\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,array,tabularx,enumitem}
\usepackage{tikz,fancyhdr,xcolor,titlesec,needspace,xurl}
\usetikzlibrary{arrows.meta,positioning,calc,fit}
\definecolor{fog}{HTML}{E4EEEE}
\definecolor{accent}{HTML}{94422A}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2,numbered,open,openlevel=1}
\newcommand{\MSTitle}{Weighted Linear Matroid Parity in Deterministic $\widetilde{O}_{\varepsilon}(nr^{3/2+\varepsilon}\log(2+W))$ Time}
\newcommand{\MSDisplayTitle}{Weighted Linear Matroid Parity\\[3pt]in Deterministic $\widetilde{O}_{\varepsilon}(nr^{3/2+\varepsilon}\log(2+W))$ Time}
\newcommand{\MSPaperTitle}{Weighted Linear Matroid Parity in Deterministic \unichar{213}\textunderscore\unichar{949}(nr\textasciicircum(3/2+\unichar{949}) log(2+W)) Time}
\newcommand{\MSShortTitle}{Weighted Linear Matroid Parity}
\newcommand{\MSDate}{2 January 2027}
\newcommand{\MSRecord}{Preprint}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:verification}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}
\colorlet{ink}{MSInk}
\colorlet{sea}{MSAccent}
\hypersetup{pdfkeywords={linear matroid parity, integer weights, deterministic algorithms, rectangular matrix multiplication, scaling}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Pf}{Pf}

\DeclareMathOperator{\id}{id}
\newcommand{\dif}{\mathbin{\triangle}}
\newcommand{\trp}{^{\mathsf T}}
\newcommand{\Oh}{\mathcal O}
\newcommand{\soft}{\preccurlyeq}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Mprod}{\mathcal M}

\newcommand{\code}[1]{\textnormal{\small\texttt{#1}}}
\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2em}}
\makeatother
\newcommand{\contentsgroup}[1]{\par\addvspace{8pt}\noindent{\bfseries\color{ink}#1}\par\nobreak\vskip2pt}
\newcommand{\tocband}[1]{\addtocontents{toc}{\protect\contentsgroup{#1}}}
\titleformat{\subsubsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsubsection}{.7em}{}
\AddToHook{cmd/subsubsection/before}{\Needspace{6.5\baselineskip}}
\AddToHook{cmd/section/before}{\Needspace{7.5\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6.5\baselineskip}}
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.53em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\maketitle
\begin{abstract}
The columns of an $r\times n$ matrix over an arbitrary field come in pairs.
Each pair has an integer weight of absolute value at most $W$. We seek a
maximum-weight set of pairs whose columns are jointly independent. For $r,n>0$
and fixed $\varepsilon>0$, our deterministic algorithm uses
$\widetilde{O}_{\varepsilon}(nr^{3/2+\varepsilon}\log(2+W))$ arithmetic,
comparison and array operations. Only logarithmic factors in the dimensions are
suppressed. This improves the row exponent from $5/3+\varepsilon$ in our
earlier scaling algorithm (Hexagon 2701.00763, Theorem 1.1). We process the
weights one digit at a time. Two exchanges that work separately can fail
together through cancellation. A basis of local responses lets us find
compatible choices. We build these bases by calling a weighted solver
recursively, an idea we first developed for weighted linear delta-matroid
intersection (Hexagon 2701.00775). Each call solves just one digit. Lean 4
verifies optimality, termination and the operation bound for each fixed field.
\end{abstract}
\MSGuide{Section~\ref{sec:idea} gives the idea.
Section~\ref{sec:pass} lists the steps for one digit.
Section~\ref{sec:finish} proves the bound.}

\tocband{Problem and reduction}
\section{Introduction}\label{sec:intro}

A matrix has its columns arranged in pairs. We may take both columns of a
pair, or neither. A choice is feasible when all the columns taken together
are linearly independent. How much more does it cost to maximize a
sum of integer weights than to maximize the number of pairs?

This question includes two classical optimization problems. A graph edge
$uv$ gives the pair of unit vectors $(e_u,e_v)$, so feasible choices
are matchings. Two matrices over a common field, with respective columns
$a_i$ and $b_i$ labelled by the same objects, give the pairs
$((a_i,0),(0,b_i))$. Feasibility is then common independence in the two
linear matroids. In linear matroid parity there is no restriction on the
two columns of a pair. Costs on the pairs can change the preferred
cardinality, even when they are all positive.

\subsection{Result}

Let $A$ have $r$ rows and $n=2p$ columns over a field $\F$. Let
$\pi$ biject the labels $(i,0),(i,1)$, $1\le i\le p$, with the column
indices. Write $D(J)=\pi(J\times\{0,1\})$ and $A_J=A[:,D(J)]$.
A weight function $w\colon [p]\to\Z$ gives
$w(J)=\sum_{i\in J}w_i$. We allow the empty set and all ties.

\begin{theorem}\label{thm:main}
For every $\eps>0$ there is a deterministic algorithm over arbitrary fields
that, given $A,\pi,w$, returns a set $J\subseteq[p]$ attaining
\[
       \max\{w(K):K\subseteq[p],\ \rank A_K=2|K|\}.
\]
There are constants $C>0$ and $d\in\N$, depending only on $\eps$, such that
for $r,n>0$ and any $W\ge\max_i |w_i|$ the number of elementary operations
is at most
\begin{equation}\label{eq:main}
    C n r^{3/2+\eps}\bigl(\log(n+r)\bigr)^d\log(2+W).
\end{equation}
If either dimension vanishes, the empty set is returned in constant time.
\end{theorem}

The algorithm works in the input field, including in characteristic two.
It needs neither independent rows nor the existence of a basis made up of
pairs. The bound $W$ is for analysis only. We count arithmetic in $\F$,
zero tests, basic arithmetic and comparisons on costs and dual variables,
index operations and individual array accesses. Section~\ref{sec:tools}
gives the conventions. In particular, \eqref{eq:main} is an arithmetic
bound. Bit complexity for rational inputs is a separate question.

With polynomially bounded weights and $n=\Theta(r)$ this gives
$O_{\eps}(n^{5/2+\eps})$ operations by using a smaller internal
accuracy parameter. For unrestricted aspect ratios the exponent loss
applies to the row dimension alone. The factor in the weight magnitude
is a single logarithm, even though the algorithm solves weighted
subproblems at several levels.

\subsection{Related work}\label{sec:literature}

\paragraph{Representability and augmentation.}
Lawler's matroid parity problem~\cite{lawler} separates two ways of
accessing a matroid. With an independence oracle the number of queries
can be exponential~\cite{lovasz,jk}. Lov\'asz gave a min--max theory
and a polynomial algorithm in the represented case and developed
applications of matroid matching~\cite{lovasz,applications}.
Gabow and Stallmann~\cite{gs} turned the search for an improvement into
an augmenting path algorithm with blossoms. Orlin and Vande Vate
\cite{ov} reduced parity to a sequence of matroid intersection
problems. Orlin~\cite{orlin} later simplified and accelerated this
approach.

\paragraph{The cardinality problem.}
The alternating matrix formulation of matroid matching
\cite{gi} leads to fast randomized algorithms. Cheung, Lau and
Leung~\cite{cll} obtain $O(nr^{\omega-1})$ time with sufficiently many
sampling points, where $\omega$ denotes a feasible square multiplication
exponent. Pak~\cite{pak} gives elementary deterministic algorithms for
skew-symmetric completion over the rationals. For arbitrary fields, Hamada
and Iwata~\cite{hi} give a shortest augmenting path algorithm in
$O(nr^2)$ time using fast matrix multiplication. The comparison of
shortest lengths with the remaining possible gain is central to their
algorithm. Matoya~\cite[Theorem~1.1]{matoya} groups augmentations of
one shortest length, obtaining
$O_{\F,\eta}(nr^{3/2+\eta}+n\sqrt r\,\log(2+n))$ operations for each
$\eta>0$. We use the comparison, the survival of completing columns
and the search procedures of that work. On the graphic special case,
with $m$ pairs of edges on $s$ vertices given by their endpoints,
tree queries allow several gains per search in
$O(s+m\sqrt{s}\log(2s))$ total time~\cite[Theorem~1.1]{graphic}.
An important distinction here is that a single weighted search may
have to return several alternative realizations of the same local
linear space.

\paragraph{Integer weights and exact weights.}
In the polynomial matrix approach one can introduce a variable whose
exponent records weight. Camerini, Galbiati and Maffioli~\cite{cgm}
and Cheung, Lau and Leung~\cite{cll} give randomized algorithms
with pseudopolynomial dependence on the weights
\cite[Section~1]{ik}. A different objective asks which weights
occur at all. For zero--one weights, Sato and
Yamaguchi~\cite[Theorem~4.3]{sy} use a matrix pencil to test all
possible parity basis weights simultaneously with high probability
in $O(nr^{\omega-1})$ field operations, subject to their finite-field
size and square-root assumptions. Constructing a basis for a
specified weight has a separate cost.

\paragraph{Optimization by a dual search.}
Iwata and Kobayashi~\cite{ik} gave a deterministic polynomial algorithm
for weighted linear matroid parity. They related a polynomial Pfaffian to
a primal--dual search and allowed blossom structure in the fundamental
matrix. Their minimum-weight parity basis algorithm takes $O(n^3r)$
arithmetic operations for rank $r$ and ground set size $n$
\cite[Theorem~11.1 of the preprint]{ik}. Pap~\cite{pap} independently proposed a polynomial algorithm for
weighted linear matroid matching. The operation count in the theorem
of Iwata and Kobayashi is independent of weight magnitudes. We allow
a logarithmic dependence on them to reduce the exponents of the
matrix dimensions.
Binary scaling has a long history in matching and matroid intersection,
in particular in the algorithms of Gabow and Tarjan~\cite{gt} and
Gabow and Xu~\cite{gx}. In the intersection special case a Las Vegas
algorithm achieves expected $nr^{3/2}\operatorname{polylog}(2+r)$
cost for signed real weights~\cite[Theorem~1.1]{wmi}.

\paragraph{Earlier bounds and the origin of the recursion.}
For full row rank, the earlier arithmetic algorithm~\cite[Corollary~10.1]{prior}
takes $O_\eta(rn^{5/2+\eta})$ operations independently of weight magnitudes.
The word RAM variant~\cite{word} treats a fixed finite field and polynomially
bounded integer weights. For signed integer weights the scaling algorithm
of Matoya~\cite[Theorem~1.1]{old} gives row exponent $5/3+\eta$
with linear dependence on $n$ up to logarithms, allowing dependent rows.
We retain its reduction to successive basis problems and its dual
certificates~\cite[Section~3]{old}. The new step is to keep local alternatives
in order of the number of pairs they change.

The idea of recursively calling the weighted solver to construct a basis
of local responses first arose in the author's work on weighted linear
delta-matroid intersection~\cite[Theorem~16.1 and Lemma~16.6]{fastldmi}.
There the recursion decreases the number of pairs~\cite[Section~21.2]{fastldmi}.
Here each call runs an earlier algorithm for a single digit. We use
its final exchange table to obtain several alternatives. The number of
levels is fixed by $\eps$ before we see the input.

\paragraph{Other extensions.}
Geelen, Iwata and Murota~\cite{gim} treat parity for linear
delta-matroids. In the related intersection problem, Koana and
Wahlstr\"om~\cite{kw} exploit contraction representations. The weighted
variants include a deterministic strongly polynomial algorithm for
projected instances~\cite{ldmi} and faster randomized witness recovery
with a dependence on the sum of the absolute weights~\cite{witness}.
Gijswijt and Pap~\cite{gp} give an algorithm for weighted fractional
matroid matching. Oki and Soma~\cite{os} use noncommutative rank
for fractional linear matroid parity. Here the output is a set of original pairs, and the
two columns of each pair are used with the same binary decision.

\paragraph{Matrix multiplication.}
The square exponent upper bound $9/4$ of OpenAI~\cite{oai} and the
rectangular analysis of Uzna\'nski~\cite{uz} have versions valid over
every field by Amanov, van den Berg and Zuiddam~\cite{mm}. The
rectangular bound matters twice. It lets a batch of changes affect an
entire table at nearly the cost of reading the table, and it lets us
work with many more columns than rows. We give the conversion from
bilinear rank to our elementary operations in Lemma~\ref{lem:mm}.

\begin{table}[!ht]
\small\centering
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Source} & \textbf{Objective} & \textbf{Operation bound}\\
\midrule
Hamada--Iwata~\cite{hi} & Cardinality & $nr^2$\\
Matoya~\cite{matoya} & Cardinality &
 $nr^{3/2+\eta}+n\sqrt r\,\log(2+n)$\\
Iwata--Kobayashi~\cite{ik} & Minimum-cost basis & $n^3r$\\
Matoya~\cite{old} & Maximum weight & $nr^{5/3+\eta}\Lambda\log(2+W)$\\
Theorem~\ref{thm:main} & Maximum weight & $nr^{3/2+\eta}\Lambda\log(2+W)$\\
\bottomrule
\end{tabular*}
\caption{Selected deterministic bounds over arbitrary fields in
$O$ notation. For comparison assume full row rank $r$ and $n$ columns.
Here $\eta>0$ is arbitrary and $\Lambda$ denotes a fixed power of
$\log(n+r)$ that may differ between rows. The last two rows allow
any cardinality and signed integer weights.}\label{tab:comparison}
\end{table}

\clearpage
\subsection{What the algorithm does}\label{sec:idea}

\paragraph{Make the objective more precise one bit at a time.}
We first turn the problem into finding a cheapest basis of pairs.
In a single scaling step the previous optimum gives a bound on how
far the new solution can be from the current dual lower bound.
During the step we complete the current pairs to a basis with
individual unit columns, called \emph{singletons}. A successful
augmentation uses up two of them. Prices specify which exchanges can
be made without any slack in the lower bound. At fixed prices we look
for such exchanges. When they run out we move the prices.

\paragraph{Why two good exchanges need not combine.}
Take the pairs $A_0=(e_1,e_2)$ and $B_0=(e_3,e_4)$.
Consider the following alternatives.
\[
 A_1=(e_1+e_3,e_2),\quad B_1=(e_1+e_2+e_3+e_4,e_4),
 \quad B_2=(e_1+e_2,e_4).
\]
Every choice $A_i,B_j$ contains $e_2,e_4$. Test the other two
columns in the quotient by $\Span(e_2,e_4)$, in basis $e_1,e_3$.
The entries of the array are their two-by-two determinants.
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{c|ccc}
     & B_0 & B_1 & B_2\\ \hline
 A_0 & 1 & 1 & 0\\
 A_1 & 1 & \color{accent}\mathbf{0} & \color{sea}\boldsymbol{-1}
\end{array}
\]
The two changes to $A_1$ and $B_1$ work separately. Taken
together, they leave the same direction twice. The alternative
$B_2$, which fails against $A_0$, works against $A_1$. This
example works in every characteristic.

\paragraph{Retain alternatives until they meet.}
A part of the matrix separated by a positive dual constraint interacts
with the rest through a small set of linear tests. The answers to
these tests span a vector space. We keep a basis of responses
and the sets of original pairs producing them. In some lists we
store each basis vector up to scaling and addition of earlier
vectors. This preserves the span of every prefix of the list.
By ordering the responses by the number of changed pairs we can
therefore use one basis for every threshold on this number.
If cancellation occurs in a joint test, as in the example above,
we can revise a local choice. For a small part we obtain the ordered
basis by solving smaller weighted problems of the same kind with
an additional test column.

\paragraph{Pay for the changes that are actually made.}
Changing many pairs in a successful exchange might at first seem
unhelpful. While there are many singletons, we change the costs
of all these pairs slightly in favour of their new membership.
This locks in their decisions for later tight exchanges at the
same prices. A dual estimate over the whole digit bounds the total
number of paid changes. We try to obtain several gains together,
doubling a cap on their number as needed. With fewer singletons
we make the cost adjustments selectively. We store some local
decisions as linear data and expand them when needed.
At the very end we can afford to work directly with all the entries.

\newpage
\paragraph{Why the exponent tends to $3/2$.}
Suppose a weighted step is already available with row exponent $\beta$.
Use a row threshold that can grow up to order $r^a$ to decide
which parts to solve recursively.
After summing over the search the two principal row exponents are
\[
       \underbrace{1+a(\beta-1)}_{\text{smaller weighted problems}}
       \qquad\text{and}\qquad
       \underbrace{5/2-a}_{\text{work on larger parts}} .
\]
Balancing them gives $a\beta=3/2$. Repeating this construction a
fixed number of times, chosen before the input is given, brings the
exponent as close to $3/2$ as desired. What makes this calculation
possible is a square-root bound in the cap, together with a bound on
the sum of those square roots \emph{over the whole digit}. The proof
will establish both bounds, including unsuccessful trials.
\subsection{Guide to the proof}\label{sec:guide}

Sections~\ref{sec:tools} and~\ref{sec:scale} reduce the theorem to
one digit. Here is a guide to the rest, using the parameters of
that digit. Its extended matrix has $\rho$ rows and $P$ pairs.
Write $N=P+\rho$. A set $B$ of pairs is completed to a basis
by a set $I$ of singletons, so that $2|B|+|I|=\rho$.

\paragraph{What can be changed.}
Section~\ref{sec:prices} gives two descriptions of the same search.
A tree on the singletons gives a lower bound on the cost of an
exchange. A forest on the pairs records how to attain equality.
Section~\ref{sec:bridge} converts this information back into a
certificate for the next digit.
Sections~\ref{sec:source}--\ref{sec:budget} show how to move the
prices and bound the cumulative changes. In particular
Lemma~\ref{lem:prefix} holds after \emph{every} finite sequence
of legal steps. It will be used to prove termination.

\paragraph{Which search to use.}
The number $v=|I|$ starts at $\rho$ and never increases.
With $R=\lfloor\sqrt\rho\rfloor+1$ and
$b=\min(R,\lfloor\sqrt R\rfloor+1)$, the table describes which search to run next. The initial price
is always exhausted by the upper-band procedure. We switch bands
only after finishing the current sequence of capped trials.

\begin{center}
\small\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textbf{Singletons} & \textbf{Use of the exchange table} & \textbf{Bound proved in}\\
\midrule
$v>4096R$ & Try for several gains. Carry forward useful choices after changing prices. & Theorem~\ref{upper:main}\\
$b<v\le4096R$ & Seek one gain at a time. Keep part of the table implicit within a period. & Theorem~\ref{middle:main}\\
$0<v\le b$ & Use the full table and rebuild it after a gain. & Lemma~\ref{middle:endgame}\\
$v=0$ & Output a basis and a new certificate. & Lemma~\ref{lem:restriction}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Why the proof is in this order.}
The simplest fixed-price search is in Section~\ref{sec:plainsearch}.
Sections~\ref{upper:tools}--\ref{flags:weighted} supply ordered
choices for the first row of the table. Starting in
Section~\ref{upper:walk} we show how to use these choices without
repeating the work of building them. In Section~\ref{middle:phases}
we prove the last search bound first. Then
Sections~\ref{middle:virtual}--\ref{middle:band} show how to reach
this range. Only Section~\ref{sec:finish} iterates the improvement
and returns to the original $r,n,W$. Section~\ref{sec:pass}
summarizes one digit in order of execution. The formalization
is described after the proof.

\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup\small\tableofcontents\endgroup
\clearpage
\section*{Notation used across sections}
\phantomsection\addcontentsline{toc}{section}{Notation used across sections}
The table gives the conventions used at the interfaces between
sections. Local calculations occasionally reuse a letter, for
example $K$ for a matrix and for a count of changes. Page numbers
lead to the definitions or their first use.

\begingroup\small
\newcommand{\keyrow}[3]{$#1$ & #2 & \pageref{#3}\\}
\newcommand{\keyhead}[1]{\multicolumn{2}{@{}l}{\bfseries\color{ink}#1}&\textbf{Page}\\\midrule}
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.25}
\begin{center}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\keyhead{Dimensions and objectives}
\keyrow{A,\pi,w}{Input matrix, pairing, signed weights to maximize}{thm:main}
\keyrow{r,n=2p,W}{Rows, columns and bound on absolute weights}{thm:main}
\keyrow{D(J),\,B\dif J}{Endpoints of pairs in $J$, symmetric difference}{sec:intro}
\keyrow{H}{Row bound $\min(r,n)$ after optional row reduction}{sec:scale}
\keyrow{\rho_0,p_0}{Rows and pairs of an ordinary digit problem}{sec:scale}
\keyrow{c,Z,w}{Current prefix, marks, costs $4c-4\cdot\mathbf{1}_Z$ to minimize}{eq:mark}
\keyrow{u,\rho,P}{Private pairs, extended rows $\rho_0+2u$ and pairs $p_0+u$}{def:carry}
\keyrow{N}{A bound within a constant factor of $P+\rho$}{sec:prices}
\addlinespace[9pt]
\keyhead{The search within a digit}
\keyrow{B,I,v}{Pairs in the basis, unit columns completing it, $v=|I|$}{sec:prices}
\keyrow{K,C}{Nonbasic columns in the basis, alternating exchange table}{eq:dictionary}
\keyrow{V,S,\Delta(V)}{Pairs flipped, singletons consumed, change of pair cost}{eq:num}
\keyrow{d_i,\lambda_e,\Phi(S)}{Singleton price, edge length, sum of lengths crossed oddly}{eq:num}
\keyrow{\mu_{ij},F}{Least cost difference to consume $i,j$ alone, lower bound for a complete basis}{eq:mu}
\keyrow{q_i,l,h}{Doubled axis price, branch length and hub of a component}{sec:forest}
\keyrow{f}{Functional reading the hub coordinate after the shear}{eq:shear}
\keyrow{A,K,E}{Common move area, mark changes and exceptional moves}{eq:area}
\keyrow{G,k}{Cap on the number of gains, number of real flips in a trial}{upper:capped}
\keyrow{D,S}{Flip set and \emph{remaining} singletons in a capped search}{upper:capped}
\keyrow{R,b}{Threshold parameters of orders $\sqrt{\rho}$ and $\rho^{1/4}$}{middle:phases}
\addlinespace[9pt]
\keyhead{Cost estimates}
\keyrow{L(x),\,\soft}{Binary logarithm rounded down after adding two, comparison allowing small powers of height and logarithms of width}{sec:tools}
\keyrow{\Mprod(a,b,c)}{Cost of multiplying arrays of sizes $a\times b$ and $b\times c$}{lem:mm}
\keyrow{\sigma}{Exponent of an available digit algorithm}{eq:digit}
\keyrow{\beta_j,a_j}{Target exponent and cutoff exponent in improvement $j$}{eq:sequence}
\bottomrule
\end{tabularx}
\end{center}
\endgroup

\noindent
Two conventions are useful when reading the longer proofs.
Black axes are basic and white axes are nonbasic in the physical
table. An axis can change color at a pivot. The numerical tree
on singletons uses ordinary costs. The forest on the pairs uses
twice these costs, so consuming a singleton of numerical price
$d_i$ contributes $-2d_i$ to a scalar test.

\clearpage
\section{Elementary costs and algebraic tools}\label{sec:tools}

\subsection{Conventions}

We count a field addition, subtraction, multiplication, division by
a nonzero element and zero test at unit cost. Tests of equality use
subtraction. Integer weights and dual variables are kept separately.
We charge for each basic arithmetic operation, comparison and exact
or rounded halving on these numbers, for each index operation and for
reading or writing one entry. An array may have a specified default
outside its written domain. For example, the empty answer can be given
by an array with default false and no exceptions. For positive dimensions
we materialize the output bits. Dimensions, pair identifiers and links in
lists are indices. Fixed parameters of the algorithm can affect its
constants. Evaluation uses no ordering of $\F$.

Write $L(u)=\lfloor\log_2(2+u)\rfloor$. For a computation of height
$m\ge1$ and width parameter $N\ge m$ we use
\[
         X\soft Y \quad\Longleftrightarrow\quad
         \text{for every fixed $\eta>0$,}\quad
         X\le C_\eta m^\eta L(N+m)^{d_\eta}Y.
\]
Constants may also depend on fixed design parameters. They are uniform over fields.
A bound of this form allows a choice of algorithm for each $\eta$.
Unless otherwise specified, $m$ is the current row bound and $N$ is
within a constant factor of the row bound plus the number of pairs.
When using this convention at several levels we first fix the finite
number of levels, then choose the losses small enough. No factor
$N^\eta$ or $W^\eta$ is suppressed. We write $\widetilde O$ for bounds
with logarithmic factors only. A zero dimension that eliminates an
entire loop costs a constant test, charged to the caller.

We use the following accounting throughout.
\begin{itemize}
\item A scan of $k$ locations is $O(1+k)$. Sorting $k$ keys by merging
sorted halves uses $O(1+kL(k))$ comparisons and cell operations.
A comparison of tuples pays for the entries examined. Bucket lists on
a dense universe are built by counts, prefix sums and a scatter in
time linear in the list plus the universe size. Repeated clearing
can use a list of touched cells. Union, difference, intersection and
tests of containment of ordered index lists use a merge scan.
\item A dictionary with $k$ entries can use a tree with all leaves at
one depth and two or three children per internal node. A search visits
$O(L(k))$ nodes. Splitting an overflow into two nodes, or repairing
a deficit by borrowing from a sibling or merging, visits a constant
number of cells at each level up to a possible root change. Counts,
extrema and subtree sums update along these same paths. An interval
splits into $O(L(k))$ complete subtrees along two boundary paths.
A binary heap also uses $O(L(k))$ comparisons and moves per change
by following a parent or child path. We charge for all such operations.
\item A rooted tree with $k$ records admits a traversal in $O(k+1)$ by
storing the next child index at each active vertex. Entry and exit
times give subtree intervals. Storing the ancestor at each power of
two by composing the preceding pointers takes $O(1+kL(k))$.
Lifting the deeper vertex, then lifting both from the largest powers
down while they stay distinct, finds a common ancestor of greatest
depth in $O(L(k))$. In an acyclic graph, repeatedly removing a
vertex of indegree zero visits every incident arc once, using lists
and a queue. For merging disjoint lists we may relabel the smaller
one, so the size of the class of a relabelled item at least doubles.
\item An indirect table is charged for its access program. In particular
if a reference consists of a test, an index translation and one older
reference, a chain of $h$ such views costs $O(1+h)$ per entry.
For branching references we count every contributing entry and every
combining operation. A table evaluated only on demand may instead be
materialized, paying once for each entry obtained and written.
\end{itemize}
In estimates for one digit a convenient convention is to charge a
computation $T$ with allowed extra read cost $Q$ if, for a common
allowance $B$ covering the incoming extra cost and a constant times
$Q$, it costs $O(T(1+B))$ and passes on extra cost at most $B$.
A sequence then adds the $T$'s and may use the same maximum allowance.
When returning a new view we account for the added depth before using
this convention. In particular a chain of earlier weight digits will
be cut by writing a fresh table. All additional read allowances below
are polylogarithmic or are charged explicitly to the local operation.
No comparison of arbitrary vectors, search or set operation is a
single instruction.

\subsection{Products and elimination}

For positive dimensions let $\Mprod(a,b,c)$ denote a cost for
multiplying an $a\times b$ array by a $b\times c$ array, including
storage of the result. For $x\ge y\ge z\ge0$ define
\[
   U(x,y,z)=x+y+
   \begin{cases}
   \dfrac{[\max\{(x+y)z-xy,0\}]^2}{4xyz},&z>0,\\[3pt]
   0,&z=0 .
   \end{cases}
\]
At other arguments sort the three exponents first.

\begin{lemma}[Rectangular products]\label{lem:mm}
For fixed exponents $x,y,z\ge0$, fixed $\gamma>0$, and $u\ge1$,
\[
  \Mprod(\lceil u^x\rceil,\lceil u^y\rceil,\lceil u^z\rceil)
       =O_{x,y,z,\gamma}(u^{U(x,y,z)+\gamma}).
\]
This bound works with one program for all shapes on a fixed compact
range of exponents if the right side is allowed an arbitrarily small
additional positive power. In particular the square exponent $9/4$
and the product exponent $2$ for $(1,1/2,1)$ can be used with
arbitrarily small positive losses.
\end{lemma}

\begin{proof}
We use the integer block formulas of~\cite[Lemma~C.1]{old},
also given in real-exponent form in~\cite[Proposition~A.1]{fastldmi}.
The exponent agrees with the all-fields bound of~\cite[Theorem~1.2]{mm}.
Here is the specialization that makes the constants independent of
the field. Sort the positive rational exponents as $x\ge y\ge z$
and set $z'=\max\{z,xy/(x+y)\}$. Then
\[
 \frac{(xy+xz'+yz')^2}{4xyz'}
 =x+y+\frac{((x+y)z'-xy)^2}{4xyz'}=U(x,y,z).
\]
Choose $k$ clearing the denominators of $x,y,z,z'$. Apply the
integer formula to $(kx,ky,kz')$ with slack $k\gamma$. Its exponent
is homogeneous of degree one. Thus for some $t=h^k$, $h\ge2$,
we obtain a formula of length $d<t^{U+\gamma}$ for
$(t^x,t^y,t^{z'})$. Restrict the third dimension to $t^z$.
Permutations are allowed because permuting the three indices of
$\sum_{ijk} X_{ij}Y_{jk}Z_{ki}$ simply permutes the factors and
renames coordinates, possibly by transposition. Map all coefficients
by $\Z\to\F$. The coefficient identities survive in every characteristic.
The fixed integers can be formed from zero and one with a fixed
number of additions and subtractions.

For clarity, a formula of rank $d$ multiplies $d$ linear combinations
of left blocks by the corresponding $d$ linear combinations of right
blocks, then uses fixed linear combinations of these products. Comparing
coefficients of an entry of the left argument times one of the right
shows that every term has precisely the required coefficient in every
output position. Block substitution preserves this order of the factors.
For base $t^h$ the cost satisfies
\[
  T(h)\le dT(h-1)+C\bigl(t^{h(x+y)}+t^{h(y+z)}+t^{h(z+x)}\bigr).
\]
Indeed each array cell in a linear combination is read, scaled, added
and written a bounded number of times, and the number of blocks is
fixed. The geometric sum after division by $t^{h(U+\gamma)}$ is bounded.
Padding to the first level with sufficient dimensions and trimming
visit the padded arrays once. A unit dimension also admits the direct
dot or outer product bound.

The function $U$ is continuous, including on the boundary, since the
correction is at most $z/4$ when $z$ is smallest. Round exponents up
on a sufficiently fine finite rational grid. Uniform continuity
pays for the rounding by the additional loss, which can be taken
from $\gamma$ for a single fixed shape. Testing rounded capacities
uses integer powers with fixed exponents and comparisons. For example,
to test $a\le u^{s/t}$ for integral base $u$, compare $a^t$ and $u^s$.
The base may always be rounded up to an integer first. This gives a
finite list of fixed schemes independent of the input.
\end{proof}

The next consequences are used repeatedly. They hold also for
permutations of the dimensions, counting additions of partial products
when a split is along an inner dimension. With $b^2\le m$ one has
\begin{equation}\label{eq:thin}
       \Mprod(a,b,c)\soft ac+(a+c)b^2.
\end{equation}
Indeed, if $\max(a,c)\ge b^2$, tile the two outer dimensions in
blocks of size $b^2$. The total padded area is at most
$(a+b^2)(c+b^2)\le 2(ac+(a+c)b^2)$. In the other case take square
outer side $u=\max(a,c)$ and split $b$ into blocks of size
$\lceil\sqrt u\rceil$. Their total area is $O(bu^{3/2})=O(b^2u)$.
Both arguments use base at most $m$.
Consequently on a table of size $m\times N$ a correction given by
an $m\times k$ and a $k\times N$ factor costs
\begin{equation}\label{eq:update}
       \soft Nm(1+k/\sqrt m)
\end{equation}
by splitting $k$ at $\lfloor\sqrt m\rfloor$.
Using square tiles of side $s$ also gives
$\Mprod(s,s,N)\soft Ns^{5/4}$ for $1\le s\le m\le N$.
A long side is always tiled before applying a power loss.

\begin{lemma}[Ordered elimination]\label{lem:elimination}
Let the shorter dimension be $s\ge1$ and the longer $t\ge s$.
The column basis chosen greedily in a prescribed order, the analogous
row basis and a rank factorization can be found in time $\soft ts^{5/4}$.
In the same bound one can invert the pivot submatrix and express each
column in the basis. This includes inversion of a nonsingular square
matrix, testing consistency, and finding a nonzero null vector when
one exists. An explicit full basis of a large nullspace costs in
addition the size of its output.
\end{lemma}

\begin{proof}
Here is a block elimination proof, spelling out how to keep the order.
For a square array $A$ seek $B$ such that $ABA=A$, $BA$ is upper
triangular, and each index $i$ has either row $i$ of $B$ zero or
column $i$ of $BA$ equal to the $i$th unit vector. Call the last two
conditions the order conditions. Start with $B=0$, $P=BA$, $S=A-ABA$.
Given $E$ satisfying the order conditions for $S$, make the update
\[
    B'=B+(1-BA)E(1-AB),\qquad
    B'A=P+(1-P)ES,\qquad S'=S-SES .
\]
The middle expression is triangular. A unit column of $P$ has a zero
column in $S$ and survives. A unit column of $ES$ becomes a unit
column of $B'A$. At any other index both rows in $B,E$ vanish, so
the new row vanishes too.

Pad the side to a power of two. Traverse the four blocks in column
order, taking the top block before the bottom one. On encountering
$S_{ij}$, recursively solve it and put the result in block $(j,i)$
of a zero matrix $E$. The only possible nonzero block row of $ES$
is $j$. Earlier block columns have been cleared and the diagonal
block satisfies the order conditions. Thus the update applies.
It clears $S_{ij}$ and keeps earlier zeros since the correction in
block $(a,b)$ is $S_{aj}E_{ji}S_{ib}$. For $b<j$ the last factor
is zero, and for $b=j,\ a<i$ the first is zero. At side one return
the reciprocal of a nonzero entry and zero otherwise. Each node of
side $q$ does a constant number of square products and $O(q^2)$
scalar accesses and additions outside its four children. The sum
over levels is $\soft q^{9/4}$ at the root. Trimming preserves the
conditions. Selected columns of $A$ are independent by the unit
columns in $BA$. The identity $A=A(BA)$ expresses any remaining
column using earlier selected columns, proving the greedy assertion.

For a wide matrix process strips of $s$ columns in order, adjoining
each to the previously selected columns and applying the square
procedure with padding to side at most $2s$ up to rounding. Ignoring
previously rejected columns preserves every prefix span. For a tall
matrix first choose a row basis by this strip method on the transpose,
then work on those rows. The row and column bases $I,J$ give an
invertible $A[I,J]$ and
\[
        A=A[:,J]\, A[I,J]^{-1} A[I,:].
\]
These formulas also give a consistency test by solving on $I$ and
checking the other equations. Each nonpivot column gives a null
vector by subtracting its coordinate expansion, with a unit in the
corresponding free position. These vectors are independent and span
the kernel by the pivot equations. Building the identity block
explicitly incurs only its output cost. All strip calls and matrix
products have total cost $\soft ts^{5/4}$. The same proof applies if
one must query entries of an indirect input, adding the cost of
obtaining each of its entries once.
\end{proof}

For a nonsingular pivot supported on $k$ rows of an $m\times N$
dictionary we gather the pivot block, invert it and multiply the
pivot columns and rows to form the correction. The inversion costs
$\soft k^{9/4}$ and is covered by \eqref{eq:update} for $k\le m$.
For the intermediate product of the inverse with the $k$ pivot rows
one may use $\soft Nk^{5/4}$, also covered by \eqref{eq:update}.
This statement concerns the numerical pivot. Maintaining the additional
price information will require separate arguments.

\subsection{Bordered principal blocks}\label{sec:laminar}

The following solve is used in two different parts of the
algorithm. We state it for an arbitrary family of nested or
disjoint sets so the cost does not depend on the search procedure.

\begin{lemma}\label{lem:laminar}
Let $K$ be an alternating matrix on $d$ axes. Suppose the axes
have two colors, with $K_{ij}=0$ for like colors. Each of $p$
requests consists of an even set of axes $S$ and a vector $z$
on $S$, such that
\[
       \begin{pmatrix} K[S,S] & z\\ -z\trp & 0 \end{pmatrix}
\]
has nullity one. The sets are disjoint or nested, with repetitions
allowed. A nonzero vector in each kernel can be found
deterministically in total time
\[
                    \soft (d+p)(1+d)^{5/4}.
\]
The small power loss may be taken on $1+d$ and the logarithmic
factors on $2+d+p$.
\end{lemma}

\begin{proof}
Link each set to its largest nonempty child and use the resulting
chains, putting repeated requests for an equal set in the same
chain. The inclusion tree may be read from the underlying forest
when available. In general one can sort by set size and insert
in decreasing order, keeping at each element its last inserted
container. This takes \(O(pd)\) plus sorting and covers also
the time to list the entries. Empty sets are immediate.
The largest sizes of the chains sum to \(O(d L(d))\) since
an element moving to a child off the chain at least halves its
set size. Order the axes of a chain so each request uses a
prefix. A principal prefix requested has nullity at most two,
as bordering increases rank by at most two.

In a subproblem on \(u\) axes send prefixes of size at most
\(u/2\) to the first child. For the others take the shortest
requested prefix of this second group. Eliminate a maximal
nonsingular principal submatrix of that prefix using a rank
minor across the colors. Keep its at most two residual axes
at the start of the second child's order. All remaining
prefixes there, after elimination, use at most \(u/2+2\)
axes. Apply the same elimination to all their border vectors
by one matrix product. The diagonal correction is zero since
the inverse of a nonsingular alternating matrix is alternating.
The kernel of each bordered problem thus projects bijectively
to the smaller one. After recursion reconstruct all deleted
coordinates by the same solve with multiple columns, using zeros
in columns outside each requested prefix. This procedure also
works when a border is itself the column of a matrix axis not
in the prefix.

With \(v\) requests the local cost is
\(\soft u^{9/4}+v u^{5/4}\) by Lemmas~\ref{lem:mm}
and~\ref{lem:elimination}. Use direct solves for \(u\le8\).
The depth is logarithmic, and the sums of the dimensions at a
depth are bounded by the initial chain sizes plus twice the
number of preceding splits. In a one-child step the dimension
never increases. There are at most \(p\) two-child splits.
The stated bound follows by summing.
\end{proof}

\subsection{Unweighted search with a specified completion}

A \emph{completed} choice $(J,H)$ in an $m$-row matrix consists of an
independent set of pairs $J$ and a set $H$ of separately labelled unit
columns that together give a basis. Identical vectors with different
labels are kept distinct. The dictionary is the array of columns in
this basis. A gain changes $J$ to an independent set with one more
pair. Its length is the number of pairs in the symmetric difference.
In what follows $N$ bounds the number of columns plus $m$.

\begin{lemma}[Unweighted search]\label{lem:unweighted}
Starting with a completed choice in a full-row-rank matrix one can
find a shortest gain and the two completing columns to delete, or
certify maximal cardinality, in $\soft Nm$ operations given the
dictionary, excluding restoration. One can find a maximum-cardinality
choice, with its surviving subset of $H$, in $\soft Nm^{3/2}$
operations. Allow $\soft Nm^{5/4}$ for constructing or rebuilding a
full dictionary.
\end{lemma}

\begin{proof}
We specify the results being used from the unweighted algorithm.
If there is no shorter gain than $2k+1$, Lemma~2.1 of
\cite{matoya} gives, for every independent $U$,
\begin{equation}\label{eq:comparison}
        k|U|+|U\cap J|\le(k+1)|J|.
\end{equation}
For a larger set, this follows by finding $|U|-|J|$ gains with
disjoint supports in $U\dif J$, and for smaller sets the inequality
is automatic. To see the disjointness argument, quotient by the
common columns and project onto the span of the new columns along
a complement meeting the old span trivially. Such a complement is
obtained by maximizing a subspace disjoint from both spans. If its
sum with the larger span is proper, the two sums are proper and
their union cannot cover the vector space, contradicting maximality.
Extend the old pairs in this projection by individual columns to a
basis. In the determinant of the new basis join each row and column
to its mate whenever present, as well as using the matching from
the determinant term. Group terms by their component partitions.
Choose a finest partition with nonzero signed sum. Suppressing
off-block entries leaves only its refinements, and all strict
refinements have zero sum. Thus the product of the block determinants
is nonzero. Each path between two individual rows gives a gain,
which lifts through the projection and quotient. This is the
partition argument of~\cite[Section~3.4]{hi}.

Equality in \eqref{eq:comparison} implies that the columns of $U$
span those of $J$. Indeed, if one column of a missing old pair is
outside the new span, add it. If its mate can be added too, we
contradict \eqref{eq:comparison}. Otherwise the mate's expansion uses
a column of a new pair, by independence of the old set. Replace that
column by the mate and delete its partner, thereby increasing the
overlap at the same cardinality, again a contradiction. Thus a subset
of $H$ still completes $U$. When $2k+1$ is the actual shortest
length, every shortest gain and every tight batch of such gains
has this equality
\cite[Lemmas~2.2 and~2.3]{matoya}.

To find just one gain, length one is tested on the residual singleton
rows of the two columns of each unselected pair. Two independent
restrictions give two pivot rows. If there is no such pair, change
the two columns of every unselected pair $j$ by an invertible
two-by-two transformation to $l_j,h_j$ with $l_j[H]=0$. This takes
$O(Nm)$ by a first nonzero entry and a subtraction. For length three
try each old pair $i$. Two new pairs $j,k$ work exactly when
$l_j,l_k$ restricted to the two rows of $i$ are independent and
$h_j[H],h_k[H]$ are independent, by block triangularity.
Remove candidates with zero second vector. Give them distinct classes
and merge classes whenever a test on $H$ proves proportionality.
For fixed $i$ take the first nonzero two-vector $\alpha$, the first
one $\gamma$ independent of it, and the first nonzero one $\beta$
in a different class from $\alpha$. Missing any of the three proves
failure for $i$. If $\alpha,\beta$ are independent use them.
Otherwise one of $\alpha,\gamma$ or $\beta,\gamma$ is independent
with distinct classes. Each failed test on $H$ merges two classes.
Keep $\alpha,\gamma$ through retries. Resume the scan for $\beta$
at its current position, reusing it if its class is still different
from that of $\alpha$. Earlier positions stay ineligible since classes
can only merge. The scans take $O(Nm)$ overall, and
at most $N$ merges and the last successful test cost $O(Nm+NL(N))$,
including relabelling. A successful test identifies the two rows in
$H$ by a two-column elimination.

At this point the precondition for the synchronized search of
\cite[Sections~5 and~9, Proposition~9.1]{matoya} holds. We use its
single-search result. From a dictionary with no gains at lengths one
and three, its long search to horizon $\lfloor m/2\rfloor$ returns
a shortest gain with the two root labels, or excludes all gains up
to length $2\lfloor m/2\rfloor-1$. For $p'$ input pairs take
$h=\lfloor(\log_2 p')/m\rfloor$ in the analysis. Then
$32p'\le 2^{(6+2h)m}$ as in (3.1) of~\cite{matoya}, and the
cost is $O(Nm(1+h))=O(Nm(1+\log(2+N)))$.
The horizon suffices since the incoming pairs alone have $2(k+1)$
columns. If $|H|<2$ or $|J|<2$ the corresponding longer gain is
impossible. This proves the first assertion.

For the maximum, use Algorithm~1 of~\cite{matoya} on the matrix in
the given basis, putting $J$ first. The first sweep takes its unit
columns and can leave exactly the prescribed labels $H$ at this
point. Later steps only drop labels, by the completion property
above. Retain the surviving mask already used in that algorithm.
Theorem~1.1 there gives the stated bound including its width term.
Here and below the cited unweighted routines count field operations,
tests, indices and individual array operations, with the product bound
of Lemma~\ref{lem:mm}. Basis changes use Lemma~\ref{lem:elimination}.

For uniformity, the arbitrary-field search uses field arithmetic
and zero tests. Its only supplied coefficient tables are the
integer multiplication tables of~\cite[Section~3.3, Lemma~3.1]{matoya}.
Use the same tables in all characteristics, as in Lemma~\ref{lem:mm}.
We use Algorithm~1 throughout, with no enumeration of field elements
from the optional finite-field reduction. All remaining loop bounds
and charges in that search depend on sizes and the chosen accuracy
alone.
\end{proof}
\section{Reduction to one digit}\label{sec:scale}

\subsection{From arbitrary selections to bases}

Assume $n,r>0$. Read the columns in the order specified by $\pi$.
Put $H=\min(r,n)$. When $r>n$, retain a row basis and pad with zero
rows to $H$. A vector of coefficients annihilates the retained rows
if and only if it annihilates all rows, so simultaneous independence
of \emph{every} set of columns is preserved. Lemma~\ref{lem:elimination}
gives cost $\soft rn^{5/4}\le  nr^{5/4}$ up to the
same suppressed factors in this case. Here the power loss can use
base $n\le r$. For $r\le n$ keep the original matrix. Denote the
result by $A_0$.

In the direct sum of two copies of $\F^H$ introduce one copy of
each original pair in each summand. Also introduce $H$ \emph{links}
$((e_x,0),(0,e_x))$. Their union alone is a basis. Compute
$W_0=\max_i|w_i|$ by a scan. In either copy the expense of pair $i$ is
$W_0-w_i$ and a link costs $W_0$. A basis of whole pairs has $H$
pairs. If its two choices of old labels are $J_1,J_2$, its expense is
\[
                  HW_0-w(J_1)-w(J_2).
\]
Each choice is feasible. Conversely any feasible $J$ can be put in
both copies and completed by the same unit vectors in each. This
follows by extending its columns to a basis using the standard basis.
Hence the minimum expense is $HW_0-2\max_J w(J)$, and either copy
of \emph{any} optimum attains the desired maximum. In particular
decoding need only copy the first $p$ membership bits. The doubled
instance has $\rho_0=2H$ rows and $p_0=2p+H$ pairs. Writing its
entries costs $O(nH)$ after the $O(nr)$ input scan.

\begin{example}\label{ex:copy}
Take $(e_1,e_2),(e_1,e_3),(e_2,e_4)$ in four rows, with weights
$5,3,3$. The heaviest single pair excludes both other pairs.
Figure~\ref{fig:copy} shows the two completions in the doubled
instance. In a single copy the second and third pairs form a
basis together, and their total weight is six.
\end{example}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
  pair/.style={draw=sea,line width=1.35pt},
  link/.style={draw=accent,line width=1pt,densely dashed},
  unit/.style={circle,draw=ink,fill=white,minimum size=14pt,inner sep=0pt,font=\footnotesize},
  tag/.style={text=sea,font=\small,inner sep=1pt}]
\foreach \x/\lab in {47/{\rm I},151/{\rm II},253/{\rm I},357/{\rm II}}{
  \node[text=ink,font=\small] at (\x,113) {$\lab$};
}
\foreach \x/\a in {47/-1,151/1}{
 \draw[pair] (\x,91) .. controls +(\a*23,0) and +(\a*23,0) .. (\x,67);
 \node[tag] at ({\x+\a*29},79) {$1$};
}
\foreach \y in {43,19}{
 \draw[link] (47,\y)--(151,\y);
}
\foreach \x/\a in {253/-1,357/1}{
 \draw[pair] (\x,91) .. controls +(\a*25,0) and +(\a*25,0) .. (\x,43);
 \draw[pair] (\x,67) .. controls +(-\a*25,0) and +(-\a*25,0) .. (\x,19);
 \node[tag] at ({\x+\a*31},67) {$2$};
 \node[tag] at ({\x-\a*31},43) {$3$};
}
\foreach \x in {47,151,253,357}{
 \foreach \y/\i in {91/1,67/2,43/3,19/4}{\node[unit] at (\x,\y) {$\i$};}
}
\draw[ink!25] (202,-10)--(202,117);
\node[text=ink,font=\small] at (99,-4) {$20-5-5=10$};
\node[text=ink,font=\small] at (305,-4) {$20-6-6=8$};
\end{tikzpicture}
\caption{Two bases of the doubled instance in Example~\ref{ex:copy}.
A circle labels a unit vector in its copy. An arc labelled $i$
selects pair $i$, and a dashed segment is a link. The expenses
below the drawings precede the scaling.}\label{fig:copy}
\end{figure}

\subsection{Costs and the information passed between digits}

Multiply every expense by $H+1$. Read the resulting nonnegative
integers by binary prefixes, including leading zeros to a common
length $D=L(H)+L(W_0)+3$. Indeed
$2(H+1)W_0<2^D$. Store the successive quotients by two for each
pair in reverse order. One complete pass over this auxiliary array
costs $O(p_0D)$. Multiplication by $H+1$ could equally be done by
doubling and adding in $O(L(H))$ operations per cost. No step
stores the vector of bits of different pairs in a single integer.

At an intermediate prefix $c$, a mark set $Z$ specifies the effective
costs. In the rest of the paper $w$ within a digit denotes these costs
in the minimization problem, given by
\begin{equation}\label{eq:mark}
               w_i=4c_i-4\cdot\mathbf{1}_{i\in Z}.
\end{equation}
Marks are allowed to affect the answer at intermediate digits.
At the last prefix they cannot reverse a strict comparison of
expenses. Indeed, the difference of the numbers of marked pairs
in two bases has absolute value at most $H$, while a positive expense
gap gives a gap at least $H+1$ after multiplication. At the next
prefix $c_i=2c_i^-+\epsilon_i$ the cost of the preceding digit
$w_i^-=4c_i^--4\cdot\mathbf{1}_{i\in Z^-}$ satisfies
\begin{equation}\label{eq:gap}
         0\le 4c_i-2w_i^-=
              4\epsilon_i+8\cdot\mathbf{1}_{i\in Z^-}\le12 .
\end{equation}

We now specify a more general problem for a single digit.
Its ordinary input has $\rho_0>0$ rows, $p_0$ pairs and a known basis
$B_0$ of whole pairs. In particular $\rho_0$ is even and
$\rho_0\le2p_0$. Allow any integral prefix $c$ satisfying the two
inequalities of \eqref{eq:gap} with respect to the preceding costs.
This freedom will be needed for the subproblems. The previous basis
comes with the following certificate.

\begin{definition}[Certificate at a digit boundary]\label{def:carry}
Adjoin $u$ \emph{private pairs}, making
$\rho=\rho_0+2u$ rows and $P=p_0+u$ pairs. Of the rows, $u$ are
private rows $t_1,\ldots,t_u$. Private pair $j$ consists of a column
$v_j$ on the other rows and $e_{t_j}$. All other columns vanish
on row $t_j$. Modulo the span of the private columns, the ordinary
pairs represent the given matrix, up to an invertible row map and
invertible changes within individual pairs. The private columns are
independent. In particular a basis of the extension consists precisely
of an ordinary basis and all the private pairs. Denote this extended
matrix by $M$.

Place the row labels at vertices of a tree with integral nonnegative
edge lengths $\lambda_e$ and give them integer prices $d_x$. Each side
of every positive edge contains an odd number of rows. Write
$\dist(x,y)$ for tree distance. Require
\begin{align}
 d_x+d_y+\dist(x,y)&\equiv0\pmod 2,\label{eq:cohere}\\
 \det M[\{x,y\},D(i)]\ne0
       &\ \Longrightarrow\ d_x+d_y+\dist(x,y)\le 2w_i^- ,
           \label{eq:weak}\\
 \sum_x d_x+\sum_e\lambda_e&=2w^-(B_0).\label{eq:attain}
\end{align}
Here and below $D(i)$ means the two endpoints of pair $i$, and the
old costs are extended by zero on private pairs. Call the certificate
compact when $2u\le5\rho_0$, zero edges have been contracted,
degree-two vertices with no row have been suppressed, and there
is no nonzero $v_j(x)$ with $x,t_j$ at the same vertex and
$d_x+d_{t_j}=0$.
\end{definition}

The certificate need only store the extension, tree, prices, choice
and marks. Linear maps witnessing the representation property can
also be tracked when needed for a test column. We will specify which
ones are used. At the first prefix, take $u=0$, one vertex with zero
prices, no marks, and the links as the preceding basis. This certifies
the all-zero prefix. At later digits the tree and matrix may be
different. A compact certificate gives $\rho\le6\rho_0$ and
$P\le6p_0$, relative to the \emph{ordinary} instance each time.

\begin{lemma}[Entry and exit]\label{lem:digit}
Under \eqref{eq:gap}, a compact certificate gives an initial lower
bound for the costs $4c$ within $12\rho$ of a known basis. A complete
selection optimal for \eqref{eq:mark} on the extension, with arbitrary
marks on private pairs of raw cost zero, projects to a minimum basis
for the corresponding ordinary marked costs.
\end{lemma}

\begin{proof}
In the determinant of any full choice, expand in successive two-column
blocks. A nonzero determinant has a nonzero term of this expansion,
partitioning the rows into pairs with nonzero minors. Summing
\eqref{eq:weak} charges at least the length of each positive edge once
because of oddness. The same inequalities hold with right sides $4c_i$.
The sum on the left of \eqref{eq:attain} is thus a lower bound, and
the old choice together with the private pairs costs at most $12|B_0|$
more, by \eqref{eq:gap}. At the exit every full basis uses all private
pairs, whose costs therefore cancel in every comparison. The quotient
property gives the claim.
\end{proof}

The task of a \emph{digit algorithm of exponent $\sigma$} is to produce
a compact certificate for the new marked costs and a minimum basis,
with the new marks of its choosing, at cost
\begin{equation}\label{eq:digit}
          O_{\sigma}\bigl(p_0\rho_0^\sigma
                    L(p_0+\rho_0)^{O(1)}\bigr).
\end{equation}
We require access also to the final exchange table before repacking.
When the ordinary optimum is unique for every choice of marks,
we require the table at that basis with the normalized terminal
price forest of Sections~\ref{sec:prices} and~\ref{sec:bridge}
and the changes of coordinates within the ordinary pairs. Retain
these changes through repacking as well, modulo the common row
isomorphism on taking the quotient. We obtain these data by
saving the terminal state and tracking the two-by-two changes. The dependence of the constants on an individual
construction is understood. Costs in \eqref{eq:digit} do not contain
a factor depending on the magnitude of the previous prices.

\subsection{Compressing private pairs}\label{sec:compact}

We prove here that a moderate-size certificate can always be reduced
to the compact form. This will also justify using subproblems with
many pairs but few rows.

\begin{lemma}[Compression]\label{lem:compress}
Suppose \eqref{eq:cohere}--\eqref{eq:attain} hold with $u=O(\rho_0)$,
with a tree of $O(\rho_0+P)$ vertices. A compact certificate for the
same costs and choice is obtained in time $\soft P\rho_0^{5/4}$.
The elimination used on the ordinary columns is a quotient by
compulsory columns.
\end{lemma}

\begin{proof}
Throughout, contract zero edges and replace any two consecutive edges
at a degree-two vertex with no rows by their sum. The positive cuts
are still odd. There is no empty leaf. Write $V$ for the number of
remaining vertices and $f_x,g_x$ for the number of rows and degree
at vertex $x$. Counting the rows in the components off $x$ gives
$f_x\equiv g_x\pmod2$, and $f_x\ge g_x$ if $g_x\le2$.
Consequently $V\le2\rho$ by summing $3\le g_x+2f_x$.

\paragraph{Elimination.}
In the matrix of the $v_j$, keep as a separate submatrix each block
of rows $i$ and indices $j$ at one vertex with
$d_i=-d_{t_j}$ fixed. Select a full-rank square minor in each block.
Let $X,J$ collect the selected rows and indices. In the \emph{full}
matrix on $X,J$ these minors form the diagonal blocks of an invertible
matrix $B$. Indeed any nonzero $v_j(i)$ satisfies
$d_i+\dist(i,t_j)\le-d_{t_j}$ by the minor using $t_j$.
Thus sorting by $d_i$ and $-d_{t_j}$ yields an upper block triangular
matrix, with no off-site entries at a common price.

Eliminate the columns $v_j$ for $j\in J$ using $B$, and delete the
rows $X$, the private rows $t_j$ and those private pairs. This is
a Schur complement and hence the desired quotient. To check prices,
the new row at $s$ is the old row at $s$ minus a combination of
rows at $i\in X$ satisfying
\begin{equation}\label{eq:rowtravel}
                 d_s+\dist(s,i)\le d_i .
\end{equation}
In fact the block inverse is the inverse of the diagonal times a
finite geometric sum in a strictly upper triangular block matrix.
Each diagonal inverse stays at one location and price. Every other
factor obeys the displayed bound and these bounds compose by the
triangle inequality. Expand any nonzero new two-row minor in the
old rows. At least one term is nonzero. Apply \eqref{eq:rowtravel}
to both of its rows, with the triangle inequality, to get
\eqref{eq:weak}. A correction between equal prices can only use the
same-price diagonal block and the same vertex. There the Schur
complement is zero by the full-rank choice. Thus all local zero-slack
private entries are cleared in one sweep. Each deleted row pair has
price sum zero at one location, preserving oddness and
\eqref{eq:attain}. Remaining private units are untouched.

\paragraph{Reducing the tree.}
After a sweep let $z_x$ count the private rows at $x$.
In the determinant expansion of the certified basis take a nonzero
product of two-row minors. All its inequalities are equalities
and each positive edge is traversed exactly once by the paths
joining paired rows, by \eqref{eq:attain}. Every private path has
positive length by the sweep. Thus
\[
   u\le V-1,\qquad z_x\le g_x,\qquad
   \sum_x(f_x-g_x)_+\le\rho_0 .
\]
For the last inequality, at most $g_x$ rows at $x$ can have paths
leaving $x$. Every row matched locally belongs to an ordinary minor,
and there are $\rho_0$ such rows in all. Here $y_+=\max(y,0)$.

If $2u>5\rho_0$, call a vertex eligible when
$g_x\le2$, $f_x=g_x$ and $f_x\le z_x+1$. At least $V/64$
eligible vertices of one side of the tree bipartition can be chosen.
Indeed, with $e_x$ the eligibility indicator,
\[
        6+z_x\le2g_x+4e_x+f_x+(f_x-g_x)_+ .
\]
For degree at least three use $z_x\le f_x$. For degree one or two
use $z_x\le g_x$ and $f_x=g_x$ or $f_x\ge g_x+2$.
Summing gives $2V+4\le4\sum e_x+2\rho_0+u$.
Use $u<V$ and $2\rho_0<4u/5$ and take the larger color class.

At a chosen vertex increase all its row prices by the same amount
and decrease each incident length by that amount. Choose the first
of an incident edge reaching zero and a local private inequality
becoming equality. More explicitly the possible extra stopping
times are $(-d_i-d_{t_j})/2$ for nonzero $v_j(i)$ with both
rows at that vertex. They are positive integers by the sweep and
\eqref{eq:cohere}. There is at most one ordinary row there, so
there is no ordinary local minor. The chosen vertices are nonadjacent.
For rows in different vertices the decrease in their distance covers
the price increases at the endpoints, and any inner vertex changes
the distance by an even amount. Hence \eqref{eq:cohere} and
\eqref{eq:weak} persist. The lower bound changes by zero since
$f_x=g_x$.

Sweep again. Each chosen vertex loses an incident edge or is a
degree-two vertex at which a nonzero local private entry forces
the removal of its two rows. In the latter case, if both edges
survive, the vertex can be suppressed. These reductions count
distinct edges or distinct suppressed vertices, since the chosen
vertices were nonadjacent. The new vertex count is at most
$(1-1/64)V$. After $O(L(\rho))$ sweeps we must therefore have
$2u\le5\rho_0$.

A traversal suffices for the tree and the eligible vertices.
Sort the blocks by site and price, compute their ranks, gather
$B$ and perform the Schur complement by Lemmas~\ref{lem:mm} and
\ref{lem:elimination}. Row and column labels of the blocks are
disjoint. Their squared-size work and their products are covered
by a product with $O(\rho)$ rows and $O(P+\rho)$ columns. The
trigger times can be found by scanning the private entries.
A sweep costs $\soft P\rho_0^{5/4}$, and the logarithmic number of
sweeps is absorbed. No minimizing determinant term is computed.
\end{proof}
\tocband{Price certificates and moves}
\section{Prices and exchanges}\label{sec:prices}

We fix a digit, including its private pairs. A \emph{configuration}
$(B,I)$ consists of whole pairs $B$ and still available row labels
$I$ (called singletons) such that
\[
                     [M_{D(B)}\mid (e_x)_{x\in I}]
\]
is a basis. Thus $2|B|+v=\rho$, where $v=|I|$. Initially $B$ is
empty and $I$ contains all rows. A complete configuration has $I$
empty. Set $N=P+\rho$ or take a constant-factor upper bound for this
quantity. The numbers $P,\rho$ and $N$ refer to the present instance,
including the extension. In particular $N$ can greatly exceed $\rho$.

\subsection{An exchange table and a numerical bound}

Write the other columns in the current basis, obtaining $K$. With
the basic labels black, the other labels white, the exchange table is
the alternating matrix
\begin{equation}\label{eq:dictionary}
                   C=\begin{pmatrix}0&K\\-K\trp&0\end{pmatrix}.
\end{equation}
We use alternating to include the zero diagonal in all characteristics.
Only the rectangular block is stored. The change
$(B,I)\mapsto (B\dif V,I\setminus S)$, with $S\subseteq I$,
is feasible exactly when $C[D(V)\cup S]$ is nonsingular. Here
$C[J]$ denotes a principal submatrix. Indeed the block of the deleted
basic rows against the added columns must be square and invertible.
A change of basis within either member space of a pair of columns
is allowed, meaning a single invertible two-by-two change on the pair.
On the black side use the inverse dual coordinate change. Every test
on whole pairs is unaffected.

We use the Pfaffian with the sign of the permutation listing the
matched positions in oriented pairs. In particular
$\Pf\bigl(\begin{smallmatrix}0&a\\-a&0\end{smallmatrix}\bigr)=a$
and $\Pf(\varnothing)=1$. Congruence by a matrix $T$ multiplies
the Pfaffian by $\det T$, by multilinearity and alternation in its
rows for $TCT\trp$. Simultaneous row and column elimination splits
off nonsingular alternating blocks of size two until the remainder
is zero. This proves $\det C[J]=(\Pf C[J])^2$ for even $|J|$ and
evenness of every alternating rank, including in characteristic two.
Use zero for the Pfaffian of an odd matrix when convenient.

\begin{lemma}[Splitting a difference]\label{lem:split}
The labels of a feasible change partition into parts, each containing
whole pairs and either zero or two singleton labels, such that each
part is feasible by itself at the \emph{same} starting configuration.
The assertion still holds if some singleton labels are being restored.
\end{lemma}

\begin{proof}
In a matching term of the nonzero Pfaffian, add the given edges of
the pairs. The resulting paths and cycles give such a partition.
Group terms by partition and choose one with nonzero signed sum and
as many parts as possible. Zero contacts across its parts. The sum
that remains is the chosen sum, since every strict refinement has
signed sum zero. Up to a sign this Pfaffian is a product of the
principal Pfaffians on the parts, proving the assertion. For the
last statement keep the used unit columns in the dictionary as
individual nonbasic columns until both configurations have been
compared.
\end{proof}

The \emph{numerical tree} carries the singletons with prices $d_i$
and lengths $\lambda_e$ as in Definition~\ref{def:carry}. Keep the
oddness of both sides of each positive edge and \eqref{eq:cohere}.
For even $S\subseteq I$ put
\[
 \Phi(S)=\sum_e\lambda_e[\,|S\cap I_e|\text{ odd}\,] ,
\]
with $I_e$ on either side. The numerical invariant, for every
feasible change, is
\begin{equation}\label{eq:num}
 \Delta(V):=w(B\dif V)-w(B)\ \ge\ d(S)+\Phi(S).
\end{equation}
Initially use the tree of the incoming certificate, $Z=\varnothing$
and costs $4c$. Expand the nonzero determinant on the rows $S$ in
two-column blocks, as in Lemma~\ref{lem:digit}. Each edge counted by
$\Phi$ is crossed at least once. This proves \eqref{eq:num}.
By Lemma~\ref{lem:split} it suffices to check it for $S=\varnothing$
and for
\begin{equation}\label{eq:mu}
       \mu_{ij}:=\min_{V\ {\rm feasible\ with}\ S=\{i,j\}}\Delta(V)
                  \ \ge\ d_i+d_j+\dist(i,j).
\end{equation}
The minimum of an empty family is $+\infty$. The sum of the distances
of two-singleton parts covers every edge counted by $\Phi$.

Call an exchange \emph{tight} when $\Delta(V)=d(S)$. Each positive
edge then has even consumption on both sides. Subtract the tight
equation from \eqref{eq:num} for any further change composed with it.
This proves \eqref{eq:num} at the new configuration with the same
remaining prices and distances. Tight changes preserve the lower
bound for complete configurations
\begin{equation}\label{eq:potential}
                 F=w(B)+d(I)+\sum_e\lambda_e .
\end{equation}
Contract zero edges and suppress empty degree-two vertices whenever
necessary. At $v=0$ there is no positive edge and \eqref{eq:num}
proves optimality. A \emph{neutral exchange} is a nonempty tight
change of pairs consuming no singleton.

\begin{example}\label{ex:tight}
Let the two pairs be $(e_1,e_2),(e_3,e_4)$, with zero costs in
both digits. Put label $4$ at the centre of a three-leaf star
and $1,2,3$ at its leaves. Give each edge length $t$ for a
positive integer $t$, and take $d_4=0$, $d_1=d_2=d_3=-t$.
This is a certificate for the basis consisting of both pairs.
The only nonzero two-row minors of the individual pairs use
rows $1,2$ or $3,4$, and in both cases the prices cancel the
distance. Also $F=-3t+3t=0$ at the empty selection.
For $S=\{1,2\}$, inserting the first pair attains equality in
\eqref{eq:num}, since
\[
                0=\Delta(\{1\})=-2t+2t=d(S)+\Phi(S).
\]
Yet the exchange is tight only if $d(S)=0$. In this family that
happens at $t=0$, after contracting the three edges. This explains
why a search for tight exchanges must also know the locations of
the singletons in the tree.
\end{example}

\subsection{An algebra for exposed coordinates}

The second structure, a forest on the pairs, will permit efficient
tests for equality in \eqref{eq:num} with $\Phi(S)=0$. We describe
its algebra explicitly since choices at its nodes will later be
postponed. All exterior computations below are identities used to
prove correctness. The algorithm uses vectors and rectangular
matrices only.

For a set of axes of size $s$, put $E=\F^s$ and equip
$E\oplus E^*$ with the quadratic form $p\trp z$ on $(z,p)$.
Its polar form is $\langle(z,p),(y,b)\rangle=p\trp y+b\trp z$.
The graph $H_C=\{(z,Cz)\}$ is totally singular of dimension $s$.
The coordinate space $M_J$ given by $z_{J^c}=p_J=0$ has the same
property. Transversality $H_C\cap M_J=0$ is exactly nonsingularity
of $C[J]$. Swapping $z_i,p_i$ for $i\in J$ in this case turns
$H_C$ into the graph of an alternating matrix $C'$. It turns $M_D$
into $M_{D\dif J}$. This operation, the \emph{principal pivot},
therefore takes $J$ as the new origin. Setting $z_i=0$ and forgetting
$p_i$ deletes an axis that may no longer be used. The new black and
white sets are obtained by reversing colors on $J$. Solving the
swapped equations gives a pivot block $C[J]^{-1}$ and the usual
Schur complement off $J$. Equivalently this is the basic-column
exchange in \eqref{eq:dictionary}, up to diagonal signs. Explicitly,
let $R$ leave and $L$ enter the basis, $P=K[R,L]$, and let the other
black and white labels be $X$ and $Y$. In row order $L,X$ and
column order $R,Y$ the block after the swaps is
\[
 \begin{pmatrix}
      P^{-1} & -P^{-1}K[R,Y]\\
      K[X,L]P^{-1} & K[X,Y]-K[X,L]P^{-1}K[R,Y]
 \end{pmatrix}.
\]
Negating the axes in $L$ and $R$ gives the usual dictionary.
In particular the number of black axes never exceeds $\rho$.

For $e_T$ the increasing exterior monomial and $\iota_i$ contraction
at $i$, use the operators
\[
 \mathcal C(A)=\prod_{i<j}(1+A_{ij}\iota_j\iota_i),
 \qquad \mathcal L(T)e_i=\sum_j T_{ij}e_j
\]
where $\mathcal L$ extends by exterior multiplication. Thus if
$U$ acts on column coordinates, use $\mathcal L(U\trp)$.
In $\mathcal C(A)e_D$ the coefficient of $e_J$ for $J\subseteq D$
is
\begin{equation}\label{eq:contract}
  \epsilon(D\setminus J,J)\,\Pf A[D\setminus J],
  \qquad e_R\wedge e_J=\epsilon(R,J)e_{R\cup J}.
\end{equation}
Indeed the even factors commute, overlapping contractions vanish,
and the rest sum over matchings. Write $c(z,p)$ for exterior
multiplication by $z$ plus contraction by $p$. Its square is
$(p\trp z)\id$. Conjugation of $c$ by $\mathcal C(A)$ implements
$p\leftarrow p-Az$ as is seen first for a single factor.
Conjugation by $\mathcal L(U\trp)$ implements
$(z,p)\leftarrow (Uz,U^{-\mathsf T}p)$. The operator
$F_i=e_i\wedge(\,\cdot\,)+\iota_i$ toggles a label up to sign.
Its conjugation interchanges the two axes at $i$ and negates the
other axes. Using exterior multiplication minus contraction instead
implements the pure interchange up to a common sign. These diagonal
signs have no effect on prices and can be retained in the table.

We record two facts justifying changes of hyperbolic coordinates.
A hyperbolic basis consists of mutually polar-dual totally singular
halves $(X_i)$ and $(Y_i)$. Use $X$ for creation and $Y$ for
contraction. The common annihilator of $M_J$ on the exterior space
is the line $\F e_J$ in its original coordinates. In any hyperbolic
basis the monomial lines are defined in the same way. Indeed, for
each $i$ the products $c(X_i)c(Y_i)$ and $c(Y_i)c(X_i)$ are
complementary projections. They commute across indices and the
two operators $c(X_i),c(Y_i)$ toggle their two images isomorphically
in the relevant directions. All $2^s$ joint images thus have
dimension one. Any totally singular subspace $M$ of dimension $s$
can be made one half of such a basis. Choose polar-duals to a
basis of $M$, then add elements of $M$ to cancel their individual
quadratic values and the upper triangle of their mutual pairings.
The common annihilator of $M$ is therefore one line.

\begin{lemma}[Reading a line]\label{lem:read}
A coefficient of this line on a monomial is nonzero if and only if
projection of $M$ to that monomial's space of axes, along their
opposite axes, is invertible. Its degree-one part in creation
coordinates $X$ is nonzero precisely if $\dim(M\cap X)=1$,
and then has the direction $M\cap X$.
\end{lemma}

\begin{proof}
Interchange axes to read the monomial as the empty one.
If the projection has kernel, a nonzero pure creation operator
kills the line, forcing the scalar to vanish. Otherwise $M$ is
a graph from contraction to creation. For a vector on the line,
contraction of its degree $k+1$ part in each coordinate is then
determined by its degree $k-1$ part. If the scalar is zero, all
degrees vanish inductively. For the second assertion choose the
first creation vectors along $M\cap X$. All of them must divide
every term. In the quotient by these directions the preceding graph
argument gives a nonzero scalar and only even degrees. This also
shows that such a line is always of one parity.
\end{proof}

Give opposite axes prices $q_i,-q_i$. The value of a nonzero vector
is the maximum price in its support. This is equivalent to the flag
of spans of axes of price at most $t$, for all $t$. Define the score
of a monomial by half the sum of its $s$ chosen axis prices,
namely $q(J)-\tfrac12\sum_i q_i$ in the $z$ basis. Under a change
of coordinates preserving the flag, no nonzero term increases score.
By Lemma~\ref{lem:read} a contributing projection has a nonzero
determinant term, matching the source axes to target axes of no
higher prices. If two flags are preserved, this is true separately
at both. Consequently the change between terms at a specified
pair of maximal scores is invertible on the corresponding graded
spaces. In the product with its inverse, a path returning to both
scores must preserve both at every step.

\subsection{The forest for testing equality}\label{sec:forest}

A leaf of the forest is a whole pair. The roots and the remaining
singletons meet at a final table. Every internal merge has at least
two children and an outgoing branch of integral length $l>0$. Leaves can
also act as two-axis components without a branch. The lengths here
are independent of the numerical tree. To distinguish the two
normalizations, all prices $q$ used in the forest are in doubled
units. The two leaf prices at $i$ are integers summing to
\[
                 2w_i(1-2[\,i\in B\,]).
\]
Each singleton $x$ has price $-2d_x$. A pair may change bases
internally. For a merge use the axes produced by the children.
The contacts of different children are the entries of $C$ in
these bases, with $C$ regarded as a bilinear form. Cancel this
alternating block $A$ by $p\leftarrow p-Az$. Require
\begin{equation}\label{eq:contact}
               A_{ij}\ne0\ \Longrightarrow\ q_i+q_j\ge0 .
\end{equation}
Use the same rule for any leaf contact and for the final table.
The cumulative effect on $H_C$ at the end is $p=0$, since each
contact is removed at the first meeting of its axes. A contact with
zero price sum is called tight.

Before going up a branch, choose a hub $h$. Change the basis of
vectors by
\begin{equation}\label{eq:shear}
   e_i\leftarrow e_i-u_i e_h,\qquad u_h=0,\qquad
   u_i\ne0\ \Longrightarrow\ q_i\ge q_h .
\end{equation}
Thus the new hub coordinate is read by $f=e_h^*+\sum u_i e_i^*$.
Apply the inverse transpose on the dual side. Increase $q_h$ by $l$
and decrease all other prices by $l$. An addition at equality of
two moving prices can be included in $u$ at the bottom. For the
price flag this follows by writing, for bottom value $P_0$, top
value $P_1$ and $\alpha=q_h$ at the bottom,
\begin{equation}\label{eq:out}
   P_1(z)=\max\{P_0(z)-l,\ \alpha+l\ \text{if }f(z)\ne0\}.
\end{equation}
Omit the conditional term when $f(z)=0$. A coefficient added at
positive time has a strictly more expensive input at the bottom.
If shortened to before that time, the retained addition is a
flag-preserving change and can also be undone. We use only shears
within a color. The new prices at a merge have common parity when
the incoming components do. Every nontrivial merge used below joins
components linked by tight contacts or by readings at one price,
so it joins equal parities. A two-axis leaf can have either axis
as hub. The choice alone has no effect on the validity of the leaf.

For an input of whole pairs apply \eqref{eq:contract} at every
meeting and the exterior coordinate changes at the shears.
The price of any nonzero output $e_J$, namely $q(J)$, is at most
the input's doubled exchange cost. In fact the contraction removes
nonnegative sums and the shear replaces an axis only by a cheaper
or equal axis. For a monomial of even degree the price change on
the branch is
\[
                       (2[\,h\in J\,]-|J|)l\le0 .
\]
It vanishes precisely for the scalar and $e_h\wedge e_i$, $i\ne h$.
At the final table include the signs of any chosen singletons and
their prices. The scalar of the result is the Pfaffian of the
exchange up to a nonzero factor. This follows from the conjugations
above, or by moving all basis changes to the output and combining
the contractions. In particular a nonzero tight scalar can use
only terms with equality at every stage.

For a fixed input call the projection to the terms at its full price
its \emph{tight response}. At the top of each branch we require
\begin{equation}\label{eq:full}
       a+e_h\wedge v,\qquad v\in\Span\{e_i:i\ne h\},
       \qquad\text{the responses span this entire space}.
\end{equation}
We call the nonhub axes arms. The statement is graded by price since
each response is homogeneous in price. It holds automatically at
leaves. It means that for deciding existence of a nonzero tight test
we may replace a component by its \emph{star}, with the empty choice
$1$ and all the choices $e_h\wedge e_i$. Indeed a test with the
other inputs fixed is linear in this response. Expanding in either
spanning family, success for some choices in one implies success for
some choices in the other. This works simultaneously on disjoint
components. Recovering actual choices at the claimed cost will need
further arguments.

There is a convenient criterion for \eqref{eq:full}. At the bottom
of a branch let $f_0$ be the part of $f$ at price $\alpha$.
Contract the degree-two terms of the tight output of the children
against $f_0$, using only tight contacts at the merge. Their span must
equal $\ker f_0$. Indeed, in the sheared basis these vectors give
exactly the arms after projection away from $h$, and that projection
is an isomorphism on $\ker f_0$. The scalar one is always available.
Higher-price entries of $f$ cannot contribute at equality. This
criterion both proves fullness at formation and shows that later
additions at positive time do not change it. If an extra contact
block satisfying \eqref{eq:contact} is inserted at the top, it can
alter the tight scalar by a functional of the arms but cannot create
a new tight degree-two term, which would require a tight degree of
at least four. It may also be pushed down. Sums of two distinct
prices are no smaller below, and reversing a shear in the bilinear
form substitutes only directions of no larger price. Repeat this
argument down to the first meeting of the two axes. At length zero
the children are exposed and the outgoing shear can be undone.

\begin{example}[How five arms arise from three pairs]\label{ex:arms}
Take one black pair $U=(1,2)$ and two white pairs $V=(3,4)$,
$W=(5,6)$, all at price zero. Here the numbers denote axes.
Let the only nonzero contacts above the diagonal be
$A_{14}=A_{26}=1$. Use hub $3$ and $f_0=e_3^*+e_5^*$.
Figure~\ref{fig:arms} gives the five possible arm directions at
the end of a branch of positive length. For instance, $UV$ uses
the contact $1,4$, leaving $e_2\wedge e_3$ up to sign.
Reading with $f_0$ gives the direction $e_2$. For $UVW$ both
contacts are needed to leave two axes. They leave
$e_3\wedge e_5$, giving $e_5-e_3$. With $U$ alone the reading
vanishes, and with $VW$ no contact reduces the degree to two.
Thus at most one, two and three flipped pairs give spans of
dimensions two, four and five respectively. The last is exactly
$\ker f_0$. If we require \emph{at least} one, two and three
flips, as in \eqref{flags:all} below, the dimensions are five,
three and one. Thus the sets realizing the directions tell us
more than the full span alone.
\end{example}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
  real/.style={draw=ink,fill=white,minimum size=15pt,inner sep=0pt,font=\small,circle},
  dark/.style={real,draw=ink,fill=ink,text=white},
  hit/.style={draw=accent,line width=1.1pt,dashed},
  origin/.style={draw=sea,line width=1.15pt},
  lab/.style={text=sea,font=\footnotesize}]
\draw[origin] (8,23)--(40,23) (72,23)--(104,23) (136,23)--(168,23);
\draw[hit] (40,23)--(72,23) (104,23)--(136,23);
\foreach \x/\i in {8/3,40/4,136/6,168/5}{\node[real] at (\x,23) {$\i$};}
\foreach \x/\i in {72/1,104/2}{\node[dark] at (\x,23) {$\i$};}
\foreach \x/\i in {24/V,88/U,152/W}{\node[lab] at (\x,5) {$\i$};}
\node[font=\small,text=ink] at (88,59) {$f_0=e_3^*+e_5^*$};
\draw[-{Latex[length=6pt]},ink!70] (189,32)--(221,32);
\foreach \x/\word in {245/V,285/UV,325/UVW,365/UW,405/W}{
 \draw[origin] (325,61)--(\x,12);
 \node[lab] at (\x,-5) {$\word$};
}
\foreach \x/\i in {245/4,325/{5'},405/6}{\node[real] at (\x,12) {$\i$};}
\foreach \x/\i in {285/2,365/1}{\node[dark] at (\x,12) {$\i$};}
\node[real,draw=sea,line width=1.3pt] at (325,61) {$3$};
\end{tikzpicture}
\caption{The three pairs and their two nonzero contacts (dashed),
followed by the resulting star. A filled circle is black.
Axis $5'$ denotes $e_5-e_3$. The labels under the arms give the
flips that realize them up to a nonzero scalar.}\label{fig:arms}
\end{figure}

\subsection{Changing the origin without losing a branch}

\begin{lemma}[Tight pivot]\label{lem:pivot}
Suppose the table and forest satisfy \eqref{eq:contact}--\eqref{eq:full}
and the exchange on $J$ is feasible with total input price zero.
After the principal pivot and deletion of consumed singletons there
is a presentation on the same forest with the same lengths and all
these properties. The opposite signs are used on the flipped leaf
prices. All new hub readings can be chosen monochromatic.
\end{lemma}

\begin{proof}
For this proof retain the consumed singletons until the end.
On the physical space for a subtree $D$ use the old price flags
at the successive stages, with opposite prices on opposite axes.
Put $M=M_{J\cap D}$ there. The new creation coordinates identify with
the quotient by $M$. The quotient value is the minimum value of a
representative. This minimum exists because the original flags are
finite. At a leaf the quotient prices are the original or the
opposite prices, according as the pair stays or flips. At a merge
the quotient flag is the direct sum of the children's quotient flags.
Indeed $M$ is their direct sum and contact cancellation and the
bottom shear preserve the flag in both directions.

\paragraph{One branch.}
After the old bottom shear at hub $h$, interchange the roles of
creation and contraction at $h$. In these coordinates
\[
        X=(p_h,z_{i\ne h}),\qquad Y=(z_h,p_{i\ne h})
\]
the $X$ prices all go down by $l$ and the $Y$ prices go up by
$l$. We use names of coordinates also for their axes. The scalar
and the hub--arm terms become the degree-one part in $X$. Because
the root scalar for $J$ is nonzero at price zero, the local input
has a nonzero term meeting the bound at both ends of every branch.
Any prior loss would survive at the root. Thus $M\cap X$ is a line
by Lemma~\ref{lem:read}. Write $v$ for its generator, choosing the
normalization at a nonzero coordinate $j$ of largest bottom price.
Replace $X_j$ by $v$ and change the dual basis accordingly. This
preserves the two flags. The space $M$ now consists of $X_j$ and a
graph from the remaining $Y_i$ into the remaining $X_i$ with an
alternating matrix $B'$. Indeed orthogonality to $X_j$ sets the
$j$th dual coordinate to zero, and projection modulo $X_j$ is
invertible.

Write $a_i$ for the bottom $X$ prices. If $B'_{ik}\ne0$, the
coefficient with creation axes $j,i,k$ is nonzero, by the
projection criterion or the graph equation. The coefficient on $j$
meets the bound already at the bottom. Comparison gives
$a_i+a_k\le0$. Consequently the shear clearing this graph preserves
the bottom flag and also the top flag, since both $X$ prices
decrease. We have simultaneously made $M$ the coordinate space on
$X_j,Y_{i\ne j}$. The quotient has a single rising coordinate $Y_j$,
read by pairing with $v$, and all others fall. Let $f'$ be this
reading in the children's quotient basis, and $\gamma$ its least
support price there. The quotient flags have exactly the relation
\eqref{eq:out} with $f',\gamma$ in place of $f,\alpha$. Choose any
least-price position of $f'$, normalize its entry to one and apply
\eqref{eq:shear}. This implements these two quotient flags.

\paragraph{Checking the new contacts.}
At the root the graph $H_C$ provides representatives in the
quotient by $M_J$ without increasing value. In fact in the old
final coordinates $H_C$ is the creation space and $M_J$ is a graph
from contraction to creation since the scalar is nonzero. Every
nonzero graph entry has $q_i+q_k\le0$ by comparing a two-axis term
to that scalar. Clearing the graph preserves the flag, as above.
In pivoted physical coordinates the representative map is precisely
$z\mapsto(z,C'z)$.

The same property holds for each principal restriction $C'[D]$ at
both ends of every branch. Descend from the root. At a merge set
the other quotient inputs to zero and restrict to the desired
summand, using the direct sum flags. This gives the principal
submatrix because the omitted physical $z$ inputs are zero in
the pivoted coordinates. On a branch use the simultaneous basis
just constructed for $M$ and its quotient. Projection identifies
the adapted complementary space of $M$ with the quotient at both
flags. We may therefore use in this space the prescribed quotient
basis, adapted at both ends by \eqref{eq:out}. Use the inverse
transpose on $M$, whose paired prices are the negatives of the
quotient prices. The section differs from these coordinate
representatives by an alternating map $G$ into $M$. It preserves
the value bound precisely when
$G_{ik}\ne0\Rightarrow -q_i\le q_k$ in this frame.
For a nonzero entry the corresponding quotient price sum is thus
nonnegative at the top, and it cannot decrease on going down. This proves
the property at the bottom. At a merge the difference between the
parent section and the direct sum of child sections also preserves
the upper bound on value. Its matrix is exactly the block of new
contacts between children, giving \eqref{eq:contact}. The same
reasoning applies at leaves.

\paragraph{Checking the span.}
Let $Q(A)$ denote old input price in the subtree and $s_0$ half
the sum of old creation prices at one end. In the new coordinates
the corresponding quantities are
\[
     Q'(A\dif(J\cap D))=Q(A)-Q(J\cap D),\qquad
     s'_0=s_0-Q(J\cap D).
\]
The latter equality holds at leaves and every branch changes the
total price by the same amount in the two presentations. Thus the
score bounds $Q(A)-s_0$ at both ends are unchanged. Each input
still defines the same annihilator line up to a nonzero scalar.
The change of hyperbolic coordinates preserves both flags. The
two-score argument following Lemma~\ref{lem:read} now gives an
invertible transformation between the terms attaining both bounds.
For a fixed input, these are exactly the degree-one coordinates
\emph{at the specified scores} in the corresponding $X$ frame.
Indeed only the scalar and hub--arm terms preserve price on a
positive branch. Lower-score degree-one terms are immaterial.
The score increment is the same on all degree-one coordinates,
so each of these coordinates belongs to just one pair of scores.
For each such pair the old inputs attaining it span that graded
piece by \eqref{eq:full}. The bijection
$A\mapsto A\dif(J\cap D)$ and the invertible graded change give
the same assertion in the new frame. Taking the direct sum over
scores proves \eqref{eq:full} there.

\paragraph{Finding the reading and its color.}
Pull the old reading back to the physical axes as a column $f_D$.
In these coordinates $X$ is given by
$f_D\trp z=0,\ p=C[D]z+a f_D$. With $L=J\cap D$, its intersection
with $M$ is computed by
\begin{equation}\label{eq:hubkernel}
     \begin{pmatrix}C[L]&f_D[L]\\-f_D[L]\trp&0\end{pmatrix}
               \binom{z_L}{a}=0,\qquad z_{D\setminus L}=0 .
\end{equation}
This kernel is a line by the argument above. Give the border the
opposite color to the support of $f_D$. The kernel of a bipartite
matrix splits by color, so this line is monochromatic. Reading the
polar pairing after the swaps uses $z_L$ and
$(C[D]z+a f_D)_{D\setminus L}$. Their colors agree in the new
labeling. Descendant changes preserve color, which proves the
assertion inductively. Finally delete the consumed singletons.
\end{proof}

The proof gives a useful convention. The choice among least-price
positions of a hub reading is free. If a choice is changed, recompute
the ancestor readings in the new coordinates. This is the preceding
argument with empty exchange, and includes keeping a child's hub
when possible. Moreover, the size of the kernel of $C[L]$ in
\eqref{eq:hubkernel} is zero or two, by evenness and bordering.
We will use this small defect in batched computations.

\subsection{Placing the initial pairs}\label{sec:placement}

In the upper band we will use a link between the two structures.
Give each top component a site on the numerical tree. Each of its
axes is at that site. For the final table strengthen
\eqref{eq:contact} to
\begin{equation}\label{eq:sites}
             C^{\rm top}_{ij}\ne0\ \Longrightarrow\
                       q_i+q_j\ge2\dist(i,j).
\end{equation}
The table here is in the exposed bases. Each singleton is at its own
numerical position. An empty degree-two vertex may be retained as
a position on a suppressed edge. Count it as an interior point of
the edge when counting numerical vertices.

\begin{lemma}[Initial sites]\label{lem:sites}
The digit starts with the empty forest of internal nodes and with
\eqref{eq:sites}. The sites, leaf bases and prices can be found at
cost $\soft N\rho$. They may be chosen so that $q_i$ is even and
$q_i/2$ has the site's parity, extended along edges by distance.
\end{lemma}

\begin{proof}
Fix a pair and write $b_x$ for its row at $x$, a linear form in
two variables. Write $w$ here for its initial working cost. Whenever
$b_x,b_y$ are independent,
\[
                d_x+d_y+\dist(x,y)\le w
\]
by \eqref{eq:weak} and \eqref{eq:gap}. We claim that one can place
the pair at a point $z$ of integral distances with
\begin{equation}\label{eq:center}
        d_x+\dist(x,z)+d_y+\dist(y,z)\le w
        \quad\text{for all such pairs of rows}.
\end{equation}
Each constraint gives the neighborhood of the path $[x,y]$ of
radius $(w-d_x-d_y-\dist(x,y))/2$, a nonnegative integer.
Two such neighborhoods meet. When the paths are disjoint, match
the two ends of one path to the two ends of the other by two
independent row pairs. One of the two matchings works, by the
nonzero determinant of the change between the two row bases.
Add the two original inequalities on the matched pairs. The sum
of their distances is the two path lengths plus twice the gap
between paths. Hence the two radii cover that gap. Intersecting
paths need no argument. Root the tree, conceptually subdividing
into unit lengths. Of the closest-to-root points of the neighborhoods
take a deepest one. For any other neighborhood both closest points
lie on the way to a shared point, so the deeper one belongs to both.
This proves the claim without expanding long edges.

Here is a search independent of the numerical lengths. At a vertex
maximize $a_x=d_x+\dist(x,z)$ over nonzero rows and take a largest
$a_y$ among rows independent of the first. Their sum is maximal
among independent pairs, since at least one member of any such
pair is independent of the first. A violation locates every feasible
point in the single direction of the offending path. Bisect by a
centroid of the current tree of candidate positions, using an
additional combinatorial vertex for the open interior of each
edge. A centroid is found by counting subtree sizes and following
any side of size more than half. At an interior candidate, the
constraints on an edge with parameter $t$ have slopes $2,-2,0$
according as both rows are on the first side, both on the second,
or on opposite sides. The two same-side maxima are obtained by the
preceding two scans. For a cross maximum use the best row on the
first side and a best independent row on the second, and conversely.
If the two best rows are proportional, one of any proposed pair
can be replaced by a best row on the other side. Thus these scans
suffice also for the cross maximum. Intersect the resulting interval
with the integral edge. If there is no point, a violated endpoint
bound determines the direction to the feasible region. Equivalently,
test the closed edge first. A violated constant bound would require
a neighborhood disjoint from the edge whose defining path crosses
the edge, which is impossible. The test takes $O(\rho)$ by traversal
of the original numerical tree, with rows labeled by side. There
are $O(L(\rho))$ tests per pair.

At the resulting site choose coordinates so that a largest nonzero
row reads only the first axis. Give that axis price $2a_x$ and the
other $2(w-a_x)$. A row reading the second axis is independent of
the first, so \eqref{eq:center} gives \eqref{eq:sites} for both
axes, with singleton prices $-2d_i$. If there is only one row
direction the second axis can have any residual price. If all rows
are zero choose any site and split the price respecting its parity.
The required parity follows from \eqref{eq:cohere} and even $w$.
All tests of dependence here are two-by-two determinants. Sort
subdivision points per edge once, and write the changed columns in
one pass. This proves the cost claim.
\end{proof}

\section{From a forest back to an ordinary instance}\label{sec:bridge}

We next close the representation change at a digit boundary. The
same construction will supply weighted subproblems on small parts
of the forest. Two precautions are important. An arbitrarily long
chain of white pairs must not create equally many new rows, and a
private pair from an earlier digit must not become an optional pair
of a later digit.

\subsection{How many hubs are needed?}

We use the following normalization of \eqref{eq:shear} at a positive
branch. Write $q$ for the bottom prices and keep only
\begin{equation}\label{eq:band}
        u_i\ne0\ \Longrightarrow\ q_h\le q_i\le q_h+2l .
\end{equation}
A higher entry can be removed without changing either flag in
\eqref{eq:out}. At the bottom and the top it only changes an axis
by one of strictly lower price. In particular it does not affect
the formation test on the lowest part of the reading. Process
ancestors in the changed coordinates. The same physical reading
still has the same lowest nonzero part, since the intervening
changes add strictly lower-price axes. To see that the assertion
continues above the next branch, note that the two choices of a
nonhub vector there differ by a vector in the kernel of its reading
of strictly lower bottom value. Both then fall by the same length.
For the hub the difference also belongs to this kernel and its value
falls while the hub rises. This proves the normalization successively.

\begin{lemma}[Runs of one hub]\label{lem:hubs}
In an ordinary forest with $m$ axes in pairs and $d$ black axes
the internal nodes can be grouped in $O(d)$ runs. A run starts with
one merge. Each further merge in the run adds white pairs only and
inherits the same hub axis. With the choice of hub made at formation
or reconstruction, all shear coefficients can be stored in
$O(m(1+d))$ cells. The same assertion holds in any subtree.
\end{lemma}

\begin{proof}
Every nontrivial subtree contains a pair of each color. At a lowest
counterexample $k\ge2$ pairs of one color have no contacts between
them. Contraction against the lowest reading gives at most $k$
directions, fewer than the required $2k-1$. Suppose just one
nontrivial child is present, with hub $h$, and the other children
are white pairs. If $h$ is white, a black arm of this child can
remain in a one-axis response only if $h$ meets the formation reading.
Indeed after reserving that arm all selected axes are white. At
least two black arms would otherwise be missing, contrary to
codimension one. If both $h$ and the reading are black, leaving
a white arm requires the reading to meet $h$, the only selected
black axis. There are at least two white arms in this case. Hence,
using the freedom after Lemma~\ref{lem:pivot}, one can inherit $h$
except possibly for a change from black to white.

In the tree spanned by the black leaves there are at most $d/2$
branch nodes and at most $d/2$ nodes whose only black-containing
child is a pair. Removing these special nodes leaves $O(d)$ chains
of white additions, with at most one color change on each.
This count also applies to a forest by summing over roots.
Within a run add the length already traversed to all current
prices. A nonhub price stays fixed after entry. The adjusted hub
price traverses successive closed intervals of lengths $2l$, with
disjoint interiors. By \eqref{eq:band} a fixed nonhub coefficient
can occur in at most two stages of the run. This proves the bound.
\end{proof}

A run acts in total by one shear with the sum of its coefficients.
Its individual stages, entry points and lengths remain recorded.
The two possible additions at a shared endpoint of successive
intervals may be combined in the earlier one. At that point the
prices agree, so the change preserves the flag and fixes all
hub--arm products. The later formation reading in the changed
coordinates subtracts the same coefficient. This convention will
also be useful when rebuilding a forest.

\subsection{Recovering contacts at either end}

For clarity we give the cost of converting a physical matrix to
all first-meeting contacts and conversely. On $m$ axes with $d$
black, either direction costs $\soft m(1+d)^{5/4}$ with the
normalization of Lemma~\ref{lem:hubs}. In the reverse direction,
apply the inverse shears from top to bottom and restore each
contact block at its own merge. On a run numbered bottom first,
write $S_s=1+u_s e_h\trp$ for the row action of an inverse
congruence and $A_s$ for the contacts at stage $s$. In reverse
order the update is $K\leftarrow S_s K S_s\trp + A_s$, using
alternating matrices for this formula. It equals one congruence
by $S=1+(\sum u_s)e_h\trp$ followed by the addition of
\[
      \sum_s S_{<s} A_s S_{<s}\trp ,\qquad
                 S_{<s}=1+\Big(\sum_{t<s}u_t\Big)e_h\trp .
\]
Only the first $A_s$ can have general children. Each later block
joins new white axes to the previous black ones. If $h$ is white,
its row in this block is zero. If it is black, simply add a multiple
of its row to each black row against the new axes. This keeps the
supports of different blocks disjoint. Cumulative coefficient lists
give the required multiples by binary search. Conversely recover
$A_s$ by the inverse of these changes.

For the operations between runs, initialize all adjusted contact
blocks at their first meetings. Undo a run by applying its one
congruence only to contacts to the outside of that run's subtree.
This is exactly the reverse procedure above, since contacts within
the subtree are restored later. In the forward direction use the
opposite sign and the opposite order, freezing a block when the
two axes meet. Thus each step has the form
\begin{equation}\label{eq:ranktwo}
              K\leftarrow K+y z\trp-z y\trp ,
\end{equation}
where $y$ is known, and $z\trp$ is a hub row of the current matrix
with the inside masked out. There is no quadratic correction
because $K_{hh}=0$. Number the leaves by depth-first traversal to
obtain the masks by two index comparisons per entry.

Bisect the ordered list of steps. Once the left steps are known,
add their effects to all requested rows on the right by two matrix
products, masking each row at its time of use. For $k$ steps at a
node these products have two dimensions at most $k$ and the third
at most $m$. Lemma~\ref{lem:mm} and square tiling give
$\soft mk^{5/4}$, including extracting rows and writing masks.
Adding over a depth and then over depths gives the stated bound.
The final sum \eqref{eq:ranktwo} is formed only in the black by
white rectangle. This also gives the same bound to apply a list
of $O(d)$ run shears to $O(1+d)$ external rows or columns of
length $m$. For that calculation each requested coefficient is
the original pivot entry plus the sum of prior coefficients times
the appropriate entries of the prior shear vectors. This is a unit
triangular system of order $O(1+d)$, followed by matrix products.

\subsection{Realizing lengths by required axes}\label{sec:pack}

\begin{lemma}[Restriction and digit output]\label{lem:restriction}
Take an ordinary forest without singletons in the representation
of Lemma~\ref{lem:hubs}. Let $B$ be its black pairs. The input can be the final forest of a digit, or any complete
subtree considered on its own, including its outgoing branch.
With $m$ pair axes and $d$ black axes the local matrix is
$[I_d\mid K]$ in the physical coordinates of \eqref{eq:dictionary}.
Then $B$ is a minimum basis at the current costs. If there is no
neutral exchange it is the unique minimum. For $d>0$ a compact
certificate for it can be supplied at cost $\soft m d^{5/4}$.
At a digit boundary the older private pairs can be discarded in
the construction, and the cost bound is $\soft N\rho^{5/4}$.
In both cases one may retain the physical exchange table and the
within-pair changes of coordinates.
\end{lemma}

\begin{proof}
A nonzero scalar on an exchange has nonnegative doubled cost by
the price bound. At a subtree the scalar is read by taking the
empty choice everywhere else, since further shears preserve degrees
and there are then no other children with which to contract.
This proves the assertions on minimality. The case of a lone white
pair with $d=0$ needs no certificate in an algorithm on subtrees.

We construct a bipartite contact matrix in which some axes are
\emph{required}, meaning that they must be in every tested principal
part. Give all physical axes prices $a_i$ at points of a new tree.
For nonzero contacts the required inequality is
\begin{equation}\label{eq:pack}
                  a_i+a_j\ge\dist(i,j).
\end{equation}
Each pair starts at one point with its leaf prices, after the
within-pair changes. There is one pointer from each exposed axis
to a physical axis. At the current center of the subtree the
physical price of a pointed-to axis at depth $d_i$ is $q_i+d_i$.
Only pointed-to axes can have external contacts, with just the
values of the exposed table. Thus identifying the child centers
at a merge satisfies \eqref{eq:pack} across children by
\eqref{eq:contact}.

For one branch let $j$ be the physical axis pointed to by the
hub, and let $\theta$ be its full reading in the current pointers,
including $\theta_j=1$. At the center insert required axes $h,t$
of prices $\alpha=q_j,-\alpha$, the first of the color of $j$ and
the second of the opposite color. For an external physical axis
$v$ and an old internal physical axis $i$, change the alternating
matrix $K_*$ by
\begin{equation}\label{eq:packone}
 \begin{aligned}
 K'_{hv}&=(K_*)_{jv},& K'_{iv}&=(K_*)_{iv}-\theta_i (K_*)_{jv},\\
 K'_{it}&=\theta_i,& K'_{ht}&=-1 .
 \end{aligned}
\end{equation}
Use the negative transpose for the opposite entries. Other new
contacts are zero. Eliminating $h,t$ by the unit pivot restores
exactly the old matrix, as follows by substitution. Replace the
pointer at $j$ by $h$. The old $j$ has lost its external contacts
and the other rows have precisely the desired shear.
For $\theta_i\ne0$ we have $a_i-\alpha\ge d_i$ by
\eqref{eq:shear}. Now move $h$ to the new center, a distance $l$
out along a new edge, increasing its physical price by $l$.
All internal inequalities persist. The depth of each other pointer
has increased by $l$ and its exposed price has fallen by $l$.
The two new required axes together with an even number previously
inside leave an odd number below the new edge. No older cut changes
parity. The price parities at the new center move with the length.

For consecutive stages using the same hub, eliminate the lower
stage's required hub $h_0$ and the next stage's $t_1$ as soon as
the latter is inserted. They are at one site, of opposite colors,
with price sum zero and a unit contact. A Schur correction through
them obeys \eqref{eq:pack} by the triangle inequality. Deleting both
preserves the parity of every cut. The next required hub inherits
the lower one's contacts. The intermediate white pairs stay at
their own sites. In particular the number of required auxiliary
axes after this elimination is $O(d)$ by Lemma~\ref{lem:hubs}.

Here is the direct batched version, which avoids even temporarily
building a square array of width $m$. For a run let $D_1$ be the
first stage's full subtree, including earlier auxiliaries in it.
Let $j$ be the first hub pointer. Sum the nonhub coefficients of
the run on their physical pointers and add $e_j$ to get $\theta$.
Only the hub pointer changes in this run. Introduce $h$ at the
last center and $t$ at the first. Use \eqref{eq:ranktwo} with
\[
       y=e_h-\theta,\qquad z_t=-1,\qquad
       z_v=(K_*)_{jv}\quad(v\text{ previously present outside }D_1)
\]
and other $z$ entries zero. For one stage this is
\eqref{eq:packone}. For the next stage, eliminating $h_0,t_1$
transfers to the new hub the earlier row against the outside of
$D_1$ and the entry $-1$ at $t$. Its subtraction from the other
rows has the new coefficients added to the old ones. This proves
the formula by induction, including the entries against pairs
that joined midway. The pointer lists and masks depend only on the
forest and readings. An inserted axis has zeros before its creation,
so the bisection for \eqref{eq:ranktwo} applies with the extra unit
entry and costs $\soft m d^{5/4}$ in total.

Identify top centers having equal price parity. If both parities
occur, connect the two centers by an edge of length one. Nonzero
cross contacts have odd nonnegative price sum, hence satisfy
\eqref{eq:pack}. Insert two more required axes of opposite colors
at the even and odd centers with prices zero and one respectively.
Give them just a unit contact with each other. This makes the new cut odd. We have used
only integral lengths and the price parity difference between
two sites equals their distance modulo two.

\paragraph{Returning the basic pairs to the input side.}
At a digit boundary all old private pairs are black. Omit both
physical axes of each such pair \emph{now}, after representing the
branches and before requiring any ordinary black pair. This fixes
their change to zero. Their reversal was never a possible exchange
between complete bases. The elimination identity for the new
auxiliaries holds on every retained principal part, so it still
holds on the restriction. In the purely local construction there
are no old pairs to omit.

Make both physical axes of each remaining black pair required.
Add a white optional pair at their site, with opposite prices and
unit contacts to these two axes only. The remaining original white
pairs stay optional. Each optional pair has price sum $2w_i$.
The required axes are now divided into black axes $X$ and white
axes $Y$. For each $j\in Y$ use a private pair consisting of the
column of its contacts on $X$ and a unit column on one new row
$t_j$ at the site of $j$. The rows of the new instance are
$X$ and those $t_j$. All optional columns are zero on the new rows.
Set $d_i=-a_i$ on $X$ and $d_{t_j}=-a_j$. Counts of rows per
site are precisely the counts of required axes. The last conversion
of a black pair added two at a common site, so oddness persists.
Parity gives \eqref{eq:cohere}. For a nonzero ordinary two-row
minor take a nonzero term. Apply \eqref{eq:pack} at its two contacts
to the same pair site and use the triangle inequality to obtain
\eqref{eq:weak} with new costs $w$. The analogous private inequality
is exactly \eqref{eq:pack} on one contact.

To see \eqref{eq:attain}, before the black pairs were made required
the total auxiliary price equaled total tree length. Each insertion
added zero and each move increased both totals equally, including
the unit edge. The eliminations removed price zero. The remaining
black pairs contribute $-2w(B_{\rm ord})$ to the required price,
where $B_{\rm ord}$ omits the old private pairs. Negating the
required prices and adding the lengths gives $2w(B_{\rm ord})$.

Finally, the auxiliary block alone is nonsingular by its successive
unit eliminations. This remains true after the paired eliminations
inside runs by the Schur determinant identity. All eliminations
preserve bipartiteness. The white auxiliary columns on the black
auxiliary rows therefore form a square invertible block. In the
quotient by the new private columns, the remaining ordinary matrix
is the Schur complement on the old black rows. By
\eqref{eq:packone} this is the physical $[I\mid K]$, up to the
signs of unit columns, restricted to the retained labels. In a
digit output the old black rows belonging to former private pairs
were dropped, which is precisely quotienting by them in the old
basic coordinates. This proves the representation property, not
just agreement of the lists of bases. In particular within-pair maps
can be kept by multiplying their two-by-two factors as they arise.
The signs may be absorbed into these factors.

There are $O(m)$ sites before suppression, $O(d)$ new private
pairs and $d$ ordinary rows in the local case. At the full output
$d=\rho\le6\rho_0$, so these counts are $O(N)$ and $O(\rho_0)$
respectively. Scanning the rectangle and recording the tree takes
$O(m(1+d))$ operations. Apply Lemma~\ref{lem:compress} in both
cases. This completes the proof.
\end{proof}

\section{A search from one source}\label{sec:source}

We give a search that uses only the tight table. It serves three
purposes. It tests a linear condition on possible exchanges, gives
a legal direction of price change, and ultimately gives the first
cost seen by \emph{every} linear test.

\subsection{The space of responses}

Let $A$ be the alternating matrix of contacts between stars. Inside
a star put zeros. A hub--arm contact there can be absorbed into
the scalar choice by a triangular change of the two choices, and
two arms of the same star are never chosen. Add a source $o$ with
row $c\trp$. A choice $S$ takes from each star either nothing or
its hub and an arm. Order the selected axes in these pairs, hub
first. Write $(a_S,w_S)$ for the signed Pfaffian cofactors of
\begin{equation}\label{eq:border}
             \begin{pmatrix}0&c[S]\trp\\-c[S]&A[S]\end{pmatrix},
\end{equation}
extending the nonsource entries by zero. The sign on coordinate
$i$ in one-based order is $(-1)^{i-1}$. Thus $(a_\varnothing,
w_\varnothing)=(1,0)$. Alternating expansion with a repeated row
shows that this column belongs to the kernel. It is nonzero
exactly when the kernel is one-dimensional. Indeed an alternating
matrix of rank $k$ has a nonsingular principal set of size $k$.
Take a basis of columns. The corresponding rows span the rows, so
restriction to them cannot lower the chosen column rank.

\begin{lemma}[One source]\label{lem:source}
Partition the stars into unreached stars and reached groups. This
can be done so that the space $W=\Span\{w_S\}$ has the following
direct sum description.
\begin{enumerate}
 \item A group of the first kind contributes the hyperplane
 $W_G=\ker f_G$ of its full coordinate space. For the problem
 confined to this group with source row $f_G\trp$, the responses
 span this hyperplane.
 \item A group of the second kind is one star contributing just
 its hub line.
\end{enumerate}
The summands are mutually orthogonal for $A$ and orthogonal to
all unreached axes. The source row kills them and the unreached
axes. With contacts of price sum zero and a source of one price
the normals $f_G$ have one price each. In the bipartite case with
a monochromatic source row they also have one color each.

The decomposition is obtainable by a scan with at most one
two-coordinate correction per candidate. For $m$ axes and at most
$d$ axes of the smaller color it costs $O(m(1+d)L(m)^{O(1)})$.
For a source whose price decreases from $-t_0$ to $-t$, the
corresponding dynamic assertion is \eqref{eq:alltests} below.
\end{lemma}

\begin{proof}
First observe an upper inclusion. Suppose prescribed spaces on
disjoint groups satisfy the stated orthogonalities. Suppose also
that in the selected subspace of each group their intersections
have codimension at most one for every choice. Then the responses
are contained in the direct sum of the prescribed spaces. In the
$k$ groups with deficit one the intersections have odd dimension.
Choose a nonzero vector in the radical of each restricted form.
These vectors and the source span a $(k+1)$-space orthogonal to
all the intersections and all selected unreached axes. The $k$
remaining equations still leave a nonzero kernel vector. When
the cofactor column is nonzero it spans that kernel, proving the
inclusion. This argument will apply even when the prescribed spaces
are defined over an extension field.

\paragraph{Existence of a tight decomposition.}
For a candidate $a=(i,u)$, where $u$ is an arm basis vector of
star $i$ of hub $h_i$, put $J_a=u h_i\trp-h_i u\trp$. Use
independent variables $x_a$ over $\F$, exclusively in this proof.
Over their rational function field define
\[
 \begin{gathered}
 L=\sum_a x_a J_a,\quad B_*=-A,\quad M=(1-LB_*)^{-1},
 \quad P=B_*M,\\
 w=MLc,\qquad y=c+B_*w=M\trp c .
 \end{gathered}
\]
We have $M=1+LP$. Both $P$ and $ML=L+LPL$ are alternating.
For example substitute $v=(1-LB_*)r$ in $v\trp Pv$ and use
alternation twice. All denominators here are nonzero at the origin.

Let $\Psi=\sum_S a_S x^S$ and $\mathcal W=\sum_S w_S x^S$,
using the product of the variables of the chosen arms. We have
\begin{equation}\label{eq:generating}
        \mathcal W=L(\Psi c-A\mathcal W),\qquad
        \mathcal W=\Psi w .
\end{equation}
For the first identity append one axis $j$ to the ordered list
consisting of the source and a choice. Expansion at the last
axis gives $(a_S c-Aw_S)_j$. This is zero for a repeated axis.
Multiplying by $J_a$ supplies the two new coordinates of the
cofactor when $a$ is added. For a forbidden monomial with two
distinct arms of the same star, the two possible contributions
to its hub cancel, by interchanging the two arms in the appended
list. All other forbidden terms vanish by repetition. This proves
the first identity coefficient by coefficient, including in
characteristic two. The second follows by solving, and
$\Psi(0)=1$. Thus a row over $\F$ kills $w$ identically exactly
when it kills $W$.

Use formal derivatives in distinct variables. Direct differentiation
gives
\[
 \partial_a w=M J_a y,\qquad
 \partial_a y=P J_a y,\qquad
 \partial_a P=P J_a P .
\]
The mixed derivatives of $w,y$ for $a\ne b$ are $M C_{ab},P C_{ab}$
where $C_{ab}=(J_aP J_b+J_bP J_a)y$. No division by factorials
is involved. Mark star $i$ unreached if $y_i=0$, writing $y_i$
for its full block. If $y_i\ne0$ and $y(h_i)=0$, give it the
second kind. On the other stars take the connected components of
the graph joining different stars when some candidates $a,b$
on them satisfy
\[
                           y\trp J_a P J_b y\ne0 .
\]
Temporarily prescribe the hyperplanes $\ker y_G\trp$ there, and
write $Z_*$ for their sum with the second-kind lines.
For each star of the first kind the $J_a y$ span its own
$\ker y_i\trp$, and for a second-kind star they span its hub.
Modulo these spaces, testing $C_{ab}$ on an edge by the two
endpoint blocks of $y$ gives a nonzero multiple of the difference
of their two coordinate vectors. Along a spanning tree these
differences supply the whole missing part of each group hyperplane.
Consequently $MZ_*$ lies in $W$ extended to the rational function
field, since constant rows killing $w$ kill these derivatives.

\paragraph{Orthogonality and descent.}
For $b$ outside $G$, $(PJ_b y)_G$ is proportional to $y_G$.
First, on each star $i\in G$ separately this follows from absence
of an edge when $b$ is of the first kind. For the second kind use
$\partial_a y(h_b)=0$ for candidates $a$ on $i$, since $J_b y$
lies on that hub. For an unreached star $J_b y=0$. Denote the
resulting factors on $i$ by $d_i$. To compare adjacent $i,k$, take
the candidate $a$ on $k$ witnessing their edge. Differentiate the
identity on $i$ in $x_a$ and reduce modulo the line of $y_i$.
This gives
\[
       d_i(PJ_a y)_i\equiv
       d_k(PJ_a y)_i+(PJ_b P J_a y)_i \pmod{\langle y_i\rangle}.
\]
The last term is on the line of $y_i$. For a first-kind $b$ use
the reverse block proportionality on its star, for a second-kind
$b$ use $J_b\partial_a y$ on the hub line, and when $J_b y$ is
identically zero use its derivative. The edge ensures that
$(PJ_a y)_i$ is off the line. Hence $d_i=d_k$, proving the
assertion for the group.

Differentiate this proportionality once more outside $G$, and
differentiate the identically zero blocks and hub entries. The
same generators of $Z_*$ give
\[
 P_{G,\bar G}(Z_*)_{\bar G}\subseteq\langle y_G\rangle,\qquad
 (PZ_*)_{\rm unreached}=0,\qquad
 (PZ_*)_{h_i}=0\quad(i\text{ of the second kind}).
\]
The block $M_{GG}$ is invertible since it is the identity at zero.
Put $v_G=M_{GG}^{-\mathsf T}y_G$. Then $M_{GG}(Z_*)_G=\ker v_G\trp$,
and $w_G=L_G y_G$ belongs to this hyperplane too. Indeed
\[
 v_G\trp L_G y_G
       =v_G\trp(L_G+L_GP_{GG}L_G)v_G=0 .
\]
Using $M=1+LP$ now gives containment of $MZ_*$ in the direct sum
of these latter hyperplanes and the hub lines. Equality follows
by dimension. The vector $w$ also lies in this sum.

Take $u\in MZ_*$ supported on one summand and write $u=Mx$
with $x\in Z_*$. We have
$B_*u=Px$. It vanishes on unreached axes and second-kind hubs.
If $u_G=0$ then $x_G=-L_G(B_*u)_G$, whence
\[
    M_{GG}\trp(B_*u)_G
       =P_{G,\bar G}x_{\bar G}\in\langle y_G\rangle .
\]
This proves the cross orthogonality of the summands. Also
$c\trp MZ_*=y\trp Z_*=0$, and $c=y-B_*w$ vanishes on the
unreached axes. The upper inclusion gives $W=MZ_*$ after
extension of scalars. Ranks of the coordinate projections of
$W$ are unchanged under scalar extension. The dimensions of
those projections add to the dimension of $W$, so the direct
sum and its normal lines descend to $\F$.

For a hyperplane group $G$ restrict $w=L(c+B_*w)$ to the group.
The input $c_G+(B_*)_{G,\bar G}w_{\bar G}$ from outside is a
multiple of its normal $f_G$. This multiple is nonzero, since the
internal system is invertible at zero and $w_G$ is not identically
zero. Applying \eqref{eq:generating} to the internal system shows
that exactly the same constant rows annihilate its responses to
$f_G$ as annihilate $w_G$. This proves the internal span assertion.
This last argument applies to any decomposition attaining the upper
inclusion with equality. Finally, every nonzero coordinate of
a fixed cofactor has the total price of the selected axes including
the source, because all other prices cancel in pairs. With two
colors it has the unique color left over. Thus $W$ splits by
price and color, and a codimension-one deficit is confined to one
such class.

\paragraph{Computing the groups.}
No polynomial or rational-function operation is required.
Maintain a list of confirmed directions, starting with the source,
and provisional groups. In the first kind there is one passive
original axis $b$ and a confirmed direction or a candidate for
each other main axis. In the second kind a single star has just
its hub confirmed or pending. Its arms are passive and one is
designated as $b$. Each group has a parent direction outside it,
the earliest confirmed direction touching $b$. It precedes all
confirmed directions in the group. Parent paths lead to the source.
Whenever a new direction is confirmed, activate all as yet untouched
stars it meets. If it meets a hub, designate that hub as $b$ and
use the first kind. Otherwise designate one contacted arm and use
the second kind. Candidates initially equal their original axes.

For a pending $y$ find the earliest confirmed direction $x$ outside
its group having nonzero contact with $y$, including the source
in this test. If there is none, confirm $y$. Otherwise take the
last common group of their parent paths from the source, allowing
the source itself as that group. At the common group each path
uses the parent direction of its next group, or its endpoint there.
\begin{enumerate}
 \item If these two directions differ, merge the common group and
 both following path segments. Retain the designated passive and
 the parent of the common group.
 \item If they agree, merge just the two following segments. Retain
 the designated passive $b$ of a first group after the common group
 and its parent, the common direction. If one segment is empty,
 its endpoint must be the confirmed $x$. In exactly this case make
 the correction
 \begin{equation}\label{eq:correction}
          y\leftarrow y-\frac{K(x,y)}{K(x,b)}\,b ,
 \end{equation}
 where $K$ here includes the source. This rule includes a segment
 consisting of just one group.
\end{enumerate}
Make the result a first-kind group and release all other passives
as candidates. Continue with $y$ before processing a new candidate.
Previously confirmed vectors are unchanged.

To verify this procedure fix one true decomposition proved above.
Maintain that confirmed directions belong to the source line plus
$W$, that confirmed directions in different provisional groups are
orthogonal, and that each provisional group lies inside one true
group. No unreached star can be activated. A true second-kind
star is activated with passive arms and its hub never collides.
When a parent path enters a true first-kind group $H$ from outside,
the entering direction reads a nonzero multiple of $f_H$ there.
Any two such entering directions touch each other's designated
passives, so earliest priority makes them a single direction $p_H$.
A parent path cannot use the same direction twice. Thus it cannot
leave and reenter $H$, and all confirmations in $H$ are later
than $p_H$.

If $y$ is in $H$ and $f_H(y)\ne0$, its first collision is with
$p_H$. The second rule makes \eqref{eq:correction} and sets
$f_H(y)$ to zero. If $f_H(y)=0$, every collision is inside $H$.
Even if the common group is outside $H$, the two paths then use
the same $p_H$ there, so a merger stays inside $H$. If a correction
is needed in this case, $p_H$ does not touch $b$ by the priority
of its parent $x$, and $f_H(b)=0$. This proves the invariants and
shows that confirmation is sound. In particular a true second-kind
star cannot be absorbed as an interior group of either segment.

The retained parent is still earliest at the retained passive and
precedes every confirmation in the merger. During a correction
no earlier direction touches $b$, and later mergers can only move
the parent earlier. Hence the scan of $y$ advances past $x$ and
a second correction is impossible. Each confirmed direction is
its main axis or that axis minus a multiple of one passive,
of the same price and color in the graded case. The latter axis
is either passive at termination or confirmed later. The directions
are therefore unit triangular if final passives are put last.
When all candidates are confirmed the stated orthogonalities hold,
including those to the unreached axes by activation. Apply the
upper inclusion. We have found exactly $W$, and the internal
span argument applies. Read each first-kind normal by setting its
passive entry to one and processing confirmations backwards,
using $f(y_{\rm main})=\alpha f(b)$ for a correction of coefficient
$\alpha$, and zero for an uncorrected axis.

\paragraph{Elementary cost.}
There are $O(m)$ activations, releases, mergers, corrections and
confirmations. Parent paths can be climbed alternately, marking
the visited groups until one path meets the other. Even if one
path goes above the common group, at most twice the total segment
length plus a constant is charged. All but a constant per visit
are paid for by removed groups. Maintain group identities by
relabeling the smaller list on a union. Each label changes at most
$O(L(m))$ times. For each main axis scan the opposite-color list
for the earliest collision, resuming after mergers, and once for
activation. A corrected direction still takes at most four matrix
entries per comparison. List the confirmed directions by color
in chronological order. This costs $O(m(1+d)L(m)^{O(1)})$
including the source. Without colors a dense scan costs
$O(m^2L(m)^{O(1)})$. The proof of the dynamic assertion follows.
\end{proof}

\subsection{Motion and persistence}\label{sec:persist}

Attach the source to the exposed table by a fixed physical row,
in the current coordinates, with feasible price $-t$. We increase
$t$. Keep the source separate throughout. On tight contacts apply
Lemma~\ref{lem:source} and perform the following operations.
\begin{itemize}
\item Leave unreached components stationary.
\item Merge the stars of a first-kind group, using its normalized
normal as the hub reading, and lengthen the resulting branch.
The internal span assertion is precisely the formation test for
\eqref{eq:full}. If there is only one positive-length branch in
the group and no other star, continue it with its old hub.
Indeed the normal must see that hub, since otherwise the internal
responses lie on the hub line, short of the full hyperplane.
For a lone ordinary pair a within-pair change and a change of its
price split suffice.
\item Shorten a second-kind branch, lowering its hub price and
raising the arm prices. For a single pair this just chooses the
other axis as the rising axis.
\end{itemize}
Call a falling coordinate \emph{active}, including the source,
and a rising one \emph{passive}. Between distinct new components
there is no tight contact of two active axes or of an active axis
with a stationary one. Within a merged component the old contacts
remain recorded at its bottom. Motion therefore continues to
the first of the prescribed end, the disappearance of a shortening
branch, half the slack of a nonzero active--active contact, or
the full slack of a nonzero active--stationary contact. Count
the source as a separate component. Every activated component has
the source parity, by tight contacts and common parity inside
each component. Thus a strictly positive half-slack here is an
integer. All stops are integral and a step has positive length.
At zero length open the branch, undoing its shear, then perform
the new scan. The equality and price conditions persist by
Section~\ref{sec:forest}.

We need the following persistence assertion, also at a time when
several branches disappear together. Just after the operations
at the left endpoint draw an arrow from one component to another
if an active axis has a tight contact to a passive there. All
moving components are reachable from the source. Indeed, omit
all others from the proposed active spaces and declare them
unreached. Orthogonality to those components holds by absence of
an arrow and active--active orthogonality. The selected space in
a first-kind group still meets the active hyperplane in codimension
at most one, even using the choices before merging. The analogous
statement holds for the hub line. The upper inclusion in the
proof of Lemma~\ref{lem:source} would give a smaller space, a
contradiction.

In the open interval the arrows stay tight. Other tight contacts
between moving components are impossible except for those from
an active to a passive. To reach a specified active axis take
a shortest directed path from the source. In each intermediate
component select the incoming passive and the outgoing active,
and at the end select the incoming passive and the specified
axis. This is a legal choice in each star since one of the two
is the hub. In the cofactor leaving the specified axis unmatched,
the other active and passive axes occur equally often. The matrix
between them is triangular by shortestness, with nonzero diagonal.
The projection of this cofactor to active axes can otherwise be
nonzero only on earlier components of the path. Ordering by
distance from the source proves surjectivity onto the active
coordinates. By \eqref{eq:full} the same holds for real tight
responses.

To pass to the right endpoint, take any nonzero test supported on
one price of the old active coordinates, excluding the source.
Add a test axis at the negative of that price. Just before the end
a real tight choice passes the test by surjectivity. Its total
price remains zero to the endpoint because the source and test
prices change oppositely. The physical choice still passes there.
When a branch is opened carry back the test by the same coordinate
change as its row. This preserves feasibility of the test, and
terms of positive slack cannot contribute. For the disappearing
branch the old active coordinate was just the hub. Its test is
therefore now the lowest part of the bottom hub reading. The
resulting projection to all continuing active coordinates and one
such reading per disappearing branch is surjective. Different
prices can be treated separately since the response space is graded.
This proof uses real choices at the endpoint and does not require
a branch of length zero to satisfy a positive-length condition.

In particular an extending branch cannot turn to shortening during
this motion. Its projection onto all old arms is surjective, so it
can neither become unreached nor be left with just its hub active.
If it stays a separate component the same hub can be used.
A shortening one continues to shorten, switches to extension, is
merged, or disappears. A moving pair can retain its rising axis
when alone, by surjectivity onto the other one. Thus only branches
present at entry can disappear. The total number of children
released, the total decrease in component count at mergers, and
the numbers of activations and changes from shortening to extension
are all linear in the number of axes. There can be additional
times at which the group structure stays fixed but the basis
changes.

\subsection{All linear tests in one motion}

Fix a linear functional $\ell$ on the original cofactor coordinates,
possibly including the source. Let $\rho_\ell$ be the least
\emph{doubled exchange cost of pairs} of a choice with a nonzero
test on its full physical signed cofactor column. Write $\ell_i(t)$
for its coefficients in the changing exposed basis and use the
unchanged direct entry for the source. Define
\[
         g_\ell(t)=\min_{\ell_i(t)\ne0}\bigl(t+q_i(t)\bigr)
\]
including the source term of value zero if present. A zero test
has value $+\infty$. The motion satisfies
\begin{equation}\label{eq:alltests}
 \min\{\rho_\ell,g_\ell(t_0)+t-t_0\}
                  \le g_\ell(t)\le \rho_\ell .
\end{equation}

For the zero test all three quantities are infinite. Otherwise
give a test axis price $t-g_\ell(t)$. All its contacts are
feasible, and the scalar bound proves the upper inequality by
expansion at that axis. On an interval of fixed coordinates the
terms defining $g_\ell$ have slopes zero, one or two. At a basis
change the first price detected by a row is unchanged, since the
flag is preserved in both directions. Thus $g_\ell$ is continuous
and nondecreasing. On a fixed interval $[u,v]$ if
$g_\ell(v)<g_\ell(u)+v-u$, only slope-zero terms can attain
the minimum just before $v$. A direct contact to the source is
then realized by the empty choice, if it attains the minimum.
Otherwise the tight test is supported on active coordinates and
passes on a real choice by the preceding surjectivity. So in
this case $g_\ell(v)=\rho_\ell$. Combining consecutive intervals
gives \eqref{eq:alltests}. In particular a horizon exceeding the
difference between an upper bound on all finite costs and a lower
bound on all initial nonzero test values makes the estimate exact
for all finite tests simultaneously. For tests that never pass,
the estimate then exceeds the finite cost range. No enumeration
of tests or iteration over integer costs is implicit in this
assertion.

Finally, in any such motion the first value detected by a fixed
row on the pair axes alone can fall by at most the elapsed time.
This follows either directly from the slopes, or by subtracting
$t$ from $g_\ell(t)$. It will be useful when only part of a
physical table moves.

\section{Paying for a motion by its duration}\label{sec:window}

Scanning a whole rectangle for each change of direction would be
too costly. Here we give the implementation of the preceding
search. We separate the number of individual contacts requested
from the arithmetic needed to supply a contact in a changing basis.

\begin{lemma}[Motion bound]\label{lem:motion}
Use $m$ as an upper bound on the total number of axes and $d$ as
an upper bound on the number of black axes, with $1\le d\le m$.
Allow a constant factor in these bounds. Start with the rectangle
in the top bases, \emph{including} all internal entries, with
the normalized forest data. A one-source motion of integral duration
at most $U\ge1$, stopped at the prescribed end or just before a
specified kind of merger, costs
\begin{equation}\label{eq:motion}
                  \soft m d\sqrt{1+\min(U,d)} .
\end{equation}
The bound includes the final rectangle in the new bases. It allows
external rows and columns within the same dimensions, as well as
disjoint searches done concurrently with no contacts used between
them. Their basis changes are applied also to their mutual
rectangle. Use at most $O(d)$ sources and stopped searches, each
with a row of one color. In a search one may introduce old subtrees
at specified times, counting them in the dimensions from the start.
Their cross contacts must be feasible on introduction. A protected
bottom star may be used provided its last positive branch is never
opened and it has the two colors with at least two axes of each.
For all these assertions hidden descendants need not be accessed.

In particular a common numerical move of window $U$ takes
$\soft N\rho\sqrt{1+\min(U,\rho)}$, and a full individual move
takes $\soft N\rho^{3/2}$. The interpretation and the tests that
select the numerical move are given in Section~\ref{sec:budget}.
\end{lemma}

We prove \eqref{eq:motion} in several steps. The logarithms of
$m+d$ allowed in $\soft$ include all the ordered-list operations.
No logarithm in the magnitude of $U$ is needed. We first describe
the search as if an individual contact were available at unit cost.

\subsection{Preparing only branches that can open}\label{sec:prepare}

A branch in the entering forest can open only when the sum of
lengths on its path from the root, including itself, is at most
$U$. One must shorten each ancestor first. Cut off all other
subtrees at their top outputs. The depth left is at most $U$.
At each node let a child of largest black count be the main child,
the others side children. Put the main child last in a depth-first
numbering of leaf axes. A merge of one nontrivial child with white
pairs, inheriting its hub, will be called simple. Use this inheritance
whenever possible, taking that child as main. At other nodes of
the entering forest take the \emph{last} nonzero position of lowest
price in the reading. This uses \eqref{eq:out} and the freedom in
Lemma~\ref{lem:pivot}. There are $O(d)$ nonsimple nodes by
Lemma~\ref{lem:hubs}. In the presence of a protected star the
same count holds, since it has both colors and contributes at
least two black axes. The one-child color argument uses only
these two facts. At a new simple merge inherit the child hub as
well. A new nonsimple merge may use the passive left by the scan.

Here and below all decisions of this kind can be made explicitly.
For $U\le\sqrt d$ pull the bottom rows back to the common bases
of the cut subtrees, then recompute in order from children to
parents. A shear on a set $D$ costs $O(|D|)$ on one row and
affects at most $U$ ancestor rows. Since $\sum |D|\le mU$,
the cost for the readings is $O(mU^2)\le O(md)$. For applying
the old and new shears to the full matrix, combine those in each
inherited run. Schedule their applications by depth, in reverse
order for undoing. A run is considered one node of the contracted
tree. The supports at one depth are disjoint. The matrix procedure
in Section~\ref{sec:motionmatrix} below, with depth in place of
time, gives \eqref{eq:motion}.

For $U>\sqrt d$ we can spend $\soft m d^{5/4}$. Only the first and
last readings in each run have to be transported to the common
bases. Here are details of this reduction. Write $V$ for the
columns of the new bases at entry to a run, including the bases
of white pairs that will join later. Let $F_s$ be the desired
physical reading at stage $s$ in the common underlying coordinates.
The first reading $F_1 V$ gives the hub $h$ and its starting price.
Subsequent simple stages can inherit $h$. In fact the color of the
lowest part of each physical reading is independent of the adapted
bases, and the proof of Lemma~\ref{lem:hubs} forces inheritance
whenever these two colors agree. For $y\ne h$, if its adjusted
price after entry belongs to at least one of the closed intervals
in that proof, put
\begin{equation}\label{eq:endrow}
                 \frac{F_k V e_y}{F_k V e_h}
\end{equation}
at the first such stage, with $k$ the last stage. Put zero
elsewhere. To verify this prescription imagine computing every
row, in order. The hub column stays fixed, and before the last
stage the other column is $V e_y$ minus the previous coefficient
sum times $V e_h$. If the last stage qualifies, its normalized
coefficient brings the sum to \eqref{eq:endrow}. If its qualifying
stages are already past, its price at the last bottom is strictly
below the hub and $F_k$ vanishes on that column. This gives the
same sum. Moving an endpoint coefficient to the previous stage
was justified after Lemma~\ref{lem:hubs}. An axis with no qualifying
stage contributes zero. Thus these two readings suffice even
though intermediate readings may be reexpressed.

Pulling a specified first or last row back through earlier runs
uses one shear per run, and within the same run uses its appropriate
prefix sum. Transport $O(d)$ rows and solve for the new rows in
order by bisection. The left interval supplies one shear per run
to all later rows, in the cost proved for \eqref{eq:ranktwo}.
Price intervals and entries are found by cumulative sums and
binary search, in $O(mdL(m)^{O(1)})$ time. Conversion of the full
matrix uses the same batched congruences. This proves the preparation
bound, with an unchanged basis on every unopened bottom.

\subsection{Ordering a scan by the preceding interval}

The scan of Lemma~\ref{lem:source} admits two useful freedoms.
Activation may wait for a specified touched axis. Use its earliest
parent even if another axis had an earlier contact. The proof that
every true hyperplane group has one common entering direction used
only earliest priority at the designated passive. In a true group
of the second kind an external contact to its hub is impossible.
Thus every confirmed direction still belongs to the true response
space. Also, one can allow the choices of a star gradually, one
hub--arm pair at a time. At a checkpoint suppose all allowed
nonpassives in activated groups have been confirmed and all allowed
axes of unactivated stars are orthogonal to all confirmations
and the source. Within a first-kind group the allowed axes have
just one passive missing by triangularity. In the second kind
every nonempty choice contains its confirmed hub. The upper
inclusion of Lemma~\ref{lem:source} puts the responses of all
allowed choices in the confirmed span. The reverse inclusion
at such a checkpoint is unnecessary.

In the preceding open interval order the active axes
$a_0=o,a_1,\ldots,a_s$. In each reached component designate one
passive whose earliest touching active outside the component
precedes every active inside. This is its parent. For an extending
component the passive is the hub. For a shortening branch it is
one of the arms. Regard a single active pair as extending with
its rising axis as hub. We will maintain this order and parent
property from scan to scan. Initially there is only $a_0$.

At the new time open all vanishing branches first, saving any
old contacts needed by the following procedure. Denote by $K_-$
the tight form just before this time, and by $K$ the new tight
form. In this scan use only contacts between \emph{input} stars,
unchanged by provisional mergers. Project current coordinates by
$\pi$ onto old active positions. Keep the source and the active
coordinates of surviving components, use zero on the unreached,
and on an opening $X$ use its lowest bottom reading $f_X$ at the
old active hub $h=h_X$, $f_X(h)=1$. A newly introduced component
has projection zero. For each child axis $y\ne h$ of $X$ put
$y^-=y-f_X(y)h$. For a surviving passive put $y^-=y$. For every
vector $v$ supported off the old component we have, before any
new introductions are used,
\begin{equation}\label{eq:old}
                  K(v,y^-)=K_-(\pi v,y_{\rm old}).
\end{equation}
Here $y_{\rm old}$ is the corresponding passive axis. An old
passive had increasing price sum with another passive or a
stationary coordinate, so such a nonzero contact cannot be tight
at this time. Active--passive sums were constant. In undoing the
shear only the bottom equal-price part can affect a tight entry,
since adding a strictly cheaper axis contributes zero there.
This proves \eqref{eq:old} even for simultaneous openings, by
applying it on the two sides.

\paragraph{Choices to allow on opening.}
Let $x$ be an old active before $h$ touching a passive of $X$.
Use its row $g$ against the old arms in $K_-$, setting $g(h)=0$.
Only contacts in the preceding open interval are used. Among
the children let $v_S$ be the vector cofactor for the probe $f_X$
on choice $S$. These vectors span $\ker f_X$ by \eqref{eq:full}.
Since $g$ is nonzero there, some choice has
\begin{equation}\label{eq:openwit}
                             g(v_S)\ne0 .
\end{equation}
Allow all side choices. For the main child $H$ it suffices to
allow one arm with the hub that retains a witness. Bisect its
arms, testing by the scan of Lemma~\ref{lem:source} whether $g$
annihilates the restricted span. At least one half succeeds,
possibly both if $H$ is unnecessary. For a nonsimple opening
we can also allow a designated additional entry if used in
activation.

For a node with $a_B,a_W$ black and white axes and $b_B,b_W$
of them outside $H$, a test and hence this bisection cost, apart
from logarithms,
\begin{equation}\label{eq:sidetest}
               O(a_B b_W+a_W b_B+a_B+a_W)
\end{equation}
individual queries and operations. Keep a second confirmed list
of main indices outside $H$. A candidate whose main index belongs
to $H$ need only inspect this list, since all confirmed main
indices in $H$ already belong to its group. The same saving
applies to activation. Other candidates may inspect all opposite
indices. Corrections use at most two entries of one color and
are charged to the main index, including when their other index
is in $H$. There are $O(d)$ nonsimple openings. Each axis is
in a side child only $O(L(d))$ times, because positive black
counts at least double on going up from a side child, and a
black-free child is a white pair. Thus the total in
\eqref{eq:sidetest} for nonsimple openings is $O(md)$ up to
logarithms. We give a more restrictive rule for simple openings
below to avoid paying the linear terms on long runs.

\paragraph{Processing an old rank.}
At rank $j$ allow the old $a_j$ with the designated passive of
its component if that component survives. At its first rank,
activate it using the old designated passive. In an extending
component wait for the individual ranks of the other old arms
even after a provisional merger. At the rank of a disappearing
hub allow the choices just described, with no earlier activation
of the children. Old unreached stars and new introductions wait
until after the old ranks. Close each rank by activating whenever
an allowed unactivated axis is touched, then processing the
allowed candidates, repeating until no such work remains. Upon
entry into the first kind allow all pairs of that star except
those at future old active ranks. A second-kind star tests only
its hub. Do not interrupt a candidate by a new confirmation or
activation. Use the designated arm for activating the second
kind and the hub for the first kind. On a disappearing component
one may first allow just the witness pairs, using the elementary
activation rule on these pairs. Enlarging to the first kind
releases the other permitted arms.

Let $T_j$ be the confirmations at rank $j$ and $p_j$ their first
position with nonzero $j$th projection. We claim that through
$T_j$ the projections of all confirmations span exactly
$\langle a_0,\ldots,a_j\rangle$, putting $T_0=(o)$. The upper
containment follows from the permissions, including the axes used
in corrections. By induction the old parent of a surviving
component at rank $i<j$ becomes $p_i$ for its first activation.
Indeed \eqref{eq:old} gives zero before that representative and
nonzero there. It remains to prove that the projection at $j$
is attained.

For each old moving component $X$ use $b_X$ equal to the designated
passive if it survives. If it vanishes, use $b_X=v_S$ from an
allowed witness of \eqref{eq:openwit}. The latter is a linear
combination of the $y^-$, since $f_X(b_X)=0$. In both cases,
using \eqref{eq:old}, the earliest old external active touching
this vector has rank $i(X)$ less than the first rank of $X$.
Trace these ranks backwards from $a_j$ to the source and reverse
the path. Write its components as $X_1,\ldots,X_k$, with
$u_0=o$, $u_l=a_{i(X_{l+1})}$ for $1\le l<k$ and $u_k=a_j$.
Use $(u_l,b_{X_l})$ in a surviving component and its witness in
an opening. These are all allowed by rank $j$. Append the test
of the $j$th projection.

After internal contractions a disappearing component supplies
\[
                   d_X+h_X\wedge b_X+E_X
\]
in the basis of $h_X$ and the $y^-$, up to consistent signs.
Each term of $E_X$ has more passive than active axes, since it
has two passives or degree at least four. The source supplies
one active and the test removes one. Distinct old passive blocks
are orthogonal, so no term of $E_X$ contributes. In all remaining
terms actives must match passives. The last passive can only be
paired with $u_{k-1}$ by earliest priority. This forces the
previous component to be present, and inductively forces every
edge back to $u_0$. The value is a signed product of nonzero
contacts. Thus an allowed response is detected by the $j$th
projection, and by the checkpoint upper inclusion so is a
confirmed direction. This proves the claim, including the
existence of the representatives $p_j$.

\subsection{Remembering an inspected prefix}\label{sec:prefixscan}

For each shortening component remember a cut in the active order
strictly before its first active. Record the largest axis number
$z$ in the component touched by a tight contact from that prefix,
and the earliest position touching $z$. An empty record is allowed.
The record is separate from the designated passive. Positive time
spent stationary resets the cut to the empty prefix.

At a new scan carry a cut after old rank $i$ to the end of
$T_0,\ldots,T_i$. In a continuing shortening component the passive
record is unchanged, replacing an earliest rank $j$ by $p_j$, by
\eqref{eq:old} and the projection just proved. The hub itself
must be orthogonal to outside confirmations if it continues
shortening. Discard the record at extension or merger. At an
opening, reset the cut for side children and carry it to the main
child $H$. On the new prefix the identity is
\begin{equation}\label{eq:recut}
 K(v,y)=\sum_i\pi_i(v)c_y(i)+f_X(y)K(v,h),\qquad
 c_y(i)=K_-(a_i,y_{\rm old}),\quad c_h=0 ,
\end{equation}
where the formula for $c_y$ uses $y\ne h$. At a nonsimple opening
there are just two contenders for the largest touched index in
$H$. One is the old $z$ if it is in $H$, since $H$ is a suffix.
The other is $h$ if it is in $H$ and touched in the new prefix.
If $h$ is outside $H$ then $f_X$ vanishes on $H$. Otherwise
$f_X$ vanishes on indices larger than $h$ and $c_h=0$.
Consequently the larger contender and its earliest position
are unaffected by cancellation. At $O(d)$ such openings we can
inspect an entire column for $h$.

Once the old ranks are closed, inspect every unactivated component.
Before its cut use the record. After it, for each axis enumerate
in order all confirmations of opposite price and color, even
when an early inspection succeeds. Find the largest index touched
and the earliest position touching it. Move the cut to the end
of the list and save that record. If touched, activate with this
designated axis, of the first kind for a hub and the second kind
for an arm. Determine all such activations before resuming candidate
processing. For each subsequently confirmed direction notify all
remaining unactivated components it touches, extending the prefix
and again recording the largest index hit. In a second-kind star
whose hub is confirmed we need not inspect its other arms for
activation, even as they are allowed. Every choice still contains
the hub when nonempty. Thus the upper inclusion now applies to
all choices and the final space is exact.

\paragraph{Simple openings.}
Here the last-index convention is replaced by inheritance.
Suppose $X$ opens at rank $k$ with main child $C$ and inherited
hub $h$. Extend the old cut to just before $k$, inspecting only
opposite prices after the old cut. There is a largest old passive
$z$ touched, since the designated parent is present. Use its
earliest parent as $x$ for $g$ in \eqref{eq:openwit}. Write $P$
for the new prefix before rank $k$, including all confirmations
in $T_i$ with $i<k$. Detect whether $P$ touches $h$, using the
active--active comparisons and notifications from new directions
counted below. If it does, activate $C$ in the first kind with
the earliest such parent. No cut for it is then needed. If it
does not, the correction term of \eqref{eq:recut} vanishes, so
the old $z$ and representative suffice for the new cut on $C$
if $z\in C$, and the new record is empty otherwise.

If $z\in C$ the choice $h,z$ is a witness of
\eqref{eq:openwit}, since $g(h)=0$, $f_X(h)=1$. If $P$ does
not touch $h$, start $C$ in the second kind with $z$. In both
cases allow all side pairs. If $z\notin C$, $g$ is supported on
the side pairs, all white. View \eqref{eq:openwit} as a nonzero
Pfaffian with two probes $f_X,g$ and zero direct contact.
It uses just one side pair $Y$ alone, or $Y$ and $h$ with a
black arm $w$ of $C$. Indeed $g$ needs a white coordinate.
For black $f_X$ one black is needed for that probe too. For
white $f_X$ the hub is white, leaving at most one black axis
for all other matches. The two forms on $Y$ must be independent
in the first case. In the second case with white $h$ the rows
$K(w,Y)$ and $g|_Y$ must be independent. Test the first case
and, if needed, the constant-size Pfaffians of the second case
in $O(d)$ work per side pair. This uses no scan of all white
axes in $C$. If the first case succeeds we need not allow $C$
at this rank, unless already activated by contact to $h$.

Suppose the second case is needed and $P$ does not touch $h$.
By \eqref{eq:recut} the whole prefix $P$ is orthogonal to $C$.
Allow $h,w$ and test them only against new confirmations at rank
$k$. We verify that $C$ must be activated by the close of this
rank. When $h$ is black, surjectivity of the $k$th projection
forces it, since that projection has black support only in $C$.
When $h$ is white suppose $C$ stays unactivated. The test
$\ell=K(\,\cdot\,,w)$ vanishes on all confirmations. It also
vanishes on every allowed axis outside $X$ by \eqref{eq:recut},
since the projections there are earlier, $f_X(w)=0$, and no old
prefix contact entered $C$ on a passive. The restrictions from
$P$ to $Y$ span a space containing $g|_Y$, by the projection
claim at $k-1$ and $K(P,h)=0$. In particular $Y$ is activated.

On the allowed axes of its provisional group $G$, the confirmed
span has codimension one. This is also true for a second-kind
single pair. Since $\ell|_Y\ne0$, $\ell$ defines that hyperplane.
If $G$ contained an activated star from outside $X$, take the
first such activation. Its parent must be outside $G$, since
the side children could not be activated before $P$ was finished
and the parent belonged to an earlier activation. That parent
annihilates the hyperplane in $G$, so reads a multiple of $\ell$
there, contradicting its nonzero contact at the designated
passive of this outside star. Thus $P$ lies outside $G$. All its
contacts to $Y$ must then be proportional to $\ell|_Y$,
contrary to independence of $K(w,Y)$ and $g|_Y$. This proves
the activation assertion. It avoids having to notify a new black
passive $w$ from every old white active at every simple opening.

\paragraph{From confirmed directions to the next order.}
In a first-kind group write $b_*$ for the final passive and
$d_i=e_i-\beta_i e_{b_i}$ for each confirmation, with
$\beta_i=0$ for an uncorrected axis. Compute $f$ backwards with
$f(b_*)=1$, as in Lemma~\ref{lem:source}. Choose the physical
hub $c$ by the rules above, keeping the old hub on a lone
positive branch. With
\[
 r_i=e_i-\frac{f(i)}{f(c)}e_c,\qquad r_c=0,\qquad
 d_i=r_i-\beta_i r_{b_i},
\]
let $B_G$ consist of $b_*$ and all $b_i$ with $\beta_i\ne0$,
excluding $c$. Include a used $b_i$ even if $f(b_i)=0$.
Insert all $r_b$ for $b\in B_G$ immediately before the group's
first confirmation. At each old confirmation for $i$ keep $r_i$
except when $i=c$ or $i\in B_G$, in which cases leave a blank.
Do not move the source or a second-kind hub. A prefix includes
the insertions at the positions it contains. Its new span equals
the old confirmed span plus the inserted vectors there, by the
displayed identity. In particular the first position seeing any
test is the earlier of the old first hit and the first inserted
hit. If a hit was blanked, an earlier insertion already sees it.

Determine new parents by this rule, testing the rising hub or
designated passive. Before the first confirmation in a group
the old parent touched that group by a nonzero multiple of its
normal in the first kind, or at the designated arm in the second.
It stays before all positions of the group. Update prefix records
also with the hits from insertions before the cut. Each insertion
may inspect all opposite-color axes. Delete the blank positions.
This establishes the entry conditions for the next scan.

\subsection{Counting the inspections}\label{sec:motioncount}

We show that a motion uses $O(mdL(m)^{O(1)})$ individual requests.
In this count there is as yet no cost for evaluating a changed
matrix entry. Split each axis history into active intervals.
Arms of an extending component, and the falling axis of a moving
pair, are permanent actives. Indeed, activation in the next scan
uses the old designated passive. A continuing arm is held to its
own rank, never used as a correction source, and never chosen as
the final passive. The physical hub chosen at a simple merge or
at continuation of a lone branch is not such an arm either.
Persistence from Section~\ref{sec:persist} excludes subsequent
opening. The other actives are shortening hubs. A shortening
phase lasts until opening, merger or extension. Thus $O(m)$
intervals suffice, even restarting a white hub at openings.

For black axes the sharper bound is $O(d)$. At a simple opening
with black $h$, if the main child $C$ stays of the second kind,
the same $h$ continues at exactly rank $k$ without correction.
The old projection there reads only black axes of $C$, hence its
confirmation at this rank is forced. Otherwise $C$ becomes of the
first kind and gains a permanent black active, since it has at
least two black axes and no permanent actives while shortening.
With white $h$ the only new black confirmations inside $C$ also
require a change to the first kind. A fresh black shortening hub
can therefore start only at entry to an old run or among children
of nonsimple openings. The total number of such children containing
black is $O(d)$ by counting edges of the compressed tree of runs.
This proves the sharper bound.

A main index confirmed provisionally without an old active interval
will be permanent or a shortening hub, except if blanked as the
physical hub $c\ne b_*$. For a single positive-length component
this change can occur only on first becoming extending, once per
old run used this way. New nonsimple mergers number $O(d)$ as the
new branches form a forest and do not open. In a new simple merger
continuing an extension, $c$ was the only possible old passive
of its child, and the other inputs are white pairs. Thus if $c$
is black there cannot be another black final passive or a black
correction source. Conversions of a previously shortening or
stationary main child are paid by a new permanent black active.
Insertions contain no previously permanent active and themselves
become permanent. This gives $O(m)$ new main indices and insertions
in all, with $O(d)$ black ones. A last scan stopped before any
positive time can inspect all indices once more.

Use chronological lists by price and color. Comparisons in
candidate scans need only opposite prices and colors. With a new
main index on either side charge a whole opposite list. Otherwise
the two active prices fall together and can sum to zero only once
during the overlap of the two intervals. A correction stays at
the same price and the scan does not backtrack. This also pays
for inquiries about the continuing $h$ at a simple opening.
At nonsimple openings notify the permitted axes when the later
of permission and confirmation occurs. The side count from
\eqref{eq:sidetest} and $O(1)$ main-child permissions per such
opening pay for these notifications. A transition to first kind
inside an already activated star does not need further activation
tests. At a simple opening each white side pair can inspect all
black directions. In the special case of the arm $w$ above, its
notifications at rank $k$ from new white directions are charged
to those directions. They are new since no earlier components
gain permissions at this rank and the only continuing old main
index of the opening could be $h$ itself.

It remains to pay for scans after a remembered cut, including
extensions of the cut before simple openings. For an active $x$
and another axis $y$ put
\begin{equation}\label{eq:times}
                R_x=t+q_x(t),\qquad v_y=t-q_y(t).
\end{equation}
$R_x$ is constant in an active interval, $v_y$ is continuous and
nondecreasing, and equality of opposite prices means $R_x=v_y$.
If the same main indices are inspected at two times without an
activity change for $x$, then $y$ was passive throughout the
intervening positive time. A component which has begun extension
cannot return to the unactivated list. Thus $y$ was in shortening
components, continuing or opening into a main child, unless a
side transition occurred. Charge a new allowance of all opposite
comparisons when $x$ starts, is reinserted or changes interval,
or when $y$ passes to a side child. These allowances total
$O(md L(m)^{O(1)})$. Without one of them the first inspection put
$x$ before the cut, even if the inspection succeeded. Afterwards
$x$ has its main position in its own $T_i$, the cut moves past
the \emph{whole} of $T_i$, and transfer to the main child retains
it. This includes an inherited black shortening hub. A second
inspection after the cut is therefore impossible. Changes of
old white shortening hubs at simple openings can use a fresh
allowance each time. After all old ranks, confirmations needing
full notifications are new main indices or opened hubs already
counted. This completes the inspection bound.

For $U\le d$ management is now simple. At each integer time
rebuild the lists of prices, positions, groups and cuts, retaining
the start, end and first representative of every $T_i$. Maintain
membership by unions of lists and climb parent paths as in
Lemma~\ref{lem:source}. At one time the overhead beyond inspections
is $O(mL(m)^{O(1)})$, for a total $O(mdL(m)^{O(1)})$.

\subsection{Skipping times in a long motion}\label{sec:longmotion}

We give the management details for $U>d$. This case includes
horizons arbitrarily large compared with the number of columns.
One must skip long time intervals and avoid visiting all white
axes at every structural change.

\paragraph{Predicting a change of basis.}
Between activations, openings, mergers, changes from shortening
to extension, introductions and stops, keep the current parents.
For an extending component $C$ denote its parent by $x_C$ and
hub by $h_C$. An active $y$ in it can receive a hub addition
only at the unique future time $\tau$ when its price equals that
of $h_C$. To continue with the same structure the addition is
forced to be
\begin{equation}\label{eq:predict}
            y\leftarrow y-
           \frac{K(x_C(\tau),y)}{K(x_C,h_C)}h_C .
\end{equation}
Apply simultaneous trial additions in parent order, using the
already changed parent in the numerator. The denominator is the
original nonzero parent contact. Adding another rising hub to
the parent cannot change it, since two rising axes have strictly
positive sum after positive time. Orthogonality of the new active
to its parent proves necessity. Conversely if after these additions
no decreasing sum at zero has a nonzero contact between different
components, we can continue. The additions preserve the flag in
both directions. A previously negative sum cannot acquire a nonzero
entry at such a change. The tight parent contacts persist, giving
the path and projection argument of Section~\ref{sec:persist}
on the next open interval. Relative priorities at passive entries
are unchanged too. If a nonzero contact survives, undo the trial
and run the scan above at that time. A structural change or the
specified stop is then forced. At a simultaneous opening or
introduction use the scan directly. A trial needs only its changed
positions and the contacts of decreasing sums at zero.

\paragraph{Full and partial scans.}
There are $O(m)$ structural times in total. Designate as full times
the beginning and end, all stops, nonsimple openings, nonsimple mergers,
changes of black activity, new black main indices or insertions,
the first extension of a nontrivial component, and introductions
containing black. There are $O(d)$ such times by the preceding
counts. Here the list bookkeeping can spend linear time in $m$,
up to logarithms, still obeying the inspection bound.
At any other structural time allow $O(d)$ positions, all actual
changes and the positions used by the counted inspections. The
following implementation suffices.

Keep the active order and its subsequences by color and $R_x$
in balanced ordered lists with links to the positions. Store
ranks by subtree counts. Split and concatenate at a rank by
descending a tree path and joining the resulting pieces in order.
Logarithmically many pieces and logarithmic time per join suffice.
Comparisons in a subsequence can use the main-list ranks, at the
cost of another logarithm. Keep one record per nontrivial component,
black pair and source, including first position, designated passive,
parent and cut. A white pair has a link to its black parent position
or to its source. At a partial time we process all old black positions.
The white positions we need fall into three groups.
\begin{itemize}
\item first positions of nontrivial components and disappearing hubs,
\item all active positions $y$ with $R_y=2t-R_x$ for some black
active $x$, obtained from the subsequences,
\item positions used for activation, correction, insertion, change
of parent or another individual edit.
\end{itemize}
The second list over all times is paid by pairs of active intervals.
A white position not listed merely confirms its own main index
without correction. Indeed no new black main index occurs at a
partial time and no old black active has opposite price. For a
white pair its designated activation comes from the same black
parent position as before. For a later white rank of an extending
component its permission and confirmation give the same one-entry
$T_i$. The representative at an old black position is the position
itself, even for a simple opening continuing a black shortening
hub, by the proof in Section~\ref{sec:motioncount}. Without black
insertions these parent links need no editing. Thus entire unchanged
intervals serve as their own new list. Materialize a skipped
provisional group on first use in a parent path or merger. A
still isolated pair has its unique unchanged initial state. Groups
already involved in a merger have been materialized when taking
part. For a new white insertion check all black positions.
The reverse calculation of normals gives zero at any uncorrected
nonpassive main index. Thus only corrected indices, their sources,
the final passive, the inherited hub and the newly joined pairs
need inspection. For a simple opening or merger keep the membership
link for the main child and edit the entering or departing side
pairs. If a full-time condition is first discovered during a partial
scan, undo the edits and redo this time as a full scan with the
same permissions and order. Store the prior value of each edited
entry for this purpose. All skipped positions agreed with the
full scan up to that condition, so this at most doubles the
inspection and editing charges.

To advance a cut or inspect the surviving main child at a simple
opening, query all black active positions after the cut against
lists of white passive positions keyed by $v_y=R_x$. Conversely
for each black passive use the white active subsequence after the
cut. The lists for a shortening component have constant keys
apart from its hub. If it becomes stationary, advance their
values by a common time offset. At a simple opening split off
only the departing white pairs. These operations require $O(d)$
work per opening up to logarithms, plus the enumerated inspections.
A new white direction notifies black axes directly. A new black
direction can inspect all white axes. New introductions and side
pairs can similarly be checked against the whole opposite color.

\paragraph{Event times.}
Keep a priority queue for the next introduction, opening or stop,
the possible times in \eqref{eq:predict}, and the times
$(R_x+R_y)/2$ for opposite-color active intervals, including source
contacts. Register the latter at the start of the later interval
and invalidate them when either ends. A simple merger keeps its
old hub and need only register new arms. At full times all possible
arm--hub coincidences can be registered afresh in $O(m)$ entries.
At a trial-only time process only the coincident arms and scheduled
contacts. Parent order among simultaneous arms is the active
order of their components' first positions, since a parent is before
every position of its child. For a parent arm also changing at
that time, order by the active positions of the arms themselves.

It remains to schedule the contacts to stationary axes. At the
start of each active interval $x$, register $R_x$ for every
opposite-color $y$ that is stationary or a shortening passive.
An active hub returning to this set can register against all
opposite active intervals when it returns. For each $y$ maintain
the least registered value and for each stationary component the
least difference $R_x-v_y$ over its axes. This difference counts
down uniformly while stationary, and is constant on shortening
passives. Thus a common offset per component suffices. A further
heap over components gives the next event. When splitting a
nonsimple component, rebuild the lists of per-axis minima, keeping
the individual heaps. At simple openings detach just the side
pairs. Entering or leaving the passive lists as a shortening hub
may inspect all opposite axes, except that a continuing black
shortening hub never changes lists. Remove obsolete heap entries
by their stored interval identifiers, at latest on extraction.
A record already examined at $R_x\le v_y$ can be discarded.
Equality upon a return to stationary status is handled by the
opening scan, and after positive stationary time $v_y$ is strictly
larger. Records are therefore created, extracted or invalidated
only $O(mdL(m)^{O(1)})$ times in total. These events include
everything that can stop motion by Section~\ref{sec:persist}.
In particular, in a partial scan these heap extractions report all
new equalities between previously stationary white axes and old
black active positions, even for entries equal to zero. New
positions, introductions and departing side pairs already have an
allowance to inspect the entire opposite color. No scan of other
stationary white pairs is necessary. The entire bookkeeping bound
is independent of the numerical horizon.

\subsection{Providing the matrix entries}\label{sec:motionmatrix}

We finish the proof of \eqref{eq:motion}. We use two stages of
delayed application. A shear that is still being accumulated on
a single hub is called pending. When it is submitted to the matrix
it gives an update of the form \eqref{eq:ranktwo}, whose application
to the full rectangle can itself be delayed for a block of time.

Accumulate consecutive reversals at simple openings with the
same shortening hub. If the hub is white, submit the coefficients
on departing side pairs when they leave, retaining the other
coefficients. A black hub has no coefficients on a white side
pair. Submit the remainder at a nonsimple opening or change to a
different direction of motion. It can stay pending while the main
child is stationary, since the basis is then fixed. In extension
also accumulate the additions from one hub. At simple mergers
first submit any independent pending operations on the joining
white pairs. At other mergers finish the child operations before
starting the parent's. A lone pair uses a shear on its two axes.
Submit all remaining operations at the end. At each instant the
different pending parts are disjoint. A pending change and the
new change on a disjoint part commute, and a submitted restriction
to a departing pair commutes with the remaining change on the
same hub. Any requested entry is therefore obtained from at most
four entries of the submitted matrix.

At shortening's end or before a change to extension or merger
restore \eqref{eq:band} on a surviving branch by removing the
excess coefficients as part of its pending operation. The hub is
then strictly cheaper than the affected axis at the top. A new
tight external entry cannot be created or destroyed by the removal,
so the scan need not be repeated. During extension add only at
equal prices. By the adjusted-price intervals of
Lemma~\ref{lem:hubs} a coefficient in one inherited run occurs
at most twice. Keep a list of its occurrences at their stages,
with an accumulated coefficient at the top. There are $O(d)$
whole-run submissions on either side of motion, plus $O(m)$
submissions restricted to pairs. Thus the numbers $k_B,k_W$
of operations with black and white hub satisfy
\[
                    k_B=O(d),\qquad k_W=O(m).
\]
In this count a white side pair released separately from a
pending operation is a white submission. All explicit coefficient
processing costs $O(md L(m)^{O(1)})$. In particular the coefficient
lists for a simple opening are read sparsely. A full traversal of
the white part of the main child is unnecessary.

Put $b_*=\lceil\sqrt{1+\min(U,d)}\rceil$. For $U\le d$ block time
by $b_*$ successive integer times. Otherwise block it by $b_*$
successive full times, including all intervening partial and
trial-only times. The number of blocks is $O(b_*)$. For a submitted
outer product call the subtree or pair carrying the coefficient
vector its support, allowing zeros there. Each axis is in
$O(b_*)$ supports per block. Indeed a full time submits only
a bounded number at that axis, and between full times only
restrictions on individual pairs have to be submitted. Each
such pair enters or leaves its inherited run only a bounded
number of times. Use two laminar families, old opening subtrees
and new extending subtrees, and individual pair supports.
In an old subtree use just the part still pending after the
side releases. New extending parts are never reopened. Each
family admits a depth-first numbering in which its supports are
intervals. It suffices to construct this order at the end of a
block. Process the explicitly listed supports by decreasing size,
inserting each in its current smallest containing set found at
one member, then relabel its members. The total list length per
block is $O(mb_*)$.

Keep an explicit rectangle at block entry and a list per coordinate
of the subsequent updates whose coefficient side contains it.
Read an entry by the lists of its row and column in $O(b_*)$
operations. At submission compute the required full pivot row
against the opposite color in this manner, store it, and add the
new update to the lists. The cost of all requests, submissions
and lists is $O(mdb_* L(m)^{O(1)})$, since a black pivot row has
length $O(m)$ and a white one length $O(d)$.

At block end apply each family and each orientation separately.
Let $a$ and $a'$ bound the coefficient and opposite dimensions,
respectively, using $d,m$ in the appropriate order. Group the
coefficient-side indices into consecutive intervals of size
$b_*^2$. If $k$ products were submitted in this family and $k_I$
meet interval $I$, then
\[
              \sum_I k_I\le 2k+O(a/b_*).
\]
Indeed a support has at most two end intervals, and the other
intervals are entirely covered. Count such coverage by the
$O(b_*)$ bound per coordinate. For each $I$ split also the opposite
side into $b_*^2$ indices and the products into groups of $b_*$.
Use the thin product \eqref{eq:thin} on each tile, padding by
zeros. The cost at $I$ is $\soft a'b_*^2(1+k_I/b_*)$, hence
$\soft aa'+a'b_* k$ for this family in this block. Enumerating
the blocks touched by each support and writing the tiles fits
the same bound. Since $b_*^2=O(d)$, summing over blocks and the
two color counts gives \eqref{eq:motion}.

The argument allows independent searches with their own source
clocks. Start them on the same elapsed-time axis and freeze
each on reaching its end. Combine the supports and events,
omitting comparisons between different searches but retaining
their cross entries in all matrix updates. The budgets just proved
use the total dimensions. To avoid scanning other sources at
trial-only times keep a heap of the next events of individual
searches. At a structural time their $O(d)$ records can all be
visited. An introduced subtree has its prepared representation
on entry and is treated as an unreached input after the old ranks.
The projection argument uses the old choices without that subtree.
Total introduction work is covered by the initial dimensions and
the scans of the new axes. Finally the preparation by depth in
Section~\ref{sec:prepare} has disjoint supports per depth and
$O(d)$ combined run operations. The same block calculation applies
to it. This proves the implementation claim of Lemma~\ref{lem:motion}.

\section{Numerical moves, observations and their total cost}\label{sec:budget}

We now give the rules that use the last two sections. We work with
the ordinary table first. The later suspension of parts of a
table will preserve the same numerical transitions.

\subsection{Changing the cost of an exchange}

To \emph{observe} a set $H$ of pairs replace the mark set by
\[
                        Z'=(Z\setminus H)\cup(B\cap H).
\]
For any change $V$, its cost difference $\Delta(V)$ increases
by $4|V\cap(Z\dif Z')|$, since observing a mismatched pair makes
its present membership cheaper relative to the other membership.
Thus \eqref{eq:num} persists, a previously impossible tight
consumption remains impossible, and a change remains tight exactly
if it was tight and avoids all changed marks. The potential $F$
decreases by $4|Z'\setminus Z|$.
When all marks agree with membership, make a tight exchange on
$D$ and then observe the changed pairs. Tight continuations are
then exactly the old tight solutions retaining all the flips of
$D$, with the already consumed singletons still consumed.
This follows by adding or subtracting the tight equation and
using the increase formula. In particular an inclusion-maximal
set of flips at fixed consumption excludes a neutral continuation.
If retaining those flips also precludes additional consumption,
the new state is \emph{exhausted}, meaning that no tight exchange
consumes any singleton. This property alone allows numerical motion.

Here is how to increase the doubled cost of a flip at some leaves
by even nonnegative amounts $d'_i$ (eight per changed mark).
The aim is that the maximum-support price function $P'$ of the
repaired outlet satisfy $P'\ge P$ on every physical vector.
Equivalently the first price detected by any linear functional
does not decrease. One direction follows by inclusion of sublevel
spaces. For the converse test the old coordinate functionals.
At a leaf raise one price by $d'_i$. Repair the ancestors from
bottom to top. The children can now be forests. Their cross contacts
are feasible by the monotonicity just stated, since a new axis is
a combination of old axes of no greater price.

Let $f$ be the old physical reading at a branch of length $l$,
including all later additions, and $\alpha$ its old first price
at the bottom. Use $f$ as a source row at price $-\alpha$ in
the repaired children and move for time $l$. Remove the source.
Each old bottom coordinate functional loses at most $l$ from
its first price. The functional $f$ ends at first price at least
$\alpha+l$ by feasibility of the source contacts. These bounds
give both terms of \eqref{eq:out} and prove the required monotonicity.

\begin{lemma}[Time needed inside a repair]\label{lem:reprice}
If $D$ is the sum of doubled increases on the leaves below this
branch, at most $\min(l,D+1)$ units of the motion require ordinary
scans. A longer remainder is a single extension with the same hub,
with possible additions to it at price coincidences.
\end{lemma}

\begin{proof}
Assume $l>D$. For each nonzero row $r$ vanishing on the old bottom
hub vector, let $\beta$ be its former first price there. Use it as
a test with zero direct contact to the source $f$. Before the
increases the least doubled cost of the pairs in a passing input
is $\alpha+\beta$. Indeed the two test axes have prices
$-\alpha,-\beta$, so a nonzero scalar requires at least
$\alpha+\beta$ from the pairs. Equality follows since
the cheapest part of $r$ is independent of the cheapest part of
$f$, which sees the hub, and the latter probe has the whole kernel
as its response span. In particular the tight choices can be
expanded into real ones at that price. The true least price after
repair is at most $\alpha+\beta+D$ using the same input. Since
$t_0=\alpha$, the initial estimate $g_r(t_0)$ is at least
$\alpha+\beta$ by monotonicity for the children. Thus \eqref{eq:alltests} is exact for every such
$r$ from elapsed time $D$ on.

On any ensuing open interval a nonzero one of these tests must
see an active direction. Otherwise its estimate would increase
at speed at least one. With $s$ axes the row space in question has
dimension $s-1$, so the active space on those axes has dimension
at least $s-1$. Each component costs at least one inactive
direction. Since the original branch has at least four axes,
the only possibility is a single extending component. It persists
and only the forced additions \eqref{eq:predict} remain. Their
times and coefficients are read once from the source contacts.
A unit scan can include the transition at time $D$.
\end{proof}

\subsection{The stronger bound at distinct sites}

\begin{lemma}[Keeping sites]\label{lem:siteskeep}
Starting from Lemma~\ref{lem:sites}, tight exchanges and the repairs
just described preserve \eqref{eq:sites} at the top components.
Tight tests for complete exchanges factor over distinct sites.
If singletons at one site increase their numerical prices by
$\delta$ and all incident lengths decrease by $\delta$, a motion
of duration $2\delta$ within the site, with the required singleton
prices at the end, preserves \eqref{eq:sites}. This is simultaneous
at nonadjacent sites, up to the first site encountered on each
incident edge.
\end{lemma}

\begin{proof}
A contraction using a contact of positive distance incurs strict
loss. For the scalar of a tight exchange only contractions internal
to the sites can therefore contribute. Factoring the scalar shows
that each local change is tight and nonsingular. Conversely the
product of local tight scalars is the whole tight scalar up to
the ordering sign. This also holds for a fixed subset of singleton
labels. Local tight exchanges cannot interfere across sites.

To verify the new cross contacts it is important to allow for
the full pivot. In the coordinates after canceling all contacts
internal to each site, the graph of the old table is $p=Az$,
where $A$ consists of the cross contacts. The chosen subspace
at each site is a graph $z=G_i p$, with $(G_i)_{jk}\ne0$ only
for $q_j+q_k\le0$, by the tight scalar argument of
Lemma~\ref{lem:pivot}. Put $G=\bigoplus_i G_i$. Use quotient
coordinates $y=z-Gp$ with dual coordinates $p$. The new graph
is
\begin{equation}\label{eq:sitespivot}
                      p=A(1-GA)^{-1}y .
\end{equation}
Indeed a factor $A$ changes site and lowers axis value by at least
twice the distance, while $G$ cannot increase it. Thus $GA$ is
nilpotent by the finite set of axis prices. Each term of the finite
inverse expansion lowers value by at least twice the sum of the
distances traveled. The triangle inequality proves \eqref{eq:sites}.
Adapted bases of the local quotient are interchangeable by changes
preserving the flags. Indeed a change of quotient inputs $y=Dy'$
with $D$ a direct sum by site changes the cross blocks by
$D\trp(\,\cdot\,)D$. Changing a local section adds only diagonal
site blocks. A correction returning to the same site is
an admissible extra contact there and can be pushed inside as
in Section~\ref{sec:forest}. After returning to the adapted pivot
coordinates delete the consumed singletons by restricting the
quotient input. Formula~\eqref{eq:sitespivot} is
a proof identity. The actual computation is one pivot in the
original rectangle.

Repair can only raise outlet values, so the cross inequalities
persist. During a motion a vector value can decrease at speed
at most one, since each change of basis preserves its flag and
each fixed axis has that speed bound. Thus an endpoint's price
can lose at most $2\delta$ in doubled units. For distinct sites
the path length decreases by at least the sum of the two endpoint
increments. Inner vertices can only shorten it further. This
proves the last assertion by applying the changes to both sides
of the cross table. At a contact with an interior site combine
the two forests at their common center. Their former cross entries
are feasible there. When endpoints meet, keep the zero edge
until all simultaneous moves have finished, then contract it.
\end{proof}

\subsection{Which numerical prices to raise}\label{sec:localrule}

Let $v>0$ be the number of live singletons. Contract zero edges
and suppress vertices of degree two without singletons in the
numerical tree. Call this the reduced tree and denote its vertex
count by $V$. Keep any top components at suppressed points as
interior positions on the new edges. Let $f_x,g_x$ be the number
of singletons and the degree at vertex $x$. The odd sides give
$f_x\equiv g_x\bmod 2$ by counting all the other sides from $x$.
Thus a leaf has at least one singleton and a degree-two vertex
at least two. There is no empty leaf. The number of vertices of
degree at least three is smaller than the number of leaves, so
$V\le 2v$, also for a one-vertex tree. Consumption followed by
simplification never increases $V$.

Assume exhaustion. For a vertex $x$ put
\begin{equation}\label{eq:allow}
 a_x=\min\left\{b_x,\
          \min_{i\ne j\text{ at }x}
                  \frac{\mu_{ij}-d_i-d_j}{2}\right\},
\end{equation}
where $b_x$ is the minimum incident length, infinite at a sole
vertex. Finite half-slacks are positive integers by exhaustion,
\eqref{eq:cohere} and even costs. At a sole vertex comparison
with a complete configuration and Lemma~\ref{lem:split} give a
finite two-singleton part. Every $a_x$ is therefore positive
and finite. We only use these quantities by tests described below.

Choose nonadjacent vertices by the following rules, in order.
Use either side of a bipartition of the tree, distinct from the
parities of the prices. Ties can be broken by the input indices.
\begin{enumerate}
 \item For $V=1$ choose its vertex.
 \item If $v\ge4V$, choose the vertices with $f_x>g_x$ in the
 side of larger total positive difference.
 \item If at least $V/4$ vertices have $g_x\le2$ and $f_x=g_x$,
 use these as candidates for an \emph{exceptional} move. Apply
 the lightness restriction below when in the upper band. Choose
 the side with more remaining candidates.
 \item Otherwise choose, on the more numerous side, the vertices
 with $g_x\le2$ and $f_x>g_x$.
\end{enumerate}
In all cases increase the prices of all singletons at a chosen
vertex $x$ by $\delta_x$ and decrease each incident length by
$\delta_x$. In case 3 take $\delta_x=a_x$ individually. Otherwise
use a \emph{common} width $\delta$, the minimum of the chosen
$a_x$, possibly truncated by a positive integer window. In the
upper band the common window is one. At unchosen vertices set
$\delta_x=0$.

Let $R=\lfloor\sqrt\rho\rfloor+1$. The upper band uses $v>4096R$.
For case 3 there, the region of a candidate $x$ includes its own
axes and all axes at interior points of its incident reduced edges,
excluding the other endpoints. Its size for this test is
\begin{equation}\label{eq:lightregion}
       M_x=\#\{\text{black axes in the region}\}
                   +(\rho/N)\#\{\text{all axes in the region}\}.
\end{equation}
Discard candidates with $M_x>R/16$. Each axis occurs in at most
two regions. There are at most $\rho$ black axes and at most
$2P+\rho\le2N$ axes. Hence $\sum_x M_x\le6\rho$. Fewer than
$96R<V/8$ candidates can be discarded, using $v<4V$ here.
We retain at least $V/16$ nonadjacent vertices. Their regions
are disjoint. Every new positive component made strictly inside
such a region has at most $R/16$ black axes and at most
$NR/(16\rho)$ axes in all. In particular it is small even if
the individual motion lasted a long time. An upper bound on its
length would not follow from this test. The last inequality in
the discard estimate uses $V>1024R$.

\begin{lemma}[Local rule]\label{lem:local}
The rules preserve the numerical invariant and parity. The
increase $g$ of $F$ in a common move is at least $v\delta/16$.
Either the full window is used or a vertex disappears or a
positive tight consumption becomes possible. An exceptional move
keeps $F$ fixed and, after a maximum tight consumption and
simplification, loses at least $V/16$ vertices. In the upper
band the exceptional assertion also holds for an exchange whose
flips cannot be retained while consuming a strict superset of
its singleton set, provided there was no neutral before the move.
\end{lemma}

\begin{proof}
The constraint for no consumption is unchanged. For two singletons
at one vertex use \eqref{eq:allow}. At different vertices the drop
in distance pays for the price increases at the two ends of the
path. Each internal selected vertex removes twice its increment
from that distance. Thus \eqref{eq:mu} and \eqref{eq:cohere} hold,
and the splitting lemma gives \eqref{eq:num}. The price change is
$\sum_x(f_x-g_x)\delta_x$. In case 1 the coefficient is $v$.
In case 2 the sum of the selected coefficients is at least
$(v-2(V-1))/2$. In case 4 there are at least $V/2$ vertices
of degree one or two, at least $V/4$ of which have positive
difference. The selected $V/8$ or more vertices each contribute
at least two. Use $v<4V$ in this case. This proves the common
gain bound. A stop strictly before the window means equality in
one of the two bounds of \eqref{eq:allow}.

For the exceptional case each contribution is zero. A chosen
vertex loses an incident edge or has degree two and its two
singletons can be consumed by a tight exchange. In the latter
case both incident edges that survived are positive, so this
is still an isolated numerical position after zero-edge
contraction. We show that a maximum consumption uses both
singletons there. Compare two tight solutions with consumed
sets $S_1,S_2$, the first maximum. Keep the removed labels for
the comparison of Lemma~\ref{lem:split}. For a part of their
difference adding $D$ to the consumption and restoring $E$,
let $c'$ be its pair cost difference from solution one.
Apply \eqref{eq:num} at the original state to solution one
changed by just that part. Subtracting the first tight equation
gives
\[
                   c'-d(D)+d(E)\ge\Phi(D\cup E)\ge0 ,
\]
since $S_1$ has even count on every positive side. The left sides
sum to zero, so each is zero. In a part with two singleton labels
they lie at the same numerical position. Both cannot be added by
maximality. This injects $S_2\setminus S_1$ into
$S_1\setminus S_2$ at each position. Use solution two that
consumes the indicated two labels.

In the upper band there is an alternative argument using
Lemma~\ref{lem:siteskeep}. No neutral can be created merely by
moving prices since $B,w$ have not changed. A tight exchange
omitting both singletons at that isolated position uses no
flips there. Any flips there would be a local neutral and hence
a global one. Consuming exactly one there is impossible by the
even local parity, or by the local alternating scalar. Thus if
both are omitted we can add the local tight exchange consuming
both and keep all old flips, contrary to the hypothesis.
This argument is applied before observing the new flips.

Chosen vertices are nonadjacent. Lost edges counted for them
are distinct, and a degree-two vertex losing no edge and both
singletons can be suppressed. Such vertices are distinct and
not involved in the edge contractions. At least $V/16$ vertices
are therefore lost. The counts and color choice require only
tree traversals, sorting and sums, with a scan of the axes for
\eqref{eq:lightregion}. All threshold tests can be made by
cross multiplication of integers.
\end{proof}

\subsection{Finding and realizing the moves}\label{sec:temporary}

The minima in \eqref{eq:allow} are over actual changes of basis.
We give their implementation, thereby finishing the application
in Lemma~\ref{lem:motion}. Unconsumed singletons are black unit
labels in the present basis. This remains true through every
exchange. Thus we can use one additional black axis per singleton
and a white source. The count of black axes stays $O(\rho)$.

\paragraph{A feasible target.}
Let $d'_i\ge d_i$ be proposed singleton prices satisfying the
new \eqref{eq:mu}, and let $T\ge 2\max_i(d'_i-d_i)$ be even.
Temporarily pair the axis of singleton $i$, now denoted $a_i$,
with a new axis $s_i$. The row of a new source has entry one at
every $s_i$ and zero elsewhere. There are no other contacts at
$s_i$. Give the source and $s_i$ price zero and give $a_i$ price
$T-2d'_i$, at least its old price. This gives the price of the
temporary pair as a whole. Move the source for time $T$. As long
as the temporary pairs stay separate, give them no basis change,
and at elapsed time $u$ use
\begin{equation}\label{eq:temporary}
            q_o=-u,\qquad q_{s_i}=u,\qquad q_{a_i}=T-2d'_i-u .
\end{equation}

To see why this works, consider the first nontrivial group containing
a temporary pair in Lemma~\ref{lem:source}. The source sees $s_i$
directly, so the pair cannot be unreached. We initialize its rising
hub at $s_i$, with $a_i$ active, processing these pairs immediately
after the source. In a nontrivial group its normal must be proportional
to the restriction of the source row, the sum of the readings at
$s_i$ in the group. If only one temporary pair were present, a
nonzero vector response in the group would require this pair.
Read the kernel equation at $a_i$. Its contact row against the
real stars kills every internal vector response. Since these span
the hyperplane with missing coordinate $s_i$, the row itself is
zero there. Then the source can give no response on the real
stars, contrary to fullness.

If there are at least two temporary pairs, their $s_i$ coordinate
differences belong to the response space. Thus some cofactor leaves
an $s_i$ unmatched. The source in it must use another $s_j$, and
no other temporary pair can be present. After removing this forced
edge one has a tight nonzero scalar for $a_i,a_j$ and some real
choices. Expand the stars by \eqref{eq:full}. Consequently
\begin{equation}\label{eq:break}
                2\mu_{ij}+2(T-u)-2d'_i-2d'_j\le0 .
\end{equation}
This is impossible for $u<T$ at a feasible target. Hence the
motion reaches $T$, opening vanishing branches there and stopping
before any new merge. Delete the source and the $s_i$. The
singleton prices are now $-2d'_i$. The real forest may have
changed but the physical basis has not. The same reasoning works
in one site on its local contacts. In applying the scan's early
stop rule, a provisional merger containing a temporary pair is
conclusive because provisional groups only coalesce and lie inside
true groups. If there is no such merger, the final decomposition
keeps all these pairs separate.

\paragraph{Common moves without sites.}
Let $D$ be the window capped by the first incident edge disappearance
at the selected vertices. On a copy propose increments $D$ at those
vertices, zero elsewhere, and set $T=2D$. Stop at the first nontrivial
temporary group before $T$, or at $T$ itself. If $\delta$ is the
true capped common width, no earlier stop than $2\delta$ is possible.
Indeed the price in \eqref{eq:temporary} of every $a_i$ at time
$u<2\delta$ is strictly higher than the corresponding price at
the feasible width $\delta$, so \eqref{eq:break} would contradict
\eqref{eq:mu} there. If $\delta<D$, two singletons at one selected
vertex attain the half-slack $\delta$. Going beyond $2\delta$ with
their temporary pairs still separate would give a negative total
price for the nonzero physical scalar consuming those two, since
both have price $-2d_i-u$ with their respective $d_i$. This
contradicts the price bound after ignoring the unused temporary
axes and the source. Thus the stop time is exactly $2\delta$.
Restore the copy's input and make the feasible move with $T=2\delta$.
This rerun matters for unselected singletons, whose initial temporary
prices depended on the proposed duration. Each run has length
at most twice the window.

\paragraph{Individual moves without sites.}
At a chosen vertex use its finite incident bound $b_x$, and put
$b_x=0$ at unchosen vertices. For singleton $i$ at $x$ set
$z_i=d_i+b_x$. On a separate trial use the same temporary construction
with target $z$, $T=2\max_x b_x$. This time let all temporary
pairs enter groups and use \eqref{eq:alltests} for a long motion,
discarding its changed forest at the end. All temporary pairs
are monochromatic ordinary pairs of even total price, so the
general bound applies. For each $i$ use as test the contacts of
$a_i$ to real axes and other singleton axes, with entry zero
at the source and all $s_j$. Such a test can pass only with
exactly one temporary pair $j$. The source must
match $s_j$ and any further $s_k$ could not be matched. The
case $i=j$ gives a repeated row, hence zero. For $i\ne j$ the
remaining scalar is the two-singleton scalar. Therefore the
true test minimum is
\begin{equation}\label{eq:individual}
      \rho_i=\min_{j\ne i}(2\mu_{ij}+T-2z_j),\qquad
      \frac{\rho_i-T}{2}-z_i=\min_{j\ne i}(\mu_{ij}-z_i-z_j).
\end{equation}
The time horizon can be taken as one plus the sum of absolute
temporary and real pair prices and of absolute initial exposed
axis prices. This exceeds the difference required after
\eqref{eq:alltests}, since the initial source price is zero.
Use $O(\rho)$ extra test rows and read their first prices by a
rectangle scan. Recognize an infinite answer by exceeding the
finite cost bound. The rightmost expression of
\eqref{eq:individual} can be negative only for two labels at
the same location. For different locations
$b_x+b_y\le\dist(x,y)$ by nonadjacency. Thus \eqref{eq:allow}
is $b_x$ plus half the minimum of zero and the right sides for
$i$ at $x$. Restore the original table and make the feasible
motion to these targets. Both runs cost $\soft N\rho^{3/2}$,
even with arbitrarily long edges.

\paragraph{Upper-band moves at sites.}
Start with \eqref{eq:sites}. In a common move one numerical unit
is feasible by integrality. Make it independently in the selected
sites, using only the singletons there. No other site can occur
strictly inside that distance on an incident edge. In an exceptional
move run each selected site with its own incident bound $b_x$,
using only the one or two singletons there. Both prices, if there
are two, fall at speed one in doubled units, so
\eqref{eq:temporary} is independent of the proposed bound until
the stop. At an interior position of distance $s$ introduce its
forest at time $2s$. Lemma~\ref{lem:siteskeep} supplies feasibility
at each introduction. Different selected regions remain disjoint.
Stop when reaching the opposite end of an incident edge or at the
first nontrivial temporary group. A group gives a local tight
consumption by the cofactor argument above. Conversely while the
site construction runs, for every possible change a nonzero
scalar still has nonnegative total input price. Thus it cannot
pass the first global half-slack of two labels at that site.
A local consumption before that half-slack would also be a
global one, impossible by \eqref{eq:mu} at the proposed width.
Equivalently the first obstruction has time $2a_x$. A site with
only one singleton reaches the incident bound. Freeze a finished
site and combine coincident centers at the end. These disjoint
motions use the simultaneous version of \eqref{eq:motion} once,
including all changes to external contacts. The ordinary upper
move costs $\soft N\rho$ and the exceptional one costs
$\soft N\rho^{3/2}$. This completes the proof of the motion
bounds for numerical moves.

\subsection{A bound before termination is known}\label{sec:prefix}

The potential in \eqref{eq:potential} is affected by observations
even though they preserve all inequalities. The next argument
pays also for observations made on a small or changing set of
pairs. It does not require that the final basis already be known.

\begin{lemma}[Prefix estimate]\label{lem:prefix}
In any finite prefix of a digit starting unmarked as in
Lemma~\ref{lem:digit}, allow common moves, exceptional moves with
their guaranteed shrinkage, tight exchanges and observations.
Let $K$ count mark changes, both additions and deletions, and
let $E$ count exceptional moves. Then
\begin{equation}\label{eq:area}
     A=\sum_{\rm common}v\delta,\qquad
     A+K=O(\rho L(\rho)),\qquad E=O(L(\rho)) .
\end{equation}
The bounds hold for partial common moves too. Tight changes of
the represented basis with the same singletons may occur between
any two operations.
\end{lemma}

\begin{proof}
There are $O(L(\rho))$ exceptional moves since $V$ starts at
most $2\rho$, never increases and loses a fixed fraction at
each completed one. If the prefix ends between an exceptional
price change and its following tight exchange, include the one
unfinished move as an additional boundary with zero gain.
Partition the prefix at exceptional moves and whenever the
live count drops below $31/32$ of the count at the beginning
of the current piece. Regard a tight exchange crossing this
threshold as a separate boundary operation. Keep every observation
in one of the pieces, splitting a compound operation at its tight
exchange if necessary. These boundaries preserve $F$. There are
$O(L(\rho))$ pieces, since each count threshold crossed reduces
the live count by a constant factor. A last piece with zero
singletons is allowed.

In one piece take the actual end configuration $(J,S)$.
Throughout the piece $S\subseteq I$ and $v-|S|\le v/32$.
Use as a comparison value at each intervening state
\[
                      H=4c(J)+d(S)+\sum_e\lambda_e .
\]
At the start $H\ge F$ by \eqref{eq:num} and $4c(J)\ge w(J)$.
At the end $H\le F+2\rho$, since $|J|\le\rho/2$.
This comparison value is unaffected by observations, tight
exchanges and tree simplifications. At a common move it gains
at least $g-(v-|S|)\delta\ge g/2$, by Lemma~\ref{lem:local}.
Hence in the piece the total common gain is at most twice the
net increase of $F$ plus $4\rho$. Writing $G_*$ for total
common gain over the prefix and $k_+$ for the number of marks
added, we get
\[
 \begin{aligned}
      G_*&\le 2(F_{\rm end}-F_{\rm start})+O(\rho L(\rho)),\\
      F_{\rm end}-F_{\rm start}&=G_*-4k_+,\qquad K\le 2k_+ .
 \end{aligned}
\]
The last inequality uses the empty initial mark set.
At the end $F$ is bounded above by the unmarked cost of the
known complete basis at entry, at most $F_{\rm start}+12\rho$.
This first bounds $G_*$ and then $k_+$ by $O(\rho L(\rho))$.
Use $A\le16G_*$ for the remaining assertion. The argument uses
a witness at the end of a finite piece only. It thus applies to
logical configurations even when their actual labels are recovered
later.
\end{proof}

\tocband{Fixed-price search and ordered witnesses}
\section{Search at fixed prices}\label{sec:plainsearch}

The spanning property \eqref{eq:full} lets us search with one
candidate for each arm. A candidate can be a linear combination
of responses from many exchanges. We show how to obtain a
\emph{single} physical exchange, even when some nonempty exchanges
have a nonzero scalar in their tight response. We will also need the
individual operations of the construction for smaller searches.

\begin{lemma}[Ordinary search at fixed prices]\label{lem:plainsearch}
Given a configuration with its physical table and ordinary price
forest satisfying \eqref{eq:contact}--\eqref{eq:full}, represented
as in Lemma~\ref{lem:hubs}, one can find
a tight exchange consuming two singletons, or certify that no tight
exchange consumes any singleton, in $\soft N\rho^{5/4}$ operations.
For the two labels so returned, the tentative choice uses as
few top stars as possible. A tight exchange consuming the maximum
number of singletons can be found in $\soft N\rho^{3/2}$ operations.
Both bounds include returning the actual set of pairs to flip.
Neutral exchanges are allowed. These are search costs, before
pivoting to the new configuration.
\end{lemma}

\subsection{A dictionary for stars of either color}

Let $K$ be an alternating matrix on $m$ axes, zero between like
colors, with black set $X$ and white set $Y$. Some axes form a
set $S$ of singletons of either color. The other axes are disjoint
stars. A star contributes nothing or its hub $h$ and one of its
arms $u$. Singletons contribute individually. We seek a choice of
axes $D$ such that $K[D]$ is nonsingular. Write
\[
        X_0=X\setminus S,\qquad S_Y=Y\cap S,\qquad
        t=|X|+|X_0|+|S_Y|.
\]

\begin{lemma}[Star dictionary]\label{lem:dictionary}
The problem of consuming two singletons, or excluding every positive
consumption, takes $\soft (1+m)(1+t)$ operations. The two consumed
labels can be prescribed by discarding all other singletons. Among
choices for the same two labels the returned choice minimizes the
number of stars used. A choice with maximum consumption takes
$\soft (1+m)(1+t)^{3/2}$ operations. These claims include recovering
the tentative arm indices. The colors may be interchanged before
forming $t$.
\end{lemma}

\begin{proof}
Use $t$ rows, with unit vectors
\[
           e_i\ (i\in X),\qquad d_i\ (i\in X_0),\qquad
           d_s\ (s\in S_Y).
\]
Assign $v_i=d_i$ for $i\in X_0$, and
$v_j=\sum_{i\in X}K_{ij}e_i$ for $j\in Y$. Supply the following
pairs in an ordinary unweighted instance.
\begin{itemize}
\item The initial pairs $J$ are $(e_i,d_i)$ for $i\in X_0$.
\item For each arm $u$ supply $(v_h,v_u)$ with its hub $h$.
\item Supply $(v_s,d_s)$ for $s\in S_Y$, and $(e_i,0)$ for
      $i\in X\cap S$.
\end{itemize}
The last pairs with a zero column ensure full row rank and are
never taken. The initial completing unit columns $H$ are $e_i$
for $i\in X\cap S$ and $d_s$ for $s\in S_Y$, labelled by their
singletons. Thus we already have the dictionary up to row order.
There are $O(m)$ pairs. Even writing a fresh copy of a hub for each
arm takes a total of $O((1+m)(1+t))$ operations. If $t=0$, only
the empty choice can be nonsingular.

Consider a basis of pairs $U$ with completing columns $H'\subseteq H$.
The row of $d_i$ for $i\in X_0$ forces exactly one occurrence of
its unit vector, in the initial pair or in a candidate using $i$.
Likewise $s\in S_Y$ has its completing column or its pair. Two
candidates from one star have identical hub columns and cannot
both appear. Let $D$ consist of the chosen hub--arm pairs and the
singleton labels in $H\setminus H'$. Expanding on the $d$ rows and
on the remaining unit columns leaves precisely
\[
                          K[X\cap D,Y\cap D].
\]
This block is square and nonsingular exactly when $K[D]$ is
nonsingular. Conversely any such $D$ specifies a basis by the
same rules. Counting columns gives
\begin{equation}\label{search:gain}
                   |S\cap D|=|H|-|H'|=2(|U|-|J|).
\end{equation}

Lemma~\ref{lem:unweighted} returns the surviving labels, so its
solutions can be decoded by these rules. If a positive consumption
exists then $J$ is not maximum and a shortest gain is found. In
such a gain let $z$ be the number of chosen stars and $w$ the
number of white singleton labels consumed. Exactly $z+w$ pairs
enter and $z+w-1$ pairs leave. Its length is therefore
\begin{equation}\label{search:length}
                              2(z+w)-1 .
\end{equation}
For given labels $w$ is fixed. This proves the minimality statement,
including the case in which the two labels were chosen by the search.
The maximum algorithm of Lemma~\ref{lem:unweighted} gives the second
bound by \eqref{search:gain}. Decoding is a scan of the masks.
\end{proof}

In the final table take $S=I$ and use only tight contacts, with
zero entries inside each top star. The coefficient of the scalar
on tentative choices is, up to the order sign, $\Pf K[D]$ by
\eqref{eq:contract}. A choice of singleton labels works for these
stars if and only if it works for a physical tight exchange.
Indeed equality throughout the forest is necessary for such an
exchange. Conversely, if a physical choice gives a nonzero scalar
using only equality, its total input price is zero. For that input
no term that lost price can reach the scalar. Hence the scalar is
unchanged by using the full table and certifies feasibility. Finally, for fixed singleton labels the
scalar is multilinear in the top responses, and by \eqref{eq:full}
the physical responses of each price span the star choices of that
price and conversely. This proves both directions, including for
an arbitrary number of singleton labels. We next implement the
passage to physical choices.

\subsection{The test passed to one child}

At an interior merge let $a$ be the outgoing hub, $q$ the bottom
prices, $l$ the branch length, and $f$ the part of the reading at
price $q_a$, so $f_a=1$. Write $d,g$ for the scalar and two-vector
obtained from the product of child responses by contracting only
tight contacts at this merge. In the outgoing response encode the
empty coefficient by coordinate $a$ and the arms by their own
coordinates. The resulting vector is
\begin{equation}\label{search:response}
                 u=d e_a+\Pi_{\ne a}\iota_f g ,
\end{equation}
where $\Pi_{\ne a}$ zeros coordinate $a$. This follows from
\eqref{eq:shear}, since any term of degree at least four loses price
on the branch. We must find one physical input passing a test
$\gamma d+\lambda\trp\iota_f g\ne0$ with $\lambda_a=0$ and return
$u$ up to one common nonzero factor. In particular the relative
scale of $d$ and the arm entries must be preserved.

Represent a child response $d_i+e_{h_i}\wedge v_i$ by two columns
$e_{h_i},v_i+d_i e_{c_i}$. The private axis $c_i$ has just the
unit contact $K_{h_i c_i}=1$ and its reverse. Give it price
$-q_{h_i}$ and color opposite to $h_i$. In the parent space it
has zero image. Let $P_*$ consist of the images of the columns,
in adjacent pairs with hub first, and let $K_0$ be their contact
matrix, using the private contacts before the projection.
A child fixed to empty can equivalently be omitted. With two more
mandatory axes $x,y$ first, form
\begin{equation}\label{search:probes}
 Q=\begin{pmatrix}
       0&\gamma&f\trp P_*\\
       -\gamma&0&-\lambda\trp P_*\\
       -P_*^{\mathsf T}f&P_*^{\mathsf T}\lambda&K_0
    \end{pmatrix},
 \qquad \Pf Q=\gamma d+\lambda\trp\iota_f g .
\end{equation}
In fact a term using $c_i$ must match it to $h_i$, giving $d_i$
with positive sign by adjacency. The $xy$ term gives $\gamma d$.
On two exposed axes $i,j$ the two remaining matches to $x,y$
give $f_i\lambda_j-f_j\lambda_i$, with the order sign of
\eqref{eq:contract}. Multilinearity proves the identity for all
the columns. At the final table we just use the selected singleton
axes and the child columns, with no $x,y$.

When $Q$ is nonsingular, set $r_*=Q^{-1}e_y$. The exact formula is
\begin{equation}\label{search:recover}
        u=-\Pf Q\left((r_*)_x e_a+
                   \Pi_{\ne a}P_*(r_*)_{\rm child}\right).
\end{equation}
For a change $b\trp$ in row $y$ with $b_y=0$ and the alternating
change in column $y$, use congruence by
$1+e_y b\trp Q^{-1}$. Its determinant is $1+b\trp r_*$. In
\eqref{search:probes} a change in $\gamma$ adds its negative to
entry $yx$ and a change in $\lambda$ adds minus its transpose
times $P_*$ to the child entries of row $y$. Comparing the changes
of the two sides gives \eqref{search:recover}, also in
characteristic two. Thus one solve suffices and no computation
of the common Pfaffian is needed.

\paragraph{Prices and colors of these tests.}
Use the pair consisting of a price and a color as a grade. For
$u$ use the outgoing grades of the arms, and at $a$ use the
\emph{opposite} price and color to the outgoing hub. Thus the
empty coordinate has price $-q_a-l$ and the others have prices
$q_i-l$. For fixed child inputs in single grades, count the hub
and the second column of each child, including private axes.
Every contraction removes price sum zero and one axis of each
color. If the sum of input prices is $\theta$, all nonzero
entries of $u$ have price $\theta-q_a-l$. In particular a scalar
can occur only at $\theta=0$. If $f$ is black, balanced input
gives only the empty coordinate or white arms, and an excess of
two black axes gives only black arms. All other differences give
zero. Interchange the colors for white $f$.

In reverse, with all inputs but one fixed, a scalar at the final
table forces the remaining second column to a single grade by
total price and balance. For an interior test on one grade of $u$,
a nonzero entry of $\lambda$ is therefore at a common bottom
price $\tau$ and color. Give $x$ price $-q_a$ and color opposite
to $f$, and $y$ price $-\tau$ and color opposite to those entries
of $\lambda$. When $\gamma\ne0$, we have $\tau=-q_a$ and the
color opposite to $f$ for the tested coordinate, also using these
values if $\lambda=0$. Hence $xy$ is then an allowed contact.
Every nonzero contact in \eqref{search:probes} goes between
opposite colors with zero price sum. Again a single variable
second column must make up the unique price and color difference
of the other columns for a nonzero Pfaffian. This proves the grade
assertion throughout the descent and return. A tentative search
can allow \emph{all} grades for its free children.

\subsection{Simultaneous substitution}

With a successful tentative choice, keep the used hubs and singleton
or probe axes fixed. Each used star has a variable second column,
initially the chosen arm, with all its arms and the private axis as
candidates. Holding all other columns at their current values gives
one linear functional of this column by Pfaffian expansion. The
functional is nonzero on the current value. Replace the column by
a physical response passing the test, then proceed to the next
column. By \eqref{eq:full} such a response exists. It is enough
to know any nonzero multiple of it, since rescaling a column and
its row scales all the Pfaffian terms by the same factor.

For a leaf choose one of the two actual inputs, empty or the pair.
At a merge, if $\gamma\ne0$ use all children empty. Otherwise
apply Lemma~\ref{lem:dictionary} with $x,y$ mandatory as in
\eqref{search:probes}. Fullness at this merge and multilinearity
in the child responses ensure success. Choose tentative arms and
substitute in turn by recursion. Return \eqref{search:recover}
after all substitutions. Induction proves that the reported vector
comes from exactly the selected physical input and passes the test.
At the final table the analogous procedure leaves a nonsingular
choice with the same singleton labels. All children omitted in
these procedures stay physically empty.

A useful consequence of minimizing the tentative star count is
that, at each substitution, the conditional functional vanishes on
the empty choice. Otherwise expand the previously substituted
responses in the tentative choices. Some nonzero term would use
fewer stars for the same singleton labels. This argument also
works if one child's tentative arms were first restricted and
that child is substituted last, with all arms then allowed. The
empty choice was available even under the restriction. In
particular every child so used contains a physical flip and has
a nonzero arm part on return. For a maximum search at the final
table no such minimality is needed. Even there we can use the
empty physical input whenever it passes the test.

\begin{lemma}[Cost of substitutions]\label{lem:substitution}
At one table count $p$ axes in all, including fixed axes and
the disjoint lists of candidate axes, with $q$ black. Let $D_0$
count fixed axes plus one column per list. Include a unit in
each bound. Start with a nonsingular assignment, each assigned
column supported in one grade of its list. To pass the tests in
any prescribed order, accept answers in their corresponding
grades and compute the final response, either of the following
cost bounds suffices, excluding the recursive work inside children.
\begin{equation}\label{search:subcost}
           \soft p q^{5/4},\qquad
           \soft p q+p\sqrt q\,D_0 .
\end{equation}
\end{lemma}

\begin{proof}
After fixing any group of variables, write the table on the
remaining candidates and the fixed axes in the form
\[
                  \begin{pmatrix} B&H\\-H\trp&W\end{pmatrix},
\]
where $B$ is a maximum-order nonsingular principal block of the
fixed part. It is found by taking a full-rank minor of the black
by white block there, by Lemma~\ref{lem:elimination}. A unit
triangular congruence splits off $B$, leaving
$W+H\trp B^{-1}H$. This operation commutes with substituting
columns on the remaining lists and multiplies each test Pfaffian
by a common nonzero factor up to a fixed order sign. The inverse
couples only opposite grades, as is seen by grouping the rows
and columns by grade before inversion. Thus only opposite-grade
entries need be retained in the new table. The surviving fixed
axes have zero contacts among themselves and their number is at
most the number of remaining variables. Otherwise their rows
would be dependent even after the current assignment, which is
nonsingular. With one variable this number is precisely one by
parity. Its contacts with the candidates give the required
functional.

Bisect the ordered list of variables. With the right half held
at current values, eliminate as above and process the left half.
In the original table of the call fix the left half to the
answers, eliminate, and process the right half. For one variable
use the preceding single test. This gives exactly the sequential
procedure, because all tests already include the effect of the
earlier answers.

To check costs, let $p',q'$ be the local counts in a call and
$D'$ the local assignment size, with the same unit convention.
We have $D'\le D_0$ and $D'=O(q')$ by balance. To fix columns,
aggregate entries in the opposite-color rectangle using the
column coefficients at one end and then the other. Each old
axis contributes to at most one new axis, so the work including
index lists is $O(p'q')$. Fixed-part elimination and inversion
cost $\soft (D')^{9/4}$. In forming the correction the product
involving the inverse has two dimensions $O(D')$ and the third
$O(p')$, costing $\soft p'(D')^{5/4}$. For the other product
only a rectangle of sides $O(q')$ and $O(p')$ with inner
dimension $O(D')$ is needed. Square tiling at $q'$ or
\eqref{eq:update} gives respectively
\[
              \soft p'(q')^{5/4},\qquad
              \soft p'q'+p'\sqrt{q'}\,D' .
\]
Both cover all preceding costs as well. At each bisection depth
the sum of $p'$ is $O(p)$ by disjointness of candidate lists and
the bound on surviving fixed axes. Also $q'\le q$ and there
are $O(L(p))$ depths. Finally assemble the current columns in the
original table and solve once for \eqref{search:recover} when
needed. The disjoint supports make the last multiplication by
$P_*$ a scan. These operations fit both bounds in
\eqref{search:subcost}.
\end{proof}

\subsection{Large children and runs}

Applying the bound $p q^{5/4}$ to the entire subtree at each
successive merge could charge the same large table many times.
We keep one child out of this calculation.

\begin{lemma}[One large child]\label{lem:onechild}
At an interior merge choose one child $C_*$ and let $A,q$ count
all axes and black axes at the merge and $b,d$ count the axes
and black axes outside $C_*$. Include unit allowances. Given
the contacts at the merge, searching and realizing one successful
test takes
\begin{equation}\label{search:largecost}
                  \soft A+Ad+qb+bd^{5/4}
\end{equation}
operations in addition to the work inside children. The
substitution cost $bd^{5/4}$ can alternatively be replaced by
$bd+b\sqrt d\,D_0$, with $D_0$ the size of the tentative
assignment including the two probes.
\end{lemma}

\begin{proof}
For $\gamma\ne0$ return the all-empty response immediately.
Otherwise first test existence with $C_*$ omitted. If necessary
find one arm to which $C_*$ may be restricted while retaining
existence. In fact any proposed subset of its arms can be tested
in two parts.
\begin{itemize}
\item With just the white arms of the subset allowed at $C_*$,
      only $O(d)$ black axes remain. The star dictionary with
      the two probes costs $\soft Ad$ for one gain.
\item With just its black arms allowed there are $O(q)$ black
      and $O(b)$ white axes. Choose the smaller side for the
      row color of the dictionary. Its cost for one gain is
      $\soft(q+b)\min\{q,b\}=O(qb)$ up to the same losses.
\end{itemize}
Both tests allow $C_*$ to be empty. Each tentative choice uses at most
one of its arms, so we can bisect any successful subset to one
arm in $O(L(A))$ tests, including scans to separate the lists.
There is no need to compute any contact between two arms of
$C_*$. Apply the minimum-star search to the resulting table
with at most one allowed arm there.

Hold $C_*$ at this tentative value while substituting all the
other used children. The counts for Lemma~\ref{lem:substitution}
are now $O(b),O(d)$. Indeed the nonsingular tentative choice uses
$O(d)$ stars by balance, so that many private axes suffice.
When $C_*$ is used, substitute it last. With its second column
removed there is just one null direction among the fixed axes.
Find this direction by elimination on the small table. The
contacts against it give the conditional functional on \emph{all}
candidates of $C_*$, as in the single-variable case of
Lemma~\ref{lem:substitution}. To form it, scan the contacts of
the white candidates against the other black axes and the black
candidates against the other white axes, including probes and
the private contact. The cost is $O(A+Ad+qb)$, since the other
answers are on disjoint supports. Use the returned value by the
same scans. The solve for the final response is on the small
table and projecting the columns to their parent coordinates
costs $O(A)$. This proves both bounds.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:plainsearch}]
Use Lemma~\ref{lem:hubs} and the contact construction of
Section~\ref{sec:bridge} to obtain the first-meeting tables in
$\soft N\rho^{5/4}$ operations. If the whole table is in outlet
bases, first apply the inverse run shears to the full rectangle
without first-meeting masks. This uses the same bound, as does
filtering for equality. In more detail, prices can be read at any meeting
using the sum of branch lengths from the leaf and twice the sum
on the subpath where the axis was hub, subtracting the former
and adding the latter to its leaf price. Use depth-first intervals,
prefix sums and the lists of hub occurrences on each axis,
ordered by depth. Binary search costs $O(L(N))$ per price.
Thus even a long run requires no per-stage copy of the arrays.
There are $O(N\rho)$ opposite-color entries in all the tables,
as each pair of axes meets once. Retain the tables and the
formation readings on the original axis labels. The reading
coefficients stored as in Lemma~\ref{lem:hubs} may be indexed
by merge and axis in $O(N\rho L(N))$ time, with zero default.
For a first merge of a run we can even store all the coefficients
in a dense vector. At later merges use a vector on the black axes
and the newly joined white pairs and keep the other coefficients
in lists. These vectors occupy $O(N\rho)$ cells in total. Thus
on a later merge we can inspect any of the former entries in
constant time, or form the whole reading by a scan of the
subtree axes and the list at this merge.

At the final table $m=O(N)$ and $t=O(\rho)$. Apply
Lemma~\ref{lem:dictionary} once for the requested objective.
The substitutions there take $\soft N\rho^{5/4}$ since the
nonsingular choice is balanced and at most $\rho$ stars require
private axes. It remains to add the costs of all interior merges
in the ensuing descent. Only one test per visited node is needed.

At the first merge of each run take $C_*$ to be a child with
most black axes. Along an edge into any other child the black
count falls to at most half of the parent count. A child with none is an
ordinary white pair by Lemma~\ref{lem:hubs}. Hence each axis
occurs outside the chosen child on its path at most
$O(L(\rho))$ times. Including the unit allowances at the
$O(\rho)$ first merges gives
\[
       \sum b=O(NL(\rho)),\qquad
       \sum d=O(\rho L(\rho)),\qquad
       \sum (A+Ad+qb)=O(N\rho L(\rho)).
\]
Also $\sum bd^{5/4}=O(N\rho^{5/4}L(\rho))$. Thus
Lemma~\ref{lem:onechild} suffices at these merges.

\paragraph{Further merges in one run.}
Let $C_*$ be the continuing child with the same hub $a$, joined
by ordinary white pairs. When $\gamma\ne0$, use the empty
input. For $\gamma=0$ first check whether $\lambda$ is nonzero
on the arms of $C_*$. If it is, use $C_*$ alone. For
$d_*+e_a\wedge v_*$, formula \eqref{search:response} returns
$d_*e_a+v_*$ extended by zero, since $f_a=1$. Thus the test
passed to $C_*$ is just the restriction. This respects the price
grade, as all continuing arms undergo the same shift. Use one
array through consecutive such steps, counting nonzero test
entries and subtracting those on discarded white pairs while
descending. On return, extension by zero needs only the discarded
positions. A run need never rescan the same long prefix in
these steps.

When $\gamma=0$ and $\lambda$ vanishes on $C_*$, a nonzero
test requires a new white pair. In a successful tentative choice
exactly one is used, possibly together with $C_*$ on a black
arm. Indeed for a black hub the probes are white and black,
and for a white hub both are black. In either case balance
gives the asserted possibilities. Try each new pair alone first,
then each with one black arm of $C_*$, by constant-order
Pfaffians. This takes $O(1+q)$ per new pair using the list of
black axes of the run and the reading entries stored there. The chosen pair is already an actual
input. If $C_*$ is used, form its conditional test by a
constant-order elimination and a scan over its candidates, and
compute the returned response in the same $O(A)$ cost in
addition to the descent. If it is unused we can also afford
to write the response in full.

Each such full pass over the array is charged to a distinct white
pair flipped in the physical exchange. There are at most
$\rho$ flipped pairs, since the old and the new pair sets each
have size at most $\rho/2$. Including run starts, initialization
and return of the arrays therefore cost $O(N\rho)$ in all.
The lists of added white pairs are disjoint, so their scans
fit this bound as well, allowing logarithmic time for indexed
access. The physical set is recorded by marking chosen leaves
in a single array. This proves the stated costs with arbitrary
forest depth and arbitrary width.
\end{proof}

\section{Ordered choices at a fixed price}\label{upper:tools}

A tight search must do more than find two singletons that can be removed.
A large positive-length component may be used many times in one search.
We will keep an ordered list of directions for each such component. We
first develop the algebra and the static algorithms for those lists.

Write \(K(x,y)=x\trp K y\) for the alternating form in the current
coordinates. A \emph{star} has a hub \(h\) and a nonempty ordered set of
arms \(u\). We use either nothing or \(h\) and one arm. All arms precede
the empty choice in order of preference. The order of a list below is
from higher to lower preference unless stated otherwise. The form pairs
black coordinates only with white ones. The hub and the different arms
need not have the same color. A \emph{neutral} is a nonempty choice of
stars and arms whose principal matrix is nonsingular. In this section
there are no neutrals. We set the diagonal block of each star to zero.
The hub--arm entries already vanish, and two arms of the same star are
never used together.

For a choice \(Y\), let \(L_Y f\) be the vector of signed Pfaffian
cofactors for a probe \(f\), extended by zero. With the signs of
\eqref{eq:border}, \(e\trp L_Y f\) is the Pfaffian on \(e,f,Y\)
in that order, with probe rows \(e\trp,f\trp\) on \(Y\) and zero
contact between the probes. Thus the empty choice gives zero here.
Changing the order of the chosen axes changes at most a common sign.
For \(Y\ne\varnothing\), the scalar cofactor at the probe vanishes by
the hypothesis on neutrals. We call a nonzero probe \emph{saturating}
if the responses span \(\ker f\), identifying a probe with its row
functional when writing a kernel. All assertions will also apply to an
additional grading by price. A contact then requires price sum zero
and each probe is supported on one price and one color. We refer to
the pair of attributes as the grade.

In the static constructions let \(m\) be the number of axes and \(d\)
one plus the number of black axes. The notation \(\widetilde O\) in
these constructions allows factors polynomial in \(\log(2+m)\).
In particular an estimate \(\widetilde O(md)\) allows no factor
\(m^\eta\). Lists of indices can be kept in balanced search trees with
subtree counts and extrema. We use binary heaps for minima. An operation
copies or examines \(O(1)\) entries per visited node and costs
\(O(\log(2+m))\) for lists of polynomial size. Disjoint classes can also
be maintained by changing the class fields of the smaller list at each
merge, which changes each field \(O(\log(2+m))\) times.

\subsection{Splitting without duplicating the hub}

Use Lemma~\ref{lem:source} on a set of stars with one probe. For a
reached group \(A\) write its active space and its complementary
coordinates as follows.
\begin{enumerate}
\item The first kind has \(W_A=\ker f_A\), with a complementary
coordinate \(p_A\) chosen as a single axis from the support of
\(f_A\), scaled so that \(f_A(p_A)=1\).
The internal responses to \(f_A\) span \(W_A\).
\item The second kind is a single star with \(W_A=\langle h\rangle\).
The complementary coordinates are its arms.
\end{enumerate}
Write \(V_A\) for the full coordinate space on \(A\). Draw an arrow
\(A\longrightarrow B\) if \(K(W_A,V_B)\ne0\) for distinct reached
groups. By orthogonality, only the complementary coordinates at \(B\)
can contribute.

\begin{lemma}\label{upper:acyclic}
The graph of reached groups is acyclic. If at least two stars are
present, they can be split into two nonempty sets with cross rank at
most one, or a single star whose hub is orthogonal to the other stars
can be detached.
\end{lemma}

\begin{proof}
Consider a shortest directed cycle of length \(k\). For every first-kind
group on it choose an internal response \(w_A=L_{Y_A}f_A\) pairing
nontrivially with a complementary coordinate at its successor. At a
second-kind group take \(w_A=h\) and choose the arm according to the
incoming arrow. Thus the choice for an incoming arrow does not
constrain the outgoing one. In a first-kind group we can take the
complement within the selected coordinates since \(w_A\ne0\).
This changes the scaled complement by a member of \(W_A\).

Expand the Pfaffian on this selection in bases consisting of one
complement and active coordinates in each group. After summing over
internal matchings, each group needs a positive even number of cross
edges, since its internal Pfaffian vanishes. Every cross edge needs
at least one complement. Hence there are exactly \(k\) cross edges,
each using exactly one complement, and they form a directed cycle
cover. The shortest-cycle choice leaves just the prescribed cycle.
Internal expansion gives, up to a nonzero factor, the product of the
\(K(w_A,p_B)\) along it, with the chosen arm in place of \(p_B\)
at a second-kind group. This gives a neutral, a contradiction.

If no hub is isolated, use the hub of any star \(s\) as a probe on
the rest. Its arms annihilate the response space, since pairing a
response with such an arm gives the Pfaffian on a choice including
\(s\). The hub also annihilates that space. A sink exists and is
reached. Its active space is orthogonal to its whole exterior, including
the unreached stars. The sink gives the claimed split or detachment.
\end{proof}

\begin{lemma}[Split tree]\label{upper:split}
A binary tree of such splits, down to individual stars, with factors
of the nonzero cross matrices of rank one, can be constructed in
\(\widetilde O(md)\) operations. The same bound holds for one
monochromatic probe in Lemma~\ref{lem:source}.
\end{lemma}

\begin{proof}
Set \(\lambda=d/(m+1)\), and weight a star by the number of its black
axes plus \(\lambda\) times the number of its white axes. All weights
can be scaled by \(m+1\) for index calculations. In a current set of
weight \(M\), there are at most \(M\) black axes and \(M/\lambda\)
axes altogether. A \emph{side} is a nonempty proper subset of the
stars with cross rank at most one. We give the details of finding
splits, since repeating a dense scan along a very unbalanced tree would
be too expensive.

\paragraph{Data along a path.}
Follow the heavier child after a split and rebuild for the lighter child.
At the start of each such path, of weight \(M_0\), build lists of
nonzeros between opposite colors, with links in both directions.
Maintain for every axis and every star the list of distinct neighboring
stars, one nonzero to each and the sum of their weights, called its
degree. Deleting a star costs a logarithmic factor times its incidence
count plus its number of axes, using the links and counts per neighbor.
Store columns in star order within each color.

To compare two rows on surviving columns of the opposite color, build
a binary interval tree on those columns. At each node keep the first
nonzero index and value for each row, and classes of rows certified
proportional by a nonzero factor. To find the first disagreement at a
given factor, check the first entries and skip a certified interval
if its factor agrees. If both rows are zero one skips directly. For
uncertified equality descend into both halves and merge the classes
on successful return. Equality up to a nonzero factor persists under
deletion. Thus each fully traversed equal interval pays for a merge,
and the partial intervals of a query lie on the boundary paths. A zero
factor only requires a first-nonzero query. Building the lists and
trees, all deletions including updates of first entries and all merges
cost
\[
 \widetilde O\bigl((M_0^2+M_0)/\lambda\bigr)
\]
on this path, by counting opposite-color row--column pairs and entries
at the tree nodes. Beyond this cost we spend polylogarithmic time per
query. To enumerate disagreeing stars, restart after the entire star
of each disagreement.

Peel stars with isolated hub by a queue, and all-white stars of exterior
rank at most one by comparing their rows to a nonzero row, if any.
Keep the remainder on the same path. All-white stars are mutually
orthogonal, so their tests need be repeated only on entering a new
path or when a black axis disappears. After peeling, each side contains
a black axis. Indeed an all-white side of rank at most one would have
allowed each of its members to be peeled separately.

\paragraph{Testing a guess \(a\).}
Try \(a=1,2,4,\ldots\) until finding a side. We show how to find one
whenever any side of weight at most \(a\) exists, at cost
\(\widetilde O(Ma/\lambda)\) for this guess. The side returned may be
different.

First look for a side \(X\) of weight at most \(a\) containing a star
of degree greater than \(3a\). Since the cross matrix has rank one,
every star of \(X\) touching the exterior touches the same set of
exterior stars, of weight greater than \(2a\), through at least one of
its axes. In a star with an axis of degree greater than \(2a\) designate
one such axis. If the star lies in \(X\), the designated row is nonzero
outside \(X\). A star of degree at most \(a\) in \(X\) forces all its
neighbors into \(X\). All other stars can be excluded from this test.

For a designated row \(p\) and another row \(y\) required to lie in
the same side, find the necessary ratio \(K[y,*]/K[p,*]\) on its
exterior. For rows of the same color sample one nonzero of \(p\) per
neighboring star, stopping just after the total weight exceeds \(2a\).
The ratio is a strict weighted majority of the sampled ratios. Cancel
equal weights of different values, storing the remaining value and
weight, and verify the surviving candidate by a second scan. With
different row colors the ratio must be zero. Enumerate the disagreeing
stars and force them into the side. A failed test or required weight
above \(a\) excludes the combination. A white row \(y\) has only
neighbors of weight at least one. For black \(y\) the lower bound is
\(\lambda\). Thus both sampling and disagreement enumeration take
\(\widetilde O(a)\) for white \(y\) and \(\widetilde O(a/\lambda)\)
for black \(y\), including the final sample or disagreement.

Start components at individual stars, comparing each nondesignated row
of a star having a designated row with that row. Keep the forced
inclusions as outgoing lists. Follow outgoing arcs, skipping internal
ones, and contract any directed cycle. All its members force each
other. Keep at most one designated row, comparing each discarded one
with it and appending the new requirements. On exceeding weight \(a\),
failing a test or reaching an excluded component, exclude the forcing
component. A proper component with no further requirements is a side,
since on its exterior every row is zero or proportional to the last
designated row. A component containing the whole set can be excluded.
No member of a possible \(X\) has been excluded incorrectly.
For implementation store the current path in a stack with a membership
field. A cycle pops a suffix, each popped component disappearing into
the contraction. On return to a predecessor its previous arc has become
internal or has an excluded target. Hence the number of steps is linear
up to logarithms in the lists and initial sizes. Each axis serves as
\(y\) at most once. Listing neighbors of low-degree stars also fits
the bound, by their degrees and the bound one on the weight of a
neighbor of an all-white star. This proves the claimed cost of this test.

\paragraph{The low degrees.}
Let \(S\) contain the stars of degree at most \(3a\), and \(H\)
the others. We seek a side contained in \(S\). If \(H\) is empty,
use a hub as in Lemma~\ref{upper:acyclic}. Otherwise take a coordinate
of \(H\) touching \(S\) as a probe on \(S\). If there is none, return
\(S\) when nonempty. Among the reached groups seek a sink with active
space orthogonal to \(H\). Such a sink gives a side, since a hub
orthogonal to all others was already peeled. If there is no such sink,
move all the reached groups to \(H\) and repeat until \(S\) is empty
or a split is found.

To verify this, take any side \(X\subseteq S\). In evaluating a
response with an extra probe outside \(X\), the cut still has rank at
most one because the first probe comes from \(H\). Two or more cross
edges cancel by expansion into cross minors, and one is excluded by
parity. Thus a choice using \(X\) has zero response outside \(X\) by
absence of neutrals. A probe inside \(X\) leaves just one cross edge,
so the projection to \(X\) lies in the internal response space to
the common cut factor. In particular it is orthogonal to the exterior.
The whole response space splits as the sum of its projections.

A reached hyperplane group straddling the cut would now have its
normal supported on one side, and its whole coordinate space on the
other side would be active. Move the latter part to the unreached
set. Orthogonality to all remaining active spaces and to the probe
persists, using the cut property just proved within this group. The
upper inclusion in Lemma~\ref{lem:source} would confine all responses
to the reduced active spaces, a contradiction. Second-kind groups do
not straddle the cut. Hence if \(X\) is reached, a sink in \(X\)
satisfies the test by acyclicity. The update of \(H\) cannot destroy
a possible side.

\paragraph{Sparse execution of a probe.}
Every white axis in \(S\) has at most \(3a\) black neighbors and
every black axis has at most \(3a/\lambda\) white neighbors. Initialize
stars only on activation. For each newly confirmed direction finish
collecting its contacts to an untouched star before deciding whether
the hub was touched. If touched, the hub is the passive axis,
otherwise the arms are passive and one contacted arm is designated
for the parent link. On promotion to a hyperplane group or merger
release all passive axes except the single one retained. Every main
axis of a direction is processed once, and a corrected direction uses
at most two axes of the same color. Listing its contacts and finally
testing orthogonality to the exterior therefore cost the stated degree
bounds per main axis. To test for an outgoing arrow it suffices to
check for a nonzero outside the group among the reached stars.

One detail is needed for the earliest collision. For each axis keep
in order the list of confirmed directions using it. During the
processing of a candidate \(y\), other candidates wait. Form the
set \(T\) of axes touching \(y\) from its one or two adjacency lists.
Besides checking the probe separately, find on each of the lists of
\(i\in T\) the first direction touching \(y\). A skipped zero uses two
axes in \(T\), so there are at most \(2|T|\) such visits by uniqueness
of the main axes. Keep the first hits in a heap by confirmation time.
When \(i\) joins the group of \(y\), discard that list entirely since
all its directions are in that group. Rebuild the heap only after
the one possible correction of \(y\). Traversals up parent paths cost
a constant per contraction or end of a path, by the merger rule of
Lemma~\ref{lem:source}. This gives the desired bound including collisions.
Find each next probe using links from the \(S\) side. For each axis
of \(H\) incident to \(S\) keep its list of such edges, and keep
the indices of nonempty lists in an ordered set. Build the lists
from the edges of \(S\). When moving stars from \(S\) to \(H\),
update only edges incident to the moved stars, inserting newly
crossing edges and deleting edges now internal to \(H\). This visits
each edge at most twice after initialization. Every star touched by
a probe is activated in that scan, and no star is activated twice
during the guess. The same analysis without degree restrictions gives
the asserted dense bound for a single probe.

\paragraph{Sum.}
If the lighter side actually found has weight \(b_0\), the last guess
is less than \(2b_0\). The sum over guesses is thus bounded by
\(\widetilde O(Mb_0/\lambda)\). Sum over splits using
\(Mb_0\le 2b_0(M-b_0)\), charging the product of two weights only
where their stars first separate. The root weight is at most \(2d\).
An axis switches to a freshly built path only logarithmically often.
There are \(O(d)\) splits with two black-containing sides and
\(O(d)\) peelings costing a black axis. Thus even scanning all
white stars on each such occasion is affordable. For the cross factors
scan opposite-color pairs where they separate, normalize at a nonzero
entry and keep the factors only on their supported colors. Each
opposite-color pair occurs at most once. Store zero blocks by a flag
and sets of stars by leaf intervals. This proves the lemma.
\end{proof}

\subsection{Comparing two columns in an acyclic table}\label{upper:comparison}

We use the following elementary determinant test twice. In the first
use, one source row is a row of linear forms. In the second, all rows
are numerical and a successful comparison changes the table.

There are ordered source rows \(S\), ordered intermediate positions
\(V\) each with one row and one column, and final columns. List them
in this order. Column \(a_i\) of position \(i\in V\) is zero from row
\(i\) on. We may also refer to the unit column of a source.
For two target columns \(c,d'\), a success consists of \(P\subseteq V\)
and distinct \(s,t\in S\) such that
\begin{equation}\label{upper:minor}
 \det [A_{*,P}\ \ c\ \ d']_{P\cup\{s,t\},*}\ne0 .
\end{equation}
Here \(A\) denotes the table and a target already present in \(A\)
is copied. Prefer the set of rows containing the last differing row.
In particular an increase under inclusion of intermediate positions
has priority over the tie break on sources.

For the proof give every intermediate position its own indeterminate
\(x_i\), let \(\mathbf e_s\) be the coordinate vectors on \(S\), and set
\begin{equation}\label{upper:path}
 Y(c)=\sum_{s\in S} c_s\mathbf e_s+
      \sum_{i\in V} x_i c_i Y(a_i).
\end{equation}
This is a recursion from earlier to later positions. For the
\(s,t\) coordinate of \(Y(c)\wedge Y(d')\), the coefficient of
\(\prod_{i\in P}x_i\) is the determinant in \eqref{upper:minor} up to
sign. Indeed take the bordered determinant with upper left block
\(I-XA_{V,V}\), right block \(-X[c\ d']_V\), and bottom rows of
\([A_{*,V}\ c\ d']\) at \(s,t\), where \(X=\diag(x_i)\).
The upper left determinant is one. Elimination gives the exterior
product coordinate, and choosing the unit entries off \(P\) gives
the coefficient. This also proves there are no other monomials.

Call rows \emph{live} if reachable from sources by following nonzero
entries to column \(i\) and then row \(i\). A column has \(Y\ne0\)
exactly when it touches a live row. For the reverse implication, the
last live row touched supplies a nonzero coefficient by
\eqref{upper:path}. Nonlive intermediate positions can be deleted,
since in any proposed nonsingular minor the first such selected
column would vanish. We work on live rows.

\begin{lemma}[Acyclic comparison]\label{upper:dag}
In a numerical table the largest success can be found or failure
certified by comparisons using a partition into classes \(D\) satisfying
\begin{equation}\label{upper:class}
  \rank A_{(S\cup V)\setminus D_V,D}=1,\qquad D_V=D\cap V .
\end{equation}
Source unit columns in \(D\) leave their rows in the exterior.
On failure, two live target positions can be put in the same class.
On success, Schur elimination at the chosen minor preserves the
class condition wherever any members survive. On every surviving live
row, the update adds only later rows. The algorithm gives a record
of the positions used and the class mergers.
\end{lemma}

\begin{proof}
The earliest column \(a_r\) of a class is zero on its internal rows
and is nonzero. Every member therefore has exterior column a
multiple, possibly zero, of \(a_r\). Applying \eqref{upper:path}
within the class shows that all its \(Y\)'s are proportional.
Intersecting classes satisfying \eqref{upper:class} may be joined.
Indeed the left hand side as a function of \(D\) is submodular.
It is the rank after adjoining the unit columns of \(D_V\), less
\(|D_V|\), and is positive for any nonempty set of live positions.
We can start with singleton classes.

\paragraph{Compression and recovery.}
Suppose one target is in a class \(D\), or is a live temporary final
column with the same exterior proportionality. Replace it by \(a_r\)
and zero the other target on \(D_V\). To see the exact effect,
consider any prescribed rows of a success and suppose \(k\) internal
rows occur. The corresponding \(k\) intermediate columns and the
target need \(k+1\) independent columns. On exterior rows they have
at most one direction. A nonzero determinant therefore requires
that direction and all \(k\) internal rows to be independent on the
\(k+1\) columns. Expanding in these columns gives a product. The
outside determinant is the compressed one, and the inside determinant
uses the \(k\) internal rows and the single row of exterior factors.
By triangularity the latter is a single path to the original target.
When the target is \(a_r\) itself, no internal row can occur, as the
remaining \(k\) by \(k\) strict triangular block is singular for \(k>0\).

Thus the two choices are independent, including for the largest support.
Recover the internal path backwards, always using the last internal
nonzero row while one exists, even when the exterior factor already
allows entry. A predecessor is live, and working backwards eventually
gives a nonzero exterior entry. The path and determinant sign are
determined for the given rows. Equivalently, in elimination the
outside row clears all \(k+1\) entries by the one exterior direction.
Its coefficients on the internal rows are zero. Consequently its
operation on any extra column agrees with compressed elimination.
The same argument applies in succession to two distinct classes.

In particular, to compare with a target in \(D\) we may use any
other live column of \(D\) in its place and change the other
target on any subset of \(D_V\). Compress both versions to the
same earliest column. Their exterior problems agree. On restoring
a largest success, discard the former internal path and take the
preferred path to the required target. In either version an
exterior row is cleared with zero coefficients on internal pivot
rows. These conclusions hold also for any larger class already
certified in the same table, with its own internal rows.

\paragraph{The comparison.}
Compress both targets when they have classes, taking the later
representative \(a\) and the earlier \(b\). Write \(a'\) for \(a\)
with the internal rows of the class of \(b\) zeroed. The reverse
mask on \(b\) is vacuous. The same procedure works with a temporary
later column in place of \(a\). If \(a'=0\), the two classes can
be merged. If there is no intermediate row touched by either column,
choose two independent source rows by scanning backwards and adding
a row when it increases rank. Failure gives the exterior proportionality
and hence the merger. Otherwise let \(i\) be the last touched
intermediate row. Use
\begin{equation}\label{upper:branch}
 (c,d')=
 \begin{cases}
   (b,\,a'-(a'_i/b_i)b), & b_i\ne0,\\
   (a',\,b), & b_i=0 .
 \end{cases}
\end{equation}
Then \(c_i\ne0\), and \(d'\) vanishes from \(i\) on. If \(d'=0\)
merge and return failure. Otherwise proceed in this order.
\begin{enumerate}
\item Compare \(a_i\) with \(d'\). A success is extended by row
\(i\). Expansion at row \(i\) proves this accounts for all successes
using that row. No later row can occur since the last selected such
row would vanish.
\item On failure \(d'\) is represented in the class now containing
\(i\). Compare its earliest column with \(c\), masking that class.
Recover \(d'\) by the internal path if successful. The path cannot
use \(i\), since \(d'\) vanishes from \(i\) on. These are exactly the
remaining successes. Failure proves the merger of the original two
classes, since both \(c,d'\) are then proportional on the exterior
of the enlarged class and the original mask was internal.
\end{enumerate}

When \(b_i=0\), the first comparison is simply \(a_i,b\), and in
the second one we mask the original \(a\) afresh. When \(b_i\ne0\),
both representatives are later than \(i\). Set aside the class of
\(a\) and put a temporary column \(d'\) at its representative for
the first comparison. Its other positions are later than \(i\)
and play no part. On failure \(d'\) joins the earlier class of
\(i\). The second comparison then uses \(b\), which was untouched.
If it too fails, restoring \(a\) and its original class leaves the
exterior rank one, by \eqref{upper:branch}. During a successful
search keep only the mergers justified on the original table. In
particular a merger with \(d'\) certifies rank at most one on the
remaining original members after dropping the temporary target.

Both recursive calls strictly reduce the last touched intermediate
row after masking. Indeed a representative of a nonzero target
vanishing from \(i\) on touches only earlier rows. If the exterior
coefficient is nonzero this follows by proportionality, and if it
is zero the representative precedes a touched internal row. In the
second call \(i\) is masked. Thus the comparison terminates, with
the asserted largest support by the branch order and path recovery.

\paragraph{After a success.}
For any set \(D\) of intermediate positions and a set \(Z_0\) of
final columns, suppose the exterior submatrix to \(D\cup Z_0\)
has rank at most one. If \(e\) columns of \(Z_0\) occur in the
success, the new exterior rank is at most \(1-e\). Indeed adjoining
the missing pivot rows and columns increases rank by at most
\[
 |P\cap D|+|P\setminus D|+2-e=|P|+2-e ,
\]
and elimination decreases it by \(|P|+2\). The same argument
applies with source unit columns. Consequently old classes survive
on the remaining live members, and if one of the targets had the
class's exterior proportionality then the remaining intermediate rows
of that class become unreachable. Temporarily define reachability
in the updated graph even before knowing that it is acyclic.

We prove the assertion about later rows by induction on the comparison.
For a source-only success it follows from taking the last independent
rows. Compression changes no elimination on the exterior, and the
omitted class rows die in both calculations. For the branch using
\(i\), eliminate \(c\) at \(i\) first. This changes only earlier
rows and leaves intermediate columns through \(i\) unaltered.
The recursive comparison on earlier rows has exactly the required
table. Later rows have zero entries in all these pivot columns, so
no new route to an earlier row can come back from them. Induction
therefore applies to the surviving earlier rows. In the other branch
the compressed class contains \(i\), which dies. This finishes the
induction. The strict triangular order is preserved on live rows,
and a suffix of zeros in a column remains zero on surviving
rows.
\end{proof}

\subsection{An ordered basis for a single probe}

\begin{lemma}[Ordered responses]\label{upper:orderedone}
For one probe \(f\) of a single grade and no neutrals, one can order
the stars and produce independent directions \(z_j\) with nonempty
witnesses \(Y_j\) in strictly decreasing lexicographic order, such that
\begin{align}
 L_Y f &\in\Span\{z_i:Y_i\succeq Y\} \qquad\text{for every }Y ,
 \label{upper:lex}\\
 L_{Y_j} f &\in \lambda_j z_j+\Span\{z_i:i<j\},
                 \qquad \lambda_j\ne0 .\label{upper:tri}
\end{align}
The order within each star is prescribed. Each \(z_j\) has one grade.
Preparation and tracing any one witness take \(\widetilde O(md)\)
operations. The procedure gives a shared linear circuit for
\((e\trp z_j)_j\) of size \(\widetilde O(m)\), with
\(\widetilde O(d)\) gates for black outputs. It also records the
branches by which the first nonzero output for a row \(e\) would be
found. In the saturating case there are exactly \(m-1\) outputs.
\end{lemma}

\begin{proof}
The following construction proves the claims together. We start with
a saturating \(f\). A single star is immediate. If \(f(h)\ne0\)
take \(u-f(u)h/f(h)\) for each arm. Otherwise saturation for a single
star requires just one arm, and \(h\) suffices.

\paragraph{Groups in order.}
Split by Lemma~\ref{upper:split}. Follow the larger child by axis
count, treating a detached star with isolated hub first as a group of
the second kind irrespective of its size. At a rank-one split \(X,Y\)
take the smaller child \(X\) and apply the one-probe decomposition to
its cut factor \(g_X\), taking zero when the cut vanishes. Order the
reached groups so that a contact from a complement to an active
space goes forward. This is possible by Lemma~\ref{upper:acyclic}.
Process the unreached part of \(X\) recursively and then continue with
\(Y\). The unreached part is orthogonal to \(Y\). The final single
star can be treated as a group of the second kind. Thus
\begin{equation}\label{upper:forward}
 K(W_A,V_B)=0\qquad\text{whenever \(A\) is earlier than \(B\)}.
\end{equation}
The split tree may be restricted to an unreached subset by pruning empty
branches, or rebuilt there. Each first-kind group containing more than
one star has at most half the axes and is solved recursively, once,
with its own saturating \(f_A\). A first-kind group consisting of one
star is handled directly as above. To order the stars for the lemma
give the last group first priority, using the recursive order inside
each group.

A first-kind group has one intermediate position per recursive
direction, with that direction as input column and \(p_A\) as output
row. A second-kind group has one position per arm, with common input
\(h\) and that arm as output row. More preferred positions come later
within a group. For each position \(i\) write \(v_i,t_i\) for its input
and output. The numerical entries between groups are \(K(t_i,v_j)\)
when \(i\) is earlier, with zero blocks on the diagonal. Rows \(f,e\)
have entries \(f(v_j),e(v_j)\). To test a final group we use the two
columns of a position and its complementary axis, both with entries
only from the preceding groups and the sources. This adds one
column \(p_A\) per first-kind group or one column per arm for a
second-kind group.

\paragraph{Every output row type is reached from \(f\).}
We justify this property before using a symbolic \(e\). Suppose a
nonempty family of groups has active spaces annihilated by \(f\),
orthogonal to one another and to all axes outside the family.
For any choice meeting these groups, intersect the selected axes of
each met group with its active space. If this costs one dimension,
the intersection has odd dimension and has a nonzero radical. If it
costs none, absence of neutrals gives a nonzero radical as well.
The direct sum of these radicals has dimension at least the number
of missing complements and pairs trivially with all the intersections,
the probe and the exterior. Some nonzero vector in this sum pairs
trivially with the missing complements too. Otherwise the pairing
with them would be square and invertible, and eliminating nonsingular
complements to the radicals within the intersections would give a
neutral on the groups of the family. Hence any nonzero cofactor
response of this choice lies in the sum of the active spaces, as a
nonzero cofactor spans the kernel of the odd matrix. Choices avoiding
the family have no component there. Saturation excludes codimension
two or more. Even for a single proper group of codimension one,
saturation would force \(f\) to vanish outside it, making all avoiding
responses zero. This too is impossible.

If a group has no position reached from \(f\), take the family of
all such groups. In each reached group all output row types are
available, since either the outputs coincide or the inputs coincide.
By \eqref{upper:forward} and the spanning property of the inputs, this
family satisfies the excluded conditions. The same proof shows that
an individual column unreachable from \(f\) is zero except for its
\(e\) entry, since every intermediate row has a reachable copy.

\paragraph{Passage through earlier groups.}
For a prefix \(P\) of the groups, evaluate \(Y\) on an axis \(v\)
of a later group using only \(P\), with entries \(K(t_i,v)\).
Write its \(f,e\) coefficients as \(F_P(v),E_P(v)\). In particular
\[
 F_P(v)= f(v)+\sum_{i\in P}x_i F_{<A(i)}(v_i)K(t_i,v)
\]
where \(A(i)\) is the group of \(i\). For any nonempty choice \(Q\)
on later groups consider \(E_P L_Q F_P\), writing probes on the
appropriate sides as row and column. Each coefficient is the
two-probe evaluation for passage through the indicated positions
and then \(Q\). To check this, append one group \(A\) to the prefix.
The terms taking an added row from both probes cancel. For a group
of the first kind they use the same row \(K(p_A,*)\), and for the
second kind the two added rows are multiples of
\(\sum_{i\in A} x_i K(t_i,*)\). The coefficient linear in an \(x_i\)
uses the corresponding input--output pair. In the first kind, with
input \(L_Y f_A\), this is the Pfaffian expansion across the
rank-one block \(f_A K(p_A,*)\). Two or more cross edges cancel by
the cross minors, and each nonempty side has zero internal Pfaffian.
In the second kind it is the direct expansion with hub and arm,
using \eqref{upper:forward}. Thus substitution of actual responses
gives actual Pfaffians up to sign. Since the inputs of the first kind
span the corresponding response space, vanishing for all choices
is equivalent to vanishing of the coefficients. When the end is an
exterior product of two coordinates these coefficients are exactly
the minors in \eqref{upper:minor}, up to sign.

\paragraph{Why the last group needs only two columns.}
Fix \(e\), try the last nonempty group in reverse order, and suppose
all later tests failed. For a second-kind group use \(h,u\) directly.
For a first-kind group \(A\) consisting of one star the same test
in its chosen basis uses \(p_A,L_Yf_A\). For larger \(A\) recall
the split at which it arose. The order has the form
\[
 P,\quad X,\quad Y,\quad T_0,\qquad
 K[X,Y]=g_X g_Y\trp,\qquad K[X\cup Y,T_0]=0 .
\]
Here \(P\) denotes earlier groups before the split, \(X\) is the
smaller side containing \(A\), and the last zero follows because
we recurse only on unreached parts before returning to a later side.
The split is nonzero. Put \(U_X=\Span\{L_Qg_X:Q\subseteq X\}\)
and define \(U_Y\) likewise, with subsets interpreted as star choices.

Selections using both sides have failed. Expanding them across
the cut and using the prefix calculation gives the polynomial identities
\[
 F_P(u)E_P(v)-E_P(u)F_P(v)=0\qquad(u\in U_X,\ v\in U_Y).
\]
For some \(v\in U_Y\), \(F_P(v)\ne0\). Otherwise \(f(U_Y)=0\)
and every output row in \(P\) is orthogonal to \(U_Y\), by taking
the monomial of a path reaching it. Such a monomial has a unique
path order. By \eqref{upper:forward} the whole prefix is then
orthogonal to \(U_Y\). The cut and the last zero above imply
orthogonality to \(X,T_0\). Applying Lemma~\ref{lem:source} to
\(g_Y\ne0\) produces a nonempty family of reached groups in \(Y\)
whose active spaces form \(U_Y\). This is the excluded family in
the saturation argument.

Thus \(E_P=\alpha F_P\) on \(U_X\) over the rational function field.
The groups of \(X\) earlier than \(A\) are reached groups of the
same probe, so their inputs lie in \(U_X\). The proportionality
persists as we pass through them. On \(A\) write
\(D=E_{<A}\), \(B=F_{<A}\). We have \(D=\alpha B+\gamma f_A\).
By alternation, for \(w=L_Q f_A\) the evaluation on any nonempty
choice in \(A\) is, up to sign,
\[
 B(w)D(p_A)-D(w)B(p_A).
\]
Both sides are polynomials, so the assertion holds for each
intermediate support separately. This proves the reduction at the
last group.

For this \(e\), compare terminal candidates from most preferred to
least, and for each use the largest intermediate support. In a
nonzero determinant there is at most one position of any group, by
the common row or column. Expanding real choices by the recursive
\eqref{upper:lex} uses only equal or preferred candidates. Conversely
substitution of the witnesses for the first nonzero determinant
leaves only the leading term by \eqref{upper:tri}. Consequently
the preferred real success and its group choices are found exactly.
This also proves inductively the failure premise used at the last
group. No polynomial is computed by the algorithm.

\paragraph{Computing the ordered forms.}
Run the comparison assuming successively that each form in the
unknown row \(e\) vanishes, recording it just before imposing that
assumption. We explain how to do so with at most \(m-1\) forms, without
a linear independence test. Call positions reachable from \(f\)
ordinary, and the others private. A private column has only an
\(e\) entry. Testing this entry means recording its linear form and
then permanently deleting that position. Two private targets fail.
For an ordinary target \(c\) and a column \(d'\) with zero numerical
entries on \(f\) and on ordinary intermediate rows, at most one
private intermediate column can be used. If used, its row must pair
with \(d'\). Thus try the private rows touching \(d'\) from last to
first and finally the \(e\) entry of \(d'\). In each case the other
part of the support is just the largest ordinary path to \(c\).
This is a Cartesian product of choices, so their possible interleaving
in row order does not affect maximality.

On ordinary columns use the classes of \eqref{upper:class}, including
private rows and both source rows in the exterior. In each second-kind
group put the copies of the hub in the same class initially. All
class conditions are required on the subspace of \(e\)'s annihilating
the forms recorded so far. External factors for ordinary columns
can be read from numerical entries, because the earliest column is
reached from \(f\). Apply compression as in Lemma~\ref{upper:dag}.
If \(a'\) has lost ordinary reachability, compare it with \(b\)
by the private-row rule and merge on failure. Otherwise, with no
intermediate row touched, record the two-source determinant. At an
intermediate row \(i\) use \eqref{upper:branch}.
\begin{itemize}
\item If \(d'\) is not ordinarily reachable, use the private-row
rule. On failure it vanishes on all remaining rows, so the two
classes merge.
\item If \(d'\) is ordinarily reachable and \(i\) is private, using
\(i\) succeeds exactly when \(e(v_i)\ne0\), since the rest is an
ordinary path to \(d'\). Record this form, delete \(i\) and repeat
the same comparison.
\item For ordinary \(i,d'\) use the two recursive calls of
Lemma~\ref{upper:dag}. The first call restores any internal path to
\(a_i,d'\) and appends \(i\) on success. In the second call the
class of \(i\) is masked, and its recovered path to \(d'\)
avoids \(i\).
\end{itemize}

The initial number of ordinary classes plus private positions is \(m\).
Each direct private test deletes its position. Other outputs at a
leaf accompany a merger of two ordinary classes. In a binary branch
the temporary column replaces the class of \(a\) one for one.
Upon return the original class joins the enlarged class containing
that temporary column. The number of classes never increases.
Both recursive calls compare different classes, since \(i\) is
outside the original pair and the class needed for the second call
has been left alone by the first. At least one ordinary class remains.
This bounds the number of forms by \(m-1\) and the total number of
calls by \(O(m)\), including the initial terminal tests, the unary
private deletions and the binary trees with merger leaves.

All forms zero means all real tests fail. Hence saturation forces
exactly \(m-1\) independent forms \(e\trp z_j\). A nonzero value
after the preceding zeros determines a fixed witness by following
the branch record and the largest numerical paths, which use no
unknown entries. On that subspace the witness evaluation is nonzero
wherever this form is nonzero and is therefore a nonzero multiple
of it. Every preferred witness evaluates to zero there. Indeed it
vanishes on the complement of the kernel of the form, which spans
the subspace over any field. For successive outputs the earlier
witness also vanishes whenever its own and the preceding forms vanish.
These facts give strict descent of the witness order and both
\eqref{upper:lex} and \eqref{upper:tri}, by taking annihilators.

\paragraph{Cost with unequal color sizes.}
The initial split and ordering cost \(\widetilde O(md)\).
On a path of larger children the smaller sides are disjoint,
and recursion on unreached sets has logarithmic depth. When necessary
we read cross blocks only at their split and find the arrows of the
reached groups using one- or two-coordinate bases of their active
spaces and only opposite-color pairs. Rebuilding after a restriction
costs at most the same per depth. The recursive solves on the ordered
groups also have disjoint subproblems per depth and logarithmic
depth for nonsingleton subproblems.

Keep one \emph{row group} per distinct output in the construction,
so a first-kind group contributes one such row group and a second-kind
group contributes one per arm. At most \(d-1\) row groups are black.
Counting a duplicated hub column only once, the initial input and
additional terminal columns are homogeneous basis vectors, in the
sense that each has a single grade and together they form a basis.
There are exactly \(d-1\) black columns. For a black row group
evaluate all input circuits. For a white row group evaluate only
the black circuits, keeping a list that skips subproblems with no
black inputs. The \(f\) row takes one full evaluation. This constructs
all required numerical entries in \(\widetilde O(md)\) by induction.

In \eqref{upper:branch} with \(b_i\ne0\) we can store \(d'\) as
\(a-\theta b\), \(\theta=a'_i/b_i\), truncated just before \(i\).
The mask on \(a\) is immaterial before \(i\), and all available
entries of the difference in the row group of \(i\) are zero.
Subtraction with nonzero coefficient preserves grade, since the
columns meet the same row. With zero coefficient use a reference to
the original array with a tightened cutoff. For the temporary
column, its replaced class can keep its other positions in the
membership lists. All those rows are later than \(i\), inaccessible
to either child. The restored class on failure is exactly the one
obtained by the mergers of the children. Membership only coarsens.

Regard repetitions deleting a private row as one comparison node.
After the reachability tests for \(a',b\), let \(j\) be the last
ordinary row, including \(f\), touching their pair. This \(j\) is
unchanged during the private repetitions. To lose ordinary
reachability by subtraction it is necessary that \(a'_jb_j\ne0\)
and \(\theta=a'_j/b_j\). Prepare only this difference once, including
its last ordinary nonzero row. Before \(j\) the mask is again
immaterial, and at or after \(j\) its ordinary entries vanish.
If \(j=f\), its \(f\) entry vanishes as well. For the other ratios
the last ordinary row remains \(j\), so that a private repetition needs
only its own form, with no subtraction stored. At a binary split
\(i=j\), so any required nontrivial difference has been prepared.

Give the earliest position of each ordinary class a token of its
column color. A replacement inherits that token, and a merger loses
just the later token. In the subtree of a comparison with later
representative \(a\), let \(B\) count nodes where \(a'_jb_j\ne0\)
and both targets are black, and \(D\) the number of black tokens
lost. Then
\[
 B\le 2D-\mathbf1_{\{a\ {\rm black}\}} .
\]
At a leaf the later token disappears. At a split with \(b_i\ne0\)
the later representatives of the children are the temporary
replacement and \(b\). The deduction for \(b\) pays for a counted
node. If \(b_i=0\), this node is not counted and \(a\) is the later
representative in the second child. This proves the inequality by
induction. Thus at most \(2d\) full black-column subtractions are
needed. A black linear form requires a new arithmetic gate only
at such a subtraction or a two-source determinant with both columns
touching \(f\), also counted above. Otherwise a reference and
normalization suffice. The forms of each color can be evaluated
separately. The total number of local gates is \(O(m)\), of black
ones \(O(d)\), and the size bounds follow by summing over the
recursive levels. In constructing the table one uses these sharper
gate counts summed over the levels, so no logarithmic factor is
multiplied at each recursive descent.

To implement the searches, store the nonzero indices of each original
or prepared black column. For the white columns keep their values
on the black row groups and one index set per black row group.
The total number of memberships is \(O(md)\).
Within each set a binary interval tree keeps the largest undeleted
private index, the largest ordinary index, and the largest ordinary
index of a different class from the latter. These summaries combine
in constant time per node and permit prefix maxima excluding one
class. Each membership is updated for a deletion or when its row
moves to a larger class list. All updates take
\(\widetilde O(md)\). Each query or white-column subtraction takes
\(\widetilde O(d)\). This proves the local work bound.

For a single recovery store the merger tree, with the class at
entry of each comparison, the cutoffs and the history of temporary
replacements. The leaves of a recorded class form an interval in
depth-first order. In each set used for maximum searches store a
sorted list of these leaf numbers per binary row interval. The last
ordinary nonzero within a recorded class is now found by a binary
descent with binary searches in the lists. The construction and
queries introduce only logarithmic factors. The one private success
at which a skipped difference is needed can materialize it once,
or use its recorded last ordinary row. The branch path and the
disjoint paths it appends have total length \(O(m)\) locally.
Tracing down to the chosen groups, once in each, gives the asserted
single-witness cost.

\paragraph{An arbitrary probe.}
For \(f=0\) return the empty list. Otherwise apply Lemma~\ref{lem:source}
to \(f\) and order its reached groups as in \eqref{upper:forward}.
This time earlier groups take priority, and the unreached stars come
last. For a choice with nonzero response write \(A_1,\ldots,A_l\)
for its reached groups in increasing order. For a first-kind group
use \(w_j=L_{Y\cap A_j} f_{A_j}\), \(p_j=p_{A_j}\), and for a group
of the second kind let \(w_j=h_j\) and \(p_j\) be its chosen arm.
Then no unreached star is used and
\begin{equation}\label{upper:singlepath}
 L_Y f=\pm w_1 K(p_1,w_2)\cdots K(p_{l-1},w_l) f(p_l).
\end{equation}
To prove this, add a probe \(e\) and expand in active coordinates
and at most one complement per group. Each used group needs at least
two external contacts after summing internal Pfaffians, including
one from the active space. An active contact requires another
group's complement or \(e\), and \(f\) requires a complement too.
Thus each group contributes exactly one active contact and one
complement. None is left for unreached stars, which have vanishing
internal Pfaffian if used. The order forces a single path and gives
the displayed product, since adding active vectors to complements
has no effect on its factors.

Every reached group starts such a path by the spanning assertion of
Lemma~\ref{lem:source}. Compute the preferred continuation backwards,
with termination considered after all later groups. In a second-kind
group first choose the best arm allowing continuation. Then use the
earliest possible next group. If that group is of the first kind,
take its preferred local direction with nonzero incoming contact.
That witness has the required contact by triangularity. If it is
of the second kind its input is fixed. The outgoing complement of
a first-kind group is fixed, so every initial local direction there
can use the same continuation. Concatenate the local first-kind
bases, using a single hub direction with its best continuation at
a second-kind group. Formula~\eqref{upper:singlepath}, disjoint
supports for different initial groups, and the preferred continuation
give \eqref{upper:lex}--\eqref{upper:tri}. The checks use only
opposite-color contacts and one pass over their lists in reverse order.
An individual continuation is stored by its first step and a pointer.
This proves the lemma.
\end{proof}

\subsection{Keeping one large star in its given coordinates}

We will apply ordered responses repeatedly along a chain of nested
components. The following refinement prevents repeated dense work
inside one designated star.

\begin{lemma}\label{upper:heavystar}
Suppose \(f\) saturates and designate a star \(H=(h,u_1,\ldots,u_l)\).
Let \(m_H,b_H\) count all its axes and its black axes, respectively.
Let \(m_S,b_S\) be one plus the corresponding counts off \(H\).
Preparation and tracing one witness in Lemma~\ref{upper:orderedone}
can be done in
\begin{equation}\label{upper:heavybill}
 \widetilde O\bigl(m_H b_S + m_S(b_S+b_H)\bigr).
\end{equation}
Assume \(l\ge2\). There is one output per arm, in order, with
coefficient one there, and no other output uses that arm. Except
for \(O(m_S)\) arms, of which \(O(b_S)\) are black, it has the form
\begin{equation}\label{upper:inherit}
 u_i+\lambda_i q_i ,
\end{equation}
where \(q_i\) is the hub or a direction from the other stars.
On each color subsequence we can use a common \(q_i\) over intervals
numbering \(O(m_S)\) in all, \(O(b_S)\) for black. The remaining
outputs and exceptional arms use a circuit on the other stars,
the hub and the exceptional arms with \(\widetilde O(m_S)\)
gates, \(\widetilde O(b_S)\) black. For \(l=1\) the arm itself
can always be declared exceptional.
\end{lemma}

\begin{proof}
Remove \(H\) and apply the one-probe decomposition to \(K(h,*)\)
on the remaining stars. Every reached space is orthogonal to \(H\)
by the same no-neutral argument as in Lemma~\ref{upper:acyclic}.
Put the reached groups in their forward order, then \(H\) as a
second-kind group, then the decomposition of the unreached stars.
This gives \eqref{upper:forward}. The common column of \(H\)
is ordinary by saturation. For a reached group \(A\) of the first
kind, its cut to all later groups has rank one. Indeed
\eqref{upper:forward} gives the upper bound, and
\eqref{upper:singlepath} starting at \(A\) requires a contact with
a later group or with \(h\). Use this cut with \(X=A\) in the
argument for the last group. Thus that argument applies to this
particular ordering as well. A lone \(H\) uses the direct formula.

Put the additional terminal columns \(u_j\) after the intermediates.
Each is used for the first time when \(H\) is terminal and its arm
is tested. Let \(C\) denote the current class of \(h\) and \(r\)
its earliest column. A private arm outputs its own entry and is
deleted. For an ordinary arm the comparison starts with \(a=u_j\),
\(b=r\). Follow the token of \(u_j\). It remains the later token
as long as present, entering the first child of \eqref{upper:branch}
if \(b_i\ne0\), otherwise the second child. At the leaf losing it,
the form is a masked \(a\) entry, a difference, or the two-source
determinant. Each has nonzero coefficient on \(e(u_j)\). A leaf
merger without an output would contradict the count \(m-1\).
No private intermediate deletion uses \(e(u_j)\). After this
comparison the arm is in \(C\) and cannot be its earliest member.
Consequently exactly one output uses it. This argument also shows
that, at the end of each comparison, the entries of the remaining
earliest columns and private positions are free parameters on
the tests annihilating earlier outputs. Each equation solves for
the token lost at that leaf, triangularly in the remaining variables.
A temporary replacement by a difference is an invertible change on
the retained entries before descending.

Count \(h\)'s token among the side tokens, together with all
ordinary tokens and private positions other than the additional
terminal arms of \(H\). Declare an arm exceptional if its whole
comparison removes a side token of its own color or changes the
earliest member of \(C\) to a member of that color. Tokens never
return and that earliest index decreases strictly when it changes.
This bounds the exceptions as asserted.

On the path of a nonexceptional token a subtraction with nonzero
coefficient in a binary split would use \(b\) of the same color.
The first failure puts the temporary column in a class with earliest
index at most \(i\), so the second failure would lose that side token
of \(b\), a contradiction. Thus the token reaches its leaf unchanged.
Any entry added at the leaf belongs to the same color. If that
other token disappeared or became a new earliest member of \(C\),
the arm would again be exceptional. Hence the entry is that of
\(r\) from the start of the comparison. This gives
\eqref{upper:inherit} with \(q_i=r\) for a nonzero correction.
While \(r\) has the wrong color we can take zero. Counting the
changes to and from black and the black exceptions gives the black
interval bound. Each time the earliest changes we can record its
ratio to the new earliest on the free subspace after the comparison
by using a numerical nonzero of the latter's exterior column.
The old earliest may have zero ratio. These ratios do not involve
the unknown \(e\) entries.

For the operation count the initial data on the other stars cost
\(\widetilde O(m_S b_S)\). Evaluate opposite-color contacts with
the arms from the side circuits. The internal zero block of \(H\)
is implicit. In tests with terminal group different from \(H\),
only the side tokens take part, since all copies of the hub
already form one class. There are \(O(m_S)\) comparisons and
\(O(b_S)\) full black subtractions by the token bound in
Lemma~\ref{upper:orderedone}. They can use all rows. When \(H\)
itself is terminal, the comparison and all its subcalls see only
the preceding groups. Now there are \(O(m_S+m_H)\) comparisons
and \(O(b_S+b_H)\) black subtractions using only \(O(b_S)\) black
row groups or \(O(m_S)\) rows, respectively. Restrict the lists
used for these searches to the prefix from the start. Thus
\eqref{upper:heavybill} covers both parts, including recovery.

For the restricted circuit, count the comparisons removing a black
side token or involving an exceptional black arm. The total number
of black tokens lost there is \(O(b_S)\), so the same binary-tree
bound controls black arithmetic. Any other black output requiring
an addition is already of form \eqref{upper:inherit}. Repeating
the argument with all colors proves the other bound. The references
to \(q_i\) at entry of an arm comparison are genuine side columns
or the hub, as temporary replacements end within a comparison.
\end{proof}

\section{Recovering all preferred witnesses in a price forest}\label{flags:lex}

The order produced in Lemma~\ref{upper:orderedone} will be used
as a tie break in a weighted calculation. For that use we need the
sets of physical pairs realizing the whole list, with one order
valid even for subtrees with different prices. We show how to obtain
them in a single computation. There are two possible sources of
excess work. A comparison can be deep even for a short witness,
and a long path in the forest can carry a large list almost unchanged.
We address the comparison records first and then the paths.

\subsection{One order on the leaves}

Consider a two-color price forest with ordinary pairs as leaves.
Assume the spanning condition \eqref{eq:full} on positive-length
components and
the absence of a nonempty tight scalar choice. This last condition
then holds at every internal node by taking empty choices outside.
When we form a node, let $f$ be the hub reading restricted to the
price of its chosen pivot axis $j$, normalized by $f_j=1$.
Use just the contacts of price sum zero between children, in the
coordinates at formation. Each selected child contributes its hub
and one arm. The arm produced by a choice $Y$ is
\begin{equation}\label{flags:drop}
            \pi_j L_Y f,\qquad \pi_j z=(z_i)_{i\ne j},
\end{equation}
up to a common nonzero factor for that choice. In fact a coordinate
of this vector is the coefficient with the new hub and the indicated
axis left uncontracted. The shear forming the hub contracts one
of those two slots against $f$. The restriction to the formation
price follows by equality. This uses only the tight two-axis terms.
A nonempty scalar contribution is zero by assumption. The map
$\pi_j$ is injective on $\ker f$, and every $L_Y f$ belongs to
$\ker f$ by alternation. Thus the spanning condition is precisely
saturation here. At the root we may instead read $L_Y f$ for an
arbitrary one-grade probe, without deleting any coordinate or
requiring saturation.

\begin{lemma}\label{flags:tri}
At any of these outputs let $v_Y$ denote the vector response of
the actual set $Y$ of leaves. There is a lexicographic order on the
leaves, preferring membership, and there are independent homogeneous
directions $z_i$ with strictly descending nonempty labels $Y_i$ such
that
\begin{equation}\label{flags:leading}
 \begin{aligned}
 v_Y&\in\Span\{z_i:Y_i\succeq Y\},\\
 v_{Y_j}&\in\lambda_j z_j+\Span\{z_i:i<j\},
                  \qquad\lambda_j\ne0 .
 \end{aligned}
\end{equation}
Consequently the $Y_i$ are exactly the labels obtained by keeping
a vector whenever it is independent of all earlier ones in this order.
\end{lemma}

\begin{proof}
A pair has one arm. Suppose that at a joint computation the children
have the stated property. They give bases of their arm spaces, by
saturation. A neutral among these basis choices would give a nonzero
tight scalar on some nonempty set of leaves, by expanding in actual
tight responses. Indeed the operation, with empty choices fixed, is
multilinear in the chosen arms. The vector of each label is supported
in one grade, since every contraction pairs opposite colors and
cancels opposite prices. A homogeneous vector in the span of the
independent homogeneous arms uses only arms of its grade. Thus both
directions of expansion respect the price restrictions.

Apply Lemma~\ref{upper:orderedone}, or Lemma~\ref{upper:heavystar},
to these bases, respecting their orders. Concatenate the leaf orders
in the resulting order of children. A nonempty choice inside a child
always outranks its empty choice. By multilinearity, expanding a
real input into child directions gives only tuples at least as
preferred. For a tuple chosen by the lemma, replacing all its
directions by their actual witnesses gives a nonzero multiple of
that tuple plus strictly earlier tuples. Equations
\eqref{upper:lex} and \eqref{upper:tri}, preserved by
\eqref{flags:drop}, now give \eqref{flags:leading}.
Finally, at every initial segment the
span of the actual inputs equals that of the listed directions in
it, by triangularity. This proves the last assertion.
\end{proof}

\subsection{From comparison records to all witnesses}

\begin{lemma}\label{flags:trace}
In one application of Lemma~\ref{upper:orderedone}, all witness
lists of chosen input arms can be recovered together within the
preparation bound $\widetilde O(md)$. The same assertion holds for
Lemma~\ref{upper:heavystar} with bound \eqref{upper:heavybill}.
\end{lemma}

\begin{proof}
Use the comparison trees in the proof of Lemma~\ref{upper:orderedone},
with the classes, temporary columns and cutoffs at \emph{entry} of
each comparison. In this proof an ordinary position is reachable
from $f$ and a private position is unreachable from $f$. Mark the nodes leading to at least one recorded
form by a traversal from the leaves upwards. Along a marked edge
the same list of positions must be appended for every output in
that branch. Here are the recovery rules, including their behavior
under a class merger.

When compressing an original target to its earliest class member,
restore the preferred internal path by the product in the proof of
Lemma~\ref{upper:dag}. A target already earliest has empty path.
For distinct classes the two restorations can be applied in succession.
The mask needed on the other target touches only rows outside that
target's class. In \eqref{upper:branch} a success in the first child
appends $i$ after that child's restorations. Record the second child
as a call on the \emph{actual} targets $d',c$, compressing them on
entry to that child. The first failure has put $d'$ in the class
of $i$. Its internal path to $d'$ cannot use $i$ because $d'$ is
zero from $i$ on. Thus no erasure of a previous append is required.
Rows of a class temporarily replaced by a difference are beyond the
cutoff while hidden. Its internal path is restored at the original
entry. The later enlargement of any of these classes on further
failures has no effect on the recorded paths. At a private success
we use the indicated private position if present, and the preferred
ordinary path to the other column. The terminal position or the
continuation of \eqref{upper:singlepath} is added as prescribed
there. All positions on a successful branch are distinct. This
follows from the compression product, the cutoff before $i$ in
the first child, and the impossibility of duplicating a group in
a nonzero minor.

We give the costs of finding the paths, since a logarithmic query
for each position is useful here. For a column in a recorded class
with earliest index $r$, every exterior ordinary row touching the
column precedes $r$. Indeed its exterior part is a multiple of the
earliest column. In a backward step take the last nonzero ordinary
row. If its index is at least $r$ the row is internal, and otherwise
the internal path is complete. For an ordinary path to the source,
continue down to the row of $f$. Ordinary rows are never deleted,
and an array of last nonzeros up to each cutoff, or the binary
interval lists of Lemma~\ref{upper:orderedone}, supplies the step.
For a repeated row store the last ordinary position of its row
group up to the cutoff. On a white column, where an entry is kept
only once per black row group, store also the last ordinary row of
the column at its construction. A cutoff inside a group uses one
search there, and the preceding nonempty group is obtained by
binary search on the groups with ordinary rows. Thus a step takes
$\widetilde O(1)$ once the arrays have been prepared. The cost of
constructing them is within the cost for the underlying entries
and lists.

In particular, on repetitions deleting private positions we need
not build the skipped columns $a'-\theta b$. Use the last ordinary
row $j$ touching the pair $a',b$, including the source. If the
difference is nonzero there, continue from $j$. If it cancels
with $b_j\ne0$, use the stored last row of the one prepared
difference with ratio $a'_j/b_j$, or of $a'$ itself if that ratio
is zero. The case $j=f$ where only the source survives has empty
intermediate path. A path to a masked ordinary target uses the
last row outside the mask, recorded at the original comparison.
The other steps are on ordinary input columns.

During a depth-first traversal maintain a shared list for the
appends, pointing directly to the preceding nonempty list. A run
of branches with empty appends now costs only its traversal.
A nonzero response on $k$ chosen stars has a nonzero two-probe
Pfaffian for some test, and in a corresponding matching $k-1$
contacts between axes must each use a black axis. Hence $k\le d$.
There are at most $m$ outputs. This pays for both the generation
and the expansion of the lists, since each generated append is read
at least once. With a designated $H$ at most two selected axes come
from $H$, so $k\le b_S+2$ in the notation of
Lemma~\ref{upper:heavystar}. This gives \eqref{upper:heavybill}.
Inside the auxiliary decompositions of the ordered algorithm use
the same argument on disjoint groups at each recursive depth.
All these charges have at most a logarithmic number of levels.
In particular the supported suffixes for an arbitrary probe can
be shared by their first-step pointers.
\end{proof}

We will expand labels through more than one computation. For each
label keep the list of its child records, using a direct reference
to an existing record for a single child. A record at a leaf holds
one pair. An expansion into $k$ leaves visits at most $k-1$ branch
nodes, since the visited child subtrees within that expansion are
disjoint. It costs $O(1+k)$ irrespective of the depth of the
original forest. If there are $b_0$ black physical axes in all,
each final witness here has $k\le b_0+1$. One way to see this
is to expand a tight response down to the physical pairs. Each
merge contracts opposite colors, and its linear maps preserve color.
With two axes left there are $k-1$ contractions. At a final
probe count the probe and an extra test separately, obtaining the
same bound.

\subsection{Sequences of white additions}\label{flags:runs}

Use the runs of Lemma~\ref{lem:hubs}. We count the first formation
in each run as an individual operation. Combine all further
formations of the run, if any, into one operation. Thus the
combined operation starts with a single nontrivial child $H=(h,U)$,
adds white pairs in stages and inherits the same hub $h$ at
every stage. There are $O(1+b_0)$ operations, also in each
subtree with its own black count. In particular a change of hub,
even one from black to white on such a path, is processed by an
individual operation.

We detail the operation on a sequence with inherited $h$. Normalize
each formation reading by $f(h)=1$. On $H$ alone, \eqref{flags:drop}
maps the choice of an arm $z$ to $z$, up to sign. Without $H$
the only possible nonzero output uses just one new pair $Q$ and
is supported there. With $H$ and new pairs, the only possibility
after projection uses one black arm $z$ and a single $Q$, and the
output is again supported on $Q$. To check this, when $h$ is white,
$f$ reads white and only $z$ can be black. At most one contact
besides the one with $f$ is possible. With $Q$ present it uses
$z$ and leaves a white axis, with $h$ dropped. When $h$ is black,
$f$ reads black. At least two black axes are needed for the probe
and a contact, forcing $z$ black. At most two white axes can then
be present, and the one left lies in $Q$.

Thus the black arms pass unchanged and an output using a new
white pair cannot use a second one even later in the sequence.
Give the new pairs priority over the bottom child, later additions
first. For each $Q$ inspect the two-dimensional responses using
the bottom black arms in their given order, then $Q$ alone.
Keep the first two independent ones. Saturation guarantees both
since no other output uses $Q$. Append the bottom list unchanged.
The triangular expansion of Lemma~\ref{flags:tri} now proves
\eqref{flags:leading} for this sequence as a unit, including the
leaf order. The circuit introduces just two local forms per new
pair, since both outputs have support on that pair. When a
direction $u$ after projection is needed back at the lower
endpoint of a stage, its unique lift in $\ker f$ is
$u-f(u)h$, with $u$ first extended by zero at $h$. This holds
both for the inherited arms and for the new directions on $Q$.
To express the nonhub coordinates in the physical basis after
all additions on a branch, the same formula uses the full
normalized reading in place of $f$.

\subsection{Applying successive additions to intervals}

\begin{lemma}\label{flags:circuit}
Consider $d\le B$ times, $B\ge1$. At each time a local linear
circuit reads and replaces some positions in an ordered list,
allowing insertions and deletions. Give separate names to the
inputs and outputs of a local replacement. On the remaining
positions, preserving their relative order, one may add to disjoint
intervals a multiple of a local source per interval, with coefficients
depending on the individual target. Suppose the total numbers of
names, including initial names, gates and intervals are each
$\widetilde O(P)$. Reading $D$ rows through the known operations
costs
\begin{equation}\label{flags:normal}
                    \soft P(D+d) B^{1/4}.
\end{equation}
For any $R\ge2$ with $B\le R^\theta$, $0\le\theta\le1$, there is
also the bound
\begin{equation}\label{flags:outside}
             \soft P\max(D,R)R^{\theta^2/4}.
\end{equation}
The small power allowances in these two bounds are on $B$ and
$R$, respectively. The first bound holds for any subinterval of
times with its actual duration in place of $d$, using $P$ as the
same upper bound.
\end{lemma}

\begin{proof}
A position used by a local circuit counts as replaced, even if
read only, with a copy as output when necessary. A source used
on an interval is included in the local calculation. For each
name partition the times when it receives only additions into
canonical intervals of a balanced binary tree on time. This
includes times with a zero addition. At the end of each interval
apply all its contributions to this set of targets together. By
the next local use the value is then current. Local sources never
depend on unfinished sums since every such use cuts the interval.

For a fixed time interval take the subsequence of names assigned
to it. It has a constant relative order throughout. Restrict
each addition interval to this subsequence, then split it into
canonical intervals of a second balanced tree, now on targets.
At a node with $y$ targets and $x$ assigned sources the updates
form one $D\times x$ by $x\times y$ product. At most one assigned
source per time covers the node, so $x\le d$. Build the coefficient
arrays by keeping the position of each name at each active time.
A full scan per time costs $\widetilde O(Pd)$, and restriction of
an interval uses two binary searches. At a fixed pair of tree
depths the sums of $x$ and of $y$ are $\widetilde O(P)$. Indeed
each target name occurs on at most two canonical nodes per time
depth for each lifespan, and each addition interval is restricted
once at that depth and split at most twice per target depth.
In particular $\sum xy\le d\sum y$.

Cutting at the shortest dimension into cubes, with a final padded
block in each dimension, gives by Lemma~\ref{lem:mm}
\[
 \Mprod(D,x,y)\soft (Dx+Dy+xy)B^{1/4},
\]
since the shortest dimension is at most $B$. Zero dimensions cost
no product. Summing and allowing $\widetilde O(PD)$ for the local
circuits proves \eqref{flags:normal}. For \eqref{flags:outside}
take blocks of $R$ rows and use square sides
$a=\min(B,\max(x,y))$ for the other two dimensions, rounding up
when needed. Since $x\le B$, per row block the number of products
is $O((x+y)/a)$ for $x,y>0$. With $\alpha=\log_R a$ the bound
$U(1,\alpha,\alpha)=1+\alpha+\alpha^2/4$ gives cost
$\soft R(x+y)R^{\theta^2/4}$ per row block. The uniform form of
Lemma~\ref{lem:mm} covers the varying $\alpha$. This proves
\eqref{flags:outside}.
\end{proof}

\subsection{The total cost in a forest}

\begin{lemma}[All tight witnesses]\label{flags:terminal}
In the setting of Lemma~\ref{flags:tri}, suppose there are $m$
physical axes, of which $b_0$ are black. With the hub choices of
Section~\ref{flags:runs}, all preferred witness sets at the top,
including the case of a final one-grade probe, can be computed in
\begin{equation}\label{flags:cost}
                         \soft m(1+b_0)^{5/4}
\end{equation}
operations. This includes preparing the contacts from the physical
table and the given price and normalized shear data. The algorithm keeps
circuits to read the ordered directions in the exposed coordinates.
For $D$ external rows and $1+b_0\le R^\theta\le R$, applying them
costs $\soft m\max(D,R)R^{\theta^2/4}$. On black directions alone
one can use $1+b_0$ in place of $m$ with the black sublists
prepared. The same external bounds apply to the coordinate shears
and their inverses. Constant factors in the size bounds are allowed.
\end{lemma}

\begin{proof}
Separate the optional root test for the moment. Compress the
sequences of Section~\ref{flags:runs}. At each remaining node
continue down a child of largest physical size, continuing with
the bottom child at a compressed sequence. This divides the tree
into chains. Each side subtree has at most half the physical size
of its parent, with the only extra side children at a sequence
being individual pairs. Hence a physical axis lies below only
$O(L(m))$ chain heads. On one chain write $P$ for the number
of physical axes below its head, and $B$ for one plus the number
of black ones. The number of operations is $O(B)$. All side
subtrees are disjoint, so in the notation of
Lemma~\ref{upper:heavystar}
\[
                 \sum m_S=O(P),\qquad \sum b_S=O(B).
\]
Use that lemma with the continuing child as $H$ at a single
formation, and the computation of Section~\ref{flags:runs} for
a sequence. With the contacts already in the ordered bases,
Lemma~\ref{flags:trace} and \eqref{upper:heavybill} give
$\widetilde O(PB)$ work on the chain including all local witness
lists.

\paragraph{The circuits and their coordinates.}
Work separately on each color. The forms for the side children
are supplied at their point of entry. Along the chain,
\eqref{upper:inherit} gives the interval additions on inherited
positions. Exceptional positions and all local gates are covered
by the remaining bounds of Lemma~\ref{upper:heavystar}.
The order of the inherited positions is preserved. A sequence
adds only new white forms. Thus on white positions the numbers
of names, local gates and intervals are $\widetilde O(P)$ and
on black positions they are $\widetilde O(B)$. No intermediate
list need be copied at an ancestor. The counts include one new
hub per operation and permit full scans of all positions per time
for the bookkeeping in Lemma~\ref{flags:circuit}.

In implementing \eqref{flags:drop}, the omitted coordinate $j$
belongs to the \emph{unordered} basis. An inherited ordered arm
can have a nonzero coefficient at $j$. Introduce a fresh input
name for the new hub and extend all future reading rows by zero
on the old $j$. Thus previously made linear forms on the old
names realize the projection automatically. The names to drop
are determined by the given shears before any ordered forms are
computed. This also determines the extension of a future row to
every earlier list. A fresh coordinate not yet introduced keeps
its input value until first used.

For already computed chains we can apply the circuits to external
rows by first reading the side children and then using
Lemma~\ref{flags:circuit} on the chain. The chains have total $P$
at most $O(mL(m))$. For those with black axes their $B$ sum to
$O((1+b_0)L(m))$. Maintain a list of the latter chains so that
reading black forms alone never visits an all-white subtree.
The optional one-probe circuit on top adds
$\widetilde O(m)$ gates, $\widetilde O(1+b_0)$ black.
This proves both external bounds by \eqref{flags:outside},
absorbing constant factors in the duration by changing the
block size by a constant. In the same way \eqref{flags:normal}
gives the cost for any completed subtree on $m'$ axes with
$B'=1+b'_0$ for its own black count,
\begin{equation}\label{flags:subtree}
  \soft
  \begin{cases}
   m'(D+B')(B')^{1/4}&\text{on white directions},\\
   B'(D+B')(B')^{1/4}&\text{on black directions}.
  \end{cases}
\end{equation}
Skip the second case altogether if there are no black directions.

\paragraph{Preparing effective contacts.}
We explain the cost in two stages. First obtain the unordered
cross blocks and formation readings at the different nodes.
Then use only equalities to compute the ordered bases.
In the first stage we can use the conversion in
Section~\ref{sec:bridge}. To specify the row conventions, the
coordinate shear on a column is $T=I+e_j u\trp$, $u_j=0$.
A row $r$ on the new coordinates pulls back to $rT$.
A physical cross block $A$ in child coordinates changes to
$T_1^{-\mathsf T} A T_2^{-1}$. Thus the two sides can be
processed by applying shears to rows. Use interval additions
on a fixed list with $j$ a local position. Inverses use reverse
order and negated coefficients. A compressed operation has one
source, with the sum of its coefficients. This and the data
for intermediate formations can be prepared in $\widetilde O(PB)$
on a chain. Indeed, by \eqref{eq:band} a nonhub coefficient
occurs at most twice in a run. If only the aggregate is given,
assign it to the first eligible branch at which that coordinate
is present, by binary search on the adjusted hub price intervals.
The common-endpoint convention after Lemma~\ref{lem:hubs} proves
this gives a valid presentation even for an aggregate zero.

For a sequence with $s$ new white axes we also need the
intermediate contacts of each pair $Q$ with the black coordinates
at its entry. If $h$ is white the black coordinates are unchanged.
If $h$ is black, keep the running sum of the multiples of $h$
added to each black coordinate. Thus one row in the bottom
coordinates gives the corresponding row at formation by adding
multiples of its $h$ entry. This costs $O(sB)$ for the sequence.
The required readings of $f$ on the black coordinates and on
$h,Q$ have the same bound. The two-dimensional responses of
Section~\ref{flags:runs} need no other entries of the reading,
even for white $h$. White pairs have zero contact with each other.
At each formation use the price sum test in the coordinates
at that formation. Positions whose names persist acquire the common
price shift for falling coordinates, so their prices there follow
from prefix lengths. In a sequence all the new labels supported
on $Q$ can be evaluated with the rows at its own entry.

\paragraph{Applying earlier work to later rows.}
Both stages use the following schedule. For a cross block between
different children, first apply the completed side subtrees on
their sides of the block. This deals also with side-to-side
blocks. For a side subtree in this chain the total number $D$
of black rows reading white directions is $O(B)$ and of white
rows reading black directions is $O(P)$. Count also the local
probe at the joint formation. Thus \eqref{flags:subtree} summed
over disjoint side subtrees costs $\soft PB^{5/4}$. Each required
cross entry is local to the first joint formation of its two
axes. Prior subtraction of a child's internal alternating block
does not affect it.

It remains to apply the prefix on the continuing child to each
incoming row. Split the times in halves recursively. Compute the
first half, apply its now known circuits in one batch to all the
rows required by the second half, then compute the second half.
Every earlier operation and later request meet at exactly one
binary split. The schedule therefore also works in the second
stage where the ordered forms depend on previous answers. In that
stage the input rows already have the equality mask appropriate
to their own formation. During a sequence the black arms pass
unchanged, and all the intermediate rows to be read on them
can be included in the sequence's single batch.

At any depth of the time division the sum of actual durations
is $O(B)$. On white arms the sum of requested row counts is
$O(B)$, since each newly arriving black axis is used once and
we need only one more probe per individual operation. The long
white sequences introduce no additional full readings on white
arms. On black arms the sum is $O(P)$, including the probes
inside the sequences. Using \eqref{flags:normal} with size
parameter $P$ on white and $B$ on black gives $\soft PB^{5/4}$
at this depth. This pays also for obtaining the unordered cross
blocks by the same schedule, using the shears in place of the
ordered circuits. On the whole forest the sums of the chain sizes
give \eqref{flags:cost}. This proves the asserted bounds for
preparation and for shear applications.

Finally, if a root probe is specified, assemble the top contacts
and read its row by \eqref{flags:subtree}. The remaining
application of Lemmas~\ref{upper:orderedone} and \ref{flags:trace}
costs $\widetilde O(m(1+b_0))$. The list expansions cost at most
this much by the bound after Lemma~\ref{flags:trace}. If the
cofactor at the source itself is included, it is zero for
nonempty labels and one uses a separate column for the empty
choice. This finishes the proof.
\end{proof}
\section{The support of greedy odd responses}\label{flags:supportsec}

The coordinates of an odd response include the column indices of
the input, even when it has few rows. To evaluate a whole list of
responses we need two bounds. First, we can put the pair sets on a common small set of indices
with one exception per set. Second, a batch of these sets admits a short
walk under symmetric difference. Both bounds require a common choice
of how to break ties.

The reason for using the actual labels from
Lemma~\ref{flags:terminal} is that its triangular directions need
not equal the responses to those labels. Moreover, the ordered
calculation retains only terms meeting the price bound in its
own coordinates. For the weighted construction in
Section~\ref{flags:weighted}
we will recompute the individual responses from the labels. The
following support argument makes this possible even in a very
wide matrix.

For a family of vectors $h_S$ indexed by subsets of a finite set, write
$\mathcal G(h)$ for the labels retained on scanning them in a specified
strict order, keeping a vector if it increases the span. Equivalently,
$S\in\mathcal G(h)$ if a linear functional is nonzero there and zero on
all earlier vectors. Scaling each vector by its own nonzero scalar has
no effect. Applying a common linear map can only remove labels.
Our orders are by increasing \emph{additive} costs $c(S)$, with the
additional property
\begin{equation}\label{flags:separated}
 c(S)+c(T)=c(S')+c(T')
 \quad\Longrightarrow\quad
 {\bf1}_S+{\bf1}_T={\bf1}_{S'}+{\bf1}_{T'} .
\end{equation}
The indicator sums are in the integers, including in
characteristic two. One can use a lexicographically ordered
abelian group for the costs, appending one signed membership
coordinate per index. These formal costs
describe the proof. The algorithm uses the indices it receives
and does not construct a number encoding the order.

\subsection{An ordinary odd matrix}

Let $A$ have an odd number $m$ of rows and $t$ pairs of columns
$(a_i,b_i)$, $i\in E$. For $S\subseteq E$ consider
\[
 H_S=\begin{pmatrix}0&A_S\\-A_S\trp&0\end{pmatrix},
 \qquad h_S=(x_S,y_S).
\]
Here $h_S$ is a generator of the kernel when it is a line and is
zero otherwise. The coordinates of $y_S$ are extended by zero off
$S$. We regard $x_S$ as a linear functional on $\F^m$.
For $K\subseteq E$ write
$d_K(S,T)=|(S\dif T)\cap K|$.

In general the response of an alternating matrix $H$ of odd size
$s$ is represented by
\begin{equation}\label{flags:cofactor}
              z_i=(-1)^{i-1}\Pf H[[s]\setminus\{i\}] .
\end{equation}
This follows from the kernel argument at \eqref{eq:border},
which applies to every odd alternating matrix, including $s=1$.

\begin{lemma}[Common support and projected length]\label{flags:shared}
For any order as in \eqref{flags:separated}, there is a set $J\subseteq E$
of size at most $3(m+1)/2$ such that
\[
                 |S\setminus J|\le 1 \qquad(S\in\mathcal G(h)).
\]
For any $K\subseteq E$ there is a connected graph containing all labels
of $\mathcal G(h)$ whose edges have total $d_K$-length at most
$\Oh(|K|L(t+m))$. Additional vertices are allowed.
\end{lemma}

\begin{proof}
The partition and graph constructed here prove existence. They
will not be built by the algorithm. We first arrange that the
rows have full rank, that the columns within
each pair are independent, and that every ordered pair of distinct
coordinate vectors occurs. To do this, add two new rows, extend
$(a_i,b_i)$ by the two respective unit vectors in these rows, and add
all ordered coordinate pairs as dummy pairs. Distinguish the pair of
the two new unit vectors, in this order. Give first priority to sets
containing this pair and no other dummy pair. This is additive up to a
constant, by counting omissions of the distinguished pair plus inclusions
of other dummy pairs. Next use the original order and finally break ties
on the dummy coordinates as in \eqref{flags:separated}.

For these first labels the new row coordinates of the kernel are zero.
The two distinguished column coordinates cancel the sums over
the first and second columns of the selected original pairs,
respectively. This gives a linear
isomorphism on the kernels, with the same projection back for all labels.
Hence each original greedy label lifts to a greedy label. Projecting a
graph back to original coordinates preserves its length measured on $K$.
There are at most $t+(m+2)^2$ pairs after augmentation. It therefore
suffices to prove the size bound $3(m-1)/2$ and the length bound
$|K|(1+\lfloor\log_2 t\rfloor)$ under the stated extra conditions,
using $m,t$ for the enlarged dimensions.

\paragraph{Two identities.}
Set $a=(m-1)/2$. By the rank of $H_S$ a nonzero response is either
a row label $R$ of size $a$, with $y_R=0$, or a column label $S$
of size $a+1$, with $x_S=0$. Write $R+i$ for adjoining $i$
and $S-i$ for deleting it. Normalize
\[
 x_R(v)=\det[v,A_R],\qquad
 y_{S,i}=\big(x_{S-i}(b_i),-x_{S-i}(a_i)\big)\quad(i\in S).
\]
The first expression annihilates $A_R$. The second is the vector of
signed maximal minors of $A_S$, since moving a whole pair past another
has positive sign. Thus $A_Sy_S=0$, and the formulas also give zero
in the rank-deficient cases. For a part $D\subseteq E$, form the matrix
\begin{equation}\label{flags:interaction}
 M_D(R,S)=\sum_{i\in D}
      \big(x_R(a_i),x_R(b_i)\big)y_{S,i}\trp .
\end{equation}
Its indices range over all sets of the indicated sizes. We have
\[
 M_E=0,\qquad
 \sum_{{\bf1}_R+{\bf1}_S=u} M_D(R,S)=0\quad\text{for every }u.
\]
The first follows from $A_Sy_S=0$. For the second, fix $i$. Only
$i\in S\setminus R$ contributes. Interchange $R$ and $S-i$ in its
summand. The two terms cancel, and a fixed point gives a zero determinant.
This holds in characteristic two as well.

For every nonempty proper $D$ the matrix $M_D$ is nonzero.
Indeed, the $x_R$ span the dual space, by pairing all but one coordinate.
If $M_D=0$, then each dependence $y_S$ remains a dependence when
restricted to $D$. Two dummy pairs sharing exactly one coordinate
must be on the same side of the cut. To see this, use these pairs
and pair off the remaining $m-3$ coordinates. The only dependence
equates the two copies of the shared coordinate. All dummy pairs
are therefore on one side, since $m\ge3$ and one can pass through a
third coordinate to compare pairs with the same two ends.
For any original pair, take it together with dummy pairs covering all
but one row on which this original pair has a nonzero entry. The resulting
matrix has rank $m$ on $m+1$ columns. Its unique dependence uses the
original pair and some dummy columns, since the two original columns
are independent. This places every pair on the same side, a contradiction.

\paragraph{Labels on parts.}
Maintain a partition, starting with singleton parts.
For each part $D$ we maintain $2|D|$ distinct greedy labels
$\mathcal B_D$, all agreeing off $D$. We also maintain an expression
\[
 M_D=\sum_{z\in\mathcal B_D} r_z s_z\trp .
\]
If $z$ is a row label, $z$ is the first nonzero position of $r_z$.
If $z$ is a column label, it is the first nonzero position of $s_z$.
Call $z$ the owner of this product. There is no requirement yet
on the other factor.
For $D=\{i\}$, let $R$ be first with $x_R(a_i)\ne0$.
Then $i\notin R$ and $R+i$ is first with the second entry of
$y_{R+i,i}$ nonzero, by additivity. Each is greedy, as witnessed by
the corresponding coordinate functional. They own respectively the
first and second products in \eqref{flags:interaction}.

Suppose there is more than one part. Minimize $c(R)+c(S)$ over all
nonzero entries of the current $M_D$, and denote this minimum by $\lambda$.
Call each pair $(R,S)$ attaining it in any part an event. All events
have the same occurrence vector $u={\bf1}_R+{\bf1}_S$. Distinct events
share no endpoint label since either endpoint and $u$ determine the other.
Both endpoints are greedy. For example, with $D,S$ fixed,
$M_D(\,\cdot\,,S)$ tests the row coordinates of $h$ and vanishes
on earlier labels by minimality. Use the other coordinates to test $S$.

We can arrange that no individual product is nonzero at an entry
of cost sum less than $\lambda$. Take a least such entry $(R,S)$
among the individual products of one part. Every product contributing
there has first nonzero positions $R,S$, since decreasing one index
decreases the cost sum. It is therefore owned by $R$ or $S$.
Their sum vanishes at this entry, so both occur. Replace
\[
 s_R\longleftarrow s_R+\alpha s_S,\qquad
 r_S\longleftarrow r_S-\alpha r_R,
 \qquad \alpha=-s_R(S)/s_S(S).
\]
This kills both contributions while preserving $M_D$ and both
ownership conditions. The change is supported on the rectangle
starting at $R,S$, so it introduces no earlier entry or other entry
at the same sum. Finiteness proves the assertion. At every event
with $M_D(R,S)\ne0$ we now choose a contributing product of $D$.
Its two factors have first nonzero positions $R,S$ and its owner is
one of those endpoints.

\paragraph{Why a single cycle appears.}
Draw the bipartite graph of events and parts having a nonzero entry
at an event, using the nonzero incidences as edges. Mark each incidence
by the owner just chosen. Both types of vertex have degree at least
two, by the two identities above and \eqref{flags:separated}.
Take a simple cycle. Consider only the bits $i$ with $u_i=1$.
At a part $D$ the two incident marks differ only inside $D$ and
differ somewhere, because distinct events have disjoint endpoints.
At an event the mark either stays the same or is complemented in
all these bits. The parts are disjoint. Traversing a whole cycle,
the number of global complements must therefore be odd, and each
part traversed changes exactly its own bits with $u_i=1$.
Every such bit belongs to some traversed part. Every participating
part has a varying bit, so every simple cycle contains all participating
parts.

In fact the graph consists of the single cycle. With at least three
parts an extra incidence on the cycle or a new event joined to two
parts would give a cycle missing some part. With two parts, a third
event would provide three distinct marks at one part, any two
complementary in all its varying bits and equal elsewhere.
This is impossible. Thus for some $k\ge2$ there are $k$ parts
and $k$ events in cyclic order.

\paragraph{The merge.}
Merge the $k$ participating parts into $V$. For a child $D$, call
its two marks its connecting labels. Their restrictions to $D$
are the two possible patterns of event endpoints on $D$.
Indeed, moving round the cycle, only the step at $D$ or a global
complement can change that restriction. The same two patterns include
the restrictions of every other child's labels, since each agrees off
its own part with its connecting labels. Thus any label of $D$ other
than its two connecting labels is distinct from all event endpoints and
all other children's labels. The new list $\mathcal B_V$ consists of
all such retained labels and all $2k$ endpoints. It contains every
child list, has size $2|V|$, and agrees off $V$.

At each event take the two chosen products from its incident
parts and assign one to each endpoint. This is possible because both
products have the same two first positions, even if their former owners
were equal. Distinct events use distinct products. The remaining
products keep their owners. Summing proves the claimed factorization
for $V$. The construction terminates at $E$. There the list is the
entire greedy set, since the vectors lie in
$(\F^m)^*\oplus\ker A$ of dimension $2t$ and the list already has
$2t$ greedy labels.

\paragraph{Counting used pairs.}
Let $m_D$ count the row labels of $\mathcal B_D$ and let $U_D$ be
the union of their supports inside $D$. We prove together
\begin{equation}\label{flags:usage}
 m_D\ge1,\qquad |U_D|\le \tfrac32(m_D-1),\qquad
 |S\cap(D\setminus U_D)|\le1\quad(S\in\mathcal B_D).
\end{equation}
At a singleton $m_D=1$ and $U_D$ is empty. At a merge every old
label already has the last property for $V$. Its part has a row
label agreeing with it outside that part, and $U_V$ contains every
$U_D$. At an event where the mark switches between endpoints, both
endpoints are old and one is a row label. The sum of their usages
on $V\setminus U_V$ is at most one. This sum depends only on $u$,
hence the last inequality holds at every event.

Let $r_D$ count the row labels among the two connecting labels of
child $D$, and put $s=\sum_D (2-r_D)$, summing over the $k$ children.
Exactly $k$ of the new endpoints are row labels, so
\[
 m_V=k+\sum_D(m_D-r_D),\qquad
 (m_V-1)-\sum_D(m_D-1)=s-1 .
\]
A new use of an index in $D\setminus U_D$ by a row label of $V$
must come from the pattern of a connecting column label of $D$,
and each such pattern uses at most one by \eqref{flags:usage}.
Thus at most $s$ new indices occur. The number of switches between
row and column marks at events is odd. Going round the cycle, the
number of switches at parts must also be odd. These are exactly the
parts with $r_D=1$, so $s$ is odd. If $s\ge3$ then
$s\le 3(s-1)/2$ pays for all new uses.
If $s=1$, a single child $D_0$ has $r_{D_0}=1$, and all others
have $r_D=2$. Starting from its connecting row label, traverse the
cycle avoiding the step at $D_0$. The row endpoint of every event
has the same restriction to $D_0$ as this starting label, because
all intermediate marks are row labels. So do the row labels from
every other child. There is no new use in $D_0$, proving
\eqref{flags:usage} also in this case. At the root $m_E\le m$
by independence of the row labels. Take $J=U_E$.

\paragraph{Length of connections.}
At a leaf, join the two labels. At a merge, retain all child graphs.
For each child $D$, consider the edge between the two endpoints
opposite its two marks at the incident events. Its length is at most
$|K\cap D|$, since complementation in the varying bits preserves
agreement off $D$. Together with the connections between the marks
inside the child graphs these edges connect all endpoints. More
precisely, regarding each child connection as a single edge, the
resulting edges trace one cycle on the $2k$ endpoints. Following
the parts once in cyclic order exchanges the two choices of endpoint
because the number of switches at events is odd. A second traversal
returns to the start. We may thus omit the new edge of a child of
maximum size. Each index in $K$ is charged once at its leaf and only
when its part at least doubles at subsequent merges. This proves the
length bound and completes the proof.
\end{proof}

\begin{example}\label{flags:example}
For a three-part merge take the pairs $(e_2,e_3)$,
$(e_3,e_1)$, $(e_1,e_2)$ in dimension three. The interactions
can be checked directly without adding dummy pairs. Use
$R_i=\{i\}$ and $S_i=[3]\setminus\{i\}$. Directly in
\eqref{flags:interaction}, the dependence on $S_i$ equates the
two copies of $e_i$. The only row functional seeing that
coordinate is $x_{R_i}$ up to normalization. Thus the three
events are $E_i=(R_i,S_i)$, of equal cost sum for any additive
order as above. With indices taken cyclically the part $D_i=\{i\}$
has marks $R_{i+1},S_{i+2}$. All three events switch marks.
Figure~\ref{flags:cycle} shows the two connections contributed
by each part. Omitting any one dashed edge still connects the six
labels. Here $|U_E|=3=\tfrac32(m-1)$.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
  flgevt/.style={rounded corners=2pt,draw=ink,fill=white,inner sep=3pt},
  flgpart/.style={circle,draw=sea,fill=fog,inner sep=2pt},
  flgbit/.style={fill=white,inner sep=2pt,text=ink},
  flgmark/.style={fill=white,inner sep=1pt,font=\footnotesize},
  flginherited/.style={draw=sea,line width=1.15pt},
  flgadded/.style={draw=accent,line width=.95pt,dashed}]
\begin{scope}
\node[flgevt] (a1) at (0,58) {$E_1$};
\node[flgpart] (b3) at (66,28) {$D_3$};
\node[flgevt] (a2) at (66,-28) {$E_2$};
\node[flgpart] (b1) at (0,-58) {$D_1$};
\node[flgevt] (a3) at (-66,-28) {$E_3$};
\node[flgpart] (b2) at (-66,28) {$D_2$};
\draw[ink] (a1)--node[flgmark]{$R_1$}(b3)
           (b3)--node[flgmark]{$S_2$}(a2)
           (a2)--node[flgmark]{$R_2$}(b1)
           (b1)--node[flgmark]{$S_3$}(a3)
           (a3)--node[flgmark]{$R_3$}(b2)
           (b2)--node[flgmark]{$S_1$}(a1);
\end{scope}
\begin{scope}[shift={(205,0)}]
\node[flgbit] (r1) at (0,58) {$R_1\ (100)$};
\node[flgbit] (s2) at (64,28) {$S_2\ (101)$};
\node[flgbit] (r3) at (64,-28) {$R_3\ (001)$};
\node[flgbit] (s1) at (0,-58) {$S_1\ (011)$};
\node[flgbit] (r2) at (-64,-28) {$R_2\ (010)$};
\node[flgbit] (s3) at (-64,28) {$S_3\ (110)$};
\draw[flginherited] (r1)--(s2) (r3)--(s1) (r2)--(s3);
\draw[flgadded] (s2)--(r3) (s1)--(r2) (s3)--(r1);
\end{scope}
\end{tikzpicture}
\caption{On the left, events, parts and the owners on their
incidences. On the right, solid edges connect marks inside a child
and dashed edges connect their opposite endpoints.}
\label{flags:cycle}
\end{figure}

\subsection{One source on the exchange matrix}

Take $p_c$ ordinary pairs. The $q$ axes of the pairs in $B$ are black
and all other axes are white. Thus $q=2|B|$. Let
\[
 C=\begin{pmatrix}0&K\\-K\trp&0\end{pmatrix},\qquad
 C_f=\begin{pmatrix}0&f\trp\\-f&C\end{pmatrix}
\]
in the corresponding coordinate orders. The probe $f$ is supported on
one color. For a flip set $V$, let $h(V)$ be the response of the
principal matrix of $C_f$ on the source and the endpoints $D(V)$,
extended by zero. As above the response is zero unless the kernel
is a line. It includes the source coordinate.

\begin{corollary}\label{flags:border}
The sets $V\in\mathcal G(h)$ for any order satisfying
\eqref{flags:separated} use a common $\Oh(q+1)$ pairs and at most
one further pair per set. On any set $K_0$ of pair indices their
labels can be connected in total $d_{K_0}$-length
$\Oh(|K_0|L(p_c+q))$. Moreover, any nonzero response satisfies
$|V|\le q+1$ and $|B\dif V|\le q+2$.
\end{corollary}

\begin{proof}
Use an ordinary odd matrix with one row per black axis and one extra
row. Black pairs consist of the corresponding unit columns. A white
axis $x$ has column $K_{*,x}$ on the black rows.
If $f$ reads white, give this column extra entry $f_x$.
The extra row represents the source. If $f$ reads black,
give all these columns extra entry zero, and force one more pair
consisting of the column $(-f_{\rm black},0)$ for the source and
the extra unit column. In either case take exactly the ordinary
pairs in $S=B\dif V$, as well as the forced pair if present.

In the equations for the line of $H_S$ (including the forced pair),
each selected unit column sets its row coordinate to zero. The equation
of that row then determines the coefficient on the unit column.
Deleting these rows and columns leaves precisely the equations for
$C_f$ on the stated principal set, up to ordering. The projection
reads black row coordinates and white column coordinates, and reads
the source on the corresponding side. It is the same linear map for
every label. The signs come from placing the black rows first in the
ordinary bipartite matrix. In particular the column for a source on
the white side begins with $-f_{\rm black}$.

Put labels using the forced pair first and order the remaining indices
by $c(B\dif S)$, ignoring the forced index. This reverses the signs of
the costs on $B$ up to an additive constant. These operations preserve
\eqref{flags:separated}, with a separate membership coordinate for
the forced pair. The required greedy labels lift to ordinary greedy
labels. Apply Lemma~\ref{flags:shared} and add $B$ to the common set.
Project the graph by forgetting the forced coordinate and toggling
$B$, which preserves the indicated lengths.

For the size bounds, a bipartite alternating matrix with one-dimensional
kernel has color sizes differing by one. The source adds one coordinate,
so writing $j=|V\cap B|$ and $k=|V\setminus B|$ gives $|j-k|\le1$.
Use $j\le q/2$ and $|B\dif V|=q/2-j+k$.
\end{proof}

\begin{remark}\label{flags:expanded}
There is an equivalent version on $2q+1$ rows that keeps one candidate
pair per flip and one auxiliary pair per black axis. Add a row $d_i$
for each black axis $i$, change the candidate column for $i$ to the
unit vector at $d_i$, and add the auxiliary pair $(e_i,e_{d_i})$.
Here $e_i$ denotes the old unit vector. A legal label takes the flip
pairs in $V$ and the auxiliary pairs at the unused black axes.
After eliminating the $d_i$ rows it gives the same matrix as above.
Rank the sets by the flip cost, with the source pair forced first
when needed, and append a fixed membership order on auxiliary pairs.
An illegal choice at any $d_i$ has zero projected response. With
neither unit column, the isolated row supplies a kernel vector killed
by projection. With both, the difference of the two unit columns
does so. On a kernel line this suffices, and otherwise the response
is zero. Thus the legal greedy labels still lift. This form also
permits the indices for a pair and the indices for its ends to be
kept separately.
\end{remark}

\subsection{Evaluating the lines without scanning all subsets}

\begin{lemma}[Numerical evaluation]\label{flags:numeric}
Suppose we receive a list of distinct labels belonging to
$\mathcal G(h)$ in Corollary~\ref{flags:border}, each given as a list of
pair indices. With $d=q+1$ we can return their actual responses, up to
individual nonzero factors, in time
\[
                   \Oh\big((p_c+1)d^{3/2} L(p_c+q)^{O(1)}\big).
\]
Besides the source, their coordinates are stored on $\Oh(d)$ common
axes and at most two axes of one additional pair per label.
\end{lemma}

\begin{proof}
The input list has at most $2p_c+1$ entries by independence.
Find a common set by a scan. Start with $J'=\varnothing$. At a label
$V$ with at least two fresh indices add all of $V\setminus J'$ to $J'$.
At least half of these new indices belong to the unknown common set
in Corollary~\ref{flags:border}, so $|J'|=\Oh(d)$. This uses one
membership array and $\Oh((p_c+1)d)$ operations including initialization.

Divide the list in its given order into batches of at most $d$ labels.
For one batch let $K_0$ be the union of $J'$ and the labels in the batch.
There are $\Oh(d)$ indices in $K_0$, so the dimension of the corresponding
restriction of $C_f$ is $\Oh(d)$. One index array, initialized once and
reset at the touched positions after each batch, converts global to local
indices. Each batch is now given by $\Oh(d)$ binary membership strings
of length $\Oh(d)$.

\paragraph{A short walk computed from the strings.}
Join every string except the first to a nearest predecessor in Hamming
distance, breaking ties by index. Write $\delta_i$ for this distance
and put $\delta_1=0$. For $s>0$, strings with $\delta_i\ge s$ are
pairwise at distance at least $s$. By Corollary~\ref{flags:border} a
spanning tree of a graph connecting them has $d_{K_0}$-length
$\Oh(dL(p_c+q))$. Walking along each tree edge twice and using the
triangle inequality at consecutive first visits shows that their number
is at most $1+\Oh(dL(p_c+q)/s)$. Summing over dyadic scales gives
\begin{equation}\label{flags:travel}
               \sum_i(1+\delta_i)=\Oh\big(d L(p_c+q)^2\big).
\end{equation}

An exact nearest predecessor can be found within the desired time.
Split every string into $\Oh(\sqrt d)$ blocks of length at most
$\lceil\sqrt d\rceil$. For each block position sort these blocks
lexicographically and assign the same integer index precisely to equal
blocks, scanning the adjacent blocks to detect ties. Reading a block
in a comparison costs $\Oh(\sqrt d)$, so all sorting and indexing cost
$\Oh(d^2 L(d))$. For a given string try distance bounds
$1,2,4,\ldots$ until a predecessor qualifies. In a pass of bound $s$
inspect all predecessors. For each, compare block indices, reading
the bits in every unequal block and abandoning that comparison as
soon as the count exceeds $s$. At most $s+1$ unequal blocks are read
for one predecessor. Keep the smallest distance that qualifies.
The sum of the pass costs is $\Oh(d\sqrt d(1+\delta_i))$ for string
$i$. By \eqref{flags:travel} this step takes
$\Oh(d^{5/2}L(p_c+q)^2)$ per batch. Only equality of single block
indices is charged one operation.

\paragraph{Simultaneous kernels.}
Traverse the tree of nearest predecessors in depth-first order,
returning along each edge. Between the two labels of an edge toggle
the differing pairs one at a time, reserving a separate position
for each requested label. This gives a sequence of principal sets
of total length $H=\Oh(d L(p_c+q)^2)$. The source is always present.
A line is requested only at the designated positions. Intermediate
sets need have no rank property. The sequence and its membership
arrays can be produced by comparing the strings of the tree edges
and copying at most $\Oh(d)$ entries per position.

Bisect the sequence and work recursively. Discard intervals without
a request. At an interval of length $l$ first discard coordinates
absent throughout. At most $2l$ coordinates change membership.
Let $U$ be the coordinates present throughout, $A'$ the current
alternating matrix and $J\subseteq U$ a set of independent columns
spanning $A'[U,U]$. The principal matrix $A'[J,J]$ is nonsingular,
because the corresponding rows also span and a dependence on those
rows would then hold on all rows. The empty block is allowed.
Pivot out $J$ by a Schur complement. Every requested line restricts
isomorphically to the line for the residual principal set. With
$D$ the residual coordinates and missing entries extended by zero,
the inverse transformation is
\begin{equation}\label{flags:reverse}
                  z_J=-A'[J,J]^{-1} A'[J,D] z_D .
\end{equation}
The block remaining on $U\setminus J$ is zero. At any one requested
set the complement of that block has at most $2l$ coordinates.
Vectors on the zero block satisfying the equations from this
complement alone give a kernel of dimension at least $|U\setminus J|-2l$.
The desired kernel is a line, hence $|U\setminus J|\le2l+1$.
Thus the recursive calls have dimension $\Oh(l+1)$.

At a leaf obtain a generator by elimination. After both children return,
use \eqref{flags:reverse} on all returned columns at once. This works
even when the active sets differ, because the $J$ equations use the
same coefficients on every active coordinate. By
Lemmas~\ref{lem:mm} and~\ref{lem:elimination} we may take a fixed
square exponent between $9/4$ and $5/2$. At each node the operations
for elimination, the Schur complement and reconstruction take
$\Oh((l+1)^{5/2})$ including the $\Oh((l+1)^2)$ scans, since
the incoming dimension is $\Oh(l+1)$ by bisection. At the root
use $\Oh(d+H)$ in place of $l+1$. The sum is $\Oh((d+H)^{5/2})$.
This argument also works on the ordinary matrices in
Remark~\ref{flags:expanded}, with a constant increase in the number
of coordinates changed by a toggle. Project back in that case.

Only $\Oh(1+p_c/d)$ batches are needed, and $d\le 2p_c+1$.
Store the common rows with an index lookup table and the exceptional
pair index with its two entries. Entries outside these positions are
zero by the principal-set restriction. This proves the lemma.
\end{proof}
\section{From a digit algorithm to all cardinality thresholds}\label{flags:weighted}

In the upper band we want a choice at a small component to carry
a numerical priority. The priority will be exactly the number of
real pairs flipped there. This requires a family of \emph{actual}
tight responses, including their labels. Throughout this section a
digit algorithm as in \eqref{eq:digit} at exponent $\sigma>3/2$
is available. We use its
terminal table as well as its next certificate.

This use of the terminal table adapts the extraction of a response list
from a problem with a unique completion in weighted linear delta-matroid
intersection~\cite[Corollary~7.20 and Lemma~16.6]{fastldmi}.
Here the list must serve every lower bound on the number of flips without
processing the original weight digits again.

\subsection{The local input and the required output}

Fix one top component without a singleton, with $p_c$ pairs, hub $j$,
and $q=2|B|$ black axes, using the notation of
Corollary~\ref{flags:border}. Here $B$ consists of the basic pairs in
this component. As in Section~\ref{flags:lex}, assume there is no
nonempty tight scalar exchange. Use the normalized presentation of
Lemma~\ref{lem:hubs}. By Lemma~\ref{lem:restriction} its underlying ordinary
instance has $q$ rows, matrix $[I_q\mid K]$, integer pair costs $w_i$,
exchange matrix $C$ as above, and, if $q>0$, a compact certificate
for $B$.
The $w_i$ are the current effective costs, marks included.
All $p_c$ local pairs count as ordinary in this problem, even if
a pair was private in the surrounding digit. In the proof, private
or auxiliary pairs refer to those adjoined by the local certificates
of Definition~\ref{def:carry}.
Write $w(S)=\sum_{i\in S}w_i$ and
\[
 \Delta(V)=w(B\dif V)-w(B),\qquad
 \tau(V)=2\Delta(V).
\]
Use $P_i$ for the exposed prices in this component, and $U$ for the
invertible map from its physical coordinates to the exposed coordinates,
with the within-pair basis changes absorbed into the physical input.
It preserves colors. Take $f=U\trp e_j$ and write $h(V)=(a_V,x_V)$
for the bordered response. Use $a_\varnothing=1$.
Since $f\trp x_V=0$, the $j$ coordinate of $Ux_V$ is zero. The
full vector can therefore be stored in $2p_c$ coordinates as
\[
 t_V=a_V e_j+Ux_V .
\]
This map of the responses has a common linear left inverse, obtained
by separating the $j$ coordinate and applying $U^{-1}$ to the remainder.

Here are the price properties that will be used. With
$\ell_j=0$ and $\ell_i=P_j+P_i$ for $i\ne j$, we have
\begin{equation}\label{flags:parent}
 (t_V)_i\ne0\ \Longrightarrow\ \ell_i\le\tau(V),
 \qquad u_V=\operatorname{pr}_{\ell=\tau(V)} t_V .
\end{equation}
The notation $\operatorname{pr}_{\ell=\alpha}$ keeps exactly the
coordinates of level $\alpha$. The displayed $u_V$ are the tight
responses in the component, with the scalar in place of the hub.
Indeed, in the expansion of $\mathcal C(C)$ on the endpoints $D(V)$,
the constant coefficient is $\Pf C[D(V),D(V)]$. Its two-axis
coefficients paired against $f$ give $x_V$, by expanding the bordered
Pfaffian at the source. These coefficients together are precisely
the odd cofactors, up to the common sign fixed by endpoint order.
For example, put the source first in \eqref{flags:cofactor}, then
the endpoints in the same order as in \eqref{eq:contract}. For
positions $a<b$ among the endpoints, the contribution of
the contact $f_a$ to the cofactor at endpoint $b$ has sign
$(-1)^{a+b+1}$. This is the sign of listing the omitted endpoints
first and $a,b$ last. The reverse contribution has the opposite
sign, as in the contraction of a bivector.
Under the change of coordinates, reading the two-axis terms at $j$
means contracting against $U\trp e_j$ and applying $U$ on the other
axis. Applying the price bound and retaining terms of equality gives
\eqref{flags:parent}. A common scalar on each response can be chosen
freely. By the absence of nonempty tight scalar exchanges and the
spanning condition for a positive-length component, we have
\begin{equation}\label{flags:full}
 u_\varnothing=e_j,\qquad (u_V)_j=0\quad (V\ne\varnothing),\qquad
 \Span\{u_V:V\subseteq [p_c]\}=\F^{2p_c}.
\end{equation}
For a single pair the same statement uses its two axes directly.
For an internal node, a nonzero tight scalar would also give a
nonempty tight scalar at the root, by using empty choices outside.
In particular, \eqref{flags:parent} and \eqref{flags:full} imply
\begin{equation}\label{flags:strict}
 V\ne\varnothing,\quad C[D(V),D(V)]\ \text{nonsingular}
 \quad\Longrightarrow\quad \tau(V)>0.
\end{equation}
Thus $B$ is the \emph{unique} minimum-cost complete selection locally.
This assertion is needed only at the input of the local construction.

\begin{lemma}[The flag for all thresholds]\label{flags:main}
One can compute $2p_c$ distinct flip sets $V_i$ with independent
$u_{V_i}$, stored up to nonzero multiples, such that simultaneously
for all integers $s\ge0$
\begin{equation}\label{flags:all}
 \Span\{u_{V_i}:|V_i|\ge s\}
       =\Span\{u_V:|V|\ge s\}.
\end{equation}
One label is empty and the others give arms of the star.
Every label has length $\Oh(q+1)$. Apart from $\Oh(q+1)$ common
axes, a stored column has entries on at most one more pair.
With the local input above, the work is
\[
       \Oh\big((p_c+1)(q+1)^\sigma L(p_c+q)^{O(1)}\big).
\]
The number of calls to the given digit algorithm is $\Oh(L(q))$,
irrespective of the magnitudes of the inherited prices and costs.
\end{lemma}

\begin{proof}
If $q=0$, the physical matrix $C$ is zero. Only the empty label and
singleton pair labels have possibly nonzero odd responses. There are
at most $1+p_c$ such labels, so \eqref{flags:full} implies $p_c=1$.
Evaluate the two responses directly. In the rest of the proof $q>0$.

The original prices decide which coordinates of a response to keep.
We run a new weighted computation to decide which \emph{labels}
to keep. Its costs put longer labels first at each original cost,
and its terminal lexicographic order breaks the remaining ties.
We then recover the physical responses on these labels before
projecting them at the original prices.

\paragraph{A perturbation implemented by legal digits.}
Set $s_0=8(q+1)$. Multiply the compact certificate's lengths and
row prices by $s_0$ and then subtract $4$ from all row prices,
except that we add $4$ on the private row of each auxiliary
pair. Clear the marks. This is a certificate for effective costs
$\bar w_i=s_0 w_i-4=4(2(q+1)w_i-1)$ on ordinary pairs and zero
on auxiliaries.
Indeed an ordinary pair has zero entries on those private rows,
so each nonzero two-row minor sees a shift of $-8$, exactly the
change of its doubled cost after scaling. In an auxiliary pair the
private column is a unit column on the private row, and its partner
is zero on all such rows. Its minors see shift zero. All distances
are scaled by $s_0$, and the total row-price shift is $-4q$,
the change of twice the cost of the complete selection after scaling.
Thus \eqref{eq:weak} and \eqref{eq:attain} are preserved.
The parity condition \eqref{eq:cohere} is immediate. The last
compactness test compares the sum on a private and a nonprivate
row with zero, and this sum is simply scaled. All other compactness
conditions are unchanged.

Use as the next raw digit the costs
\[
 c'_i=4(q+1) w_i+
  \begin{cases}1&i\in B,\\-1&i\notin B.\end{cases}
\]
The gap $4c'_i-2\bar w_i$ equals $12$ on $B$ and $4$ elsewhere.
Follow this first digit by $L(q)+1$ doublings of the raw costs.
Each subsequent gap is zero or eight, from the previous mark.
All are admissible digit transitions by \eqref{eq:gap}. We have the exact identity
\begin{equation}\label{flags:flipcount}
 c'(B\dif V)-c'(B)=4(q+1)\Delta(V)-|V|.
\end{equation}
A competing complete selection differs from $B$ on at most $q$ pairs
and has $\Delta\ge1$ by \eqref{flags:strict}. In every digit, even
the first, the right side exceeds the maximum advantage $q/2$ the
competitor can gain from marks after division by four. Thus every
digit ends with the same complete selection $B$ for \emph{any} final
marks. In particular its final table is available with no singleton.

Put $A_0=2^{L(q)+1}>q+2$. The last effective cost is
$w_i^*=4A_0 c'_i-4\cdot\mathbf{1}_{i\in Z_*}$ for the final mark set $Z_*$.
By the size bounds of Corollary~\ref{flags:border}, on nonzero
responses $|V|\le q+1$ and $|B\dif V|\le q+2$. Thus ordering by
$w^*(B\dif V)$ first minimizes $\Delta(V)$ and then maximizes $|V|$.
Indeed the final marks cannot reverse a gap of one in $c'$, and
\eqref{flags:flipcount} cannot reverse a gap of one in $\Delta$.
This also covers negative $\Delta(V)$, which can occur for odd
responses even when \eqref{flags:strict} holds.

\paragraph{Transporting the probe.}
We detail the role of private columns, since a digit can change
the numerical coordinates while its basic pairs remain fixed.
Consider the physical table just before packing the output of a digit.
The basic pairs are $B$ and all the current auxiliary pairs.
Modulo the latter columns, the nonbasic columns have unique coefficients
on the columns of $B$. Those coefficients give the black--white
block of the restricted exchange matrix. In particular, the quotient
determines the whole alternating bipartite matrix on the real pairs.
This verifies compatibility at a change of private representation by
just taking the quotient.

Record the invertible two-by-two changes within real pairs. A change
of vector coordinates $z'=Tz$ changes the alternating matrix by
$C'=T^{-\mathsf T} C T^{-1}$ and the probe by $f'=T^{-\mathsf T}f$.
The same formula holds on each $D(V)$ because $T$ acts within pairs.
For $\widetilde T=\diag(1,T)$ the bordered matrix thus changes to
$\widetilde T^{-\mathsf T}C_f\widetilde T^{-1}$. Every extended
kernel line changes by the same $\widetilde T$, and a zero
response remains zero.
Explicitly, let $R_i$ be the accumulated right multiplier on the
two ordinary columns of pair $i$, modulo the common row isomorphism.
At a boundary the block from a black pair $i$ to a white pair $j$
is then $R_i^{-1}K_{ij}R_j$, by uniqueness of the basic coordinates.
Hence the blocks of $T$ are $R_i\trp$ on black pairs and $R_i^{-1}$
on white pairs. This accounts for the interchange of a change of
basis and its inverse transpose at a pivot. Include diagonal signs
from the pivot convention in the multipliers. Updating the $R_i$
through the digit and its quotient suffices. The probe itself need
only be transformed at each boundary, where its single color is
preserved since $B$ is fixed there.
They cost constant work per changed pair and a linear scan at each
boundary, in addition to the already charged table operations.

For the last digit use the table before packing and extend the
transported probe by zero on its auxiliary pairs. In each such pair
there is a nonzero direction isolated in the full exchange matrix.
In the original coordinates it is the basic axis of the private
unit column, whose coefficient in every nonbasic column is zero
by the private row. Under a change within the pair the isolated
direction stays in that pair. It is also annihilated by the probe.
Consequently any bordered principal matrix including the pair
has a kernel containing this direction. Its response is either zero
or supported wholly on auxiliary coordinates. Responses avoiding
all auxiliaries have zero entries on them and are exactly the
original responses after the common invertible change just described.
It follows from this direct sum that at the end we can discard the
labels using any auxiliary pair.

\paragraph{Obtaining the greedy labels from one source.}
For this step include the old private pairs in the last physical table.
Let $\widehat B$ denote the enlarged basis, $\widehat w_i$ the last
effective costs, and set
\[
 \widehat\tau(J)
   =2\big(\widehat w(\widehat B\dif J)-\widehat w(\widehat B)\big).
\]
Write $(\widehat a_J,\widehat x_J)$ for the corresponding bordered
responses. Use the vector part alone in the one-source motion.
For the starting exposed prices $P_i^0$ choose
\[
 M=1+\sum_i |P_i^0|+2\sum_i|\widehat w_i|.
\]
Give the source price $M$, making every source contact feasible, and
run the one-source motion for length $4M$. The horizon is obtained
by a scan. The initial lower bound for any nonzero test is at least
$-2M$, whereas $\widehat\tau(J)<M$ for all $J$. By
Lemma~\ref{lem:source} and \eqref{eq:alltests}, with
$t_0=-M$ and $t=3M$, every linear test that sees a nonzero
response has terminal lower bound equal to its true first cost. The
algorithm performs a single motion for all tests.

We spell out why this suffices even with ties. Write $x'_J$ for the
terminal coordinates of $\widehat x_J$, $p_i$ for the terminal prices
and $p_o$ for the terminal source price. Put $\nu_i=p_i-p_o$.
If $T_*$ is the common invertible change from physical to terminal
vector coordinates, we take $x'_J=T_*\widehat x_J$ and transport
a test by $e'=T_*^{-\mathsf T}e$. This fixes the normalizations
for this argument. The bounds and equality rule for the motion give
\[
 (x'_J)_i\ne0\ \Longrightarrow\ \nu_i\le\widehat\tau(J),
 \qquad y_J=\operatorname{pr}_{\nu=\widehat\tau(J)}x'_J ,
\]
where $y_J$ is the tight output. For each nonzero test $e$ in the
physical coordinates which is nonzero on some $\widehat x_J$, its
transported row $e'$ satisfies
\begin{equation}\label{flags:bid}
  (e')\trp x'_J=e\trp\widehat x_J\quad\text{for all }J,\qquad
  \min_{i:e'_i\ne0}\nu_i
    =\min_{J:e\trp\widehat x_J\ne0}\widehat\tau(J).
\end{equation}

For every strict order refining $\widehat\tau$, the greedy labels
of $y_J$ and $\widehat x_J$ agree. Indeed a test separating $y_J$
from its predecessors can be restricted to its own level, and
separates $x'_J$ as well, since lower-cost vectors have no entries
there. Conversely, transport a test separating $\widehat x_J$.
The right side of \eqref{flags:bid} is $\widehat\tau(J)$.
The test is supported from that level up, whereas $x'_J$ and
all predecessors are supported from it down. Restricting the
test to that single level separates $y_J$.

Throughout this motion a nonempty tight scalar exchange is impossible.
The basis is fixed and such an exchange would contradict its strict
optimality, since the auxiliary pairs are compulsory. At an internal
node any such exchange lifts by empty choices above the node.
Use the terminal source row, restricted to contacts of price
sum zero, at the root. It is supported on one color and on
$p_i=-p_o$. By equality in every contraction this one-probe
calculation gives precisely the $y_J$ up to the individual
normalizations. Hence Lemma~\ref{flags:terminal} applies. It gives
the greedy labels of the $y_J$ in one lexicographic order of the
physical leaves of this table. Each $y_J$ has just one price level, so using increasing
$\widehat\tau(J)$ first and this order within each level leaves those
labels unchanged. This order is additive and satisfies
\eqref{flags:separated}. Indeed $\widehat\tau$ adds the signed
doubled costs of flipped pairs, and the lexicographic order uses
one membership coordinate per leaf. By the preceding argument it yields exactly the greedy labels
of the actual vector parts. Drop the labels using auxiliary pairs.
The induced order on the remaining $V$ refines $w^*(B\dif V)$
and still satisfies \eqref{flags:separated}.

Finally adjoin $\varnothing$ to the vector-part labels. Its full
response is $(1,0)$. Every other label with nonzero scalar has
positive final exchange cost by strict optimality. Thus before
$\varnothing$ all scalar entries are zero, and after it any scalar
entry can be eliminated by this one column. We have obtained
exactly $\mathcal G(h)$, including the scalar. The argument does not
require the motion itself to test the empty label.

\paragraph{Returning to the original levels.}
Compute the corresponding $h(V)$ by Lemma~\ref{flags:numeric}.
Their labels are also the greedy labels for $t_V$, by its common
left inverse. With the above order, each $t_V$ is in the span of the
retained vectors no later than itself. Apply
$\operatorname{pr}_{\ell=\tau(V)}$ to such a relation for a nonzero
$t_V$. By \eqref{flags:parent} this kills every earlier term with
smaller $\Delta$. Every other retained term has the same $\Delta$
and at least as large a flip count. Its projection is the corresponding
$u_{V_i}$. This proves \eqref{flags:all}. By \eqref{flags:full}
the retained list must have at least $2p_c$ labels. It has at most
that many by independence before projection in $2p_c$ coordinates.
Thus all $2p_c$ projected responses are independent. In particular
every nonempty label gives a genuine arm and the empty label
represents the hub.

\paragraph{Representation and cost.}
By Lemma~\ref{lem:hubs}, with the grouping in
Section~\ref{flags:runs}, the
product $U$ of the component's coordinate shears differs from the
identity on $\Oh(q+1)$ output rows. Indeed in physical-to-exposed
coordinates a shear changes the hub row alone. The row list can be
formed in the cost of Lemma~\ref{flags:terminal}, or read from the
restriction. Take the union of these output indices, the hub, and
the common axes in Lemma~\ref{flags:numeric}. On the changed rows
apply $U$ to the common part of the responses by a product with inner
dimension $\Oh(q+1)$ in blocks of $\Oh(q+1)$ columns, then add at
most two exceptional contributions per entry. Leave the other entries
unchanged. Forming the levels and testing equality in
\eqref{flags:parent} uses one scan of the stored entries and of the
label lists. This representation uses $\Oh((p_c+1)(q+1))$ entries and indices,
including the labels. This step costs at most
$\Oh((p_c+1)(q+1)^{3/2} L(p_c+q)^{O(1)})$ by Lemma~\ref{lem:mm}.

The calls to the given algorithm use dimensions $q,p_c$ and add a
factor $\Oh(L(q))$. All integer rescalings here could even use
repeated doubling and addition in $\Oh(L(q))$ operations per
entry. The membership coordinates of the formal lexicographic
costs serve only to prove which sets are selected. The final table, including private pairs, has
$\Oh(q+1)$ black axes and $\Oh(p_c+1)$ axes in all.
For Lemma~\ref{lem:motion} use the full rectangle in the
top bases, including its internal entries. If a conversion from
or to physical coordinates is needed at either end, apply the
shears of Lemma~\ref{flags:terminal} to each side. In
\eqref{flags:subtree} there are $O(q+1)$ rows on white directions
and $O(p_c+1)$ on black directions. The same calculation includes
the single source row. Thus conversion costs
$\soft (p_c+1)(q+1)^{5/4}$. In \eqref{eq:motion} use duration
$4M$ and bound $\min(4M,d)$ by $d=O(q+1)$. The one-source motion
costs $\soft (p_c+1)(q+1)^{3/2}$, independently of $M$. The static recovery and the numerical evaluation have powers
$5/4$ and $3/2$, respectively, on $q+1$. In the estimates using
$\soft$ take positive slack smaller than $\sigma-3/2$. All these
charges fit the bound of the lemma, with the inherited allowance
for reading an input entry. The list scans are sequential and
take the same upper bound on the read cost throughout. This proves
the claimed flag computation.
\end{proof}
\tocband{The upper band}
\section{Several augmentations with one set of prices}\label{upper:walk}

We now search at the root of a price forest. The number of
augmentations we ask for can be much smaller than the number still
needed. We shall stop with an inclusion guarantee even when we
interrupt the search. The changes of intermediate choices, including
those overwritten before the end of the search, will enter the cost.

\subsection{The order to impose on a component}

Fix a feasible state with pair set \(B\) and singleton set \(I\).
Suppose there is no other tight basis with singleton set \(I\).
Partition the physical pairs into \emph{slots}. There is a slot for
each top positive-length component, and a slot for each
pair outside them. Here an ordinary pair means a single leaf
of the price forest. The construction includes the private pairs
of the current digit. For a local flip set \(D\) the response of a slot
is the empty scalar \(1\) for \(D=\varnothing\), and otherwise a
vector \(v_D\) of arm coordinates (possibly zero). Indeed a nonzero
scalar at a nonempty set would give a forbidden tie with the other
slots empty. A vector stands for the bivector with the hub. For each
fixed set of singletons to be removed, the root evaluation is
multilinear on the direct sums of scalar and arm space, up to
irrelevant nonzero normalizations of inputs. It is nonzero on actual
responses precisely for a tight basis. On single arms and empty
choices it is the Pfaffian of the root contact matrix on the selected
hubs and arms and the specified singletons. These are the equality
contractions of Section~\ref{flags:lex}.

We use a basis \(u_a\) of arms for each slot. Each has a nonempty
realization \(D_a\) of physical flips, and a positive integer level
\(\nu_a\). Give the empty choice level zero and use its actual
response. The two requirements on a list are
\begin{equation}\label{upper:levels}
\begin{split}
 v_{D_a}&\in \lambda_a u_a+
       \Span\{u_b:\nu_b>\nu_a\},\qquad\lambda_a\ne0,\\
 v_D &\in\Span\{u_b:\nu_b>\nu_a\}
                   \qquad(D_a\subsetneq D).
\end{split}
\end{equation}
With the empty scalar as \(u_a\), these hold also for the empty
choice. For the directions in Lemma~\ref{flags:tri}, give each arm
its own level, higher for more preferred arms. A second possibility,
by Lemma~\ref{flags:main}, is to take the actual vectors up to scale
with \(\nu_a=|D_a|\). A one-pair slot can always use the latter rule.
Break ties within a level once for testing. A \emph{weak improvement}
in a slot keeps the same choice or increases its level strictly.
It does not include changing to a different arm of the same level.
A strict improvement of a tuple is weak everywhere and changes
at least one slot.

There is no neutral in the resulting star problem. In fact every
arm belongs to the span of actual nonempty responses, by downward
induction in \eqref{upper:levels}. A neutral would therefore expand
to a nonempty tight physical flip at fixed \(I\). For the same reason
we can remove slots with no arms. Below \(K\) denotes the numerical
alternating table for this problem and its successive residual
problems.

\begin{proposition}[Capped search]\label{upper:capped}
For a cap \(1\le G\le\rho\) we can return \(g\le G\), a tight basis
\((J,S)\) with \(S\subseteq I\) and \(|I\setminus S|=2g\), and its
flip set \(D=B\dif J\), with the following properties.
\begin{enumerate}
\item With singleton set \(S\), no tight basis has flip set properly
containing \(D\).
\item If \(g<G\) or \(2G\ge\rho\), no tight basis with singleton set
properly contained in \(S\) has flip set containing \(D\).
\end{enumerate}
Let \(k=|D|\), \(i_0\) be the number of distinct slots used, \(z\) the
total number of changes in slots given cardinality levels, and
\(z_*\) the total number in all slots, counting a first use as a
change. If \(l\) slots use the other rule, then
\begin{equation}\label{upper:changes}
                  i_0\le k,\qquad z\le k,\qquad z_*\le z+gl .
\end{equation}
\end{proposition}

We first prove correctness and the bounds on changes. We then show
how to keep the decomposition through several successes, which is
needed for the running time.

\begin{proof}
In a nonsingular principal selection, regard the two selected axes
of a star as a pair. Such a selection can be partitioned, without
splitting pairs, into nonsingular principal selections with zero
or two singletons each, all in the \emph{same} table. Indeed for a
matching in the Pfaffian expansion, add the pair edges. Its path and
cycle components define a partition of the required type. Among the
partitions with nonzero signed sum of matching terms take one with
as many parts as possible. Set the entries between its parts to zero.
Only partitions refining it survive, and all proper refinements have
zero signed sum individually. This proves nonsingularity of every
diagonal block. Absence of neutrals now forces two singletons in
each part.

Following Lemma~\ref{upper:orderedone}, make a list of groups
satisfying \eqref{upper:forward}, with no probe on the whole table. The final star alone is the terminal. For each earlier
group put the positions \(v_i,t_i\) of that construction in order,
with the more preferred positions later. Use singletons as sources.
For a proposed terminal arm use its column and the hub column as
the two targets. Read every entry between distinct groups or from a
source as \(K(\text{row},\text{column})\), taking the diagonal blocks
of intermediate groups to be zero.

\paragraph{What the comparison tests.}
A success of \eqref{upper:minor} is equivalent, in existence, to a
nonsingular selection using the proposed terminal pair and the two
specified singletons. For the Pfaffian expansion on the latter
selection suppose \(j\) earlier groups are used. In each first-kind
group split its selected space into the part in \(W_A\) and at most
one complement, normalized by \(f_A\). At a second-kind group use its
hub and the chosen arm. Upon summing the internal matching terms,
each used group needs at least two external incidences by absence of
neutrals and parity. Together with the two terminal axes and two
singletons this requires at least \(j+2\) external edges. Each must
use one of at most \(j+2\) complements and singletons by
\eqref{upper:forward}. Hence equality is necessary. Each earlier
group sends out one complement and one active direction, and all
these edges run between the two sides
\[
 \{\text{singletons, complements}\},
 \qquad
 \{\text{active directions, terminal axes}\}.
\]
The active direction after internal summation is \(L_Y f_A\) for
the selection \(Y\) in a first-kind group and the hub in a
second-kind group. This follows by expanding the two remaining
indices of the internal Pfaffian, one paired against \(f_A\).
The result is the determinant between the displayed sides up to a
nonzero factor, with same-group entries zero and the fixed scaled
\(p_A\) usable in place of each normalized complement. The latter
claim follows since their difference is in \(W_A\). This calculation
also covers \(L_Y f_A=0\), in which case the term is zero.

A minor in the comparison uses at most one position of each group
because either the output rows or the input columns agree.
Expansion in the basis \eqref{upper:lex}--\eqref{upper:tri} in both
directions proves the asserted equivalence. More precisely, take the
largest successful support by Lemma~\ref{upper:dag}. Replace the
chosen first-kind inputs simultaneously by their actual witness
responses. In expanding the determinant, any term using a higher
candidate would give a larger successful support if nonzero. The
corresponding output row is the same. Thus only the leading term
remains and the actual choice is nonsingular.

\paragraph{A single success.}
Try terminal arms in decreasing preference. An arm that fails can be
discarded. Indeed any nonsingular selection containing it could be
partitioned as above, and its part containing this arm would give a
success. At the first successful arm take the largest comparison
support. There is no strict improvement for the same two singletons.
A better terminal arm has already failed. In an improved group
the internal response uses only more preferred directions by
\eqref{upper:lex}, or the improvement chooses a more preferred row
in a second-kind group. A newly used group adds a position, and
unchanged groups expand only in their own or higher positions.
Some larger support would have to succeed. This also explains why
the tie break within a level needs no compatibility with the order
at another slot.

For each used star \((h,U)\) with selected arm \(u\), keep only
arms strictly above the level of \(u\). If any remain, install a
fresh hub \(d\) having just a unit contact with \(u\) before
elimination. Give it the opposite color and negative price of \(u\).
Take the Schur complement of the nonsingular selection including
the two singletons. In the residual table a use of the new star with
arm \(u'\) corresponds to using \(h,u'\) in place of \(h,u\).
This follows by expanding at \(d\) before taking the Schur
complement, and works simultaneously in all changed stars. Omitting
a new star keeps its current choice. Thus residual nonsingular
selections correspond to nonsingular weak improvements, with
additional singletons removed as specified. In particular no neutral
is left, by maximality for the same two singletons. Entries between
arms of one star may again be treated as zero in local tests, since
at most one arm is used. Leave these entries intact in the actual
table for subsequent Schur calculations. The terminal itself has
no remaining arms.

\paragraph{Continuation and stopping.}
Repeat until \(G\) successes or until the stars have been exhausted.
When the last group of a list contains several stars, expand just
that group by the same rule to obtain a terminal star. We justify
retaining the rest of the list below. A repeated use of the residual
correspondence takes any putative improvement of the final tuple back
to each earlier tuple. In particular if it requires a discarded
choice, consider its first such loss. The choice was then part of a
nonsingular selection, contrary to the discard test. This argument
applies equally to the other safe deletions proved below. If stopped
at the cap there is no strict improvement with the same singletons,
by absence of neutrals in the residual table.

When only singletons remain, use the rectangular black--white
submatrix and choose a nonsingular minor of size its rank or the
remaining cap, whichever is smaller. This is equivalent to that
many successive successes by ordinary elimination. If we used the
rank, there can be no further nonsingular extension. Even if the
cap was reached, when \(2G\ge\rho\) there are then no singletons
left, since \(|I|\le\rho\).

Finally replace the chosen arms by their actual local flip sets.
By \eqref{upper:levels} maximality of the tuple kills every term
except its nonzero leading term. If a tight physical superset of
these flips existed, expand its responses by \eqref{upper:levels}.
In a slot with extra flips only strictly higher levels occur. Hence
some allowed improvement would be nonsingular, strict whenever the
inclusion is proper, proving both conclusions. A slot first used has
a nonempty final flip set, and a slot with cardinality levels changes
at most as many times as the size of that set. The final sets are
disjoint. Each other slot changes at most once per success. This
proves \eqref{upper:changes}.
\end{proof}

In the upper band we maintain \(Z=B\) before each search.
Both sets are empty initially. Price motions leave both sets
unchanged, and observing every changed pair preserves this invariant
across exchanges.
On committing \(J\), align the marks on \(D\) with \(J\). With the
old and new origins understood, the new ties \((J',S')\) are exactly
the old ties satisfying
\begin{equation}\label{upper:observe}
                S'\subseteq S,\qquad D\subseteq B\dif J'.
\end{equation}
Indeed before observation we may change the origin to a tie and
restrict to \(S'\subseteq S\), by the tight pivot rule. Observation
adds four to slack for each member of \(D\) on which \(J'\) disagrees
with \(J\). Agreement on \(D\) is exactly the second inclusion.
Thus the next search again has no nonempty fixed-singleton tie.
At either stopping condition in part 2, it has no tie decreasing
the remaining singleton set either.

\subsection{Keeping the comparison after elimination}

We prove the reuse assertions needed to implement Proposition~\ref{upper:capped}.
There are two different tables, the alternating table on actual star
axes and the rectangular table of positions. We need the first when
a group is opened and the second during the comparison. In particular
a column used as an intermediate input need not be an actual arm.

\begin{lemma}\label{upper:keep}
After a success one may retain the order and the internal descriptions
of all unused groups still live. A used group of the second kind may
continue in its old position with one new common input. Its old arm
rows that survive keep their relative order. A used group of the first
kind is deleted, except for a subset of its residual stars which can
be appended at the end, in a fresh decomposition. These subsets from
different groups are mutually orthogonal. On the retained live rows
the elimination of rectangular entries adds only later rows, with
the same coefficients as in the successful minor before replacing
ordered inputs by their realizations. Classes of
\eqref{upper:class} persist on surviving members if the copies of
each second-kind input start in one class.
\end{lemma}

\begin{proof}
We include details because an upper arm can be used much later, after
several changes in other groups.

\paragraph{New input in the second kind.}
Suppose row \(u\) of a second-kind group was used. In the comparison
table \emph{before} elimination give each remaining higher arm the
new common input \(d\), with its unit entry only at row \(u\). This
is still strictly triangular. In any new nonsingular minor a position
with this input requires position \(u\). Two such new inputs cannot
be used together, and \(u\) still precludes every earlier copy of the
old input. Expanding at \(d\) gives exactly the old test with common
input \(h\) and the final arm row. Conversely an old use of this
higher arm lifts by inserting \(u\). This operation preserves the
largest support. An additional occurrence of \(u\) is compared only
after the choice of the higher arm. The argument applies to all
these changes at once.

The common-input class contains \(u\) and all the changed positions,
so the change just zeros exterior entries of some of its columns.
These columns are live via \(u\). Every class certificate remains
valid. The chosen minor and its row multipliers are unchanged. We
can therefore apply the post-success assertions of
Lemma~\ref{upper:dag} to this modified table. Delete positions at
ineligible lower or equal levels after elimination.

\paragraph{Higher columns in the first kind.}
Write \(H\) for the square successful minor, \(P_0\) for its rows
and \(Q_0\) for its columns. On a remaining row \(x\) write
\[
                    L_x=A[x,Q_0] H^{-1}.
\]
For a chosen first-kind position \(i\), every more preferred input
\(a_y\) of the same group satisfies
\begin{equation}\label{upper:zero}
           a_y[x]-L_x a_y[P_0]=0
                  \qquad\text{on surviving live rows }x .
\end{equation}
Here a row of the group of \(i\) itself is discarded. It would be
zero since the output rows agree.

To prove this, reason with the uncompressed test for the same
largest support. Process rows backwards, skipping a row only if
there is no success using it with the later decisions fixed.
At a row used, eliminate one target at that row from the other and
take the input of the row as one new target, by expansion along the
row. No earlier column changes since the later row is zero there.
At the group of \(i\), the two target values are the same across
its copies of the output row. Pivot on a nonzero one, leaving a
target \(c\) zero throughout the group and restricted to the prefix
before it. On that prefix, the test of \(a_i,c\) succeeds, and
the test of \(a_y,c\) fails. Indeed the latter success would replace
\(i\) by the preferred \(y\). All earlier positions needed for
these tests are in the prefix, since no two copies can occur.

If \(a_y\) was already dead, all its entries on live rows vanish.
Otherwise both targets of the failed test are live. Treating them
as final columns, Lemma~\ref{upper:dag} gives a set of intermediate
positions of the prefix whose columns, together with \(a_y,c\),
have exterior rank one. In the successful test on \(a_i,c\) the
column \(c\) is consumed. The rank argument after
\eqref{upper:class} makes the exterior rank zero, so no surviving
live row of the prefix touches the updated \(a_y\). Rows fixed later
in the backwards test, including \(i\), are zero in the prefix
columns and in \(a_y\). Eliminating them first has the same effect
on the prefix as the target operations just described. No later
surviving live row can enter the prefix or touch \(a_y\), since it
receives only later rows. This proves \eqref{upper:zero}.

By \eqref{upper:tri} the actual input at \(i\) is a nonzero multiple
of the old one plus a combination of these higher inputs. The new
minor is nonsingular as proved in Proposition~\ref{upper:capped}.
By \eqref{upper:zero}, on each surviving live row the same \(L_x\)
still clears every pivot column. This holds for all first-kind
substitutions together. The retained entries on those rows are thus
unchanged, including zeros to newly dead positions. The live set is
unchanged as well, since its paths persist and no edge leaves it to
a dead position. We can consequently use the surviving classes and
the original backwards row order.

\paragraph{The actual Schur complement.}
In a used first-kind group \(A\) let \(Y\) be the actual internal
selection of the group and write \(w=L_Y f_A\ne0\). The radical of
\(K[Y]\) has dimension two. It is nonzero by absence of neutrals,
and two probes, one of them \(f_A\), can make the form nonsingular.
One radical direction is \(w\) and the other can be taken to be
\(p\) with \(f_A(p)=1\), since \(f_A\) must be nonzero on the
radical. Choose a nonsingular complement \(Z_A\) within \(\ker f_A\)
by subtracting multiples of \(p\). For a used second-kind group use
\(w=h,\ p=u,\ Z_A=0\).

Eliminate the \(Z_A\)'s. They are mutually orthogonal, orthogonal to
the two terminal axes, and orthogonal to all the active spaces of
other groups. Within their own selection they are orthogonal to
\(w,p\). The remaining pivot on the axes
\[
 \mathcal I=(\text{two singletons and the chosen } p\text{'s}),
 \qquad
 \mathcal J=(\text{the }w\text{'s and the two terminal axes})
\]
has the form
\begin{equation}\label{upper:schur}
 \begin{pmatrix}D_0&\widehat H\\-\widehat H\trp&0\end{pmatrix},
 \qquad \widehat H=K[\mathcal I,\mathcal J].
\end{equation}
Here \(\widehat H\) is precisely \(H\) with the realized inputs.
Replacing \(p_A\) by \(p\) changes no such entry, with the diagonal
zero justified by the radical. The inverse has zero
\((\mathcal I,\mathcal I)\) block. In particular two vectors
orthogonal to \(\mathcal J\) retain their pairing under this last
elimination. If the column vector is orthogonal to \(\mathcal J\),
its pairing with any row vector is updated by clearing that row on
\(\mathcal J\) with rows \(\mathcal I\). This is exactly the
rectangular update by \(L_x\) on a retained live row.

\paragraph{Unused groups.}
Let \(K'\) be the residual alternating table before resetting
irrelevant within-star entries. For an unused first-kind group its
active space is orthogonal both to all \(Z_A\)'s and to
\(\mathcal J\). The internal change is therefore zero on the
hyperplane \(W_A\) paired with itself, hence is \(f_A\wedge q\)
for some row \(q\). We use the elementary identities, for any
alternating \(C_0\),
\begin{equation}\label{upper:wedge}
\begin{split}
 L_Y^{C_0+f\wedge q} f&=L_Y^{C_0}f,\\
 \Pf((C_0+f\wedge q)[Y])-\Pf(C_0[Y])&=\pm q L_Y^{C_0}f .
\end{split}
\end{equation}
In the two-probe Pfaffian the change is removed by adding multiples
of the probe axis \(f\) to the other axes. For the second identity
append probes \(f,q\) paired by a unit, and compare expansion at that
unit with its elimination. These arguments use alternating forms
also in characteristic two. Both internal Pfaffians vanish on every
nonempty choice, the new one by the maximality already proved.
Saturation forces \(q\) to vanish on \(W_A\), so the internal table
itself is unchanged.

The unused \(W_A\)'s, including the second-kind hub lines, stay
mutually orthogonal. New second-kind hubs \(d\) have the same
orthogonality, since before elimination they touched only the chosen
\(u\). Hence pairings from singleton and complement rows to all
these spaces are given by the rectangular update. This applies
also to an input originally unreachable but in a group with some
live positions. It was zero on live rows, including the pivot rows,
and stays zero there. Thus among retained groups
\eqref{upper:forward} holds, and all retained rows annihilate the
active spaces of groups with no live position. A surviving second-kind
star may be used again in its old position. Using the old hub column
for this purpose would incorrectly give zero everywhere.

\paragraph{Remainder of a used first-kind group.}
Fix such a group \(A\), suppressing its index on \(p,w,Y\).
Let \(R_A\) be the coordinates of its residual stars including any
new hubs. For this calculation include those hubs already in \(K\),
each with its one contact as prescribed, and extend \(f_A\) by zero
there. Put
\[
       d_A=K[R_A,w].
\]
Here \(d_A\) is a probe, distinct from an individual fresh hub \(d\).
Lift each remaining axis by subtracting a multiple of \(p\) to kill
\(f_A\), and then adding a vector of \(Z_A\) to make it orthogonal
to \(Z_A\). Denote the lifted list by \(\widehat R_A\). Adding pivot
axes does not change the final Schur complement. The lifts of
different groups are mutually orthogonal and orthogonal to all unused
active spaces, and to the fresh second-kind hubs. The only contact
of these lifts with \(\mathcal J\) is \(d_A\) at \(w\), by
\eqref{upper:forward} and the radical property. In particular
\[
        K'[R_A]=C_A+d_A\wedge q_A,\qquad C_A=K[\widehat R_A],
\]
for some \(q_A\), since the change vanishes on
\(\ker d_A\times\ker d_A\) by \eqref{upper:schur}. When \(d_A=0\)
there is no change.

Apply Lemma~\ref{lem:source} in \(K'[R_A]\) with probe \(d_A\).
Its reached active spaces and its full unreached part lie in
\(\ker d_A\). Therefore all of these spaces are orthogonal in the
new table to their counterparts for other used groups and to all
the active spaces just retained or declared dead. Within one group
the orthogonality between different reached active spaces and
between these and the unreached part follows from that lemma.
It remains to prove that every retained live row annihilates the
reached active spaces as well.

Lift such a row, first clearing all \(Z_A\)'s and then subtracting
rows \(\mathcal I\) (already cleared on the \(Z_A\)'s) with coefficients
\(L_x\) to annihilate \(\mathcal J\). Call the resulting row \(x\)
and let \(e\) be its old pairing with all axes of \(A\), including
fresh hubs. Then
\begin{equation}\label{upper:outside}
 e(w)=0,\qquad e L_{Y\cup X}^{K} f_A=0
        \quad \text{for every nonempty residual choice }X
                 \text{ in }R_A .
\end{equation}
The first equality is the clearing at \(w\). For the second,
the Pfaffian on \(Y\cup X\) is zero by expansion at the fresh hubs
and absence of neutrals before the success. Thus the response lies
in the radical on that choice. Components of \(x\) supported on
the group's own \(Y\) make no contribution. The remaining components
have zero pairing with the fresh hubs, so one may again expand at
these hubs. This leaves a test on a choice strictly preferred to
\(Y\). Its response is in the span of higher inputs by
\eqref{upper:lex}. On those inputs the components of \(x\) outside
the group give exactly the cleared row of \eqref{upper:zero}. Indeed
changing another group's complement by an active vector, or clearing
its \(Z\)-space, makes no difference, and the rectangular table uses
zeros in the group's own block. This proves \eqref{upper:outside}.

Subtract \(e(p)f_A\) from \(e\), without changing
\eqref{upper:outside}. The test is now zero on \(Y\) since it was
zero on \(Z_A\) and \(w\). In the two-probe Pfaffian for
\(Y\cup X\) use the lifted \(X\) and eliminate \(Z_A\) and the unit
pair \(f_A,p\). The two remaining probes are \(w\) and the modified
test, with zero mutual contact. They read \(d_A\) up to sign and
\(K[x,\widehat R_A]\) on the remaining axes. Therefore
\[
     0=K[x,\widehat R_A] L_X^{C_A}d_A
      =K[x,\widehat R_A] L_X^{K'}d_A ,
\]
by \eqref{upper:wedge}. These responses span the reached active
spaces, and their lifts are orthogonal to \(\mathcal J\), as is
\(x\). Thus their pairings in the final Schur complement are zero
as claimed.

\paragraph{Deleting and appending.}
Collect the dead groups and the reached groups just found. Their
active spaces are mutually orthogonal and orthogonal to everything
outside the collection, including the remaining singletons.
Every selection within a group intersects its active space in
codimension at most one, measured in the selected space. Consequently
no nonsingular selection can meet this collection. To see this, take
the radical in each such nonempty intersection. If its codimension
in the selection is one, the intersection is odd dimensional.
Otherwise absence of neutrals gives a nonzero radical as well.
Their direct sum is orthogonal to all the intersections and to the
exterior. Nonsingularity would force it to pair bijectively with
the missing complements, since there are at most as many of these
as radical dimensions. Eliminating the nonsingular parts of the
intersections then shows that the selected part in the collection
alone is nonsingular, a neutral.

Among the new remainders, keep the unreached stars. They are
orthogonal to all retained active spaces and, across groups,
orthogonal to one another. Append their decompositions independently,
keeping a last single star as an intermediate group of the second
kind when more groups follow. Earlier nonlive input positions in
a retained group may be omitted only for its current intermediate
role. Its full internal table is available when that group becomes
last. This completes the proof.
\end{proof}

\subsection{Size of all preparations}\label{upper:volume}

Initially let there be \(O(N)\) axes and \(O(\rho)\) black axes,
and \(O(\rho)\) stars other than one-pair slots. In the application
the last bound holds because each nontrivial component contains a
black pair. In any current table these bounds continue to hold.
An elimination of \(j\) stars and two singletons consumes \(j+1\)
axes of each color and adds at most \(j\) axes.

The total size of the groups prepared, apart from repeated new
common inputs in the second kind, is \(\widetilde O(N)\), with
\(\widetilde O(\rho)\) black coordinates. Here and below we can
prepare, at the creation of a list, the decompositions for successive
openings on the assumption that all subsequent tests fail. To verify
the bounds, follow one star. On entering a group with several stars
its ambient size is at most half the size of the set being split,
by the smaller-child rule of Lemma~\ref{upper:orderedone}. This
also applies when passing to an unreached part on that child. If
the group is later opened or used, the same halving applies to the
next group with several stars containing it. Replacing a hub while
removing at least one arm does not increase the size. This counts
each original arm and each persistent or replaced hub in such groups
only logarithmically often. For the black count, each ordinary
one-pair slot retains its color until used, and we may count a black
hub for every other slot. Tentative preparations later abandoned
cost at most another logarithmic factor, by the same argument
inside each prepared set.

A single-star group of the first kind has no remainder after use.
If there are several arms then saturation requires \(f_A(h)\ne0\).
The coefficient of the selected arm \(u\) in \(w\) is nonzero, so
\(d_A\) is nonzero on the fresh hub. The star is reached and deleted.
A second-kind group continues in place using only one fresh common
input each time, and can never enter a group of several stars
thereafter. These fresh inputs cost \(O(z_*)\) names, of which at
most \(O(z_*)\) are black. For a final star its hub column is one
name across all its consecutive tests.

On a group of size \(p\) with \(b'\) black axes, the split tree, the
ordered directions, and recovery of the one selected witness when
used cost \(\widetilde O(p(1+b'))\) by Lemmas~\ref{upper:split}
and \ref{upper:orderedone}. Thus the preparation and tracing on
available internal tables cost \(\widetilde O(N\rho)\) altogether.
Applying the circuits to every row of an available external table
would cost \(\widetilde O(\rho p+Nb')\) per group. Black outputs
need only be read by white rows and vice versa. Below, we account
separately for obtaining current entries and maintaining comparison
records through changes.

There is one final computation independent of these records.
For \(u>0\) remaining successes when the stars are gone, split
the singleton rectangle into groups of \(u\) rows. Select a basis
truncated to \(u\) rows from each, merge adjacent lists in pairs
and truncate again until one list remains. Each node either spans
all rows below it or has \(u\) independent rows. With at most \(2u\)
rows against \(O(\rho)\) columns this costs \(\soft\rho u^{5/4}\)
per node by Lemma~\ref{lem:elimination}, or by merging column bases
in blocks of size \(u\) with square cost \(\soft u^{9/4}\).
Find matching independent columns for the last list in the same
way. Total cost is \(\soft\rho^2 u^{1/4}\), within
\(\soft N\rho\sqrt G\). For \(u=0\) we do no rank computation.

\section{Batched comparison in a wide table}\label{upper:batch}

A comparison can inspect an entire column for each intermediate row
it visits. Repeating this after every success would lose a power of
the height. We give the schedule of reads here. The next section
implements the reads by rectangular products, both for the comparison
table and for the alternating table.

\subsection{The requests to be supplied}

Call the interval from one success to the next a \emph{round},
including the initial and final intervals. Throughout a round use
the live rows of a fixed numerical table. New tests can be introduced
progressively as follows. Provisionally assume that all tests fail.
When groups are removed at the end of the list and smaller groups
become available, append the new positions in order of appearance.
Keep the old positions for the rest of this round only. Set contacts
between noncoexisting positions to zero, and let each terminal test
have entries only on the positions present at its test. This is one
fixed strictly triangular table. Indeed a removed row has zero
entries to all remaining positions, since removal is from the end.
Its entries to future positions are zero by definition. In a test
after removal, no removed row can be used, as the last such chosen
row would be zero on the chosen columns. Future rows are zero on
all old columns. Old and current tests consequently give the same
largest supports in this fixed table as in their actual lists.
Only the prefix through the first success is committed. In the
next round, delete removed and dead rows and columns. Restricting
a class to remaining positions and restricting the table to those
same rows and columns preserves exterior rank at most one.

Each row and column has a color. Only opposite colors have nonzero
entries. We count distinct \emph{names} of columns, meaning numerical
columns stored once in a given round, as well as positions.
Two copies of a second-kind input belong to the same class from the
start and use a single name, placed at the earliest copy. If copies
lie in a later block than this name, their inputs are zero throughout
that later block. Indeed the copies are consecutive, and all
contacts within the group vanish. Charge the input to the block
of the first surviving copy only. Their output rows are separate.
When a fresh hub
\(d\) replaces the input, give it a fresh name and compute its current
column once. A terminal hub likewise uses just one name across the
consecutive tests of that star. Equal names are used only for
identical entries, in particular with the same coexistence intervals.

There is another replication that would cause a difficulty if counted
literally. In a first-kind group the common output \(p_A\) may be
black with many copies. In this case make the rows of these positions
white, with just a unit entry in a new black column immediately after
the group. At this extra position take the actual black output row
\(p_A\).
 In a successful minor any use of the group forces
this extra position and conversely, with exactly one of the original
positions. Expanding at the unit gives the old determinant up to
sign. The position deciding whether a group is used precedes its
internal choices in the backwards comparison. The order of supports
is preserved. Without using the group, elimination preserves the
unit entries, since the pivot rows and columns have zero entries
there. When used, all other copies have zero row after elimination
and are deleted. The numerical Schur update on other positions is the
old one, by the same unit elimination. This construction adds at most
one pivot per group used. It gives a triangular graph to which
Lemma~\ref{upper:dag} applies, including for the row order after a
success. For the interpretation on actual axes one may eliminate the
extra units first and use Lemma~\ref{upper:keep}.

We state bounds for a stretch of at most \(G+1\) rounds in which
total positions, new names and tests, counting their actual first
appearance, are \(\widetilde O(N)\), and black rows and new black
names are \(\widetilde O(\rho)\). There are \(O(\rho)\) sources.
The total number \(K_*\) of intermediate pivots in the stretch is
\(\widetilde O(\rho)\). We will split longer stretches just after
successes. We include polylogarithms of \(N+2\) in
\(\widetilde O\). Take a parameter \(L\ge1\), with \(GL^2\le\rho\),
and put
\begin{equation}\label{upper:widths}
 w_D=D/L,\quad B_D=D/(GL),\quad M_D=D/(GL^2)
                      \qquad (D=N,\rho).
\end{equation}
Round widths up as needed. Split intermediate positions into
\(\widetilde O(L)\) consecutive blocks with bounds \(O(w_N)\) on
positions and \(O(w_\rho)\) on black rows and distinct black columns.
One can cut whenever any bound is reached. The block partition may
change at a round boundary. We write \(H\) for the current block
and \(P\) for the prefix of all rows before \(H\), including the
sources. This use of \(P\) is local to the comparison. A diagonal
entry request means a request in the rectangle of rows and columns
of one block, even when the two indices differ.

\begin{lemma}[Schedule of reads]\label{upper:schedule}
Suppose the live positions and last nonzero live row of each column
are known at the start of a round, and the numerical effects of
successes are supplied separately. The largest successful supports
and failures of the ordered tests can be obtained with
\(\widetilde O(N\rho)\) elementary operations plus the following
requests over the whole stretch.
\begin{enumerate}
\item At most \(\widetilde O(GL^2)\) batches, each for at most
\(M_\rho\) full black columns or \(M_N\) full white columns.
A column need only be returned on opposite-color rows.
\item At most \(\widetilde O(N\rho)\) diagonal entries, requested
individually on live rows.
\item At most \(O(K_*+G)\) further full columns, requested
individually on the successful supports or for the two targets of a
success.
\end{enumerate}
This includes determining the live rows and last nonzeros of
positions appended within a round once their initial columns have
been supplied in the batches.
\end{lemma}

Three counts will be important. Reaching a white row with a black
input column does not automatically justify reading that column.
A comparison passed through many blocks must not create a fresh copy
of the column in each block. Finally, a subtraction of two black
columns on their full common prefix costs as much as \(N\), whereas
on the block alone it costs at most \(O(w_N)\). We prove the requisite
bounds separately.

\subsection{Two procedures for one block}

Here and in the proof of Lemma~\ref{upper:schedule}, an
\emph{ordinary} name at a block is an unaltered intermediate column
with its own position in \(P\) or \(H\). The other incoming names are
called \emph{general}. These include columns restricted from a later
block. Put the general names after all ordinary positions, in order
of first appearance, without rows of their own. A repeated name
uses just one such position. Source unit columns are not used for
class mergers in this algorithm. When only source rows remain, use
the direct two-column test by backwards greedy row selection.

At the start of a round we have the classes already proved, restricted
to each prefix as needed. They restrict since the later rows removed
in a restriction are zero on every retained ordinary column. Call the
earliest position of such an initial class its \emph{old first}.
We shall merge classes during tests. For a test of a position we
always use its column as a temporary final column. Distinguish two
numerical values of a temporary column even if they are produced
using the same storage.

Two procedures, A and B, run in this order at \(H\). Each processes
a stream of comparisons. Locally they proceed on the assumption
that all lower requests fail. For now consider the part on which
the assumptions are true, up to and including descent to the first
success. A and B keep separate merger histories. A uses only entries
on \(H\) and the fact that a specified column is live. B can use
prefix entries called for by A. We shall schedule the intervening
reads later.

\paragraph{Procedure A.}
In comparing two incoming positions, use the earliest positions of
their current classes, reporting failure if the classes agree.
Write \(a\) for the later and \(b\) for the earlier column, and
\(a'\) for \(a\) masked on the rows of the class of \(b\)
\emph{in \(H\) only}. Masking just these rows is allowed by
compression in Lemma~\ref{upper:dag}. A nonzero minor using the
target of that class needs all its selected internal rows in the
expansion on the class, so the other target can be modified there
at will. The earlier column \(b\) vanishes on the class rows of
\(a\) already. If the rank on \(H\) of \([a'\ b]\) is at most one,
A records a leaf and assumes the two classes merge. For rank two
let \(i\) be the last row touched in \(H\). Use \eqref{upper:branch}
in the following form.
\begin{itemize}
\item If \(b_i=0\), the two children in order are
\((a_i^{\rm in},b)\) and \((a_i^{\rm in},a)\), where
\(a_i^{\rm in}\) denotes the input of row \(i\). Upon failure of
the first, remask \(a\) against the class now containing \(i,b\).
\item If \(b_i\ne0\), put
\[
                  d=a'-(a'_i/b_i)b .
\]
The children are \((a_i^{\rm in},d)\), then
\((a_i^{\rm in},b)\). Pass the later position of \(a\) temporarily
to \(d\), holding its original class aside. The latter has no row
at or before \(i\) since \(i\) is earlier than both representatives.
The class of \(b\) likewise cannot be touched by the first child.
\end{itemize}
Here \(d\) is nonzero already on \(H\), vanishing from \(i\) on.

In both cases the first child tests precisely the successes using
\(i\). The second, after the first fails, compares with the class
containing \(i\) and the other target of the first child. In
particular it uses that class's current representative. Failure of
both children merges the two original classes together with \(i\).
Column operations are restricted to the current test and its
descendants. Send the entry, children and exit records to B in this
order, specifying the ordinary columns used. At rank two both
representatives are in \(H\) or later, so a temporary mask on the
block is the full class mask then needed. The computations after a
rank-one leaf need no further information from \(P\) for A to
continue.

\paragraph{Procedure B.}
B keeps, when available for a class, a nonzero column in the class
supported on \(P\), its \emph{prefix representative}. Every
ordinary name in \(P\) is already such a representative. Use these
representatives first, before the masking in A. Whenever one is
used, the block rank is at most one, so B can skip the entire
prospective subtree of A. Without such a substitution, B follows
A, including the first positions A has used. If B already knows the
two targets to be in one class it can stop that comparison
immediately. A temporary transformed target and its original are
kept distinct until the appropriate failures have been proved.

At rank zero send the comparison to \(P\) if both columns are
nonzero. At rank one let \(x_H\ne0\), with the other column \(y\),
and set \(d=y-\lambda x\) so that \(d_H=0\). If \(d=0\) the test
fails immediately. Otherwise proceed as follows.
\begin{enumerate}
\item Visit the rows of \(H\) touched by \(x\), last first.
At row \(i\) compare its input with \(d\). Use a known prefix
representative if there is one, and otherwise start at the
old first of its class at the start of the round. In the latter
case descend recursively through \(H\) in the same order. Every
step goes to a strictly earlier row. If a comparison succeeds,
append the row used to enter it. On failure the position joins
the class of \(d\). Its row in \(x\) can be masked and the visit
continues. A position already known to be in that class is skipped.
\item After visiting all such rows compare \(x|_P,d\) on \(P\).
Omit this request if \(x|_P=0\). On failure \(x\) joins the class
of \(d\).
\end{enumerate}

This is depth-first search with a fixed second column \(d\).
A send to \(P\) is a comparison of two temporary final columns
extended by zero on \(H\). A certificate returned for them holds
on the larger table, since positions in \(P\) have zero entries
on \(H\). On ascent the omitted entries of \(x\) are on rows in
the class just proved, so exterior rank is still at most one.
If \(x|_P=0\), the same conclusion follows directly. This proves
the failure assertions, including the case that a masked column
vanishes. Expansion at each visited row and compression prove
that the first success gives the largest support, with the internal
paths restored by the rule of Lemma~\ref{upper:dag}. In particular
when \(d\) is compressed the comparison still uses that rule even
if the class has positions on both sides of the cut.

To determine \(d=0\) at a rank-one entrance one needs prefix values
of the columns in the record of A. On the other hand the new prefix
values of ordinary columns first visited during the depth-first
search are needed only for their final \(x|_P\) request. Whether or
not that request is empty, the assumed failure puts the position in
the class of \(d\), with a prefix representative. Thus these reads
can be delayed until B sends its records. Keep also a partition
using just previous failures among sent names on \(P\). Omit any
request whose endpoints are already joined in that partition.
For a delayed request make the decision to send after testing
nonzeroness and consulting this partition in the prescribed order.
Use previously issued representatives in preference to creating new
names.

\paragraph{Why skipping a subtree preserves the history.}
Suppose a failed test by another route has already put both targets
of a rank-two branch of A in one class \(C\). Join to it all the
classes used for replacement at that branch. Then \(i\) must be
internal to \(C\). Otherwise the linear combination zero at \(i\)
is zero on the whole exterior, by the nonzero exterior row \(i\).
It is nonzero in \(H\) at an earlier row \(j\), so \(j\) belongs
to \(C\). The earliest intermediate column of \(C\) has a nonzero
exterior entry and vanishes on row \(i\), contradicting rank one.
The mask used at the branch changes only internal entries of \(C\)
and makes no difference to this argument.
 Both child targets can
therefore be put in \(C\), including a transformed target, and the
argument repeats. Thus all of A's mergers in a skipped subtree are
justified on failure of the shortcut. On success the skipped work
will be counted as advance reading. No new rank-two branch needs to
be computed by B.

\subsection{What passes from one block to the preceding block}

We give counts for a round and a cut \(P,H\). They apply also to a
prefix of the stream stopped in the middle of the last comparison.
Call an ordinary column at \(H\) \emph{opened} when we first require
more than the last-live-row index, either inspecting its block entries
or ordering its prefix values. A name for an earlier ordinary column
in \(P\) can simply be passed unchanged as a position, since it
vanishes on \(H\) and is nonzero on \(P\). It is considered for
opening only in its own block. We give the precise rule for opening
a black column below.

\paragraph{One name sent per input.}
Give one token to each incoming general name and one to each old
first needed in its own block. For an ordinary column, require it
to be opened before issuing a general name from it. A token may
issue at most one distinct name in nonempty comparisons sent to
\(P\). The color does not change. In fact a subtraction with nonzero
coefficient occurs only for columns nonzero at a common row. We
keep a name on restriction or zero-coefficient subtraction and give
the result of a genuine subtraction a separate name. Masking in
\(H\) does not change prefix entries. A class replacement reuses
the representative's name.

Here is the induction proving the one-name bound.
\begin{itemize}
\item At rank zero the two tokens supply their prefix names or
reuse known representatives. At rank one with \(d=0\) neither token
is issued anew. If \(d\ne0\), it uses the token of \(y\), unless
it is already a representative. The column \(x|_P\) can use the
token of \(x\) once. The same holds at the last exit from each
ordinary column visited in the search. After the assumed failures
all these positions have prefix representatives. The active
recursion path cannot return to an unfinished ordinary column
because it goes strictly backwards.

\item At a branch with \(b_i\ne0\), \(d\) takes the token of
\(a\) temporarily. The original class is out of reach of both
children. The token of \(b\) is held for the second child. At a
branch with \(b_i=0\) the first child uses \(b\), the second uses
\(a\). In either case the two children refer to position \(i\)
with the same token, using any prefix representative acquired in
the first child. On failure of both, the original classes join the
class of \(i\) and inherit any representative obtained. If B
shortcuts the branch, the previous case applies instead.
\item A masking operation can occur only after B has checked for a
prefix representative. A name issued from the masked column gives
a representative for the original class on return from a failed
test. While the masked column is in use the later original name is
unneeded by the preceding positions. Truncating it without a
subtraction needs no new prefix name.
\end{itemize}
These rules also show that an incoming general name no longer first
in A is never needed independently. An old first of an ordinary
class can be needed later in B's search, in which case the same
token and any representative already acquired are used. For counts
over many blocks, a token for an ordinary position is introduced
only in the block of that position. A position name merely passing
through later blocks is not counted again as a new general name.

\paragraph{Subtractions on full prefixes.}
The preceding bound by itself could still charge for the same long
column at each cut. We prove a stronger bound for the subtractions
B actually makes on full prefixes, as distinct from A's tests on
\(H\). Consider black tokens only, or all tokens. In the list
entering \(H\) write \(m_H\) for the number of distinct general
names counted and \(b_H\) for the number of comparisons in which
both ends are such general names, both appearing for the first time
in this list. An earlier occurrence with either color counts as an
appearance. Define \(m_P,b_P\) on the list sent to \(P\), after
omitting empty and redundant requests. Write \(D_H\) for the number
of ordinary tokens of the counted kind opened in \(H\) and \(u_H\)
for the number of genuine subtractions of the counted kind extended
to the prefix by B. We claim
\begin{equation}\label{upper:tokens}
  \ell_H=m_H+D_H-m_P\ge0,\qquad
  b_P+u_H\ \le\ b_H+4D_H+2\ell_H+O(1).
\end{equation}
The first inequality follows from the tokens. In particular at most
\(\ell_H\) tokens can be lost without ever issuing a name.

First count events using just two general tokens. Per incoming
comparison at most one such event contributes to \(b_P+u_H\).
Indeed, a child of a rank-two branch always has an ordinary
position \(i\) or a representative at or before it in A. A depth-first
search introduces only ordinary positions and known representatives.
Two general tokens can therefore be subtracted only at the entrance,
both being firsts of A with no prefix representative in B.
If the entrance rank is one and \(d\ne0\) is a new prefix
representative, it occurs in a nonempty outgoing comparison before
\((x|_P,d)\). To see this, follow the nonzero rows of \(x_H\)
backwards. Each visited input is live and supported strictly
earlier, so one must reach an existing prefix representative or
an ordinary column with nonzero prefix. If a request is omitted by
known connectivity, \(d\) was already represented. Hence when a
subtraction took place at this entrance, these two tokens cannot
also give a first appearance together on output. With \(d=0\)
there is no output. At rank two the token of the transformed later
column is used by the first child. If issued there it is already
seen by the time the second child uses the other token, and if
unissued it is replaced by an ordinary first or an existing prefix
representative. With no subtraction, the two tokens can give at
most one joint first appearance.

A prefix representative of general origin from a previous completed
entrance is already issued. Indeed at rank zero the comparison itself
issues it, and at rank one the backwards argument just given applies.
An unissued ordinary representative is counted separately. It follows
that a general-only event either counts towards \(b_H\) or uses a
previously seen class whose first is general in A with no prefix
representative in B. Such a class has no ordinary position. Every
completed entrance contributing to its formation without introducing
an ordinary position or a prefix representative must have failed
by proportionality on the entire prefix and block. A branch would
have added \(i\), even if bypassed in B. Rank zero or rank one with
\(d\ne0\) would have given a prefix representative. There is no
internal mask in a class with no ordinary position. In particular
all its general names then have the same color.

Reserve one unused lost token for each such previously seen class.
When the class first forms, its later name loses first place without
being issued. It can never be requested on its own again, since it
has no row. When a general-only event uses an old class, charge
it to the reserve. If the merged class still needs a reserve,
another first has just been lost by proportionality without being
issued.
 Comparisons with identical names have been omitted
at issuance. Thus the bound for general-only events is
\(b_H+\ell_H\), allowing a constant extra for a final unfinished
entrance.

For a genuine subtraction involving an ordinary token the earlier
first \(b\) is an opened position in \(H\), since general positions
are later and an ordinary position in \(P\) has zero block.
At a rank-two branch \(i\) precedes \(b\), and \(b\) is held out
of the first child. In the second it is the later position and
upon failure loses first place. Thus the \emph{earlier} ordinary
token can pay for at most one such branch, including pending
branches in a prefix of the traversal. It may reappear on the
later side in the second child, so we pay separately for leaves.
At rank one with \(d\ne0\), the ordinary token gets a prefix
representative and pays at most once in this role. At rank one
with \(d=0\), charge the later token, which loses first place
without being issued. If it is ordinary there are at most \(D_H\)
such losses, and if general at most \(\ell_H\). The same applies
to a transformed token carried down a sequence of first children.
Finally output comparisons with two new names including an ordinary
token of \(H\) account for at most \(D_H\). This gives
\eqref{upper:tokens}.

If \(E\) counts the general terminal names at the entrance to the
last block, summing from that block to the first gives
\begin{equation}\label{upper:subtract}
 \sum_H\ell_H\le E+\sum_H D_H,\qquad
 \sum_H u_H=O\left(E+\sum_H D_H+\#\{\text{blocks}\}\right).
\end{equation}
These sums are for true failures and the path down to the first
success. The extra work done on assumptions past that success is
controlled separately below.

\subsection{Charging actual comparisons}

We next bound the distinct old firsts encountered in a round,
summed over rounds. The count is for the entire list of blocks
together. A name for an unchanged ordinary position in an earlier
block, even if used often as a prefix representative, is charged
only at its first use in this round. Read columns once and store
them within the round.

\paragraph{Opening rule.}
White columns may be opened at first use in their block. For a black
old first \(c\) in \(H\) avoid opening it until one of the following
operations. While unopened use just the position and its last
nonzero live row.
\begin{enumerate}
\item A may open \(c\) against an earlier first, or against a
different black column. Otherwise the opposite column is later and
white, so the mask is only on that white column. The two supports
are disjoint. A knows the rank on \(H\) from nonzeroness and knows
the last row from the two last indices. If \(c\) supplies the
branch row \(i\), open it. If the other column does, \(c\) passes
unchanged to the first child.
\item At rank at most one in B, first substitute prefix representatives
and check for a known merger. Open \(c\) against a different black
column if needed. With a white partner, \(c_H=0\) makes \(c\) a
nonzero prefix representative usable by name. If \(c_H\ne0\), the
other column must vanish on the block. If that column is zero
stop without opening \(c\). Otherwise open \(c\) when descending
through its nonzero block. The same rule applies when first reaching
\(c\) during a depth-first visit.
\item When \(c_H=0\) and \(c\) has remained unopened, open it for
sending only if the other prefix column is nonzero and a comparison
is actually to be sent. Check identical names and known connectivity
first. If a white column is awaiting its prefix test, order that
white read first.
\end{enumerate}
An unopened \(c\) thus neither changes value nor gives rise to a
different name. A black input shared among several positions has
one first. In particular, meeting a copy of the same column never
counts as meeting a different black column.

\paragraph{Failed tests.}
Take all failures of terminal tests up to the success. Join the
intersecting class certificates on the fixed table, attaching
temporary final columns for distinct numerical targets as needed.
Every old first used in any such test belongs to the resulting
class of that test's two live targets. If a terminal column is zero
on live rows the test is rejected before any descent. To prove the
assertion, induct through the branches. Two child failures bring
\(i\) into the class, also for a skipped subtree as proved above.
In a rank-one search with \(d\ne0\) all visited positions join
\(d\), even when the last prefix test of a visited position was empty.
With \(d=0\) there was no visit.
 The prefix proof extends by zero
on later rows, and a restoration joins the classes of the original
names as soon as failure justifies it. If a name is used again
in a later failed test, the earlier certificate joins this one
through the common name. It is enough to consider this sequential
order of tests, even if a cache was filled earlier during advance
reading.

Consequently the total number of old firsts used on these failures
is bounded by the total number of lost firsts plus the number of
terminal names, since at most one old first survives per joined
class. For black firsts we need a bound in terms of \emph{black}
terminal names. A class losing a black first can pay for it. If
there are \(j\ge2\) old black firsts in the class, the loss of
at least \(j-1\) pays for all of them within a factor two. It
suffices to exclude the following case. A class has just one old
black first \(c\), it is still first, and every root terminal of
this class is white, yet \(c\) was opened.

Consider its first opening in the sequential order. A different
black column in this joined class would require a black terminal,
another old black first, or a black name already issued by opening
one of these or \(c\) itself. This is impossible by the color rule
for tokens. Meeting an earlier first contradicts the fact that \(c\)
remains first. If \(c\) supplied a branch row or started a visit in
a nonzero block, a row \(i\) earlier than \(c\) would have joined
the class. In the only remaining case \(c|_P\) and a nonzero white
column supported on \(P\) enter the class. Every row of \(P\)
is exterior because \(c\) is first in \(H\) and in the joined
class. The two disjoint nonempty supports on \(P\) give exterior
rank at least two. This rules out the case.

\paragraph{The successful path.}
When row \(i\) leads to a successful first child, or to a successful
visit during the depth-first search, it is a pivot upon return.
When the second child succeeds, the first has failed and the success
uses a target in the class of \(i\). In the latter case all remaining
positions of that class die by the exterior rank calculation of
Lemma~\ref{upper:dag}. Every failed side subtree of this path has
its positions in such a consumed class, either the class of \(i\)
or that of the fixed \(d\) in the depth-first search.

These charges persist through ascent. When adding a later row as
pivot, elimination there leaves the columns through its position
unchanged. The earlier subproblem keeps its elimination, and
live rows farther back cannot enter it. When restoring a class
representative, compression preserves exterior elimination and
uses or kills the internal positions. Use the whole class already
proved at this point, including the old classes. These two operations
cover restoration of masked entries too. In particular, if \(i\)
is subsequently removed from the pivot set during restoration,
its old class is contained in a used or killed class. We have
therefore charged each new old first of the successful path either
to a final pivot \(i\), at most one per such \(i\), or to that
old first itself being used or dying. We need not assume that use
of an \emph{intermediate} pivot kills every member of its class.
For a black opening charge only a final pivot or the removal of
an actual black first. The removal of a white position alone would
not pay this cost. Any change of first due to an earlier failure
uses an old first already encountered, and new firsts in a passage
to the prefix arise only at terminals or by actual visits to
intermediate rows.

\paragraph{The potential across rounds.}
Joining classes never increases their number, and a class stays
together on its remaining positions. For the black count use the
number of classes with a black ordinary first, ignoring the
temporary columns. In a class with a white first, all black columns
vanish on exterior rows, by proportionality and disjoint supports.
If no intermediate row of the class is used as pivot, the pivot
rows are exterior and the black columns keep these exterior zeros
under elimination. Deleting dead or removed positions or zero rows
of duplicate outputs cannot then make the surviving first black.
It would have to be reached from an earlier exterior row. Thus a
white-to-black change is paid by an intermediate pivot in the
class. Replacing one black first by another has no net cost in
this potential. A new common input or a new position pays for
itself as a new name. This argument concerns the actual retained
intermediate classes only, after dropping temporary targets.
It applies to the unit positions as well. In the second-kind
modification before elimination, a new hub initially has only its
unit inside the class, and its use is in any event counted by a
pivot.

It follows that total losses of black firsts by merger are bounded
by the initial and added black names plus \(K_*\). A black input
common to several positions disappears as one name when dead,
replaced or removed together with the group. This gives on the
actual prefixes, over the stretch, the bounds
\begin{equation}\label{upper:actual}
 \#\{\text{old firsts used}\}=\widetilde O(N),\qquad
 \#\{\text{black old firsts opened}\}=\widetilde O(\rho).
\end{equation}
The proof also bounds the extra branches of A. Mark every rank-two
branch except the first in each incoming comparison at \(H\).
At a marked branch there is at least one ordinary first \(r\), in
\(H\) by rank two. If there are two, take the earlier one. If
row \(i\) does not touch its column, the first child compares \(i\)
and \(r\), in distinct classes by the mask. Otherwise the second
child compares them, and \(i<r\), so the first child cannot have
used the class of \(r\). In either case one child compares distinct
ordinary classes, with later first in \(H\). On failure this later
first is lost precisely on closing that child. Its own later class
cannot be reached inside the child, since all rows in the child
are earlier than that first. This pays for each such marked branch
separately, including those justified by a shortcut failure which
can be expanded in A's order. On the successful path the branch
row is used or dies. The same row cannot be charged in different
blocks, and the branch rows on the path go strictly backwards.
Hence the marked branches in all blocks together are
\(\widetilde O(N)\) on the actual prefixes.

\subsection{The cost inside a block}

We describe the local implementation even for a provisionally
computed prefix. Let \(t\) count black general names received and
ordinary black names opened in this block during the round.
An ordinary position in \(P\) referenced just by name does not
count towards \(t\).

\paragraph{Testing rank on the block.}
A needs a genuine subtraction of two black columns only when the
last touched row is nonzero in both. Include the subtractions made
to decide the rank, even when it is one. At most \(O(t)\) such
subtractions occur. To see this, mark the firsts carrying the
\(t\) counted names. At a branch transfer the later mark to a
temporary column if one is made.
 At a subtraction branch \(i<b<a\)
in position order. The later first in the first child carries
the mark of \(a\), the later first in the second carries the mark
of \(b\), held aside during the first. At any other branch the
mark of the later first, if present, passes as later first to one
child. Failure at a leaf loses the later mark if present.

For a formal count close an unfinished comparison as a failure
without expanding the remaining children. At a pending branch
include a second child closed immediately if necessary. No
additional subtraction is counted in these closures. If \(h\)
subtractions occur in a subtree and \(s\) counted marks are lost,
then
\[
   h\le 2s-\mathbf1_{\{\text{later first at entry is marked}\}} .
\]
This holds for the leaves, and at a subtraction branch the second
child's indicator pays for the subtraction at the parent. In the
other branches the later indicator passes to a child. A child
carrying that later first compares distinct classes, since it was
held out of the other child or has temporary rank later than \(i\).
This proves the bound also for a stopped stream.

On creating a numerical black column or a black difference, inspect
its \(O(w_N)\) block entries and store the nonzero row indices in
an interval tree. At each node store the last such row and the
last such row in a different A-class from it. This suffices to find
the last row excluding one specified class, also below an index
bound, by combining logarithmically many nodes. Keep lists linking
each row to all its occurrences. On class merger change the class
numbers of the smaller class, maintaining the first independently.
Each row changes number at most logarithmically often, so the cost
of maintaining the trees is within a polylogarithmic factor of
their total initial size. A held-out class does not need to be
split. The temporary name is a separate position without a row,
and neither child reads the held-out rows.

If \(b_i\ne0\) in \eqref{upper:branch}, all rows before \(i\)
are outside the class of \(b\), since \(i\) precedes its first.
The new column is \(a-(a'_i/b_i)b\) there and zero from \(i\)
on. At zero coefficient use just the old column and an index
bound. If \(b_i=0\) use the enlarged class mask in the second
child. Thus no accumulation of masks is needed. When the last row
touches just one column the block rank is decided by the other
column's nonzeroness.

In B a black column scanned in full in \(H\) in depth-first search
gets a prefix representative on completion, since the search
started only after checking \(d\ne0\). Unfinished visits on the
active path are all distinct. The transfer of a token and any
masking obey the same rule as for sending names. Thus these scans
cost another \(O(tw_N)\) operations apart from logarithms.
Black support trees are needed for A, while a prefix representative
substitution by B never creates a new rank-two test. For white
columns we can afford \(O(w_\rho)\) per local record. Store the
first as well as the last live nonzero in every full column obtained,
and in each full difference when formed. This permits a prefix
zero test without scanning the prefix. A mask local to \(H\)
does not affect this test. The bounds also pay for traversing the
rows encountered along scans. A separate outgoing record for
each raw encounter would be too expensive. A known prefix
representative instead leads to a connectivity test, and an actual
outgoing comparison only if not already implied. A new ordinary
visit has just one delayed exit whose prefix might be zero.

\subsection{Advance reading and support recovery}

\begin{proof}[Proof of Lemma~\ref{upper:schedule}]
Place the stream of terminal tests first, then A and B of the
blocks in decreasing order, and finally the source-only test.
Whenever a stage has \(B_N\) records or \(B_\rho\) black marks
ready, pass the group to the next stage immediately and wait for
its processing before continuing. A record is a comparison,
branch entry or exit, visit requiring a new read, or a mark of
the following kinds. Split a record into a bounded number of
records if necessary.
\begin{enumerate}
\item Mark every terminal test and the first read of a terminal
name, marking a black read also in black.
\item Mark the first use of an old first in a round, including
a use by ordinary position name alone. Mark also its first black
opening in black, before reading or scanning it.
\item Mark the extra branches of A counted after
\eqref{upper:actual}.
\item Mark each added position, marking black as well for a new
black input. Mark a subtraction just before B extends it to the
prefix, marking it in black for black columns.
\end{enumerate}
Every black mark is a record too. Pass each mark exactly once
through every remaining stage, even if the associated request
is suppressed.
 Put a parent's marks before requests produced from
it, and a later sibling's marks after the previous subtree. For
a shortcut by B, marks needed at the entrance still come first,
but all marks internal to the skipped A-subtree follow the requests
for the shortcut. Hence if the shortcut succeeds the skipped work
has been read ahead. Respect the thresholds even inside a depth-first
visit. In particular the mark for opening a column is placed before
scanning, without waiting for the visit to finish.

Read the columns requested by a group of records together, before
passing records that need their values, and share them within the
round. In particular supply the prefix entries of columns opened
by A in a group before B uses its records. If both columns are
black, A opens both for a genuine subtraction. A also opens a
later ordinary column of \(H\) before masking its entries against
an earlier first, so even a masked zero on \(H\) can be tested for
a nonzero prefix. Every difference
with nonzero coefficient uses only opened columns, incoming general
names or previous such differences. An ordinary column in \(P\)
is zero on \(H\) and therefore cannot enter such a subtraction.
Substitution of a prefix representative by B leaves at most one
column nonzero on \(H\), so it can never create a new subtraction
with nonzero coefficient. Thus B can decide \(d=0\) at a rank-one
entrance, using the known prefix representative itself when one
was substituted. During a new depth-first visit of B, the only
possible new prefix request is delayed until the exit as above.

At a B exit with a pending white test and possible black
opening, obtain the white values first. Process the decisions to
open black names in record order. If the black bound fills, send
what is ready and keep the rest of that group of white results,
without beginning the later black scans. One additional stage per
block suffices for this ordering. Direct tests of success in the
middle of the stream are forwarded in their order too. At the end
flush partial groups, starting upstream.

On reaching a success at the last stage follow the records back
to the terminal test. Discard everything after that prefix. The
reason this gives the actual first success is that the sequential
test and each procedure agree up to the first nonfailure of a
lower request, which has priority over all later requests. The
substitution argument for skipped subtrees ensures that the mergers
needed by later records of the retained part are valid. Keep
changes to partitions in a log, or replay just the retained records
with their stored values. If a provisional assumption leads to a
violated precondition, forward a stop record in the same order and
do no more speculative work there. Such a violation cannot precede
a true success, by induction on the sequential prefix. Counts for
speculative work use only the syntactic rules for naming, visiting
strictly earlier rows and merging on assumed failures, which can be
checked before each use. Future appended positions do not have to
be known. Their rows vanish on the old columns and cannot yet be
requested. Start new blocks behind the last existing block as
necessary, keeping the prescribed record order. All tentative
appends can be undone at the end of the round.

\paragraph{Bounds on reading ahead.}
At the first success, any mark past it is still in a pending or
currently processed group at some stage. Otherwise it would have
preceded that success at the last stage. A stage has at most a
constant number of such groups, since sending suspends the sender.
This includes the group from A partly consumed while B executes
a shortcut. If B skips the interior of that subtree, its marks
still pass on before later siblings' marks. Passing them or
suspending at the next threshold is compulsory even while skipping.

Excess marks in the stretch are thus
\(\widetilde O(GL B_N)=\widetilde O(N)\) overall and
\(\widetilde O(GL B_\rho)=\widetilde O(\rho)\) black. For the
retained prefixes the very same bounds follow from
\eqref{upper:actual}, the marked branch count, and
\eqref{upper:subtract}, using \(GL\le\rho\). Totals here are for
all blocks together. The full-prefix subtractions therefore cost
\(\widetilde O(N\rho)\), as a black subtraction costs \(O(N)\)
and a white one \(O(\rho)\) up to logarithms.

We also need a count \emph{per stage}. The first inequality of
\eqref{upper:tokens} works throughout the provisional execution.
Hence a block receives at most as many general names as introduced
at terminals or opened there and downstream in the order of positions.
In traversing blocks an ordinary name is introduced only at its
own block. The unchanged names for positions in earlier blocks are
covered by the old-first use marks. Consequently summing the local
name bounds over all stages and rounds gives
\(\widetilde O(NL)\), and for numerical black names
\(\widetilde O(\rho L)\). This argument uses the bound on blocks
in each round, so need not identify a block with the same block in
a different round. Each nonempty outgoing comparison joins two
different names under assumed failure in the partition of names
sent. Thus their number is within the name bound. A has at most
one unmarked branch per incoming comparison, and the other branches
have marks. The resulting binary trees have only a linear number of
leaves and exit records in their size. B has at most one unresolved
exit per new visit, the other prefix comparisons being omitted or
charged as just shown. This gives \(\widetilde O(NL)\) total records,
including forwarded marks. Initializing class arrays even at
\(\widetilde O(N)\) per stage per round costs
\(\widetilde O(NGL)\). At the sources a direct scan costs
\(O(\rho)\) per comparison and the same name bound with no factor
\(L\) applies to this last stage.

The block scans and interval trees now cost
\[
      \widetilde O\bigl(NL w_\rho+\rho L w_N\bigr)
                     =\widetilde O(N\rho).
\]
This includes the claimed diagonal entry count.
 The number of sends,
including partial groups and white-first stages, is at most
\[
 \widetilde O\left(NL/B_N+\rho L/B_\rho+GL\right)
                         =\widetilde O(GL^2).
\]
There are only \(\widetilde O(N)\) fresh full columns and
\(\widetilde O(\rho)\) fresh full black columns requested by all
the sends, by the global mark bound. Cutting the reads further
into groups of sizes \(M_N,M_\rho\) increases the number of
products by at most \(\widetilde O(N/M_N+\rho/M_\rho)\) of the
same order. On first obtaining a full column, selecting the
coexisting live rows and building its extremal indices takes one
scan, over opposite-color rows. Appending a block of positions
requires their own live statuses in order. A batch can return the
unmasked numerical columns, then a single forward scan in order
provides these statuses, since each new input is supported on
earlier rows. A shared input needs just one live determination.

\paragraph{Recovering the actual support once.}
Recover the success by undoing the recorded comparisons. For this
purpose join the proved classes, including those of failures before
the success and on completed side subtrees of the success. A changed
temporary target is attached to its original name only when justified
by an actual failure. The internal part of the solution when restoring
a target of a class can always be replaced for this entire joined
class, by the product decomposition in Lemma~\ref{upper:dag}.
This is valid even if a smaller class was used for compression,
since the current numerical comparison is a test of temporary final
columns in the same triangular table. The greatest support on the
complement is unchanged.

Keep the intermediate pivots ordered separately for each joined
class. An ascent can insert one row. A substitution discards all
pivots then held in the class and reserves the internal path to
the desired column, without yet computing it. A later substitution
of that class can simply erase the reservation. Treat subsequently
added rows as separate insertions. They cannot duplicate a reserved
row, since the explicit solution at each ascent would already be
a nonsingular minor using only earlier rows in the subproblem.
Different classes are disjoint. Thus no reservation has to be
partially read. Process the final reservations by the last-internal-row
rule, even if an exterior factor is nonzero.
 A last row can be
found by a scan, or by a backwards search in the ordered support.
Masked targets can be stored with their mask and its merger time,
using the recorded union tree for membership. If a last row from
an ordinary column needs a fresh direct read, it is on a final
path. Its starting target is a stored numerical column, an original
terminal or a copy of an intermediate input. In the last case the
corresponding row is added one level up, unless a further substitution
cancels the request. Thus unstored columns require only
\(O(K_*+G)\) direct reads.

For clarity, the searches in stored data need no extra factor in
the matrix height. For each full numerical column formed in the
round keep its nonzero rows in order, separated by the final joined
classes when the comparison is undone. This costs one scan per full
column, within the bounds above. For a masked or prefix version
use its index cutoff and note that masked entries were only in
the class of the other target. When restoring a class in a
successful comparison the other target cannot be in that class,
by \eqref{upper:class}. Alternatively represent a former mask as a
subtree interval in the merger tree and use a range tree on row
indices and leaf numbers to exclude that interval. Subtraction with
nonzero coefficient creates a new stored column, and a temporary
mask at a branch with no subtraction needs only a cutoff or the one
class being excluded. Range trees use a logarithmic number of
sorted lists per entry, with a predecessor search in each, giving
only polylogarithmic overhead. Direct scans for the additional
requests cost \(O(N)\) per pivot or terminal. This completes the
proof.
\end{proof}

\section{Paying for repeated choices at the root}\label{upper:rootcost}

We measure this computation from the time the ordered top arms and
their mutual contacts are available. Recovering a local witness
at a chosen top arm and returning to the physical basis of the
digit will be treated separately. For this section \emph{actual
axes} are the top star axes and singletons, as opposed to the
intermediate input directions made during the decomposition.
Write \(k,i_0,z,z_*,l\) as in Proposition~\ref{upper:capped}.
We have \(k\le\rho\), since each basis uses at most \(\rho/2\)
pairs. Put \(U_0=2^{20}(\rho+1)\).

\begin{theorem}[Numerical root search]\label{upper:cost}
The search of Proposition~\ref{upper:capped}, including determining
the final top arm in each slot, has cost
\begin{equation}\label{upper:longbound}
                \soft N\rho\sqrt G+N\sqrt\rho\,z_* .
\end{equation}
If \(G^8<U_0\), or if \(G^5<U_0\) and \(l=O(\sqrt\rho)\), it also
has cost
\begin{equation}\label{upper:shortbound}
                \soft N\rho\sqrt G+N\sqrt\rho\,k .
\end{equation}
The constants in the second bound may depend on the constant in
the bound for \(l\).
\end{theorem}

We give shared implementation details first. In particular we
describe how to obtain the numerical columns used in a round and
how to find the live positions for the next round. The distinction
between the two estimates arises from the width of the Schur
corrections and from handling the last reserved paths differently.

\subsection{Tables, blocks and liveness}

We use \(G=\rho^\gamma\), \(L=\rho^\lambda\) in exponent estimates,
with the widths from \eqref{upper:widths}, and set
\(\xi=1-\gamma-2\lambda\). Bounded heights can use direct methods.
Fixed factors in a dimension, or polylogarithmic factors, are always
handled by splitting into pieces before applying an exponent.
Throughout the section a product with one long dimension \(N\)
instead of \(\rho\), or \(N/D\) instead of \(\rho/D\), costs at most
\(O(N/\rho)\) copies of a corresponding height calculation, including
the summation when the long dimension is internal. The two colors
ensure that we need only one such long dimension.

\paragraph{Interpolation of product costs.}
We spell out the convention for checks at a few rational shapes.
If a list of dimension exponents varies affinely on a polygon, we
may interpolate \emph{available product exponents} at its vertices,
including fixed affine factors for repetitions. Indeed use the
fixed bilinear formulas of Lemma~\ref{lem:mm} at those vertices.
For barycentric proportions \(\theta_j\) use the formula with base
\(t_j\) to depth \(\lceil \theta_j\log_{t_j}\rho\rceil\), applying
the different formulas at successive groups of levels. The padded
dimensions are large enough, and the product of the ranks is at most
a constant times \(\rho\) to the interpolated exponent with an
arbitrarily small loss. Linear work on blocks respects the same
bound, since at each level the rank bound covers every pair of
dimensions at that level. Equivalently one may enlarge each local
rank bound by the sum of the three pairwise areas, increasing the
loss arbitrarily little by taking fixed large bases. The depth
factor is logarithmic. For a uniform algorithm, use a sufficiently
fine fixed rational mesh of proportions, padding any short dimensions
by one more small fixed power, or try the polynomially many in
\(\log\rho\) depth tuples and compare their integer capacities and
rank bounds. Thus no logarithm of a field element or exact real-power
oracle is used. The following checks require no convexity assumption
on \(U\).

\paragraph{Actual axes and input columns.}
Store the alternating table on actual axes by its two opposite-color
rectangles. A first-kind output can always be read from a single
scaled axis and a second-kind output is an arm. Keep an additional
rectangle of the pairings of actual axes with the intermediate
candidate inputs. Its purpose is to obtain any row or column
of the numerical comparison by selecting the output rows, scaling,
setting the same-group and noncoexistence entries to zero and
inserting any auxiliary units. The artificial positions for a
repeated black output require only the prescribed unit entries and
a copy of a row. A repeated input has just one column. Support
lists for the unit entries and ordered index lists for the other
rows suffice. For each stage of the decomposition this is a table
of \(\widetilde O(N)\) total rows and columns with
\(\widetilde O(\rho)\) black ones.

An implicit table has a reference array and a sum of corrections
given by pairs of factors, of total inner width \(s\). A new candidate
is a linear combination of current actual axes. Apply the circuits
of Lemma~\ref{upper:orderedone} once to the columns of the reference
array and to all right factors, giving that candidate in this
representation. For a group of size \(p\) with \(b'\) black axes
this costs \(\widetilde O(\rho p+Nb')\) when \(s=O(\rho)\), since
the right factors contribute only \(O(\rho)\) further rows. Never
read the candidate again after its supporting group has been used
or opened. This rule applies to tentative decompositions too.
Preparations within a surviving group can remain available by
Lemma~\ref{upper:keep}. In successive rounds, discarded requests
read ahead need no new preparations until the supporting group
itself changes. When replacing a second-kind common input, store
just the new hub. Each fresh hub has only its specified unit
contact before that pivot, hence zero against all previous pivot
axes. This extends the reference array by a single signed unit and
older correction factors by zeros. For any existing candidate that
continues to be used the old pairing with this fresh axis is zero.
New candidates containing the fresh axis include its unit in their
reference columns. Thus forming the circuits against newly needed
parts of the table has total cost \(\widetilde O(N\rho)\) by
Section~\ref{upper:volume}, apart from the auxiliary hubs and
explicit table resets which we count below. These rules apply also
when the reference is moved forward. One can apply all still needed
circuits again in \(\widetilde O(N\rho)\) at a reset.

The graph among coexisting positions is maintained only on live
rows. At the next success the numerical entries for terminal tests
and the opening of a group must always be read from the actual
table with its true corrections. The row-operation assertion in
Lemma~\ref{upper:keep} only updates entries between retained
intermediate positions and from surviving sources.

\paragraph{Batch costs.}
Suppose \(s=O(\rho^q)\). A direct read of a row or column costs
\(\widetilde O(N\rho^q)\). For a full batch of black columns use
a product of dimensions \(N,\rho^q,M_\rho\), and for a white batch
use \(\rho,\rho^q,M_N\), with polylogarithmic overheads.
 We can
split sums of products into colors or concatenate their inner
dimensions. By Lemma~\ref{upper:schedule} the batch cost is
\begin{equation}\label{upper:batchcost}
          \soft (N/\rho)\rho^{1-\xi+U(1,q,\xi)} .
\end{equation}

\paragraph{Finding the live positions.}
For each column retain a pointer to the last nonzero live row.
After a success the pointer can only move earlier in the order.
Indeed a zero suffix stays zero on surviving live rows by
Lemma~\ref{upper:keep}, and appended rows have no contact to old
columns. A fresh input, including one replacing a common hub, gets
a new pointer. Test liveness in order of positions, starting from
the remaining singletons. Only rows found live are queried.
Although the maintained comparison entries on other rows need not
be correct, a row reached by this test is genuinely live by induction.
Conversely all genuinely live rows are reached, because their graph
has the same strict forward order after elimination. An input with
no live predecessor can never be reached while retained as a position,
so we can remove it. If an input is shared, decide its liveness
just once and retain the output rows of eligible copies.

Work through the blocks of columns in order. In the diagonal part
of each block move pointers by individual queries to earlier live
rows as necessary. Charge a query to a passed index of the opposite
color or to the stopping position of the column in the round. Over
a stretch as in Lemma~\ref{upper:schedule} there are
\(\widetilde O(N\rho+NG)=\widetilde O(N\rho)\) such queries. Column
blocks can change at boundaries. The underlying order persists, so
deleted indices need only be passed once. A list for each color
also lets us skip indices of the wrong color.

For the earlier blocks all row statuses are now known. For black
columns partition earlier white rows in order into sets of size
\(N/G\), and for white columns partition earlier black rows in
sets of size \(\rho/G\). Include the sources. Register a column
at the set containing its pointer and visit sets from last to first.
At a set process all registered columns, in batches of \(B_\rho\)
black columns or \(B_N\) white ones. If a column has no nonzero
live row at or before its pointer in the set, move its registration
to the preceding set.
 At most the first and last sets per pointer
per round cost more than the entries it passes. The total entries
read are bounded by
\[
    \widetilde O\left(N\rho+\rho G(N/G)+NG(\rho/G)\right)
                           =\widetilde O(N\rho).
\]
There is just one incomplete batch per row set per column block
per color per round, since all registrations for the set have
already arrived. Thus the number of products is
\[
 \widetilde O\left(\frac{N\rho}{(N/G)B_\rho}+
                   \frac{N\rho}{(\rho/G)B_N}+G^2L\right)
                          =\widetilde O(G^2L).
\]
A final row set of smaller size is counted here too, by padding
the ordered row list by less than one set at its beginning. The
same count follows if we pay for one further row set per column
per round. Use the full-table factors to read these submatrices.
The total cost for these reads is
\begin{equation}\label{upper:pointercost}
        \soft (N/\rho)\rho^{2\gamma+\lambda+
                   U(1-\gamma,q,1-\gamma-\lambda)} .
\end{equation}

\paragraph{Reopening actual groups.}
When a first-kind group has been used, we also need \(w=L_Y f_A\)
and \(d_A\) in the proof of Lemma~\ref{upper:keep}. The choice \(Y\)
is the one recovered on the actual axes of that group. Compute any
generator of the one-dimensional kernel of the odd matrix bordered
by \(f_A\) on \(Y\). Its non-probe part is \(w\) up to scale, since
\(w\ne0\) and the probe cofactor is zero. The internal table of
this group was saved at preparation. For \(y=|Y|\) selected axes
and \(p\) total axes this takes \(\soft y^{9/4}+py\) including
the product with the remaining rows, augmented by the fresh units.
Each such group is used only once. For its residual internal
rectangle we need the actual updated entries, then one application
of Lemma~\ref{lem:source} and a fresh decomposition on the unreached
part. With \(b'\) black coordinates the traversal and decomposition
on an available rectangle cost \(\widetilde O(p(1+b'))\) by
Lemmas~\ref{upper:split} and \ref{upper:orderedone}.
 If the
correction width used to form the new rectangle is \(s\), the
product for it takes
\begin{equation}\label{upper:innercost}
                \soft p(1+b')+p\sqrt{1+b'}\,s
\end{equation}
by \eqref{eq:update} on the opposite-color rectangles, using here
the black count of the remaining axes with their fresh hubs.
We only need these rectangles when reopening, not on every change
outside the group. Their total \(p\) is \(\widetilde O(N)\) by
Section~\ref{upper:volume}. Entries between arms of one star can be
ignored locally without overwriting them in the actual table.

\subsection{An estimate charging every change}

\begin{proof}[Proof of \eqref{upper:longbound}]
First work in a stretch as in Lemma~\ref{upper:schedule}. Write
\(z_j\) for the number of stars used in success \(j\). The actual
pivot has size \(2z_j+2=O(\rho)\). Each used intermediate group
contains at least one such star. Counting the extra position for
a common black output, there are at most \(2z_j\) intermediate
pivot positions. Thus \(K_*\le 2\sum_j z_j\) and the total actual
pivot width is \(O(\sum_j z_j+G)\). We use
\[
               q=1/2,\qquad
               \lambda=\min\{\gamma/2,(1-\gamma)/4\}.
\]

\paragraph{Full table.}
Keep the sum of the actual Schur corrections up to total width
\(\lceil\sqrt\rho\rceil\), applying them to the entire table and
resetting as soon as this bound is reached. For one pivot of size
\(t\) first read its rows and columns directly from the preceding
representation, including the rows against all prepared candidates.
This costs \(\soft N\sqrt\rho\,t\). Inverting the pivot and multiplying
one factor by the inverse costs \(\soft Nt^{5/4}\) by
Lemma~\ref{lem:elimination} and square tiling. Append this correction,
even if it crosses the width bound in one step. A reset with accumulated
width \(t'\) takes \(\soft N\rho+N\sqrt\rho\,t'\) by \eqref{eq:update},
including any needed reapplication of the circuits.
 Fresh hub rows
can be read individually at \(\soft N\sqrt\rho\) each, or obtained
from the pivot factors using their unit entries. The same cost per
column suffices for the direct requests in Lemma~\ref{upper:schedule}.
The kernel calculations on used groups fit this bound since
\(\sum_A y_A\le 2z_j\) for each success and
\(y_A^{9/4}\le O(N\sqrt\rho\, y_A)\).
For \eqref{upper:innercost} we may use the width after any reset,
or the preceding bound plus \(t\), since \(\sum p=\widetilde O(N)\)
and \(b'=O(\rho)\). Summing, the work just described costs at most
\[
                   \soft N\rho+N\sqrt\rho\,(\sum_j z_j+G).
\]

\paragraph{Diagonal tables.}
Use a separate array and corrections for the diagonal rectangle of
each block. On rows that survive, only pivot rows in the block can
contribute to its changes. A later pivot row is zero on the block's
columns, and only later rows are added, by Lemma~\ref{upper:keep}.
The factors to store are the columns of the row multipliers for
those pivot rows and the corresponding pre-pivot rows of the
rectangular comparison table. To compute the multipliers, read
the pivot rows and columns of that table and solve with the square
successful minor, before the substitutions by internal realizations.
The cost is again \(\soft N\sqrt\rho\,t\), even if we compute all
multipliers on all rows. The equality of row multipliers proved
in Lemma~\ref{upper:keep} is essential here. We may store arbitrary
values on newly dead rows, since the forward liveness test only
queries rows already proved live. A new position enters with current
entries, setting its right entries in older pending factors to
zero and its new row against older columns to zero. In particular
a fresh common input is computed as a new column. For a second-kind
group keep its diagonal data only in the block of the first
surviving copy. All later blocks containing copies use zeros for
that input. If the first copy advances on use of the group, charge
the insertion of the new name at its new block once, independently
of the number of copies.

For \(\gamma\le1/3\) apply these diagonal corrections explicitly
after each success. By \eqref{eq:update} the total is at most
\[
       \soft (N/\rho)\left(L w_\rho^2 G+
                   w_\rho^{3/2}(K_*+2G)\right).
\]
Here \(L=\sqrt G\). For \(\gamma\ge1/3\) defer them separately in
each rectangle to accumulated width \(\lceil\sqrt G\rceil\).

The total for applying them is then
\[
 \soft (N/\rho)\left(Lw_\rho^2+
     (w_\rho^2/\sqrt G+w_\rho^{3/2})(K_*+2G)\right).
\]
Now \(w_\rho^2/\sqrt G=\rho^{3/2}\). Individual diagonal reads
in the schedule and pointer tests cost \(O(\sqrt G)\) each up
to logarithms, for \(\widetilde O(N\rho)\) reads in all.

Here is one way to manage the block sizes. Charge rows and column
names at first insertion and keep their occupied indices in the
ordered list, even after deletion. Append a new block when the
last fills. A changed common input can also insert a name at the
first remaining copy in an existing block. If insertions make a
block exceed twice one of the bounds, split in order at a median
of the overflowing measure, at the round boundary. Count insertions
one at a time, separating old deleted names as adjacent dummy
indices if necessary. The children then contain at least a constant
fraction of the bound in that measure. Thus the total number of
blocks ever needed, except for rolled-back tentative appends, is
\(\widetilde O(L)\). Indeed every block left by a split carries
that much historical size in some measure, and the sums are bounded
by the stretch assumptions. Split the pending rectangles by
restriction. For the earlier child, a later pivot row contributed
zero to its columns. In the later child no surviving row received
an earlier pivot row. Alternatively flush the rectangle at the split
or rebuild it, paying up to \(\soft N\rho\) per split. Since
\(L\le\sqrt G\) this also fits. Tentative appends affect only the
end during a round and use the data supplied with the new columns.
Their unused parts are rolled back, as in Lemma~\ref{upper:schedule}.

\paragraph{The two rectangular exponents.}
In \eqref{upper:batchcost} and \eqref{upper:pointercost} the
exponents needed after extracting \(N/\rho\) are at most
\(2+\gamma/2\). For the two pieces separated at \(1/3\), the
endpoint bounds are
\[
\begin{array}{c|ccc}
 \gamma&0&1/3&1\\ \hline
 \xi&1&1/3&0\\
 U(1,1/2,\xi)&2&3/2&3/2\\
 U(1-\gamma,1/2,1-\gamma-\lambda)\ \le&2&4/3&1/2
\end{array}
\]
and interpolation gives the claim.

\paragraph{Splitting into stretches.}
In a single attempt we may have \(z_*>\rho\). Start a new stretch
as soon as the accumulated actual pivot width reaches \(\rho\)
at the end of a success. One overshooting success has width
\(O(\rho)\). The other new positions, terminal tests and ordinary
names, apart from new common inputs, are bounded even over the
whole attempt as in Section~\ref{upper:volume}. Fresh inputs in a
stretch are bounded by its pivot width. Hence the hypotheses of
Lemma~\ref{upper:schedule} hold in each stretch. Rebuild all
numerical tables at a boundary and recompute live pointers, keeping
the current ordered groups. Even charging the full \(G\) in each
stretch, the main term is bounded by
\[
       \soft (1+z_*/\rho) N\rho\sqrt G
           \le N\rho\sqrt G+N\sqrt\rho\,z_*
\]
up to constant factors, since \(G\le\rho\). The same observation
pays for terms \(N\sqrt\rho\,G\). The singleton-only ending has
already been covered in Section~\ref{upper:volume}. This proves
\eqref{upper:longbound}.
\end{proof}

\subsection{Charging the first and last axes only}

The following identity allows many changes to the same star in a
short run. It is applied to the alternating table on actual axes,
before making irrelevant within-star entries zero.

\begin{lemma}\label{upper:compress}
Fix a reference time with current table \(K_0\). Form \(Q\) out
of the singletons used since then and, for each star used at
least once since then, its hub at reference time and its most
recently selected arm. Then \(K_0[Q]\) is nonsingular and the
current entries are
\begin{equation}\label{upper:compressed}
 K'(x,y)=K_0(x,y)-K_0[x,Q]K_0[Q]^{-1}K_0[Q,y].
\end{equation}
For a hub created after the reference time, use its signed unit
contact with its preceding arm as its reference row.
\end{lemma}

\begin{proof}
In this time interval a star may contribute
\[
                  (h,u_1),(d_1,u_2),\ldots,(d_{a-1},u_a)
\]
with possibly \(d_a\) still present.
 Each new hub can be regarded as
present from the start, touching just the arm of the same step,
since it is orthogonal to all earlier pivots. The successive
eliminations are elimination of the union of the pivots, which is
nonsingular by the Schur determinant identity. Deletions of unused
axes are just restrictions. Reorder the elimination, first removing
\(u_j,d_j\) for \(j<a\). Each such pair is nonsingular with a unit
entry, and its elimination has zero effect on other entries since
\(d_j\) touches only \(u_j\). What remains of the pivot is exactly
\(Q\), proving the identity. No old arm becomes eligible again.
\end{proof}

A currently present \(d_a\) has a signed unit column against \(Q\).
Thus all such columns in the current table can be read from
\(K_0[*,Q]K_0[Q]^{-1}\), and their pairings with one another
from entries of the inverse. There is no separate multiplication
by the inverse for every replacement.

\paragraph{Economical recovery in a short run.}
For \eqref{upper:shortbound} we will reconstruct all diagonal tables
in each round, but the full corrections may have width greater than
\(\sqrt\rho\), and we cannot afford a direct full read for every
pivot. At the last reservations in Lemma~\ref{upper:schedule}
only an actual intermediate pivot column might still be unavailable,
besides a constant number of targets. To look for the last internal
row of its class, first look in its own block. If no internal
predecessor is found and there is no earlier block containing a
position of the class, stop. Only otherwise make a direct read.

In this last case \emph{all} live entries to this column in its
own block are zero. The internal ones were inspected, and the
exterior ones are multiples of the earliest column of the class,
which is in an earlier block. In any nonzero permutation term of
the successful minor the edges form two forward paths from the
two sources to the targets by strict triangularity. This column
must enter its block on one of those paths from an earlier block.
Each path enters a block at most once. Thus there are only
\(\widetilde O(L)\) such direct reads per success. For a shared
input with copies in different blocks, use the block of the
selected copy, setting its local entries to zero when the input
belongs to an earlier block.
 No two copies of one input can be
chosen in this minor. Hence whenever \(K_*=\widetilde O(\rho)\)
the local scans use at most \(\widetilde O(N\rho)\) diagonal
queries. We do not need the reserved paths themselves to coincide
with a prescribed permutation term.

\begin{proof}[Proof of \eqref{upper:shortbound}]
First suppose \(0\le\gamma\le1/8\), without a bound on \(l\).
Use \(\lambda=3\gamma/4\). Keep the initial axes as reference.
As long as
\[
           \max\{\sqrt\rho,\,|Q|\}\ \le\ \rho^{1/2+4\gamma/3}
\]
use \eqref{upper:compressed} to form the factors anew after each
success. At the first crossing switch immediately to the procedure
below, including for the newly enlarged pivot. For the rounds below
the threshold use \(\rho^q\) as a common upper bound for the left
side, with
\[
         \tfrac12\le q\le\tfrac12+\tfrac43\gamma .
\]
In bounding the total one may take the smallest such power for the
rounds under consideration. This is an analysis parameter. The
implementation only needs the current \(Q\). In each of these
rounds every used star had already been counted in \(Q\) or becomes
counted when the round ends. Thus the intermediate pivot count is
\(O(G\rho^q+\rho)=O(\rho)\), allowing a last crossing success,
since \(\gamma+q\le19/24\). Lemma~\ref{upper:schedule} applies
without further splitting. In particular rebuilding the diagonal
blocks requires no preservation of their old correction factors.

Put \(V=\max(2+\gamma/2,3/2+q)\). Excluding the common factor
\(N/\rho\), the following are the six exponents to check.
\begin{equation}\label{upper:six}
\begin{array}{ll}
 A_1=\gamma+U(1,q,q),&
 A_2=\gamma+\lambda+U(1-\lambda,q,1-\lambda),\\
 A_3=1-\xi+U(1,q,\xi),&
 A_4=2\gamma+\lambda+U(1-\gamma,q,1-\gamma-\lambda),\\
 A_5=1+q+\gamma+\lambda,&
 A_6=3/2+q .
\end{array}
\end{equation}

\begin{itemize}
\item \(A_1\) covers forming \(K_0[*,Q]K_0[Q]^{-1}\) and the
other factor on all active columns, including circuit columns.
The inverse itself costs \(\soft \rho^{9q/4}\), within each
such product by padding the first dimension or the same fixed
product bound. Each one of the required right columns has already
been formed on the reference rows, with any fresh units included.
\item \(A_2\) covers the \(\widetilde O(L)\) diagonal products
per round on dimensions \(w_N,\rho^q,w_\rho\). Mask entries after
the products. Positions appended during the round have their own
initial full-column reads.
\item \(A_3,A_4\) are \eqref{upper:batchcost} and
\eqref{upper:pointercost}. \(A_5\) pays for \(\widetilde O(L)\)
direct columns per success at \(\widetilde O(N\rho^q)\) each.
\item \(A_6\) pays for used-group internal rectangles by
\eqref{upper:innercost} with \(s=O(\rho^q)\) and total size
\(\widetilde O(N)\). The other kernel work also fits since
\(\sum_A y_A=O(\rho^q)\) per success without a crossing,
\(\gamma+9q/4\le3/2+q\), and \(\sum_A p_A y_A\) here denotes
size times selected size and is \(\widetilde O(N\rho)\).
\end{itemize}

All six exponents are at most \(V\) in the sense of product
interpolation. The exact differences \(V-A_i\) at the endpoints
are supplied for checking the small margins. We include the extra
point needed below.
\[
\begin{array}{cc|cccccc}
 \gamma&q&1&2&3&4&5&6\\ \hline
 0&1/2&7/16&0&0&0&1/2&0\\
 1/8&1/2&3/8&55/2048&63/1408&4231/89600&11/32&1/16\\
 1/8&9/16&303/1024&23/2304&1847/101376&9071/403200&9/32&0\\
 1/8&2/3&19/72&549/8192&263/4224&24957/358400&9/32&0\\
 1/5&1/2&27/80&31/800&3/80&2479/41600&1/4&1/10
\end{array}
\]

The first four rows are the vertices after cutting the region at
\(q=1/2+\gamma/2\), where \(V\) changes formula. Thus the bound
is \(\soft(N/\rho)\rho^V\). Since \(|Q|\le2i_0+2G\le2k+2G\),
this is within \eqref{upper:shortbound}.

\paragraph{After the first crossing.}
When \(|Q|\) exceeds \(\rho^{1/2+4\gamma/3}\), use a full table
in every subsequent round. Form it directly from
\eqref{upper:compressed}, including the success that caused the
crossing. Now take \(\rho^q\) up to constant factors to be the
largest width reached, limited to \(q\le1\), and put \(d=q-1/2\).
This width still satisfies \(\rho^q=O(k+G)\). A full product at
width \(\rho^q\) has exponent
\[
    U(1,1,q)=2+d^2/(1/2+d).
\]
With \(d\ge4\gamma/3\ge\gamma/(1-2\gamma)\), the exponent including
all \(G\) rounds is at most \(2+d\). Forming the factors is covered
by the same cost. For example a square inversion at width \(\rho^q\)
fits because \(9q/4\le 2+d^2/q\) for \(q\le1\).
With explicit tables we can do one round at a time, taking a single
block of intermediate positions and the direct source test. The
schedule with one success, and the direct scans, then cost
\(\widetilde O(N\rho)\) per round, also within this bound.
The calculations on used groups fit as before, since
\(\gamma+9q/4\le3/2+q\) for \(\gamma\le1/8,\ q\le1\).
This procedure uses no advance knowledge of \(k\).

\paragraph{Between the two small-cap thresholds.}
If \(1/8\le\gamma\le1/5\) and \(l=O(\sqrt\rho)\), still take
\(\lambda=3\gamma/4\). Reset the reference just after a success
whenever the accumulated number of changes in cardinality-level
slots since the reference reaches \(\sqrt\rho\).
 Up to, but
excluding, the crossing success, \(|Q|=O(\sqrt\rho)\) because
there are \(O(\sqrt\rho)\) other slots and at most \(2G\)
singletons used. On the whole attempt,
\(z_*\le k+O(G\sqrt\rho)=O(\rho)\), so the comparison schedule
and its counts can continue across reference resets. For
\(q=1/2\) the first and last rows of the table of differences
give the bound \(2+\gamma/2\) throughout this interval by
interpolation. The estimate includes rebuilding the diagonal
tables and read factors after a reset. For a crossing success
let \(b'\ge\sqrt\rho\) now denote the number of cardinality-level
changes since the previous reset, including this success. The
new width is \(O(b')\). Compute the factors and apply the full
correction in
\[
                  \soft N\rho+N\sqrt\rho\,b'
                          =O(N\sqrt\rho\,b')
\]
up to the suppressed factors, by \eqref{eq:update} and square
tiling. This also covers the kernel and internal calculations for
this success since \(z_j=O(b')\). Resets do not change the actual
numerical table, the live pointers or the classes. The total of
\(b'\) at resets is at most \(z\le k\).

Finally the cut tests in the theorem use \(U_0\) in place of
\(\rho\). This changes the cap thresholds by fixed factors only.
For the first range one can take \(G\) within a fixed factor of
\(\rho^\gamma\) with \(\gamma\le1/8\), clipping the exponent
at \(1/8\), and similarly at \(1/5\) in the second. All loop and
width bounds, including the crossing test, tolerate these fixed
factors. The parameters can be rounded using fixed integer powers
and comparisons. This proves \eqref{upper:shortbound}.
\end{proof}

\section{Physical pivots and the stability of branch depths}\label{upper:physical}

We now describe how to realize a successful search and pay for
the observations it makes possible. A flip will mean a flip of a
real pair of this digit, including a private pair when present.
The letters black and white refer to the current dictionary.
Throughout, keep a rectangular table in the \emph{outlet bases}.
These are the bases at the exposed ends of the roots. Include
in the table the internal blocks of the same physical bilinear
form in these bases. When testing prices at the root use only
the cross contacts there. On going down through a branch use
the congruence by \(1+u e_h\trp\), with \(u\) as in
\eqref{eq:shear}. On going up use its inverse. Thus the entries
between newly exposed children are exactly the contacts to
be used there. The elementary costs include both directions
of the transformations and writing the new table.

\subsection{Mass in a rectangular table}

For a component \(U\) write \(p_U\) for the number of axes and
\(b_U\) for the number of black axes. Put \(\lambda=\rho/N\).
At a positive branch with hub \(h\) define
\begin{equation}\label{upper:mass}
 m(U)=b_U/2-[h\text{ black}]+\lambda p_U,\qquad
 \bar m(U)=b_U/2+\lambda p_U .
\end{equation}
Use the same formulas on a single pair, so that \(m(U)=2\lambda\)
there. We call a positive branch \emph{large} if \(m(U)>R\)
and \emph{light} otherwise. These definitions are for the upper band.
When counting cells one must use both terms of \(\bar m\).
For example, looking up all entries between disjoint sets \(U,V\)
takes \(O((N/\rho)\bar m(U)\bar m(V))\) operations if the two
lists of axes, separated by color, are available and only
opposite colors are examined.

\begin{lemma}\label{upper:masslemma}
At a positive branch \(b_U/2-[h\text{ black}]\ge1\).
The sum of the masses of the children is at most the mass
of their parent. The mass \(m\) is unchanged by a tight pivot.
On repairing \(U\), at each instant the sum of the masses of
its growing nontrivial groups is at most \(m(U)\).
In particular repairing a light subtree introduces no large branch.
\end{lemma}

\begin{proof}
Every nontrivial merge contains a pair of each color by
Lemma~\ref{lem:hubs}. If the parent hub is black, some child hub
is black, with an ordinary black pair counted as having a black
hub. Otherwise every star choice has at most as many black as
white axes. Contracting a degree-two term against a black reading
could never leave a black axis. This contradicts fullness, since
there are at least two black axes.
This proves the sum inequality.

In a lowest counterexample to the first assertion, the unique
black pair must therefore be a child, and the other children
white pairs. To leave an axis in a specified white pair, exactly
these two pairs must be chosen. Their single response cannot
span both white coordinates.

For a pivot let \(b,w\) denote the counts of black and white
axes flipped in \(U\). The two sides in \eqref{eq:hubkernel}
have sizes
\(b+[h\text{ white}]\) and \(w+[h\text{ black}]\).
Their difference is one in absolute value, with the kernel on
the larger side. The new hub has color opposite to this kernel
in the old coloring. Thus
\[
 (b_U+w-b)-2[h'\text{ black}]=b_U-2[h\text{ black}].
\]
The assertion is also immediate on pairs.
In particular the two bordered dimensions above imply
\(|w-b|\le 2\). If \(U\) initially has at most \(q\) black axes
and \(k\) of its pairs are flipped, then
\(2k=b+w\le 2q+2\) and at most \(q+2\) axes are black afterwards.
These bounds also hold on a single pair.

For repair recall the bottom-up procedure of
Lemma~\ref{lem:siteskeep}. After repairing the children, use the
fixed old hub functional as a source row and move through the old
length. At an instant of growth, the groups are disjoint and
contain whole pairs. The only possible deficit in the sum
inequality is for a black old hub when all black axes are in the
growing nontrivial groups and all their hubs are white.
Then every black axis is active. The tight source row kills
all these axes and reads no white axis. This contradicts
reachability from the source. The other cases follow by adding
black counts and sizes, since an omitted black pair saves one.
A shortening cannot create a new branch.
\end{proof}

\subsection{An arbitrary given tight pivot}

\begin{lemma}[Full reconstruction]\label{upper:bulk}
For a given tight feasible exchange on an ordinary forest, the
physical pivot and the reconstruction of a normalized price
forest take time \(\soft N\rho^{5/4}\) without observations,
regardless of the branch lengths. In a subtree of \(p\) axes,
with at most \(q\) black axes on either side and \(O(q)\) flipped
axes, the computation of the new hub data alone takes time
\(\soft p(1+q)^{5/4}\) from the corresponding old internal table.
This latter assertion allows a singular internal pivot block.
\end{lemma}

\begin{proof}
We give the details of the subtree calculation. Take the initial
pair bases as physical coordinates and swap into the inverse
dual coordinates on the flipped pairs. Group old branches as in
Lemma~\ref{lem:hubs}, splitting a run before each stage with
a flipped white side pair. There are \(O(q)\) runs. In each of
them, after the first stage the black counts of the parent and
the principal child agree before and after the pivot. The old
hubs have the same color. Lemma~\ref{upper:masslemma} therefore
gives equality of the two new hub colors. By inheritance the same
new hub can be used throughout the run.

Consider the new physical readings \(F_s\) given by
\eqref{eq:hubkernel} in a run of \(d\) stages. Let \(V\)
be the new child bases entering the run, together with the
bases of all later side pairs. Read \(F_1 V\) on the first
merge to choose \(h\) of least support price. Add elapsed
length back to the prices as in Lemma~\ref{lem:hubs}.
For an axis \(i\ne h\) whose adjusted price lies in a closed
hub interval after its entry, put
\[
                 u(i)=\frac{F_d V e_i}{F_d V e_h}
\]
at the first such stage, with no other addition. Use zero
when there is no such stage. To prove this, imagine executing
the entire sequence of readings. The column of \(h\) is
unchanged and the denominator is nonzero by inheritance. Just
before the last stage the column of \(i\) is
\(V e_i-\sum_{s<d}u_s(i)V e_h\).
If stage \(d\) is eligible, the ratio is exactly the total
coefficient. If eligibility has already ended then \(i\) is
strictly cheaper than \(h\), so \(F_d\) kills the current column
and gives the same conclusion. Combining the two possible
additions at a joint endpoint is legitimate by the observation
after Lemma~\ref{lem:hubs}. This proves that it suffices to
obtain the first and last readings of each run.

There are \(O(q)\) requested old readings. They are the
functional at the first or last stage, pulled back through all
runs below. Within a run the cumulative coefficients are obtained
by summing. Process the list of run transformations in reverse
order, inserting each request at the time of the run. Each
transformation changes a row by the entry at its hub times a
fixed vector. Bisecting the list, apply the product of completed
operations in the first half to the rows carried through them
and use the inherited rows in the next half. Equivalently, use
the triangular calculation following \eqref{eq:ranktwo} on
each time interval, with requests inserted by splitting their
remaining time into \(O(L(p))\) such intervals. At one depth the
numbers of requests and operations sum to \(O(q)\) each. A
product of \(j\) shears applied to \(i\) rows costs
\(\soft p(i+j)^{5/4}\), by triangular solution and square tiling.
Thus all physical old readings and the internal physical table
are available within the asserted bound.

The kernel requests use nested or disjoint subsets of the
flipped axes. Apply the elementary bordered-solve
Lemma~\ref{lem:laminar}. One block product by the \(p\)
rows of the physical table against the resulting \(O(q)\)
vectors, each supported on \(O(q)\) common axes, finishes
\eqref{eq:hubkernel}. Process the new readings from descendants
to ancestors. Again bisect the list, this time applying the
product of the known shears of the first half to the requests in
the second before solving that half. On a single run the eligible
stages are found by a binary search per axis against the partial
lengths. Charging \(O(pL(p))\) per run includes the price updates
and writing the coefficient lists. This proves the subtree bound.

For the whole table, apply the inverse old and forward new
congruences in the same bound by the computation following
\eqref{eq:ranktwo}. Between them perform the principal pivot.
Its inverse and Schur complement use rectangular products
with two dimensions \(O(\rho)\) and one \(O(N)\).
Indeed the pivot uses \(O(\rho)\) axes of each color and
there are no same-color entries to form. Apply
Lemmas~\ref{lem:mm} and \ref{lem:elimination} and delete
the consumed singleton rows. All other work, including
recording the tree and the surviving labels, is within the bound.
\end{proof}

\subsection{Recovering common depths from the outlet prices}

We need a stability result for cost increases. In particular it
must apply when a short list of observations is buried under an
arbitrarily long chain. We prove it first as an identity, with
no algorithm for computing the expression on its right required.

Take a forest on whole pairs with a final contact table.
The depth of the meeting of two distinct leaves is the sum of the
lengths of the positive branches containing both leaves. Call a
branch split by a set \(Y\) of pairs if it has leaves both in
and out of \(Y\). Write \(d(Y)\) for the maximum depth through
a split branch, including that branch, with maximum zero for
the empty family. In physical coordinates set
\[
             Q_Y(z,p)=\sum_{i\in D(Y)}z_i p_i .
\]
For a flag with prices and a quadratic form \(Q\) let
\(\nu(Q)\) be the least price sum of a nonzero monomial,
using twice the price on a square and \(+\infty\) on the
zero form. This is independent of the adapted basis. Indeed
a column of price \(u\) in a new basis uses only old axes of
prices at most \(u\). Substitute these columns and use the same
argument in the opposite direction.

\begin{lemma}[Depth identity]\label{upper:depth}
On \(H_C\) use the flag of the final creation axes, after all
the contractions. For every \(Y\),
\begin{equation}\label{upper:nu}
       \min\{0,\nu(Q_Y|_{H_C})\}=-2d(Y).
\end{equation}
In particular the depth of the meeting of \(x,y\) is the
minimum \(d(Y)\) over all \(Y\) separating them.
\end{lemma}

\begin{proof}
We first examine a merge with a positive outgoing branch.
After the shear, call \(X=(p_h,z_{i\ne h})\) the falling
half of the hyperbolic coordinates. In the child coordinates,
on taking just the terms of equal price in changes preserving
the flag, it is the totally singular space
\[
    L=\{(z,p): f_0\trp z=0,\quad p=A_0 z+u f_0,\quad u\in\F\}.
\]
Here \(A_0\) keeps the tight cross contacts and \(f_0\) the
least-price part of the reading as a column. In fact substitution
in the coordinate changes can contribute to a lowest price sum
only through entries of equal price. We refer to this substitution
as restriction at equal prices.

Give each child \(i\) a formal input
\(d_i+e_{h_i}\wedge v_i\), with independent variables for
\(d_i\) and the coordinates of \(v_i\) on its arms. A leaf
has one arm. Over the rational function field its annihilating
space \(M_i\) is given by
\[
        d_i z=-p_{h_i}v_i+p(v_i)e_{h_i} .
\]
Indeed the displayed condition cancels the degree-one part
of the Clifford action and makes its degree-three part zero.
This is a graph, so the annihilator has full dimension.
With tight cross contacts and the equal-price shear take the
degree-one output on interchanging the hub coordinates as in
Lemma~\ref{lem:pivot}. Pull it back to \(L\), and denote the
resulting vector polynomial by \(r\). Use
\(e_h\wedge(\,\cdot\,)-\iota_h\) for this interchange throughout.
It takes \(d+e_h\wedge v\) to \(d e_h-v\).
The coefficients of \(r\) span \(L\)
by \eqref{eq:full} and multilinearity. In particular \(r\ne0\),
and Lemma~\ref{lem:read} gives, over the rational function field,
\[
                L\cap\bigoplus_i M_i=\langle r\rangle .
\]
Here the interchange takes a scalar and hub--arm terms to the
one-coordinate terms. The factors at different children have
even degree, so their product has annihilator the direct sum.

We draw two consequences.
\begin{enumerate}
\item The sum of the hyperbolic forms of any nonempty proper
subset of the children is nonzero on \(L\). If it were zero,
the projections of \(L\) to the two sides would both be totally
singular. Their dimensions are bounded by the respective
half-dimensions, whose sum is \(\dim L\). Thus \(L\) splits
as their direct sum. Its intersection with \(\bigoplus M_i\)
then splits too. One side of the line must be zero identically,
contradicting the spanning property of its coefficients.
\item For any \(k\ge1\) positive-branch children, the projection
of \(L\) onto the direct sum of their falling halves has
codimension at most \(k-1\). Indeed, in the \(i\)-th such half,
the projection of \(r\) in coordinates \((p_{h_i},z_{\ne h_i})\)
is proportional to \((d_i,-v_i)\) and is nonzero. Otherwise
all of \(L\) would project to zero there, impossible since its
\(z\)-projection is a hyperplane and this child has at least
two arms. The ratios on all these blocks thus contain
\(\sum_i(\dim X_i-1)\) algebraically independent elements.
In a space of dimension \(b'\) over \(\F\), all such ratios
are rational functions of \(b'-1\) ratios of basis coefficients
of the vector in question. This proves
\(b'-1\ge\sum_i(\dim X_i-1)\).
\end{enumerate}

There is a second vector polynomial \(r_{\rm real}\) in which
the child inputs are the sums of their actual tight responses
with a separate variable for each of the two choices at each
real leaf. More precisely a response is multiplied by the product
of the variables of its real choices. These products are distinct.
Again its coefficients span \(L\) by fullness. Moreover the
projection to the falling half of a child is a scalar multiple
of that child's corresponding real vector polynomial. This is
the same equation defining \(M_i\), now by substitution.
With \(p_{h_i}\) as the hub coordinate the degree-one line
of a scalar-plus-arm input is \((d_i,-v_i)\). These statements
also follow by clearing denominators, since the all-empty
coefficient of each \(d_i\) is nonzero.

We prove a stronger induction before restricting to the root.
In the full hyperbolic space of a split branch, the lowest
price sum of the partial form from \(Y\) at its outlet equals
minus twice the greatest split depth measured from that outlet.
Its lowest form uses only the falling half, has polar rank at
least two and vanishes on that branch's \(r_{\rm real}\),
with the latter written in falling coordinates.

If no child is split, the input form is the sum of the full
hyperbolic forms of a nonempty proper subset of the children.
Its lowest price sum is zero. By the first consequence above
the equal-price restriction to \(L\) is nonzero. Each child
form vanishes on the real polynomial since the vector belongs
to the sum of the \(M_i\) after substitution.

Otherwise the least price sum is negative. Take the \(k\)
children attaining it. Their combined lowest form on their
falling halves has block diagonal polar form of rank at least
\(2k\). If its restriction to \(L\) were zero, the projection
in the second consequence would be isotropic for that polar
form and have codimension at least \(k\). This is impossible.
The restriction vanishes on \(r_{\rm real}\) by the induction
hypothesis and the projection property.

In either case the restricted nonzero form cannot be a product
of linear forms, even over an algebraic closure. In such a
factorization, substitution of \(r_{\rm real}\) in a polynomial
ring would kill one of the factors, contradicting the span.
Consequently its polar rank is at least two. In odd characteristic
a nonzero symmetric form of rank one yields a square up to scale.
In characteristic two the polar rank is even and rank zero
would give a sum of squares, a square over the closure.
During length \(l\) the price sum of two falling axes decreases
by \(2l\), and every other sum stays fixed or increases.
This proves all the induction assertions, including the strict
selection of the falling half after a positive length.

To restrict to \(H_C\), take a root attaining the deepest
split, and allow only its nonhub creation axes to vary.
Before the final contacts are removed, the dual coordinates
of this root are zero since the final contacts are cross
contacts. The lowest form on its falling half remains nonzero
on this hyperplane. Otherwise it is divisible by the omitted
coordinate. In any other root attaining that depth only its
dual hub coordinate may be nonzero in its falling half, and
the lowest form there vanishes on this line by the all-empty
term of \(r_{\rm real}\). No higher form can contribute since
the final contacts preserve the flag. Thus the least price sum
is attained on the graph. When no branch is split all sums
remain nonnegative. This proves \eqref{upper:nu}.
Any set separating \(x,y\) splits every branch containing both.
Taking the leaves of the child on the side of \(x\) at their
meeting realizes equality, including a meeting in the final table.
\end{proof}

\subsection{How often two leaves can separate in a repair}

\begin{lemma}\label{upper:stability}
Increase the doubled prices of flipping \(k\ge1\) pairs
by nonnegative integers bounded by a fixed constant \(c\)
and respecting the parity conditions. Work inside an ordinary
subtree with at most \(q\ge1\) black axes. There is a constant
\(c_1\) depending only on \(c\) such that, for
\(D_*=c_1(1+\min(k,q))\), the old and repaired outlet flags on
the same physical creation space satisfy, on every nonzero vector,
\begin{equation}\label{upper:pricegap}
                  P\le P'\le P+D_* .
\end{equation}
For two distinct pairs \(x,y\) divide each old repair motion
containing both into open unit intervals. Count an unchanged
old branch as just growing in one piece. Put \(s(x,y)=1\)
if both are in the same growing group, \(-1\) in the same
shortening group and zero otherwise. Then
\begin{equation}\label{upper:lost}
           \sum(1-s(x,y))=d_{\rm old}(x,y)-d_{\rm new}(x,y)
                    \le D_* .
\end{equation}
Here \(d(x,y)\) denotes their meeting depth.
\end{lemma}

\begin{proof}
Equivalently compare the minimum prices detected by each
nonzero row. To pass from vector inequalities to row inequalities
minimize over vectors detected by the row. Conversely apply the
inequalities to coordinate rows and take the maximum on the
support of a vector. At a leaf \eqref{upper:pricegap} is immediate,
and direct sums preserve it. The lower inequality for repair
follows from Lemma~\ref{lem:siteskeep}. We include the argument
for the upper inequality because using a bound proportional to
the number of white leaves would be too costly.

Let \(\alpha\) be the old inlet hub price and \(f\) the old
reading. Express a row as \(r=t f+r_0\), \(r_0(h)=0\),
and let \(\beta\) be the minimum old inlet price of \(r_0\),
infinite if \(r_0=0\). Its old outlet minimum is
\[
            \min\{\alpha+l\ \text{if }t\ne0,\quad\beta-l\}.
\]
If the first term attains the minimum then the old inlet
minimum of \(r\) is \(\alpha\). By induction the new inlet
minimum is at most \(\alpha+D_*\). It can rise by at most
\(l\) in the motion.

Otherwise consider the two tests \(f,r\) on the physical
pairs, with no direct contact between the two tests.
Replacing \(r\) by \(r_0\) gives the same scalar by alternation.
There is a real input of cost \(\alpha+\beta\) detected by
these two tests. Indeed \(r_0\) on price \(\beta\) is nonzero
on the kernel of the least-price part of \(f\), since it
kills the hub. The fullness test at the old merge thus supplies
a nonzero tight coefficient for these rows. All lower terms
vanish by the price bound. In this argument cost is the pair
input alone, in doubled units. A nonsingular input with the
two tests has at most \(q+2\) white axes, since they can only
match black axes or a test. Thus this witness increases in
cost by at most \(D_*\) for a sufficiently large \(c_1\).
The upper bound of \eqref{eq:alltests} at time
\(\alpha+l\) for the source \(f\) now bounds the new minimum
of \(r\) by
\(\alpha+\beta+D_*-(\alpha+l)\). This proves the upper
inequality without adding a new error at each generation.

On \(H_C\) the flag is just the creation flag under the
physical projection. Substitute the new columns into a quadratic
form and then the old columns into its new expression.
By \eqref{upper:pricegap} the minimum price sum increases by
between zero and \(2D_*\), with a zero form unchanged.
Lemma~\ref{upper:depth} shows that each meeting depth falls by
at most \(D_*\). On the first old branch containing both leaves
the new meeting depth starts at zero. From an old child outlet
to the parent inlet this depth does not change. During each
motion its derivative is exactly \(s(x,y)\), continuously through
the disappearance or formation of branches of length zero.
The old depth counts every such unit with weight one. This gives
\eqref{upper:lost}.
\end{proof}

\section{Repair of a light component}\label{upper:lightpart}

We give a bound that will also be used with a different cutoff
in the middle band. An arm in a response means a nonzero
degree-two part of the tight response \eqref{eq:full}.

\begin{lemma}[Light component]\label{upper:light}
Let \(1\le a\le H\) and \(H^2=O(\mathcal N)\). In an ordinary
subtree assume there are \(p=O(\mathcal N a/H^2)\) axes
and at most \(q=O(a)\) black axes, with \(1\le q\le p\).
Allow \(O(\mathcal N)\) exterior rows reading black axes
and \(O(H^2)\) reading white axes.
Let \(k\ge1\) pairs in this subtree be flipped as part of
a tight pivot. Require the following arm condition. At every
positive branch containing flips, the input consisting of its
flips has an arm in the old presentation.

One can undo the necessary old bases to perform the pivot and
reconstruct the new bases, including all internal and external
table changes except the single principal pivot itself, in time
\begin{equation}\label{upper:lightrate}
                            \soft \mathcal N a k .
\end{equation}
In the same bound one can raise the doubled costs of flipping
back these \(k\) pairs by nonnegative bounded integers respecting
parity, and repair the table. The latter operation by itself
requires just the arm condition for flipping back in the table
immediately before repair. Either operation includes carrying
the given rows through the basis changes.

Without any arm condition, internal repair for arbitrary increases
on \(k\) pairs of the specified type takes time
\begin{equation}\label{upper:internal}
                     \widetilde O(p q^2(1+\min(k,q))) .
\end{equation}
For a full observation its external work can always be bounded by
\(\widetilde O(H^2 p q+\mathcal N q^2)\).
\end{lemma}

The proof has two independent parts. First we obtain
\eqref{upper:internal}, where charging one full pass for each
merge would fail on chains of white pairs. Then we bound the
number of changed coefficients acting on exterior rows.
Here and below an ordinary pair alone uses constant internal
work and a direct change on its two axes.

\subsection{Counting the units needing complete scans}

Write \(D_*=O(1+\min(k,q))\) as in Lemma~\ref{upper:stability}.
Take the black pairs in depth-first order in the old subtree.
Within each old merge they are consecutive. Apply
\eqref{upper:lost} to each adjacent pair in this list. If an
old merge has at least two black pairs, every unit in which
they are not all in one growing group is counted. For a black
pair that is the only black pair in some old merge, fix one white
pair of its lowest positive ancestor. Apply the same argument
to this pair of leaves. We obtain
\begin{equation}\label{upper:badunits}
 \begin{gathered}
 \text{In all but \(O(q D_*)\) units, all black pairs in the}\\
 \text{old merge lie in one growing nontrivial group.}
 \end{gathered}
\end{equation}
A newly growing branch is counted as nontrivial from its first
unit. In particular a lone black pair changing price split does
not suffice.

Divide the old merges into \(O(q)\) runs by Lemma~\ref{lem:hubs}.
Work through a run from bottom to top, introducing its additional
white pairs at their prescribed times. We process only the suffix
requiring repair. Let \(s\) be elapsed length along the run and
\(\alpha\) the initial old hub price. The source price is
\(-\alpha-s\). Its physical row can change at a new merge, by
adding terms on old nonhub coordinates and by using new white
axes. Write \(\Delta\) for the difference on the already present
part. At the change time \(s\), it uses only old nonhub
coordinates of old price at least \(\alpha+s\). The nonhub
coordinate rows did not change at the preceding shear. At that
preceding inlet their minimum was thus at least
\(\alpha+s+l\), where \(l\) was the preceding length.
By outlet domination for its repaired children and the motion
bound for a row, at time \(s-\epsilon\) in the preceding
motion their combination \(\Delta\) detects only prices at least
\(\alpha+s+\epsilon\). A passive direction then tight with
the source has price \(\alpha+s-\epsilon\). Consequently its
contact with the source does not change on replacing the row.

Use complete one-unit scans of Lemma~\ref{lem:source}
until a nontrivial growing group \(C_*\) contains all the black
axes. From then on, until the end of the old run, everything
outside \(C_*\) is an ordinary white pair. In particular no
branch is shortening there. The persistence argument of
Section~\ref{sec:persist} still holds across a change of the
source row. Indeed in a shortest-path cofactor for an old active
coordinate the passives have to match the actives bijectively,
since passive--passive tight entries vanish by the preceding open
interval. The active-to-passive entries of that cofactor are
unchanged, including those from the source, as just shown.
The new pairs can be left empty. Thus the old active projections
are still spanned. The group containing \(C_*\) must keep growing,
possibly absorbing other pairs. Being stationary or shortening
would give zero projection onto its old arms. At a merge its hub
can be inherited except for at most one change from black to
white, by Lemma~\ref{lem:hubs}.

\subsection{Processing a stretch with the same growing hub}

We give an explicit rule for the remaining part of the old run.
During one stretch put \(h\) equal to the hub of \(C_*\), using
the same name for its enlargement. All contacts in the following
tests are tight contacts. A white \(h\) is reached directly
from the source, since all directions outside \(C_*\), other
than the source, are white. A black \(h\) is reached directly
or by way of one white pair. Take as parent \(x\) the source
in the direct case, or the active direction of such a pair
otherwise. This description follows from reachability and
the absence of white--white contacts. The indirect parent pair
cannot be absorbed while \(h\) stays black. Its passive has a
nonzero source contact which would then be on an active white
axis. The old arrows of this path persist at every event.

First correct an indirect parent pair, if used, to kill the
source on its active direction. Use its passive at equality of
the two prices as in \eqref{eq:correction}. Next, on each arm
of \(C_*\), use \(h\) at equality of prices to kill the
contact with \(x\). These corrections are forced by the
requirement of retaining \(h\). Indeed \(x\) remains outside,
and the normal of the growing group must be a multiple of its
row there. The denominators are the old arrows. For an arm
with a nonzero contact to \(x\), equality of prices with \(h\)
holds by tightness.

For an outside white pair \(Y\) form a two-column matrix
\(M_Y\) with rows from the corrected active black axes of \(C_*\)
and the source. Denote the latter row by \(c_Y\).
\begin{enumerate}
\item At rank zero leave \(Y\) stationary. At rank one use its
kernel for the active line and a contacted axis for the passive.
When already reached, keep the passive and correct the active
by it at price equality if necessary.
\item At rank two absorb \(Y\). For black \(h\) require
\(c_Y=0\), and use the coordinate at \(h\) for the reading.
For white \(h\) extend the reading by \(c_Y/c(h)\), where
\(c(h)\) is the source contact at \(h\).
\end{enumerate}
If a required correction or condition fails, return to a complete
scan at that instant.

Here is the justification of this local test.
At rank at most one the stated rule gives the required external
orthogonality, including for simultaneous outside pairs since
they have no mutual contacts. The surviving active line when
already reached is forced by an old nonzero passive entry.
Only a new tight entry on the old active coordinate can require
a change. If the two coordinates have different prices, no
single tight row can use both, so such a change would give
rank two. At rank two, leaving \(Y\) outside is impossible.
A black \(h\) cannot then have \(c_Y\ne0\), since a black
reading leaves both of its white coordinates active. A white
\(h\) requires precisely the stated extension by orthogonality
to the source. With these extensions outside orthogonality holds.
The active black axes have already been corrected, and an
outside white axis does not meet any newly added white axis.

We check fullness for all absorptions. The old arms are available
from \(C_*\) alone. When \(c_Y=0\), select \(C_*\) with a black
arm and also \(Y\), in the internal test of
Lemma~\ref{lem:source} using the proposed reading. Pairing the
reading with \(h\) and the black arm with an axis of \(Y\)
gives the two projections on \(Y\) as the alternating
two-coordinate transform of that arm's row on \(Y\).
They span both coordinates by rank two.

For \(c_Y\ne0\), \(h\) is white. The choice \(Y\) alone gives
the line killed by \(c_Y\). With a black arm whose row is
independent of \(c_Y\), choosing both stars gives a nonzero
cofactor at \(h\), the determinant of these two rows up to
a nonzero factor. Thus both missing directions are obtained.
Use the same choices separately for each absorbed pair.
These arguments together with the upper inclusion in
Lemma~\ref{lem:source} show that the described spaces are valid.
In particular, in a stretch where the hub can stay, no absorption
at rank zero or one is needed, and a rank-two absorption has
the necessary reading. The test cannot fail while this hub is
inheritable. Upon failure a full scan gives the single possible
hub change of the run.

\paragraph{Elementary event count.}
Use as reference the instant when \(C_*,h\) are first fixed in
the stretch. Each old arm can be corrected by \(h\) only when
their prices agree, at most once. A white pair outside has at
most the following changes, in order. It enters, is reached,
can have one correction of its active axis at equality with
its passive, is absorbed and can then have one correction per
axis by \(h\). Some of these changes can coincide or be absent.
Thus at all times each column in \(C_*\) is a reference column
or a combination on one pair, plus a multiple of \(h\).
The exterior pairs have two-coordinate changes only.

Maintain the next times of white introductions, source changes,
equalities at which corrections are possible, and zero price
sums for decreasing sums of opposite-color prices. Include
the end of the run and the prescribed stopping time. Prices
have slopes \(-1,0,1\) and can be kept by a timestamp.
Between two changes of each of the two involved columns,
a decreasing sum reaches zero at most once. Hence
\(O(pq)\) potential pair events suffice, even if zero matrix
entries are included. A new column state can enumerate its
opposite color list to schedule these events, invalidating
obsolete requests by version numbers. New pairs use their
own two-dimensional changes. No passive--passive inspection
is needed. A previous tight active-to-passive value stays
fixed through an equal-price correction, because any added
passive has zero tight contact with the other passive.

At coincident times first install new pairs and the current
source. Process the indirect parent, arms of \(C_*\), then
the other pairs. Reevaluate incident events at the new state.
No cyclic dependency is introduced. For a reached pair keep
one incoming row with a nonzero passive entry. Correct by this
row when the prices agree. After the correction, any nonzero
contact from a tested row to its active axis gives rank two.
Before a pair is reached one can accumulate the row span on
two coordinates at the instant of first contact. Full two-column
scans of \(O(q)\) rows can thus be restricted to changes of
pair state such as first contact, basis correction or absorption.
All individual contacts other than those with the source use
a constant number of cells of the reference table. With the
source there are only \(O(p)\) new tests. Its price line is
unbroken, so each stationary or active interval of an axis
has at most one decreasing-sum equality with the source.
Tight contacts on continuing passive intervals are unchanged
even at a source change by the calculation with \(\Delta\).
A mere change of source coefficients needs no scan outside
these events. Nonzero entries of strictly negative price sum
are excluded by feasibility at each such change.

\paragraph{Reading the changing physical row.}
It remains to implement the \(O(p)\) source tests without
writing \(p\) coefficients per old merge. Use the fixed initial
bases on pairs as physical axes. In each old run let \(V_0\)
be the entering old child basis matrix, with all its future
white pairs included in their initial bases. In these coordinates
the old reading at a stage is the hub row plus the cumulative
coefficients of the run. Write its physical row as
\[
                         f_s=\theta_s V_0^{-1}.
\]
The row \(\theta_s\) changes at most twice per nonhub coordinate
by \eqref{eq:band}. The matrix \(V_0^{-1}\) differs from
identity only in the \(O(q)\) hub rows of the old forest.
All such rows needed at each run can be made in total time
\(\widetilde O(pq^2)\). Indeed a postorder computation stores
the rows for the current child products, with disjoint products
on different children. One run is one row update from a linear
combination of its \(O(q)\) exceptional rows and the identity
on all other rows. Copying the \(O(q)\) rows for use at each
run costs \(O(pq)\) there.

Maintain the current physical basis columns as a combination of
their own two pair axes and \(O(q)\) common axes. This holds
because, after within-pair changes, the product of the forest
shears differs from identity only in its hub rows. The number
of hub runs is \(O(q)\) even in the intermediate forest.
On a direct unit or a whole stretch, updating these columns at
the end costs \(O(pq)\). There are \(O(p)\) actual additions or
two-coordinate changes, each using \(O(q)\) coefficients, and
the active list of hub rows can be updated or compacted by
a scan of the stored coefficients. A hub that ceases to occur
can be dropped after undoing its last shear, keeping the pair
changes separate. The same operations on the rectangular table
cost \(O(pq)\) per unit or stretch, since black additions number
\(O(q)\) and white additions \(O(p)\). They include contacts to
the future pairs kept in reserve.

For the reference columns of a stretch, precompute \(f_s\) on
the \(O(q)\) common physical axes throughout the stretch.
Each of the \(O(q)\) exceptional coefficients of \(\theta_s\)
changes only twice, so its contributions there take \(O(q^2)\)
in total. Add the identity contributions individually and sort
the change lists by stage. For a private coordinate of a pair,
evaluate \(f_s\) by summing the exceptional contributions in
\(\widetilde O(q)\). The \(O(q)\) common entries are also
available in that time by binary searches. Thus one source
test on a current column takes \(\widetilde O(q)\).
For a complete one-unit scan we may evaluate all entries of
the physical row and apply it to the current basis in \(O(pq)\)
apart from the same list searches.

A complete unit costs \(\widetilde O(pq)\), including the scan
and actual updates. The preceding event implementation costs
\(\widetilde O(pq)\) for a whole stretch. Store only the new
nonzero additions at each stage of a run. By
\eqref{upper:badunits}, the number of complete units and
starts of stretches is \(O(qD_*)\). This proves
\eqref{upper:internal}. For a full observation the initial and
final forest products on exterior rows use \(O(q)\) run shears
and within-pair changes. This gives the asserted external work
without any arm assumption.

\subsection{Two surviving axes bound the number of additions}

Call the \(k\) flipped pairs distinguished for this proof.
Partition the positive branches having distinguished descendants
by their exact nonempty set \(J\) of such descendants. Each class
is a chain. There are at most \(2k-1\) classes, by adjoining
missing singleton sets to the laminar family and counting the
nodes of the inclusion forest with at least two children.

\begin{lemma}\label{upper:trace}
Consider a chain above the first merge containing all of \(J\)
with all other inputs empty. Suppose a nonzero degree-two
output has price sum at most \(b_*\) below the input price.
A final contact contraction is allowed in taking this output.
Except for \(O(1+b_*)\) branches, the number of nonzero
additions of \eqref{eq:shear} on the chain is \(O(q)\) on black
and \(O(p)\) on white.
\end{lemma}

\begin{proof}
Take a nonzero expansion term contributing to that output.
Contractions and basis changes preserve or lower price, and
each positive length traversed without exactly two exposed
axes including the hub costs at least twice that length, unless
the exposure is empty. Empty exposure is impossible since no
further nonempty inputs join. Exposure cannot increase here.
Exclude the first merge, all stages before only two axes remain,
and the stages with two axes missing the hub. There are
\(O(1+b_*)\) such exclusions.

Follow the two surviving factors through each shear, assigning
a nonvanishing term of the exterior expansion. Add elapsed
length to prices. Each factor stays at its adjusted price except
for downward jumps in the shears and upward traversal of a
hub interval when it occupies the hub. The total of the drops
is at most \(b_*\). On each of the two tracks discard a hub
interval starting strictly below a previously attained maximum.
Such a traversal decreases the deficit from that maximum by
at least one by integrality, and the drops pay for all increases
of deficit. Hence at most \(b_*\) further intervals are discarded.
The remaining hub intervals on each track have disjoint interiors.

Now follow each coordinate label independently, starting when
it enters the chain. Its adjusted price is constant until it
is a hub. Start another constant interval when it ceases to
be a hub. By Lemma~\ref{lem:hubs}, over all labels this creates
\(O(q)\) constant intervals of black labels and \(O(p)\) of
white labels. Consecutive uses of one hub add only one break.
By \eqref{eq:band}, a coefficient on one constant interval can
be nonzero at most twice on each track, because its price has
to be in the corresponding closed hub interval. This proves
the claim.
\end{proof}

By the arm condition this argument applies with loss zero before
the pivot. The bottom merge of each chain and a constant number
of exceptions per chain can be paid for in full. Thus the totals
are \(O(q k)\) black and \(O(p k)\) white additions. The same
is true immediately after the pivot, for the flips back to the
old origin. Indeed, on each affected branch the old empty and
the old chosen responses are independent. The invertible change
of the tight one-coordinate space in Lemma~\ref{lem:pivot}
takes the old chosen input to the new empty input up to scale.
It therefore takes the old empty input to a response with
a nonzero arm. A self-contact from above satisfying the price
bound at the outlet can change only the scalar of the tight
response, as proved in Section~\ref{sec:forest}. This also
explains why the two parts of the present lemma can be used
separately.

Undo just the branches containing distinguished leaves.
The other maximal subtrees are left in their outlet bases.
For an internal calculation we can still materialize the entire
subtree table. A branch avoiding the flips has the same reading
by \eqref{eq:hubkernel}, so its basis need not change.
By the bordered dimension count in Lemma~\ref{upper:masslemma},
both the number \(2k\) of flipped axes and the number of black
axes after the pivot are \(O(q)\).
The internal pivot data are computed by Lemma~\ref{upper:bulk},
retaining the old bases on those subtrees. In the run calculation
one can split at the first affected stage, adding at most
\(O(q)\) runs. For the external rows the two sparse lists of
changes already proved suffice. Use the same lists on the two
sides of the actual principal pivot, changing color only at
the pivot itself.

\subsection{Which repaired branches require a dense correction?}

For the rest of the proof call the table just before the cost
increase old. Let \(B_*=O(k)\) be the total increase.
For each old class \(J\) take its top branch \(U\) and consider
the instant when \(U\) has been repaired, before work above it.
Apply all contractions inside \(U\), including the cross contacts
of the new roots there. For the input \(J\) the physical
degree-two vector is unchanged. In fact it is given by
\eqref{eq:contract} on the same physical matrix, with two axes
left free. Internal basis changes simply express it in different
coordinates. By the arm assumption its old maximum component
price equals the old input price. This maximum does not decrease
under repair. Expressing each new vector in the old basis uses
only old axes below or at its new price by
\eqref{upper:pricegap}, and taking exterior products gives the
assertion. Thus a new nonzero two-axis component has loss at
most \(B_*\). The new branches containing all of \(J\) at this
instant form one chain. Lemma~\ref{upper:trace} bounds their
additions by \(O(q)\) and \(O(p)\), apart from \(O(1+B_*)\)
exceptions.

We explain why these snapshots suffice up to few further
exceptions. During the repair of any old branch, count the
growing and shortening groups containing a nonempty proper
subset of the distinguished leaves of that branch. In an
open unit assign to each such group an ordered pair of
distinguished leaves, one inside the group and the other
outside it but in the old branch. These ordered pairs are
distinct in that unit, and have \(s(x,y)=0\). By
\eqref{upper:lost} the total is \(O(k^2 D_*)\).
Each final positive branch containing a distinguished leaf
was either left unchanged or had its last creation or
modification during a growth or shortening of that branch.
Include all changes made when restoring \eqref{eq:band} in
the adjacent unit. A disappearance followed by creation is
counted as a new branch. If the last change involved just
a proper subset, count the branch as an exception just paid
for. Otherwise its distinguished set \(J\) was all of the
distinguished set of the old branch then being processed.

The branch was present with its final coefficients in the
snapshot for \(J\), since that snapshot is taken at the end
of the topmost old branch with this set. Unchanged branches
with distinguished leaves are covered by the same snapshots.
Altogether, apart from \(O(k^3)\) branches, the final additions
on branches with distinguished leaves number
\(O(q k)\) and \(O(p k)\) respectively.

\paragraph{Operations away from the distinguished leaves.}
Take a nondistinguished leaf \(y\) and fix a distinguished
leaf \(x\) in the lowest old branch above \(y\) having one.
If none exists, no repair includes \(y\). The old motions
involving \(y\) are exactly those containing both \(x,y\),
counting also unchanged branches in the sense of
Lemma~\ref{upper:stability}. A unit acting on \(y\) in a
group without distinguished leaves has \(s(x,y)\ne1\).
Thus by \eqref{upper:lost} there are at most \(D_*\) such
units per leaf. Charge an opening to its last shortening
unit, and combine corrections made while a branch stays
outermost into its shear. On groups without distinguished
leaves the numbers of actual additions, reversals and
within-pair changes are therefore \(O(qD_*)\) on black and
\(O(pD_*)\) on white.

The following order gives the correct change of outlet basis.
First undo only the old branches with distinguished leaves,
from the top down. Then execute in chronological order only
the internal repair operations on groups without distinguished
leaves, also combining within-pair changes on distinguished
leaves at the end. Finally apply from bottom up the shears of
the final branches containing distinguished leaves.
To check this, temporarily strip off all current branches with
distinguished leaves at each stage of the internal calculation.
Creating, changing or opening such a branch has no effect on
this stripped basis. Any group without a distinguished leaf is
acted on in exactly its current coordinates. Induction over
the operations proves the order asserted. The record of these
operations can be kept in the internal time bound by listing
the changes and the distinguished counts at each affected
group. Unchanged old subtrees retain their counts, and counts
add on grouping.

\paragraph{Exterior work.}
The lists proved sparse cost
\[
       O((H^2p+\mathcal N q)k)=O(\mathcal N a k)
\]
on the specified exterior rows. The internal work
\eqref{upper:internal} and the subtree cost of
Lemma~\ref{upper:bulk} fit \eqref{upper:lightrate}, since
\(a\le H\). It remains to apply the final exceptional shears.
We need not know the particular terms witnessing
Lemma~\ref{upper:trace}. Drop the \(C k^3\) final shears largest
in number of black coefficients and the same number largest
in white coefficients among the branches with distinguished
leaves, or all of them if fewer. Here \(C\) is a fixed sufficiently
large constant. Sorting the listed counts suffices, and the
remaining sums cannot be larger than the proved bounds.

The difference of the true product and the product with omissions
has rank \(O(k^3)\), by changing one factor at a time. Each
product differs from identity in only \(O(q)\) rows, since
inherited runs can still be combined. Compute these rows, take
their difference and factor it by ordinary elimination, all in
\(O(p q^2)\) operations. In this calculation within-pair changes
have already been done, and the product is just the final list
of shears. We thus have a correction supported on \(O(q)\)
input rows of rank \(t=O(\min(q,k^3))\) on each color.
Apply it to the saved exterior data from before this product
and add to the result with omissions.

Tile exterior rows in groups of \(a^2\) and columns in groups of
\(a\), rounding sizes by constant factors. Both products of
the rank factorization use dimensions bounded by constant
multiples of \(a^2,a,t\) in some order. On black coordinates
the number of tiles is \(O(\mathcal N/a^2)\). On white coordinates
it is
\[
       O\bigl((1+H^2/a^2)(1+p/a)\bigr)
                           =O(\mathcal N/a^2).
\]
For \(k\le a^{1/8}\) use \(U(2,1,3/8)=3\).
Otherwise \(U(2,1,1)=3+1/8\). By Lemma~\ref{lem:mm}
the cost per tile in either case is \(\soft a^3 k\).
This proves \eqref{upper:lightrate} and finishes the proof
of Lemma~\ref{upper:light}.

\section{The cost of changing large components}\label{upper:large}

We prove the bound for a period of the upper band. Only large
branches need to have small total length on a path. Depth bounds
in the following argument are completely independent of the
lengths inside the light subtrees.

\begin{proposition}[Physical work in a period]\label{upper:period}
Start with the outlet table and normalized forest. Let \(H_0\)
bound the initial sum of lengths of large branches on each path.
Between searches allow ordinary motions of total duration \(L_0\).
Before each successful exchange there is no neutral. An exchange
flips \(k\) pairs in a given tight choice consuming \(t\)
singletons, followed by observations of its flipped pairs.
Allow a full observation also at entry. Suppose that, up to
polylogarithmic factors,
\begin{equation}\label{upper:periodbudget}
   H_0+L_0+\#\{\text{exchanges}\}=O(R),
                  \qquad \sum (k+t)=O(\rho).
\end{equation}
Then the total time for these operations, excluding finding
the exchanges, is \(\soft N\rho R\). At each search the whole
outlet table, including its self blocks, is available. The sum
of \(\bar m\) of branches opened in ordinary motions or during
repairs of large branches is \(\widetilde O(\rho R)\).
\end{proposition}

We first give an algebraic consequence of the absence of neutrals.
Its role is to control the overlap of price intervals in the
\emph{new} forest. Applying a separate estimate from the light
case to every set of distinguished descendants would give a
power of the number of flips.

\subsection{Following all flipped pairs simultaneously}

Call the flipped pairs distinguished. Before the pivot, on every
positive branch with distinguished leaves the tight response
of the specified flips has an arm. A zero response would prevent
the exchange. A nonzero scalar by itself, or indeed any nonzero
tight scalar, would give a neutral by taking the empty input
everywhere else. This proves the hypothesis of
Lemma~\ref{upper:light}. For the rest of this subsection, use
the pivoted origin, and call the table immediately after the
pivot and before increasing costs old.

\begin{lemma}\label{upper:jointtrace}
In each old positive root \(U\) with distinguished set \(J\ne
\varnothing\), two physical test rows can be fixed so that in
the repaired forest on \(U\), the input \(J\) with these tests
has a nonzero scalar expansion term passing through every
positive branch containing distinguished leaves with nonempty
exposure. The total loss of price in these terms, summed over
roots, is \(O(k)\). Before the pivot and immediately after it
the analogous simultaneous passage is possible with zero loss.
\end{lemma}

\begin{proof}
Before the pivot take the functional on the root's tight
response that extracts its scalar. It is one on the empty
input and zero on all nonempty inputs by absence of neutrals.
Under the invertible transformation of Lemma~\ref{lem:pivot}
it becomes a homogeneous functional on the old responses
nonzero on \(J\) and zero on all other inputs. Indeed the
input labels are translated by symmetric difference with \(J\),
with nonzero scalar normalizations. Homogeneity follows from
the common shift of the two score bounds there. It vanishes
on the new empty choice. Thus it is a linear functional of
the arms of one price. Take the two tests to read the hub
coordinate and this arm functional, with test prices opposite
to the prices they read and with zero mutual contact. Pull
these rows back to physical coordinates.

Let \(r(T)\) denote the principal Pfaffian of \(T\subseteq J\)
with these tests, \(c(T)\) its old pair input cost and \(b_0\)
the test price sum. By expansion in the old outlet basis
and the price bound,
\begin{equation}\label{upper:two}
\begin{split}
 &r(J)\ne0,\qquad c(J)+b_0=0,\\
 &T\subsetneq J,\quad r(T)\ne0
               \quad\Longrightarrow\quad c(T)+b_0>0 .
\end{split}
\end{equation}
In the repaired forest the tests are feasible by outlet
domination. Their physical Pfaffians have not changed.

In the full expansion of \(r(J)\), impose empty exposure at a
nonempty family of the new branches containing distinguished
leaves. For each such branch \(A\), write \(J_A\) for its
distinguished leaves outside all strictly smaller imposed
branches. Let \(T\) be the distinguished leaves outside the
whole family. The sum of terms with these restrictions equals,
up to a common sign,
\begin{equation}\label{upper:factor}
                  r(T)\prod_A\Pf C[D(J_A)] .
\end{equation}
Indeed imposing a scalar at a branch evaluates the internal
contractions to that scalar and supplies the empty choice to
the rest of the computation. Do this from descendants to
ancestors. All exterior inputs have even size and the empty
factor is one. This also proves the formula for nested
restrictions. The matrix in \eqref{upper:factor} is the
physical matrix at the pivoted origin.

If all internal factors are nonzero then \(c(J_A)\ge0\)
by feasibility before the increase. Hence
\(c(T)+b_0=-\sum_A c(J_A)\le0\). Since \(T\) is proper,
\eqref{upper:two} makes \eqref{upper:factor} zero. Inclusion
and exclusion leaves a nonzero sum of terms avoiding all
these events, also in characteristic two. Choose one such
term. Its total loss is the increase on \(J\), by the equality
in \eqref{upper:two}. The same proof with no increase applies
immediately after the pivot. Before the pivot expand the
given tight exchange. For a nonempty family of empty-exposure
events a minimal branch in the family would need a nonzero
tight scalar on a nonempty input, which is impossible.
This proves the last assertion. The choices of terms and
test rows are used only in this proof.
\end{proof}

\begin{corollary}\label{upper:overlap}
On any consecutive chain of branches containing distinguished
leaves, let \(j\) count nodes with distinguished leaves in
at least two children, and \(e\) the loss on its stages of
the term of Lemma~\ref{upper:jointtrace}. Its closed adjusted
hub intervals have maximum overlap
\begin{equation}\label{upper:chainoverlap}
                             O(1+j+e).
\end{equation}
Over disjoint lists of stages in one forest the sum of the
\(j+e\) terms is \(O(k)\).
\end{corollary}

\begin{proof}
Set aside the first stage and each join counted by \(j\).
In a remaining consecutive piece no further distinguished
leaf enters, so the off-chain inputs are empty. Since exposure
is nonempty, each stage with more than two exposed axes or
with the hub missing loses at least two. Remove such stages.
On each remaining stretch use the two tracks in the proof
of Lemma~\ref{upper:trace}. Apart from intervals charged to
drops, each track contributes at most two closed intervals
at a point. This proves \eqref{upper:chainoverlap}, since
the number of stretches is \(O(1+j+e)\).
There are at most \(k-1\) joins in the whole forest.
\end{proof}

\subsection{Applying shears on a chain}

Put \(s=N/\rho\). On a set of size \(a\) measured by
\(\bar m\) there are at most \(2a\) black and \(sa\) white
axes. Say the number of exterior rows is bounded by \(M\)
in these units when there are \(O(sM)\) rows acting on black
and \(O(M)\) acting on white. A test row can always be counted
as one in these units. We give two bounds, one for applying
a change to the whole table at once and the other for applying
it to rows needed at a later stage of the same calculation.

\begin{lemma}\label{upper:chainapply}
Take \(u=\widetilde O(R)\) nested stages on sets of size at most
\(a\), with \(a=\Omega(R)\) and \(a=O(\rho)\). Let \(D_0\)
bound the overlap of their adjusted hub intervals. Their
product, or its inverse, can be applied to external rows as
follows.
\begin{enumerate}
\item With \(M=\rho\), the cost is
\(\soft Na+NR D_0\).
\item With \(1\le M=\widetilde O(\rho)\) and
\(D_0=O(1+p_*)\), the cost is
\(\soft NM+NR p_*\).
\end{enumerate}
The lists of nonzero coefficients and the prices and lengths
are given. In the second assertion the parameter \(p_*\) need
not be known to the algorithm.
\end{lemma}

\begin{proof}
Use a separate copy of an axis for each constant-price interval
in adjusted coordinates as in Lemma~\ref{upper:trace}.
There are \(O(a+u)\) black and \(O(sa+u)\) white copies.
For one row the value used at a hub is its original entry
or its previously saved value at that hub, plus the contributions
received in the intervening copy. There are at most \(D_0\)
such contributions. This statement holds in reverse order as
well. Make the incidence lists by sorting the sparse additions
on each axis by stage. Hence the pivot values can be obtained
on all the rows by \(O(sM u D_0)\) operations once these lists
are given. It remains to apply all the contributions to all
copies, summing them back to the axis labels at the end.
The list preparation costs \(\widetilde O((sa+u)(1+D_0))\)
since a coefficient can occur only in the corresponding hub
interval by \eqref{eq:band}.

For parameters \(1\le z\le M,\ 1\le d\le\sqrt z\), allowing
constant-factor rounding, sort each color of copies by
adjusted price and divide into blocks of \(z\) black or
\(sz\) white copies. In a block gather the intervals that
meet it and split those into groups of \(d\). The total number
of groups over both colors is
\begin{equation}\label{upper:intervalnumber}
      \widetilde O\bigl((1+a/z)(1+D_0/d)+u/d\bigr).
\end{equation}

An interval partly covers at most two end blocks, and a
whole block is covered by at most \(D_0\) intervals. Here
\(u=\widetilde O(a)\) has been used in the number of blocks.
These lists can be constructed by sorting endpoints and
enumerating the blocks in each interval. For one group use
the matrix of saved pivot values and the coefficient matrix
on that block, with zeros for ineligible copies. Tiling at
width \(z\) on both outer sides and using \eqref{eq:thin}
gives time \(\soft s M z\), including the padding and the
additions.

For the first assertion choose \(z=a^2/\rho,\ d=a/\sqrt\rho\),
clipping \(z\) to \(\rho\) and \(d\) to \(\sqrt z\) if necessary.
Since \(a=O(\rho)\) this affects the bounds only by constant factors.
Equation~\eqref{upper:intervalnumber} gives \(\soft Na+NRD_0\),
as \(z u/d=\widetilde O(a)\) and \(a/d=O(\sqrt\rho)\). Computing
pivot values and preparing lists are also covered. For the
second assertion with \(M\ge R\), take \(z=M^2/\rho\),
\(d=M/\sqrt\rho\), clipping \(z\) to \(M\) and \(d\) to
\(\sqrt z\) if needed. This loses at most logarithmic factors.
The terms without \(D_0\) cost \(\soft NM\) since
\(s M(a+z+zu/d)\soft NM\). The coefficient of \(D_0\) is
\(\soft s M(a+z)/d\soft NR\), and its constant part fits
\(NM\). Computing the pivot values takes
\(O(sM uD_0)\soft NM+NRp_*\). Finally, for \(M<R\)
apply the sparse lists directly. The cost
\(\widetilde O(sM a(1+D_0))\) satisfies the second assertion.
This proves the two bounds.
\end{proof}

\subsection{Length and three charges for repairs}

Let \(H_>\) denote the greatest sum of large lengths on a path.
A tight pivot leaves \(H_>\) unchanged by Lemma~\ref{upper:masslemma}.
During a motion it grows at speed at most one because the
affected top components are disjoint. Repair cannot increase
it. In fact the reconstruction below an old branch can add at
most one large unit per unit of the old length on any axis
path. Below a light branch no large unit can be added.
Thus in the period
\begin{equation}\label{upper:H}
               H_>\le H_0+L_0=\widetilde O(R).
\end{equation}

For any large branch \(U\) write \(a_U=\bar m(U)\). Use the
three functions
\[
       \varphi_1(x)=x,\qquad \varphi_2(x)=x^2,\qquad
       \varphi_3(x)=x\log(2+x)
\]
and the potentials
\[
           P_i=\sum_{U\ {\rm large}} \varphi_i(a_U) l_U .
\]
These are for analysis only. In one unit of repair of an
old large \(U\) let \(G\) run over the growing large branches,
including new ones, and \(F\) over the shortening large
branches. The charge is
\begin{equation}\label{upper:delta}
       \Delta_i=\varphi_i(a_U)-\sum_G \varphi_i(a_G)
                                  +\sum_F \varphi_i(a_F)\ge0 .
\end{equation}
Indeed the growing pieces are disjoint and \(\bar m\) is
additive. An unchanged branch can be counted as growing
alone, with zero charge. Subtraction of all old lengths and
addition of all motions shows that the sum of these charges
is exactly the decrease of \(P_i\) from repair. In ordinary
motions count also the shortening terms as charges, with
the growth terms as a budget for increases.

The total size on an antichain is \(O(\rho)\). Thus the initial
potentials plus ordinary growth are bounded by
\[
 O\bigl((H_0+L_0)\varphi_i(C_0\rho)\bigr)
\]
with a fixed constant \(C_0\).

A pivot can change \(\bar m\) by at most one at a branch,
and only on paths from the \(k\) distinguished pairs.
There is no jump at the cutoff, since the status uses \(m\).
By \eqref{upper:H} the three increments are bounded by
\[
             O(k H_>),\qquad O(\rho k H_>),\qquad
                          O(k H_> L(\rho)).
\]
All three potentials are nonnegative. Summing therefore gives
\begin{equation}\label{upper:charges}
 \sum\Delta_1=\widetilde O(\rho R),\qquad
 \sum\Delta_2=\widetilde O(\rho^2 R),\qquad
 \sum\Delta_3=\widetilde O(\rho R),
\end{equation}
including the specified ordinary shortening charges.

Here are the consequences of \eqref{upper:charges} used below.
\begin{enumerate}
\item In a repair unit \(\Delta_1\) pays the size of everything
outside the growing large branches. This includes all shortening
branches, light ones included, as well as single pairs changing
basis. An opening is paid by the preceding shortening unit.
In an ordinary motion an opening of a large branch is paid
by a large shortening. The light openings in ordinary motions
also cost in total size \(O(\rho L_0)\), by disjointness of
shortening pieces at each time. This proves the opening assertion
of Proposition~\ref{upper:period}.
\item For any growing branch of size \(a_G\le 2a_U/3\), charge
its size to a constant times \(\Delta_3\), or to \(\Delta_1\)
for a light branch. Indeed on the large ones the difference
in logarithms is at least
\(\log((2+a_U)/(2+2a_U/3))\), bounded away from zero.
These charges for different groups in the same unit add.
\item Weight a black axis by \(1/2+\lambda\) and a white axis
by \(\lambda\). The total product weight of ordered pairs of
axes in \(U\) outside a common growing large group is bounded
by \(\Delta_2\). This follows by expanding the squares.
\end{enumerate}
In the first two items we can spend \(\soft N\) operations
per unit of size. In the third we can spend \(\soft s\)
per unit of product weight.

\subsection{Executing a given exchange}

Fix one successful exchange. Group the large branches by
\(\bar m\) in geometric ranges \([A,4A/3)\), using successive
endpoints starting at \(R\). In each range there are disjoint
chains. Indeed two disjoint descendants of size at least \(A\)
cannot fit in an ancestor of size less than \(4A/3\).
Restrict to branches with distinguished leaves. These form
an upward closed family, so the restricted chains are still
consecutive. The sum of their top sizes is \(O(\rho L(\rho))\).
All these lists and the distinguished counts can be obtained
by tree traversal and sorting. In all there are
\begin{equation}\label{upper:numberlarge}
 \#\{\text{large branches}\}
    \le R^{-1}\sum_{U\ {\rm large}} a_U
    \le O(\rho H_>/R)=\widetilde O(\rho).
\end{equation}
This uses integral positive lengths. Ranges can be determined
by repeated rational comparisons. No numerical logarithms are
required.

Undo the shears on the affected large branches, first on the
highest ones. By Corollary~\ref{upper:overlap} and part 1 of
Lemma~\ref{upper:chainapply}, this costs \(\soft N\rho+NRk\).
The constant overlap allowance on a chain of top size \(a\)
is paid by \(Na\). The excess over all chains is \(O(k)\).
Apply the products to both sides for congruence.
At maximal light subtrees use Lemma~\ref{upper:light} with
\(H=R,\ a=R,\ \mathcal N=N\), and the distinguished list
inside each subtree. The hypotheses on both colors follow
from \eqref{upper:mass}. The cost here is \(\soft NRk\).
Unchanged maximal subtrees retain their outlet bases.

The now exposed physical pivot uses \(O(k+t)\) axes.
Its cost, including updating the entire rectangular table, is
\begin{equation}\label{upper:pivotcost}
                        \soft N\rho+NR(k+t).
\end{equation}
Use Lemma~\ref{lem:elimination} for the selected bipartite
block. The inversion costs \(\soft (k+t)^{9/4}\), the solves
against the remaining rows and columns cost
\(\soft N(k+t)^{5/4}\), and the large Schur complement uses
\eqref{eq:update} since \(k+t=O(\rho)\).

Here is the cost of the reconstruction data for the large
branches. On descent prepare their old physical readings,
on ascent apply all completed child changes to each ancestor
reading before choosing its hub. A shear is needed on at most
\(H_>\) such rows at its coordinates, and the sum of the
subtree widths at large branches is \(O(N H_>)\).
In a maximal light subtree touched, even a complete local
change to physical coordinates for this computation uses
only \(O(R)\) run shears and pair changes on the external
readings. Thus the cost in both directions is
\(O(N(1+H_>)^2+NR H_>)\) up to logarithms. One can carry
these rows by a stack of ancestors, using the current
coordinates of the untouched subtrees as physical axes.
The old readings needed for the kernels are taken before
the pivot.

For \(k>0\) all large-branch requests in \eqref{eq:hubkernel}
take time \(\soft (k+\rho) k^{5/4}\) by \eqref{upper:numberlarge}
and Lemma~\ref{lem:laminar}. The remaining multiplications
by \(C[U]\) can even be done directly in
\(O(NH_> k)\) since only the rows of \(U\) are needed there.
Use the old table saved on these axes. These bounds fit
\eqref{upper:pivotcost}. Maximal light subtrees reconstruct
their own affected hubs as in Lemma~\ref{upper:light}.
The choice of inherited hubs and the normalization
\eqref{eq:band} are made on ascent. Changing the pair bases
at the pivot by inverse transposes is included. To apply the
large shears to the entire table after the pivot repeat the
chain calculation in the pivoted forest, with the same
overlap estimate.

At the start of repair, store the pivoted large-branch readings
as fixed physical test rows. Undo the affected large branches
as above. Carry these rows through the light repairs as exterior
rows in Lemma~\ref{upper:light}. Their number at each subtree
is at most \(H_>\). Threshold counts such as
\eqref{upper:numberlarge} with a logarithmic excess may
always be handled in logarithmically many groups of rows.
At this point the bottom inputs of the large-branch repair
are ready. They are allowed to have split into several roots.

\subsection{The local work of one unit}

Consider one unit repairing an old large branch \(U\).
At its start let \(B_i\) be the current top pieces within \(U\)
and put \(a_i=\bar m(B_i)\). We claim a bound of
\begin{equation}\label{upper:localscan}
         \widetilde O\biggl(p_U+
                              s\sum_{i\ne j}a_i a_j\biggr)
\end{equation}
plus opening costs, given the contacts between distinct pieces
and the old source row in their bases. The internal entries of
each \(B_i\) are unnecessary until it opens. We will supply
the stated inputs in the next subsections.

Use Lemma~\ref{lem:source}, distinguishing the original top
piece of each main coordinate in a candidate or confirmed
direction. A pending candidate need never test a confirmed
direction from the same original piece. They already belong
to one provisional group, which cannot split during a scan.
Keep the confirmed order by color, with links skipping maximal
runs of one original piece, so the list omitting any specified
piece can be scanned in time proportional to the other entries
plus one. On appending, only the final run and its end need
updating. Equivalently store a pointer to a run record with
a mutable endpoint. The collision search resumes where it
stopped. A correction of a candidate does not change its main
index or color. For activation, keep lists of nonempty groups
of the opposite color among the unactivated stars, visiting
only their axes of that color. A two-axis corrected direction
still takes at most four individual entries per comparison.
The parent paths and membership changes have the near-linear
cost proved for Lemma~\ref{lem:source}. Thus one scan costs
\(\widetilde O(p_U+\sum_{i\ne j}b_{B_i}p_{B_j})\), within
\eqref{upper:localscan}.

After the scan each new group uses one actual shear and each
single pair a two-axis change. The groups are disjoint.
Store the blocks between children of a newly formed group in
the bases just before formation. Change each remaining cross
entry by the at most two terms on each side of its congruence,
and update the source row. A lone surviving branch can
normalize its additions at this time. All this fits
\eqref{upper:localscan}.

When a branch \(F\) opens, take the stored blocks if formed
during this calculation. The children have stayed fixed.
For a preexisting unexplored branch use its self block in the
reference outlet table and undo its initial shear, keeping
subsequent additions separately. This recovers the child cross
blocks and the child self blocks if they will be needed later.
On current external contacts use the actual inverse shear.
All these steps cost \(O(N a_F)\) per opening. There is no
full self-block write per unit on a continuing branch.

Sum \eqref{upper:localscan} over the period. For one exchange
the linear terms sum to \(O(N H_>)\). To pay for the other
terms, fix two axes seen in different top pieces at the start
of a unit. If they do not grow together in a large branch,
their product weight is charged to \(\Delta_2\). Otherwise
they can be seen in different pieces again in this repair
only after a common shortening unit. The branch containing
both has to open, and passing a repaired forest to the inlet
of its old parent does not separate them. Charge to the
shortening term of \(\Delta_2\) on such a branch. Consecutive
uses of this rule for the same ordered pair use different
shortenings. The one remaining uncharged encounter per pair
per exchange has total product weight \(O(\rho^2)\), because
the colors stay fixed during repair. Hence the whole local
work is \(\soft N\rho R\) by \eqref{upper:charges} and
\eqref{upper:periodbudget}.

\subsection{Comparing bases at two times}

Again split the old large branches with distinguished leaves
into chains in ranges \([A,4A/3)\). Process chains with
descendants first. For one chain let \(U_*\) be its top,
\(a=\bar m(U_*)\) and \(k_*\) the number of distinguished
leaves there. Within this chain process old branches from
bottom to top. At a stage introduce the side subtrees in
their already repaired bases. At the first stage include
all its children. During a chain call a growing branch
\emph{major} if its size \(\bar m\) exceeds \(2A/3\).
Such branches have intersecting supports, since \(a<4A/3\),
and there is at most one per unit. The others can be paid
for from \eqref{upper:charges} at rate \(N\) per unit of
size.

\paragraph{Major growth without distinguished leaves.}
The number of such units in the chain is \(O(k_*)\).
Fix a distinguished leaf in its bottom old branch and compare
it to every other leaf by \eqref{upper:lost}, at the instant
\(U_*\) has been repaired. The loss is \(O(k_*)\) per
comparison even if the other leaf is distinguished.
Multiply by the two axis weights of the other leaf and sum.
Each major growth unit in question contributes more than
\(2A/3\) because all its leaves have \(s(x,y)=0\) in
\eqref{upper:lost}. The total is \(O(a k_*)\), proving
the count. Over all chains the result is \(O(k L(\rho))\).

For a consecutive interval of stages in this chain compare
the entering and leaving bases, with the newly entering side
subtrees placed at their own entering bases from the outset.
The following product can be applied to any specified exterior
rows once the interval has been executed.
\begin{enumerate}
\item Undo the positive branches present initially that opened
during the interval, ancestors first. Re-creation on the same
support always receives a new identity.
\item On initially present surviving branches whose coefficients
changed, apply their difference. These changes are shears on the
same hubs since a surviving branch on its own set retains its
hub. The affected parts are disjoint. Once a branch persists,
its interior is fixed. Apply also the final within-pair changes
on exposed pairs.
\item Apply the shears of all branches created during the interval
that survive at the end, descendants first. Those of size at
most \(2A/3\) can all be processed first. The remaining major
branches are nested.
\end{enumerate}
This product follows by canceling common portions of the
two forest presentations. A branch born and opened inside the
interval is absent on both sides. A surviving old portion
uses its original interior even when it joins a new ancestor.
At most \(H_>\) new major branches remain, since their
creations used units of this old chain.

The first step and the smaller creations of the third are
paid by \eqref{upper:charges} at rate \(O(N)\) per unit
of size. With \(M\) exterior rows in size units, the second
step costs \(O(s M a)=O(NM)\), and \(O(Na)\) for the
whole table. Apply Lemma~\ref{upper:chainapply} to the final
major chain, using its currently known intervals. We verify
the following amortization of the overlap term. It holds
for any collection of disjoint processing intervals, including
intervals in distinct old chains in one repair.
\begin{itemize}
\item Count an interval of a major branch later opened once
towards overlap. The \(O(NR)\) charge is paid by the opening,
since its size is \(\Omega(R)\). A major branch without a
distinguished leaf contributes at most one, paid by the
major growth count above.
\item Of the major branches surviving to the end of the entire
repair, only the outermost such branch can change its coefficients
or length after the interval. Allow one unit of overlap for it.
The others have a surviving ancestor and are frozen.
\item The remaining major branches with distinguished leaves
form a consecutive chain in the final forest. Indeed a branch
between two of them must have been formed after the inner
and before the outer one, hence inside the interval. It too
has major size and a distinguished leaf and must have survived.
Use \eqref{upper:chainoverlap} on this chain. Changing the
point from which the adjusted prices are measured translates
all its intervals by the same constant.
\end{itemize}
These are counts of newly created branches. A creation belongs
to just one of the disjoint processing intervals. Hence in
\(D_0=O(1+p_*)\), apart from the payments by openings, the
sum of the \(p_*\) terms is \(O(k L(\rho))\), by
Corollary~\ref{upper:overlap} and the major growth count.
The argument uses future information only to prove this bound.

\subsection{Supplying the rows needed farther up}

At entry to a chain all lower chains have been processed.
The full table contains the bases of the ready side subtrees
and all old test rows needed above. Work on a separate copy
of the chain's blocks for its internal calculation. Bisect the
list of old stages, in bottom-up order, by the following rule.
\begin{enumerate}
\item Solve the lower half. At a single old branch do its
unit scans of \eqref{upper:localscan}, returning the contacts
between the resulting top pieces.
\item Take the rows of all side subtrees entering in the upper
half, together with the old test rows first used there.
Apply the lower half's change of basis on the columns it
processed, by the preceding interval comparison.
\item Solve the upper half.
\end{enumerate}
At entry to a recursive call, effects from earlier calls on
the needed rows have already been included. Rows between
side subtrees yet to enter require no action until one of
them enters. Thus the second step supplies exactly the cross
contacts and the physical test functionals for the upper
half. The lower half never reads the future rows. This is
why the interval product can be formed after all its adaptive
choices of hubs have been made.

Use for \(M\) the sum of the sizes of the entering side
subtrees in the upper half plus the number of test rows in
that half. At one recursion depth in a single chain the sum
of \(M\) is at most \(a+H_>=\widetilde O(a)\), and for a
nonempty upper half \(M\ge1\). Part 2 of
Lemma~\ref{upper:chainapply} thus charges \(\soft N\rho\)
for the \(NM\) terms over one exchange, including logarithmic
depths and ranges. At each depth the lower halves compared
are disjoint. The remaining charges just established are
\(\soft NRk\) and payments by \eqref{upper:charges}, with
at most logarithmic repetition.

When a chain is complete, apply its whole-interval change
afresh to the full table held at chain entry, once on each side
for a congruence and only on the coordinate side for test rows.
Use part 1 of Lemma~\ref{upper:chainapply}. The \(Na\) terms,
including the constant overlap on each chain, sum to
\(\soft N\rho\) per exchange. The other terms use the same
payments as before. This restores also the self blocks
needed by future openings.

\paragraph{Records and repeated comparisons.}
Assign fresh identifiers on creation and retire them on
opening. Record prices, parent changes and the coefficient
lists of the groups acted on in each unit, in \(O(p_U)\)
cells there. A continuing shear can change only entries of
its own support. Mark its surviving entries or store the
entire current list at the last change. No whole matrix is
copied per unit. For an interval use the touched records,
grouping by identifier and comparing creation and retirement
times to its endpoints. This lists the disappearing and
surviving changes and supplies the actual nonzero coefficients
for the interval products. Sorting and one additional scan
of \(O(N)\) labels per interval are allowed. At a fixed
recursion depth the records used are disjoint, with total
size \(O(N H_>)\) per exchange. The additional label scans
fit \(NM\) per interval. This also accounts for making the
copy of the initial blocks of a chain, charged \(O(Na)\).
In particular the case of few future rows never pays for
a dense list of zeros at every stage.

\begin{proof}[Completion of Proposition~\ref{upper:period}]
For a full observation at entry, apply
\eqref{upper:internal} to the maximal light subtrees with
\(q=O(R)\) and \(\sum p=O(N)\). The total internal
cost is \(\widetilde O(NR^3)\). For the external work of
Lemma~\ref{upper:light} use \(\sum q=O(\rho)\), taking actual
black counts on nontrivial subtrees. Changing individual
pair prices is linear. At the large branches prepare the old
readings and work by direct unit scans, this time paying
\(O(Na_U)\) up to logarithms on the entire table in each unit,
including transporting the readings of old ancestors.
This suffices for the disjoint group shears and all openings.
The sum \(\sum a_U l_U=O(\rho H_>)\) permits this once at
entry, without absence of neutrals.

For ordinary motions use the unit case of Lemma~\ref{lem:motion}
with the following convention. Apply Lemma~\ref{lem:source}
directly at each unit, omitting the preparatory hub changes of
Section~\ref{sec:prepare}. Keep the physical hub of every
positive branch continuing on its own support. At new mergers
inherit the hub whenever possible. In a unit the actual shears
and pair changes act on disjoint groups, as do the inverse
shears at openings. Thus direct rectangular scans, including
transport of external rows, take \(\widetilde O(N\rho)\).
In the two units of a common numerical move keep the same
physical source row at each selected site and continue the
temporary prices of \eqref{eq:temporary} across their joint
endpoint.

For each exchange the costs
outside the charges are \(\soft N\rho+NR(k+t)\) by
\eqref{upper:pivotcost} and the interval calculations.
All payments by \eqref{upper:charges}, including
\eqref{upper:localscan}, are \(\soft N\rho R\) over the period.
Adding by \eqref{upper:periodbudget} proves the assertion.
\end{proof}

\section{Maintaining the ordered flags}\label{upper:lifetime}

The physical basis at a branch is suitable for motion. At an
unchanged price we also need an order on the arms and the
corresponding witnesses to apply Proposition~\ref{upper:capped}.
Recomputing a complete system of such directions at every
search by Lemma~\ref{flags:terminal} would be too expensive.
Here we give an amortized construction. It pays for a newly
created list by looking at the exchange that will eventually
remove the list. The algorithm itself has no access to that
exchange.

\begin{proposition}[Lifetime of the flags]\label{upper:life}
In the period of Proposition~\ref{upper:period} take
\(\widetilde O(R)\) instants at which a search is required.
At each instant assume absence of neutrals, also after the
observations of an exchange before another exchange is made.
For every positive top component we can supply the ordered
directions of Lemma~\ref{flags:tri} with access to the real
witnesses. In the resulting top bases the whole contact table
is available. The additional time over the period is
\(\soft N\rho R\). A witness with \(k\) pairs can then be
read in \(O(1+k)\) time. The bound holds for every finite
prefix satisfying the hypotheses.
\end{proposition}

Include the instants just before and after each exchange,
the latter after observation and repair. Require absence of
neutrals there even when this is the last instant of the period.
A full observation at entry precedes the first instant. Products
and comparisons run on the frozen data of one instant. We first
specify what can be kept.

\subsection{Branches which keep their numbers}

A positive branch loses its identifier when it is opened or
when an exchange flips a pair under it. Re-creation always
receives a new number. An identifier that persists keeps
its children and all their numbers. When exposed at the top
it can change its length and the later additions to its
physical hub. Keep this hub fixed. The first-price part of
its reading at formation is unchanged, since later additions
have strictly higher price at that inlet. Normalizing on a
shortening does not change this part either.

Consider a persistent subtree \(U\) during a pivot outside it.
The change in its physical form is a self-contact with
nonnegative price sums at its outlet. Indeed, the old and
new sections on \(U\) in the proof of Lemma~\ref{lem:pivot}
use the same empty local input and the same local quotient
coordinates. The difference of these sections is the added
alternating form and respects the outlet flag. At the bottom
of its positive branch the only possible tight entries of
the difference in the sheared basis are between the hub
and an arm. Two nonhub prices have increased in sum by
twice the positive length. The later additions to the hub
do not affect the equal-price calculation at formation.

The scalar of every nonempty real input of \(U\) at its
full price is zero both before and just after this pivot.
Indeed a neutral confined to \(U\) just afterwards would
remain a neutral after the observations, since none of their
increases is in \(U\). The change of the tight scalar is
precisely the tight hub--arm difference acting on the tight
two-axis response. By fullness it vanishes on the entire
arm space. Thus even this difference is zero at equality.
Reversing the shear cannot turn a strictly positive price
sum into a tight one. The tight table and formation tests
inside \(U\) can therefore be kept. The same conclusion
holds for motions while the identifier persists. Only the
final lifting of ordered directions at its outermost
changed outlet may need an adjustment.

\subsection{Chains and the columns to be saved}

As in Section~\ref{upper:large}, group positive branches in
ranges \([A,4A/3)\) of \(\bar m\), now starting at one,
separating large from light even within a range. These are
\(O(L(\rho))\) ranges by Lemma~\ref{upper:masslemma}.
In a chain designate the next lower child in the chain as
\(H=(h,u_1,\ldots,u_l)\) whenever it exists. Here the
\(u_i\) are the ordered child arms, smaller indices preferred.
Call the other children side children. At the bottom take
all children as side children. All nodes use saturation
by \eqref{eq:full}, and no star neutral can occur by
Lemma~\ref{flags:tri}. Apply Lemma~\ref{upper:heavystar}
with this \(H\), or Lemma~\ref{upper:orderedone} at the bottom.
For sequences of white additions with an inherited hub on
light chains use Section~\ref{flags:runs}.

Let \(p\) be the physical hub vector of the parent in the
child outlet bases. Denote its full normalized reading by
\(\widehat f\), the first-price part by \(f\), and the
price of \(p\) at the inlet by \(\alpha\). Thus
\(f(p)=\widehat f(p)=1\). For a nonexceptional inherited
arm the new physical column is
\begin{equation}\label{upper:lift}
       z_i-\widehat f(z_i)p,\qquad z_i=u_i+\lambda_i q_i .
\end{equation}
Indeed \(z_i\in\ker f\) is the response before projection
\eqref{flags:drop}. Dropping the physical hub coordinate
and using the sheared basis for all others gives exactly
\eqref{upper:lift}. The resulting map on \(\ker f\) is
injective. These arms are homogeneous in the new outlet
coordinates. The scalar \(\widehat f(z_i)\) can be nonzero
only if the inlet price of \(u_i\) lies in
\([\alpha,\alpha+2l_U]\), by \eqref{eq:band} applied to
the homogeneous column \(z_i\).

A \emph{copy} of an ordered arm continues while it receives
only additions in \eqref{upper:lift}. At an exceptional
use or a local circuit that reads the arm, save its terminal
value and use a fresh name for the output. Store the values
at the current top of the chain as well. When the chain is
extended, continue the same copies across the former top,
retiring any top values no longer needed. Keep all side inputs intact,
using duplicates to make changes above them, and save the
physical hubs, the sources of interval additions, their
coefficients, the ordering and the witness records. A saved
value means a column in the physical pair space represented
by its construction and its contacts. In addition to the
ordinary outlet table keep the rectangular portion of
\begin{equation}\label{upper:stored}
                              \mathcal Z\trp C \mathcal Z
\end{equation}
including all self contacts, where \(\mathcal Z\) lists the physical
outlet axes, the saved columns and copies of the original
individual pair bases. These columns need not be independent.
Only the opposite-color rectangle is required.

On a chain of range \(A\) the saved columns number
\(\widetilde O(A)\) black and \(\widetilde O(sA)\) white,
where \(s=N/\rho\). The side subtrees are disjoint.
The number of large stages is \(\widetilde O(R)\) by
\eqref{upper:H}, and \(A=\Omega(R)\) there. On light chains
compress the white additions so the number of separate
stages is \(O(A)\) by Lemma~\ref{lem:hubs}. In a compressed
sequence there is just one inherited hub and two new
white directions per pair. For all other stages use the
color-specific exceptional and gate counts of
Lemma~\ref{upper:heavystar}. This proves the counts, including
the number of new names. Consequently \(\mathcal Z\) always has
\(\widetilde O(\rho)\) black and \(\widetilde O(N)\) white
columns, by disjointness of chain heads in a range. Witness
lists can be kept separately by Lemma~\ref{flags:trace}.
A single child record is linked directly to the represented
record, so the leaf retrieval bound following that lemma holds.

To remove an upper portion of a chain, recover an arm at
the desired time from the last saved value of its copy by
subtracting the intervening additions. These use saved sources
and hubs. There is a saved value just before each exceptional
use. In particular this never requires inversion of a dense
circuit on all the arms. To form new contacts apply the column
operations to the old rows and then apply the same operations
on the row side to the resulting columns. Only after these
reads are the old records discarded.

\subsection{A local degree argument for the number of additions}

The sources \(q_i\) in \eqref{upper:lift} can change many
times in one merge. We now show how to choose their intervals
to obtain a stronger bound than the total number of intervals.
All valuations in the argument are degrees of polynomials in
formal variables. They are used for analysis only.

At one application of Lemma~\ref{upper:heavystar} let
\(W_i^-,W_i^+\) denote the spans of the output directions
just before and just after the comparison of the terminal
arm \(u_i\), all before dropping the physical hub. Then
\begin{enumerate}
\item \(W_i^-\) has zero \(u_i\) coordinate and contains
all responses using \(h,u_j\) for \(j<i\) with arbitrary
side choices.
\item \(W_i^+\) contains all responses using \(h,u_i\).
\item In a nonexceptional comparison with \(\lambda_i\ne0\),
\(z_i\) is the only added direction of its color, and
\(q_i\notin W_i^+\).
\end{enumerate}
For the first two assertions, later groups used by a response
have already been tested as terminal groups. When they are
absent, the terminal comparison itself exhausts the choices
of the preceding groups. Use the failure characterization in
Lemma~\ref{upper:orderedone}. No use of \(H\) as an intermediate
group has an \(e(u_i)\) entry, since the hub is its common
input. For the third assertion use the surviving free entry of
the earliest member of the hub class in
Lemma~\ref{upper:heavystar}. Removal of any other entry of
its color in this comparison would make the arm exceptional.
We use both spans so that a direction of the other color
may be output in the same comparison.

\paragraph{Four additional axes.}
Give each arm of each side star a separate variable.
For a list \(I\) of extra axis or test labels write \([I]\)
for the polynomial summing the corresponding principal
Pfaffians with all side choices, weighting a choice by the
product of the variables of its selected arms. Test rows
use a consistent orientation and have zero mutual contact.
Use only the tight table of this formation. Let \(\nu\)
be the least total degree with nonzero coefficient, infinite
for zero. Each degree counts nonempty side choices.
For an arbitrary row \(e\) put
\[
 \begin{gathered}
 F=[f,h],\quad P_i=[f,u_i],\quad G_e=[e,h],\quad Q_{ei}=[e,u_i],\\
 A_{ei}=[f,h,e,u_i]=FQ_{ei}-P_iG_e .
 \end{gathered}
\]

For the identity, at each side star use its hub and the
variable linear combination of its arms, adding a unit edge
between these two columns. Taking that edge makes the empty
choice. The side-block Pfaffian is one by absence of neutrals.
Eliminate the side block and expand the remaining four-by-four
Pfaffian, using \([h,u_i]=0\) by the same absence. In
particular \(Q_{ei}(0)=e(u_i)\). The coefficients of
\(A_{ei}\) are precisely evaluations by \(e\) on the indicated
responses, up to fixed signs. Put \(r_*=\nu F\). This is
finite. Indeed a designated child carried up a chain is a
positive branch with at least two arms. The response space
\(\ker f\) has codimension one, so some response has
a nonzero coordinate on one of these arms, say \(u_i\).
Only a choice using \(h,u_i\) can leave that coordinate,
and its coefficient, with \(u_i\) omitted, is up to sign
the coefficient of the corresponding side monomial in \([f,h]\).

Call a nonexceptional arm with nonzero correction effective.
For \(e\perp W_i^+\) one has \(A_{ei}=0\), hence
\(\nu P_i+\nu G_e\ge r_*\). For a test with
\(e(q_i)\ne0\), which exists by the third assertion above,
\(e(u_i)=-\lambda_i e(q_i)\ne0\), so equality holds.
Thus on effective positions
\begin{equation}\label{upper:valuation}
    d_i=r_*-\nu P_i=\min_{e\perp W_i^+}\nu G_e,\qquad
                      0\le d_i\le r_* .
\end{equation}
These integers are nondecreasing since the annihilators in
the minimum are nested in decreasing order.

\paragraph{Reusing a source.}
Suppose \(i<j\) are effective and \(d_i=d_j=d\). For
any \(e\perp W_j^+\) compare the homogeneous pieces of
degree \(r_*\) in the two identities for \(A\). Writing a
subscript in parentheses for homogeneous degree, we have
\[
   F_{(r_*)}e(u_i)=(P_i)_{(r_*-d)}(G_e)_{(d)},\qquad
   F_{(r_*)}e(u_j)=(P_j)_{(r_*-d)}(G_e)_{(d)} .
\]
The test with \(e(q_j)\ne0\) makes both right sides nonzero.
The polynomial ring has no zero divisors, so the two
\(P\)-pieces are proportional by a fixed nonzero scalar.

Consequently \(e(q_i)\) and \(e(q_j)\) have a fixed nonzero
ratio on that annihilator. They have the same color and
price since the span splits by these grades. The ratio holds
already modulo \(W_j^-\). Indeed restrict a test annihilating
\(W_j^-\) to this color, then change just its \(u_j\) coordinate
to kill \(z_j\). This kills all the additional outputs of that
comparison. Both \(q_i,q_j\) are outside the designated arms,
so their values have not changed.

Reuse the preceding correction source whenever it remains
a nonzero multiple of the current one modulo \(W_j^-\),
rescaling its coefficient accordingly. This changes an output
by an earlier direction only, so all witness labels and spans
are preserved. The test is numerical. Follow the ratios of
old to new earliest columns of the class of \(h\) as recorded
in Lemma~\ref{upper:heavystar}, multiplying them on each
change. A nonzero ratio is exactly the required proportionality
on the remaining free entries. A zero ratio cannot be used
since the new earliest entry is free. Thus a change of the
reused source needs a strict increase in \(d_i\), without
ever evaluating \(d_i\). The numbers of sources and the bounds
on the local circuits do not increase.

Order the resulting intervals of effective positions. Extend
each from its first to its last effective position, allowing
zero coefficients in between, and omitting exceptional copies
which end at this stage. Give an interval forward number
\(a\) and reverse number \(b\), starting at one in both
directions. By \eqref{upper:valuation}, its effective positions
satisfy \(a-1\le d_i\le r_*-(b-1)\). Define
\begin{equation}\label{upper:g}
                         g=\min\{(a-2)_+,b-1\}.
\end{equation}
The shift by two allows the use of both \(W_i^-\) and \(W_i^+\).

\paragraph{What a real choice must spend.}
Consider a true tight exchange passing through a chain with
nonempty input from \(H\) and nonempty output at every stage.
Later we will specify when such a choice is used for accounting.
In the coordinates of an inherited copy at \(i\), call the
incoming arm earlier if it belongs to
\(\Span\{u_j:j<i\}\). This property persists at the output
by the first assertion about \(W_i^-\) and multilinearity.
In particular an output in \(W_i^-\) is earlier than the copy
at \(i\), after the common injective projection and lifting.

If the position \(i\) is covered by the above interval,
every \(e\perp W_i^-\) has
\(\nu G_e\ge(a-2)_+\). For \(a>1\) use the last effective
comparison in the preceding interval. Hence for all \(j\)
\[
                     \nu A_{ej}\ge (a-2)_+ .
\]
On the other hand use an effective position \(i'\ge i\)
of the same interval and take \(e_0\perp W_{i'}^+\)
attaining the minimum in \eqref{upper:valuation}. For \(j<i\)
one has \(A_{e_0 j}=0\), so \(\nu P_j\ge r_*-d_{i'}\ge b-1\).
Consequently
\[
               \nu A_{ej}\ge b-1
                         \qquad(j<i,\ \text{all }e).
\]
These estimates include positions with zero correction in
the interior of the interval. If fewer than \(g\) side
children are used, the first estimate forces the output
to be earlier. If the input was already earlier, the second
forces the output to vanish. A nonempty side response is an
actual linear combination of arms with no scalar, so its
expansion here uses exactly one arm at that side child.
Along a surviving copy in a nonzero passage, insufficient
side use can therefore occur at most once.

\paragraph{The ends and the physical hub.}
Only a constant number of intervals per stage have \(g=0\).
For their nonzero coefficients distinguish the cases where
the target price is that of \(h\) or is \(\alpha\). These are
price lists of one value, since a correction source has one
grade. Treat the other effective positions of these end
intervals by their priority order. In these latter intervals
use only the actual correction positions for now. We explain
below how to include intermediate zero positions as well.

If \(d_i=0\), the leading degree identity with
\(e(q_i)\ne0\) has \(G_e(0)=e(h)\ne0\).
This test may be chosen in the grade of \(q_i\). Hence the
price of the target is that of \(h\). If \(d_i=r_*\) then
\(P_i(0)=f(u_i)\ne0\), giving price \(\alpha\).
For the remaining effective positions, \(0<d_i<r_*\).
Thus \(f(h)=0\), and \(f(u_j)=0\) for \(j<i\) by the
preceding bound \(\nu P_j\ge r_*-d_i\).
Apart from the first effective position of a price different
from both specified prices, we also have
\(h\in W_i^-\). Indeed for the previous such comparison
\(i_0\), \(\nu G_e\ge d_{i_0}>0\) for all
\(e\perp W_{i_0}^+\), hence \(e(h)=0\).
Treat the first such position at each stage as an exceptional
local use, ending its copy. This is a numerical price test.
For a position between two effective ones of one of these
intervals use the preceding comparison for \(h\in W_i^-\)
and the following one for \(f(u_j)=0\) for \(j<i\).
Start the interval after the separated first use if needed.

With no side use the response on the incoming arm \(y\),
before lifting, is
\[
                         f(h)y-f(y)h
\]
up to sign. Under the three properties just proved this
is earlier, and zero on an already earlier input. Thus the
one-insufficient-use rule holds with required side use one
on these remaining intervals.

For the two price lists and the physical-hub additions
in \eqref{upper:lift}, consider a consecutive passage without
side use. The two adjusted prices of the actual axes follow
two nondecreasing tracks. In each stage one crosses the closed
hub interval starting at the adjusted \(\alpha\), and the other
is fixed. Indeed \(h\) and the actual arm \(y\) are homogeneous.
If their prices differ, the reading can hit only the one at
\(\alpha\), and \(f(h)y-f(y)h\) is a nonzero multiple of the
other vector. At equal prices the nonzero combination still has
that price. Dropping and lifting gives a nonzero vector on
the nonhub outlet axes of this same adjusted price. The price of the
incoming \(h\) is the endpoint of the preceding traversal,
apart from the very first stage. Thus a fixed adjusted price
can be in the physical interval or equal to one of the two
specified prices only a constant number of times. The
adjusted price of an inherited copy is fixed because it is
a nonhub at every output. This proves the same constant
bound on the number of price-list covers of that copy in
such a passage.

\begin{lemma}\label{upper:cover}
Group the intervals with \(g>0\) by dyadic \(L\le g<2L\).
Put the remaining intervals and price lists, including the
physical-hub additions, into a constant number of separate
groups with \(L=1\). Priority and adjusted price are separate
orders. A stage has \(O(L)\) intervals per group. In a true
nonzero passage as above, on any consecutive part \(I\) of
it, each surviving copy is covered in a group at most
\begin{equation}\label{upper:covers}
                           O(1+p_I/L)
\end{equation}
times, where \(p_I\) is the total number of nonempty side
children in the passage on \(I\). For light chains without
dyadic subdivision the aggregate bound is \(O(1+p_I)\).
\end{lemma}

\begin{proof}
The number of intervals follows from \eqref{upper:g}.
Each stage covering the copy either uses at least \(L\) sides
or belongs to the one-insufficient-use case, with the
price lists covered by the no-side calculation. The order of
survivors persists both in priority and in adjusted price,
breaking equal-price ties by fixed names. A restriction to
surviving copies thus preserves intervals. For the aggregate
bound simply count the stages with side use and apply the
same arguments between consecutive such stages.

In a sequence of inherited physical hubs with added white
pairs, Section~\ref{flags:runs} gives all new pair directions
first and the old arms unchanged in their nonhub coordinates.
With no side use earliness is preserved. With a side use
every nonzero output is on a new white pair and so precedes
all the old copies. The physical column of an old arm changes
only by \(-\widehat f(u)h\), so the same price count applies.
This proves the assertion also across those sequences.
\end{proof}

\subsection{Charging a list at its last use}

Keep the identifiers in a chain as a stack, bottom first.
When a branch persists all its children persist. Two chains
of one range cannot be joined together by adding a new parent
in that range. Thus changes delete an upper part of a chain
and append an upper part, starting a fresh chain if a stack
becomes empty. Make the following partition for analysis.
\begin{itemize}
\item The portion appended to one chain at an instant is
one creation interval, including the initial list at entry.
\item At a pivot the consecutive portion deleted from one
chain because it contains distinguished leaves is one
deletion interval. Use for it the actual tight exchange
just before deletion. Except possibly at its lowest stage
the designated child is used. The input and output on that
path have nonzero arms, since a nonzero tight scalar
would give a neutral before the pivot.
\item Give each opening without distinguished leaves its
own deletion interval. At the end of the period or of the
prefix under consideration delete all remaining identifiers
for accounting. Use individual stages for this last purpose
except that a sequence of white additions inheriting one
hub in a light chain is taken together.
\end{itemize}
All intersections \(D\) of creation and deletion intervals
are consecutive. In a fixed range their number is at most
the sum of the numbers of the two types of intervals. Indeed
each removal of an intersection exhausts the currently
uppermost creation interval or the current deletion interval.
The assumptions on a true passage in Lemma~\ref{upper:cover}
are available at deletion by a pivot. In the interior of
the intersection the order, the actual coefficients at
formation and the physical liftings coincide with those at
creation. Any surviving ancestor keeps the interior fixed.
Allow a single outermost stage where later additions to
the hub can have changed, as well as the single lowest stage
where the designated child need not be used.

Let \(A_D\) be the range parameter of \(D\). Write \(p_D\)
for its total side use in the indicated exchange, taking
zero on the exceptional end stages, openings without flips
and terminal deletions. We have
\begin{equation}\label{upper:lifecharge}
         \sum_D A_D=\widetilde O(\rho R),
                   \qquad \sum_D p_D=\widetilde O(\rho).
\end{equation}
For the second estimate charge each nonempty side to one
of its distinguished leaves. This happens at most once per
range and per large or light status on that leaf's path
in this exchange. Use \eqref{upper:periodbudget}.

For the first estimate count creation intervals and the
pivot deletions by the total size of chain heads at each
instant, \(\widetilde O(\rho)\). Openings during ordinary
motion or large repairs are paid by Proposition~\ref{upper:period}.
For openings in a maximal light subtree \(U\) being repaired,
compare each nondistinguished leaf to one distinguished leaf
in its nearest old ancestor having one. As in the proof of
Lemma~\ref{upper:light}, \eqref{upper:lost} gives
\(O(k_U)\) openings without distinguished leaves involving
that leaf, where \(k_U\) counts the flips in \(U\).
Summing with axis weights gives \(O(\bar m(U)k_U)=O(Rk_U)\).
Finally, at the end the remaining large branches have total
size \(\widetilde O(\rho R)\) by \eqref{upper:H}. On a light
chain the compressed number of stages is \(O(A)\), and
\(\sum A^2=\widetilde O(\rho R)\) over the final light chains.
The stack intersection count now proves the first estimate.

In one creation interval let \(c\) count its intersections
\(D\), and put \(p_*=\sum_D p_D\) for that interval.
For a consecutive part \(I\) let \(p_I\) use just the stages
in \(I\). It follows from Lemma~\ref{upper:cover} that the
coverage per copy in a large chain is
\begin{equation}\label{upper:actualcover}
                       O(c+p_I/L)
\end{equation}
for each group. The aggregate coverage in a light chain is
\(O(c+p_I)\).

A final compressed sequence satisfies the light assertion
even without a true passage, by the disjoint adjusted hub
intervals of Lemma~\ref{lem:hubs}. The constant allowance per
exceptional stage covers each order separately, since the
intervals at a fixed stage are disjoint in the priority
list, and the number of price lists there is bounded.
A deletion can be executed using the same estimate in reverse.
For a deletion interval let \(c'\) count its own intersections
\(D\). On a consecutive part of this deletion add the coverage
bounds from these intersections, again allowing both end stages
of each. This gives \eqref{upper:actualcover} with \(c'\) in
place of \(c\). The reverse computation need not know \(c'\).
Thus \(\sum A c'=\sum_D A_D\) on deletions, separately from
\(\sum A c=\sum_D A_D\) on creations.
In particular we have never assumed
that undoing an exchange immediately \emph{after} the increases
is tight.

\subsection{Computing the products without the future exchange}

First consider a known addition circuit in one creation interval
of a large chain. This includes the local gate lists. As in
Lemma~\ref{flags:circuit} end a copy at every local read,
including an exceptional use. A source for interval additions
belongs to the local circuit, or is a saved input such as
the physical pivot. At a fixed stage the additions in
\eqref{upper:lift} are simultaneous, with the already computed
scalar \(\widehat f(z_i)\). They never use a modified target
of that stage as an input.

Use the canonical time intervals of a balanced tree for the
lifetime of a copy while it receives only additions. At the
end of such an interval \(I\) add all contributions for its
targets, so all local inputs are current by their next read.
Take separately the color and the group \(L\). There are
\(\widetilde O(R L)\) addition sources counted with
multiplicity in \(I\), by \eqref{upper:H}. Each interval
of targets restricts to an interval in the order of copies
live throughout \(I\). Suppose there are \(x\) exterior rows
of the appropriate color and \(y\) targets. The area satisfies
\[
        v_*=\min(x,y)=\widetilde O(\rho),\qquad
        \max(x,y)=\widetilde O(N).
\]
For these data the cost of applying the contributions is
\begin{equation}\label{upper:area}
                        \soft xy c + NR p_I .
\end{equation}
This is in addition to preparing the lists and coefficients,
which we count below.

Indeed if \(v_*<RL\) apply directly the
\(O(y(c+p_I/L))\) contributions allowed by
\eqref{upper:actualcover}. Otherwise choose
\[
 d=\min\bigl(\lfloor v_*/(RL)\rfloor,\lfloor\sqrt{v_*}\rfloor\bigr),
                  \qquad z=d^2 .
\]
Then \(d\) is within a polylogarithmic factor of \(v_*/(RL)\).
Form blocks of \(z\) targets and gather the contributing
sources in groups of \(d\) for each block. As in
\eqref{upper:intervalnumber} whole-block coverage is bounded
by \eqref{upper:actualcover} and there are at most two partial
blocks per interval. Each product costs \(\soft xz\) using
\eqref{eq:thin} on \(z\)-row blocks. The total is bounded by
\[
 \soft xz\left[
      \frac{y}{z}\left(1+\frac{c+p_I/L}{d}\right)
                      +\frac{RL}{d}\right]
 \soft xy c+NRp_I .
\]
Here \(xdRL\le xy\) and \(xy/(Ld)\soft NR\).
The dimensions use neither \(p_I\) nor \(c\).
The scales \(L\) are determined by the numerical source
switches and order indices, independently of all valuations.
There are at most \(O(L(N))\) scales, where \(L(\cdot)\)
with an argument denotes the logarithmic function.

At any time-tree depth, target counts sum to at most twice
the number of names, since each lifespan uses at most two
canonical intervals at that depth. The \(p_I\) are disjoint
in time. For the full table the sum of the \(xy\) terms
is thus \(\widetilde O(NA)\) per depth, since each black
target is used with \(\widetilde O(N)\) rows and each white
one with \(\widetilde O(\rho)\). The local circuits have the
same bound. One can prepare lists by scanning all the
\(O(sA)\) positions up to logarithms at each of
\(\widetilde O(R)\) stages, including sorting and restricting
the intervals by binary search.

Thus the full application costs
\begin{equation}\label{upper:creationcost}
                             \soft NA c + NR p_* .
\end{equation}
For reverse application use saved values at the ends of
copies and the same grouping of the subtractions. The lists
can be restricted before discarding the old copies. Summing
over deletions uses \eqref{upper:lifecharge} in the same way.

\paragraph{Finding the local operations adaptively.}
When building a chain we need the contacts with its side inputs
at each stage before knowing the circuit of that stage.
Bisect the stages in time. Solve the lower half first. Apply
its now known circuit to the rows from side children of the
upper half and the readings needed in the upper half, before
solving that half. Each side child enters with its own ordered
directions ready, using their saved columns. Within a stage the
needed contacts are only those between different children.
Use Lemmas~\ref{upper:heavystar} and \ref{flags:trace} with
these contacts restricted to tight ones. Summing
\eqref{upper:heavybill} on a large chain costs
\(\widetilde O(s A^2)\), since both the number of stages and
the side black counts summed over the stages are
\(\widetilde O(A)\), with \(\widetilde O(sA)\) for the side
widths. The same bound suffices for the lowest stage with
no designated child.

At a fixed bisection depth the numbers of future rows sum
to \(\widetilde O(A)\) reading white and
\(\widetilde O(s A)\) reading black. Thus even allowing
all targets in each lower half, the \(xy\) terms of
\eqref{upper:area} sum to \(\widetilde O(s A^2)\) per internal
time-tree depth. The \(p_I\) terms there sum to at most
\(p_*\). The cost therefore fits \eqref{upper:creationcost}
since \(sA=O(N)\). All temporary calculations are local to
the bisection. With the choices determined, apply the recorded
circuit once on each side of the whole table.

\paragraph{Light subtrees.}
On a light chain \(A=O(R)\). Apply all nonzero additions
directly to the exterior rows. The aggregate coverage bound
and the numbers of black and white names give
\[
                \soft NA(c+p_*)\soft NA c + NR p_*.
\]
For the internal calculation we may work afresh in each
maximal light subtree at each instant, keeping the local
choices at surviving identifiers. Write \(P'\) for its
physical width and \(B'\) for one plus its black count.
There are \(O(B')\) separate stages after compressing white
additions. For ordinary stages even a full rectangular scan,
a local ordered computation and applying the local circuit
to all internal rows take \(\widetilde O(P' B')\) per
stage by Lemma~\ref{upper:heavystar} and the color-specific
gate counts. An arm inherited by addition costs at most
two scalar additions per exterior entry.

For a compressed sequence use the rule of
Section~\ref{flags:runs}. The two new white directions for
a pair are found using the incoming black arms and the pair
alone. Earlier black arms can change physical representatives
only by the common hub, and these changes can be read as
cumulative sums. Each inherited ordered arm receives only
a multiple of this same hub. At its fixed adjusted price
there are at most two eligible stages by \eqref{eq:band}.
We spell out how to obtain the scalar multipliers, even if
one physical reading is very long. In the entering child
bases the nonhub coordinate entries of an inherited direction
are fixed. Its current hub entry in the unordered basis
is zero. Each coordinate used by that direction has the
same adjusted price. For each such price restrict the
reading to the corresponding block of nonhub axes, treating
a later side pair as absent until entry. Only the at most
two eligible stages have to be evaluated there. Thus two
rows suffice, formed by joining the first and respectively
second restrictions on the disjoint price blocks. For a
pair entering later use its own first and second eligible
stages. There is no mixing of old arms with the new pair
in nonhub coordinates. Additional empty entries are set
to zero.

Evaluating these rows by the already recorded child circuits
takes \(\widetilde O(P'B')\) by direct traversal. On a new
white pair use its two local columns. Use the same rule even when
a sequence is extended at a later instant. Its decomposition
uses the inherited hub in the forest, independently of the
creation intervals. The ordered choices within the sequence
do not depend on its upper endpoint.
The cost of the pair tests and actually changing
the internal table is bounded by the same expression,
by scanning \(O(B')\) black contacts per white pair and
using the grouped additions. Consequently the internal work
within a maximal light subtree is
\(\widetilde O(P'(B')^2)\). Its sum over one instant is
\(\widetilde O(N\rho)\).

\paragraph{The physical readings used in lifting.}
A reading of a large stage is given on its entering unordered
axes. To evaluate it on lower saved circuits, first pull it
back through the ordinary physical shears and within-pair
basis changes. Then apply it forwards through the ordered
circuit. One such row can be processed directly within a
subtree of width \(P'\) in \(\widetilde O(P'R)\) time.
In the large portion each coordinate is in
\(\widetilde O(R)\) stages. For any lower light pieces use
the compressed sequence rule just given, with \(B'=O(R)\).
At one instant the sum of the subtree widths over the large
stages is \(\widetilde O(NR)\). Thus even computing the full
and first-price readings in this manner costs only
\(\widetilde O(N\rho)\) per instant. In the adaptive construction
one evaluates a row when its descendant circuits are ready.
For a light stage, using the same direct traversal on one or
two rows per compressed operation is included in the internal
work. The physical pivot \(p\) in \eqref{upper:lift} is
always an unordered axis, so this evaluation requires no
solve in the ordered basis.

\subsection{Maintaining contacts with the physical computation}

It remains to verify the availability of the saved columns
and their contacts. We give the implementation detail since
using an independent dense reconstruction of
\eqref{upper:stored} at every instant would lose the bound.

On a transition first identify the old branches to be removed.
If they are determined during a motion or repair, the physical
calculation of Proposition~\ref{upper:period} can first be
performed on a copy, recording the opening, creation and
pivot choices. Replay the same calculation with the saved
columns included. This is at most two executions of the
physical operations, and does not use any future exchange.
The extra rows and columns are never tested by the physical
algorithm. At the old instant remove the lost portions of
the ordered chains as described above. Retain the columns
of the surviving pieces. They have no support on the flipped
pairs or deleted singletons. Leave ordinary pair copies for
unflipped pairs. On the flipped pairs use the exposed axes
themselves, making new pair copies after the pivot in the
inverse dual bases. A change of a two-dimensional leaf basis
can always be recorded by its matrix against a fixed pair
copy. At a pivot, the update of all retained column contacts
is exactly the same Schur complement. For example for two
columns supported off the pivot the correction is the product
of their contacts with the pivot axes through the inverse
pivot block. This follows by substituting the linear combinations
into the pivot formula. Ordinary coordinate changes act on the
physical part of the table and transport the corresponding
exterior rows, while a saved physical vector itself stays fixed.

The row counts proved above permit this transport in
Proposition~\ref{upper:period}, in logarithmically many
groups if necessary. A motion can carry the extra rows in
the same way. In a unit its actual shears on disjoint groups
and its openings take \(\widetilde O(N\rho)\) on the whole
rectangle. These assertions include rows reading the same
physical subtree as their own support, since the computations
use the self blocks as well.

\paragraph{Saving the new physical hubs.}
Record a copy of the pivot axis of each required final
branch in its inlet basis, just before its shear. Consecutive
inherited uses need only one copy since its column is unchanged.
There are \(O(\rho)\) distinct runs by Lemma~\ref{lem:hubs}.
On replay we request only copies that will be retained.
For clarity, the following gives the cost in each part of
the physical calculation.
\begin{itemize}
\item In an ordinary motion or in direct unit updates a hub
column is available when it is chosen. Duplication copies its
row and column once. In a chain product of large branches in
a pivot the saved values at the hubs for all exterior rows
are already computed by Lemma~\ref{upper:chainapply}.
For the new branches of a large repair take them on the
whole-interval application at the end of the old chain
that created them. Smaller creations in this application are
made explicitly. The major chain again uses the saved values
in Lemma~\ref{upper:chainapply}. Later operations on a
surviving branch do not change its hub column.
\item On a light subtree the pivot calculation uses the sparse
lists of Lemma~\ref{upper:light}. On repair the operations
without distinguished leaves are also applied directly.
A new surviving branch without distinguished leaves was
formed by such an operation, so its hub can be copied then.
For the final product on the remaining branches allow a
read of each requested hub entry just before its shear.
These reads do not change the estimates for omitted shears.
Indeed compare the two linear maps returning the output
row \emph{and} this list of reads, with and without the
omissions. Changing one shear has rank at most one on the
joint output, because the change factors through the
single pivot value at that stage and earlier reads are
unaffected. Moreover the difference depends only on the
input entries at hub positions of the product, at most
\(O(q)\) of them. On \(p\) axes with \(q\) black as in
Lemma~\ref{upper:light}, both maps on these rows are
computed in \(O(pq^2)\) time by the same grouped products,
keeping each distinct hub entry at its use. The number
of additional outputs is \(O(q)\). Hence the rank correction
and tile bounds of that lemma apply without change.

\item At period entry we can make all required copies
directly. Undo the large shears at cost
\(\widetilde O(N\rho R)\) by \eqref{upper:H}. On the
maximal light subtrees use the full-observation bound
of Lemma~\ref{upper:light}. Traverse back up, saving the
hubs. This initializes also the individual pair copies.
\end{itemize}
For a batch of such reads under a known change of basis
apply the enlarged map on the column side and then on the
row side, including the newly supplied columns. This computes
contacts between two new copies as well. Additional rows
respect the two color bounds. In particular no physical
coefficient vectors of width \(N\) are materialized at
every white attachment of a run.

For a persistent piece whose outlet shear changed, the
ordered arms use the same \(z_i\) of \eqref{upper:lift}.
Change only the multiples of its physical hub, after evaluating
the new reading. The pieces needing this correction are disjoint
since an unchanged parent fixes its interior. One such pass
on the whole augmented rectangle costs
\(\widetilde O(N\rho)\) per instant, using the reading
calculation above. Now append all newly required ordered
parts in descendant-first order. The physical columns in
\eqref{upper:lift} and all side columns are available, so
the interval calculations give \eqref{upper:stored} at the
new instant.

\begin{proof}[Completion of Proposition~\ref{upper:life}]
The repeated work per instant is \(\soft N\rho\).
The creation and deletion work is bounded, by
\eqref{upper:creationcost} and \eqref{upper:lifecharge}, by
\[
                \soft N\sum_D A_D+NR\sum_D p_D
                          \soft N\rho R .
\]
The contact maintenance and initialization obey the same
period bound. Take from \eqref{upper:stored} the top arms
and their physical hubs, the remaining ordinary pairs and
the singletons, then keep tight cross entries. The directions
are homogeneous and satisfy \eqref{flags:leading}. This
supplies all the data asserted in the proposition.
\end{proof}

\section{The algorithm in the upper band}\label{upper:close}

We combine the two ways of assigning levels to arms. At a given
price we do not know how many successes there will be. For small
caps it suffices to keep the orders supplied by the preceding
section. With larger caps it can be worth computing cardinality
levels, since repeated changes at one slot will then be paid for by
the final flips in that slot. The threshold for doing so depends
on the cap and on the cost of the available digit algorithm.

\begin{theorem}[Upper band]\label{upper:main}
Let \(3/4\le a<1\) be fixed and rational, and suppose a digit
algorithm of exponent \(\sigma>3/2\) is available. From the start
of a digit we can reach an exhausted state with
\(v\le4096R\) and no neutral, retaining the normalized forest,
the physical table in outlet bases and the hypotheses for the
prefix estimate. The cost is
\begin{equation}\label{upper:all}
             \soft N\big(\rho^{5/2-a}+\rho^{1+a(\sigma-1)}\big).
\end{equation}
\end{theorem}

\subsection{One capped search}

Let \(U_0=2^{20}(\rho+1)\) as in Theorem~\ref{upper:cost}.
For cap \(1\le G\le\rho\) put
\begin{equation}\label{upper:gate}
 T=\begin{cases}
       0,& G^8<U_0,\\
       \lfloor\sqrt{U_0}\rfloor,& G^5<U_0\le G^8,\\
       \left\lfloor\min\{\sqrt{U_0G},U_0^a\}\right\rfloor,
                       &U_0\le G^5 .
    \end{cases}
\end{equation}
The comparisons need only fixed powers of indices. For instance,
if \(a=u/v'\), scan the integers \(d\le U_0\) testing
\(d^2\le U_0G\) and \(d^{v'}\le U_0^u\) in the last case.

Take the slots of Section~\ref{upper:walk}. For a slot with \(p_c\)
pairs and \(q\) black axes use cardinality levels if \(q\le T\),
and otherwise the ordered flag from Proposition~\ref{upper:life}.
A slot consisting of one pair always allows cardinality levels
at constant cost. The test here is independent of the classification
of physical branches by \eqref{upper:mass}.
\begin{lemma}\label{upper:trial}
In addition to the work of Propositions~\ref{upper:period}
and~\ref{upper:life}, one capped search, through returning the
physical flip set of size \(k\), costs
\begin{equation}\label{upper:trialcost}
                 \soft N\big(T^\sigma+
                         \rho^{2-a}\sqrt G+\sqrt\rho\,k\big).
\end{equation}
\end{lemma}

\begin{proof}
There is no neutral at the search instant. For each slot chosen
for cardinality levels, use Lemma~\ref{lem:restriction} on
the internal table and apply Lemma~\ref{flags:main}. This gives
\eqref{upper:levels}, since a strict superset of a flip set
has strictly greater cardinality. We have
\(\sum p_c=P,\ \sum q\le\rho\). Hence all these local computations
and the scans of their inputs together cost
\[
              \soft N(1+T^\sigma)
\]
by \(5/4<\sigma\). A zero value of \(q\) occurs only at a single
pair, by Lemma~\ref{upper:masslemma}. For the other rule
\eqref{flags:leading} gives \eqref{upper:levels} since the
lexicographic order prefers membership.

We detail how to assemble the tight numerical root table. In
\eqref{upper:stored} we have the mixed contacts between the
ordered directions and the outlet bases. The new columns in
\eqref{flags:all} are given in the latter bases. Each is
homogeneous in price and color. The price follows from
\eqref{flags:parent}. For color, all contacts join opposite
colors, so a nonzero cofactor leaving one unmatched axis must
leave an axis of the color with a surplus of one in that input.
This applies to the bordered cofactors since the hub reading
is monochromatic. Projection retains this property. Therefore
the counts of either color are unchanged. Take the congruence
by these columns on the mixed table, first on one side of the
rectangle, then on the other. Keep the hub axes, and retain
only cross entries of price sum zero for use by the root.
For each such column add the contribution from the one
possible extra pair in Lemma~\ref{flags:main} entry by entry,
in \(O(N\rho)\) total. Group nonsingleton slots with
cardinality levels by \(d\le q<2d\) for powers of two \(d\).
The remaining support in a slot has size \(O(d)\). For black
outputs there are \(O(\rho/d)\) slots, each with \(O(d)\)
columns to apply against \(O(N)\) rows. For white outputs
make groups of \(O(d)\) columns in each slot. There are
\(O(N/d)\) groups in total, each with \(O(\rho)\) opposite
rows. Thus, cutting long row lists into pieces of size \(\rho\),
both costs are bounded by
\[
       O\big((N/d)\Mprod(\rho,d,d)\big)
                   \soft N\rho\, U_0^{\alpha^2/4},
          \qquad d=U_0^\alpha .
\]
Here Lemma~\ref{lem:mm} gives
\(U(1,\alpha,\alpha)=1+\alpha+\alpha^2/4\), uniformly after
allowing an arbitrarily small loss. The same estimate covers
the writes to the blocked arrays. Put \(G=U_0^\gamma\).
In the second region of \eqref{upper:gate} we have
\(\alpha\le1/2,\ \gamma\ge1/8\). In the third,
\(\alpha\le(1+\gamma)/2,\ 1/5\le\gamma\le1\), where
\((1+\gamma)^2\le8\gamma\). Thus \(\alpha^2/4\le\gamma/2\)
in either region. In the first there are no such groups.
This proves the bound \(\soft N\rho\sqrt G\) for assembly.

Let \(l\) count slots using the ordered rule. If \(T>0\)
then \(l\le\rho/T\). Consequently in the second region
\(l=O(\sqrt\rho)\), so in the first two regions we may use
\eqref{upper:shortbound}. In the last use
\eqref{upper:longbound} and \eqref{upper:changes}.
In fact
\[
 \sqrt\rho\, z_*
 \le \sqrt\rho\, k+\rho^{3/2}G/T
 =O\big(\sqrt\rho\,k+\rho^{2-a}\sqrt G\big),
\]
since \(T^{-1}=O((\rho G)^{-1/2}+\rho^{-a})\),
\(a\le1\) and \(G\le\rho\). Read the final labels, spending
\(O(1+|D_c|)\) per nonempty slot with flip set \(D_c\).
The sum of the label sizes is \(k\), and the scan to locate
the slots costs \(O(N)\). This proves \eqref{upper:trialcost}.
\end{proof}
\subsection{The caps used at one price}

Start at the initial price of Lemmas~\ref{lem:digit}
and~\ref{lem:sites}. There is no neutral since the singleton
columns already occupy every row. Execute the following rule,
even at the initial price if \(v\le4096R\).
\begin{enumerate}
\item At the initial price or after a common move start at
\(G=1\). Immediately after an exceptional move use \(G=\rho\).
\item Run Proposition~\ref{upper:capped} with this cap.
Implement the exchange, observing exactly the flipped pairs.
If \(g=0\) there are no flips and the table is unchanged.
If \(g=G\) and \(2G<\rho\), double the cap and repeat this
step at the same numerical price.
\item The price is now exhausted. Exit if \(v\le4096R\).
Otherwise make the move of Lemma~\ref{lem:local}, with
window one for a common move, then start again.
\end{enumerate}
The simplified tree, the choices of vertices and their
regions are obtainable by traversals and sums over child
lists in \(\widetilde O(N)\) per step. Interior positions on
an edge are sorted by distance and brought together at zero
distance.

Indeed \(Z=B\) throughout at the search instants.
By \eqref{upper:observe}, after each search there is still
no neutral. The two stopping conditions in part 2 of
Proposition~\ref{upper:capped} give exhaustion when we reach
step 3. A motion preserves absence of neutrals because the
pair costs and the basis stay fixed. Immediately following
an exceptional motion the single search with \(G=\rho\)
gives the inclusion condition for Lemma~\ref{lem:local},
so simplification after this exchange gives the promised
shrinkage. The motion and site arguments in
Section~\ref{sec:temporary} and Lemma~\ref{lem:siteskeep}
give the physical realization, also at any newly coincident
sites. No neutral elimination is needed between trials.
\begin{lemma}\label{upper:visits}
Counting every trial, including those without a success, we have
\begin{equation}\label{upper:sums}
      \sum\sqrt G=O(R L(\rho)),\qquad
      \sum k=O(\rho L(\rho)).
\end{equation}
The upper-band procedure terminates.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:prefix} to a finite prefix. The second
bound holds since every flip changes exactly one mark.
Common moves have unit width by exhaustion and integrality.
Their number is at most \(A/(4096R)\), and there are
\(O(L(\rho))\) exceptional moves. Each fixed-price procedure
has only \(O(L(\rho))\) steps by doubling. This proves
termination since the rules apply whenever we have not yet
exited.

At the initial price or after an exceptional move,
\(\sum\sqrt G=O(\sqrt\rho)\) by the geometric sum or the
single cap. After a common move, let \(v\) be the count at
that move and \(w\) the remaining count after the trials at
the new price. A final cap greater than one was preceded by
half as many successes, so the final cap is at most
\(1+v-w\). Thus over all these prices
\[
 \begin{aligned}
 \sum\sqrt G
 &\le 4\,\#\{\text{common moves}\}
       +4\sum_{\rm common}\sqrt{v-w}\\
 &\le 4A/(4096R)
       +4\sqrt{A\sum_{\rm common}(v-w)/v}.
 \end{aligned}
\]
The intervals \((w,v]\) of singleton counts are disjoint
because the count never increases. Hence the last sum under
the radical is at most \(\sum_{i=1}^\rho 1/i\).
Use \eqref{eq:area} and \(R=\Theta(\sqrt\rho)\).
\end{proof}
\subsection{Summing the physical and search costs}

\begin{proof}[Proof of Theorem~\ref{upper:main}]
Separate the execution into periods by removing just the
exceptional motions. Thus a period begins at the initial
price or at the new price of an exceptional motion,
\emph{before} the search there. Each exceptional motion
itself costs \(\soft N\rho^{3/2}\) by Section~\ref{sec:temporary}.
At that motion the selected regions in \eqref{eq:lightregion}
contain only light branches. In particular their total
\(\bar m\) per region, counting only disjoint axes, is
at most \(R/16\). Temporary pairs are removed before
becoming members of any lasting branch. All positive growth
is within the separate regions, with no new positive length
at the meeting of two centers. Consequently the greatest
large length \(H_>\) on a path cannot grow in these motions,
however long they last.

For a common move use the two direct unit scans in the proof
of Proposition~\ref{upper:period}, keeping the same source
and the physical hubs of surviving branches on unchanged
supports. Exceptional motions may start afresh since the
ordered lists have been closed before them.

Initially \(H_{>}=0\). By \eqref{upper:H} it can grow elsewhere
by at most the total ordinary duration, twice the number of
common moves. Indeed the proof of that inequality uses only
the mass inequalities and the disjoint growth rule, without
assuming a bound on the initial length. By \eqref{upper:sums}
and the common move count, every period now satisfies
\eqref{upper:periodbudget}. The total number of consumed
singletons is at most \(\rho\). The full observation at
each entry is vacuous since \(Z=B\). The number of instants,
including those before and after exchanges, is
\(\widetilde O(R)\). At each post-observation instant, even
one at period exit, part 1 of Proposition~\ref{upper:capped}
and \eqref{upper:observe} exclude all neutrals. We can close
all remaining lists there. Thus Propositions~\ref{upper:period}
and~\ref{upper:life} cover all the physical changes and
ordered flags in a period at cost \(\soft N\rho R\).
There are \(O(L(\rho))\) periods. These costs include the
last reconstruction, so we can leave the physical table
ready for the middle band.
It remains to apply Lemma~\ref{upper:trial} and sum
\eqref{upper:trialcost}. The two constraints on \(T\)
are used in different factors. For all three regions we have
\[
          T^\sigma=T\,T^{\sigma-1}
              \le \sqrt{U_0G}\ U_0^{a(\sigma-1)} .
\]
By Lemma~\ref{upper:visits}, the resulting bound is
\[
 \soft N\big(
       \rho^{1/2+a(\sigma-1)} R+
       \rho^{2-a}R+\sqrt\rho\,\rho\big)
 \soft N\big(\rho^{1+a(\sigma-1)}+\rho^{5/2-a}\big).
\]
This also absorbs the physical costs, since \(a<1\).
The procedure at the last price finishes all its trials
even if \(v\) has already fallen below the cutoff.
It returns the state asserted in the theorem.
\end{proof}
\tocband{The middle band and the endgame}
\section{Few singletons and the endgame}\label{middle:phases}

In this and the following sections, \(N\) bounds \(P+\rho\) within
a constant factor. Put
\[
 R=\lfloor\sqrt{\rho}\rfloor+1,\qquad
 b=\min\{R,\lfloor\sqrt R\rfloor+1\},\qquad
 s_x=1+\lfloor R/x\rfloor\quad(x\ge1).
\]
Thus \(\rho\le R^2\le4\rho\) and \(R\le b^2\le4R\).
We explain first why we can afford to return to a full table when
\(v=|I|\le b\). The same argument gives the starting point of the
induction on the time exponent.

\subsection{Windows for common moves}

Simplify the numerical tree at the beginning and end of each step.
Write \(m\) for its vertex count plus \(v\). At a nonterminal
step \(m\le3v\), by the reduction of the tree in
Lemma~\ref{lem:local}. Keep the marks. Test for one tight augmentation.
On success take it. On failure apply the local rule.
If exceptional, make the individual moves, take a maximum tight
augmentation at the resulting prices, allowing zero gain, then simplify.
Otherwise give the common move the window \(s_v^2\). Retry once on the
new table. Take a tight augmentation if found and simplify. The
augmentation and the retry each require only a single success.
If the window ends exactly at an event, we may process the event there.
In all cases the reduction, the search for the event and the choice of
move use the rules of Lemmas~\ref{lem:motion} and~\ref{lem:local}.

The same numerical progress test will apply in the middle band. There we
may first re-express a tight solution with the same \(I\) and observe
some pairs. We will verify that this preserves exhaustion before making
the common move. On a successful augmentation in that band we will also
allow an observation. No extra event is charged for such a change of
representation.

\begin{lemma}[Cost of the windows]\label{middle:harmonic}
Consider any finite sequence of these steps starting at \(m=m_0\),
including steps with the indicated observations whenever
the preconditions of the local rule hold. Then
\begin{equation}
 \sum_{\text{ordinary steps}} s_v
 \ \le\ m_0+3R\sum_{t=1}^{m_0}\frac1t+\frac{A}{R}.
 \label{middle:windows}
\end{equation}
Here ordinary includes immediate successes, and \(A\) is the common
move area in the sequence. Every exceptional step also decreases \(m\).
\end{lemma}

\begin{proof}
For an ordinary step one of two conditions holds. Either \(m\)
strictly decreases, or the actual common increment \(\Delta\) is at
least \(s_v^2\) and \(m\) does not increase. Indeed, taking an
augmentation removes at least two singletons. When a common move
stops short of the cap and the retry fails, at least one vertex is
lost by the local rule. This is where the retry is used. An
exceptional step contracts the tree by a fixed fraction.
In the first case the potential
\[
 \Psi(m)=m+3R\sum_{t=1}^{m}\frac1t
\]
loses at least \(1+3R/m\ge s_v\). In the second case
\(v\Delta\ge v s_v^2\ge R s_v\). These inequalities telescope.
\end{proof}

In particular, on entering with \(v\le4096R\), every finite prefix
uses \(O(RL(\rho))\) units of window cost and \(O(L(\rho))\)
exceptional steps by Lemma~\ref{lem:prefix}. This argument charges
also a final unsuccessful test. It proves termination as soon as all
individual steps and the loops internal to each step have been
specified. It makes no assumption on the number of steps to completion.

\subsection{A full table for the last steps}

\begin{lemma}[Endgame]\label{middle:endgame}
Given the physical table, a feasible state in a digit history and
\(v\le b\), one can reach \(I=\varnothing\) with a physical table in
time \(\soft NR^3\), preserving the digit history.
\end{lemma}

\begin{proof}
Use the preceding rule with no new marks. A test for one success,
the recovery of the real support and a full change of origin
cost \(\soft N\rho^{5/4}\) by Lemmas~\ref{lem:plainsearch}
and~\ref{upper:bulk}. This bound is valid even for a long
exchange. A common motion with the specified window costs
\(\soft N\rho s_v\). Counting the current \(I\) and simplifying the
tree are covered by scanning the singleton mask and the incidence
lists, or by \(O(N\rho)\) scalar work on the full table.
Since \(b\le4R/b\le4s_v\), the two searches and all changes of
origin of one ordinary step cost \(\soft NR^2s_v\) together.
For an exceptional step allow \(\soft NR^3\) for the individual
moves and the maximum search including all recoveries.
Sum by Lemma~\ref{middle:harmonic} and the exceptional-step bound.
Tightness, legality of the moves and feasibility give a continuation
of the original digit history. When the singleton set is empty the
last physical table is retained. If initially empty, the input table
already suffices.
\end{proof}

\begin{corollary}[Initial time exponent]\label{middle:base}
One digit, with its terminal physical table available for further use,
can be computed in \(O(p_0\rho_0^7 L(p_0+\rho_0)^{O(1)})\)
operations.
\end{corollary}

\begin{proof}
Run the full-table rule already at the entrance to the digit.
In this version use the moves without sites even for \(v>4096R\).
Omit the lightness restriction in case 3 of the local rule.
The larger side then has at least \(V/8\) candidates, and the
maximum-consumption argument of Lemma~\ref{lem:local} gives
the same shrinkage. No size bound on a new branch is needed.
From \(m_0\le3\rho\), Lemmas~\ref{middle:harmonic}
and~\ref{lem:prefix} bound the number of ordinary steps by
\(O(\rho+R L(\rho))=O(\rho)\), since each uses \(s_v\ge1\).
There are also \(O(L(\rho))\) exceptional steps.
The largest common window is at most \(4R^2\). Thus even using
the maximum-search bound for every test, each step costs
\(\soft N\rho^{3/2}\). The initial placement and the conversion
to a compact certificate at the end are covered by
Lemmas~\ref{lem:sites} and~\ref{lem:restriction}. Retain the
table and normalized price forest immediately before this conversion. This gives the
stronger total bound \(\soft N\rho^{5/2}\) for this elementary
version of the algorithm. Since \(\rho=O(\rho_0)\), \(N=O(p_0)\),
this implies the claimed starting exponent, including the small
fixed losses allowed in the matrix algorithms.
\end{proof}

The obstruction to applying the endgame calculation directly at
\(v\asymp R\) is the cost of a fresh full change of origin after
each of \(O(R)\) successes. We next show how to leave large subtrees
unexpanded while keeping every unsuccessful search conclusive.
\section{Suspending a positive-length branch}\label{middle:virtual}

A component at a positive-length branch can be used many times at
different origins. We want to postpone the choice of actual pairs
inside that component. Two facts are needed. A search outside the
component has to be exact, even if it reports failure. Also, when
we disclose the actual pairs, we must be able to keep all the prices
that were used outside. We prove these facts before estimating the
cost of disclosure.

\subsection{The data at a cut}

Let \(U\) be the axes below a positive-length branch. Keep the
configuration just below the branch, including its child contacts and
the shear for its original hub \(a\). Denote the map to this point by
\(B_0\). For instance the last operation on the product of the child
outputs is
\(\mathcal L(S)\mathcal C(A)\), with \(S=1+u e_a\trp\)
and \(u_a=0\). Here \(\mathcal L(S)e_i=\sum_j S_{ij}e_j\)
and the operation extends by exterior multiplication.
Write \(\pi_i\) for prices just before the increase in length. On
changing to coordinates in which the hub has been toggled, the prices
are \(q_a=-\pi_a\) and \(q_i=\pi_i\) for \(i\ne a\).
We call these the flat coordinates and reverse the color of \(a\)
in them. Put
\[
 F_i=e_i\wedge(\,\cdot\,)+\iota_i ,
\]
where \(\iota_i\) denotes contraction against the \(i\)-th
coordinate functional. Thus \(F_i^2=1\).

A suspended component has current hub \(h\), length \(\lambda>0\),
and formal map
\begin{equation}\label{middle:operator}
 B_U=F_h\mathcal C(\Omega)\mathcal L(T)F_aB_0 .
\end{equation}
Here \(T\) is invertible and preserves color in the flat coordinates.
The alternating matrix \(\Omega\) has entries only across colors.
We require
\[
 T_{ij}\ne0\ \Longrightarrow\ q_i\ge q_j,\qquad
 \Omega_{ij}\ne0\ \Longrightarrow\ q_i+q_j>0 .
\]
At the outlet reverse the color of \(h\) and set
\begin{equation}\label{middle:prices}
 \tau_h=-q_h+\lambda,\qquad
 \tau_i=q_i-\lambda\ \ (i\ne h),\qquad
 \gamma_U=\pi_a+q_h .
\end{equation}
Initially \(h=a,\ T=1,\ \Omega=0,\ \gamma_U=0\).
A cut hides all its descendant choices. The visible input at the cut
is a \emph{virtual leaf}, with choices \(1\) and \(e_h\wedge e_i\)
for \(i\in U\setminus\{h\}\), costs \(0\) and \(\tau_h+\tau_i\),
and no self-contact. Each suspended component stores its own input,
so inside a suspended component there can be an earlier cut. The
maps in \eqref{middle:operator} are used for the proof. Only matrices,
indices, costs and the original component data will be needed in
the algorithm.

\begin{lemma}[Exactness at a cut]\label{middle:exact}
Let \(\Gamma_U\) be the sum of the offsets \(\gamma\) for the cut
and all records below it. For real input of doubled exchange cost
\(c'\), computed relative to the stored real memberships, every
nonzero outlet coefficient on a set \(J\) has
\[
                 \tau(J)\le c'-\Gamma_U .
\]
At equality the outputs span precisely the virtual choices, separately
at each value of \(c'-\Gamma_U\). This assertion holds with any fixed
choices in the rest of the forest. More precisely, for a linear
test of the corresponding equality part at the root, nonvanishing
on some virtual choices is equivalent to nonvanishing on some
simultaneous real choices at the corresponding costs.
\end{lemma}

\begin{proof}
Argue upwards, using the price inequality at an ordinary merge.
\(F_a\) subtracts \(\pi_a\) from every monomial price. The next
two maps cannot increase price, and each contraction from
\(\Omega\) decreases it strictly. On any odd set \(J'\) immediately
before \(F_h\) we have
\[
 \tau(J'\dif\{h\})=q(J')-q_h-(|J'|-1)\lambda .
\]
Thus only the one-coordinate part survives at equality.
\(F_a\) sends \(d+e_a\wedge v\) to \(d e_a+v\) when \(v_a=0\).
The one-coordinate part at each price is taken by the corresponding
diagonal block of \(T\) to that price at the outlet, with the uniform
shift from \eqref{middle:prices}. These blocks are invertible by
triangularity. This proves the span assertion using fullness at the
original branch. It also proves the induction step for the next
ordinary merge, since only equality outputs of its children can
contribute at equality. Finally, with all exterior choices fixed,
the root coefficient is multilinear in the cut outputs. Expansion in
either spanning family proves the last assertion, including simultaneous
choices at disjoint cuts.
\end{proof}

There is a useful distinction between an actual choice and a vector in
its span. A particular virtual arm need not have a real preimage with
that exact output. Lemma~\ref{middle:exact} lets us recover a real
choice on which the required linear functional is nonzero. This is
also why tests can be done without the concealed real memberships.

Let \(X\) be the displayed set of pairs, using the latest written bit
for each hidden pair. Write \(w(X)=\sum_{i\in X}w_i\).
Put \(\Gamma=\sum\gamma_U\) over all records, with a nested record
counted just once. An invariant of the representation is
\begin{equation}\label{middle:account}
                   2w(K)=2w(X)+\Gamma ,
\end{equation}
where \((K,I)\) is a real configuration and \(K\) agrees with
\(X\) on exposed pairs. We call \(K\) a completion of the hidden
choices, allowing \(I\) to be nonempty. Indeed, the choice of all empty virtual
inputs has root scalar one. Apply Lemma~\ref{middle:exact} at the
outermost cuts. Adding the same doubled singleton and tree potentials
on both sides of \eqref{middle:account} gives the usual feasibility
account. The logical set \(K\) is used only as a witness. At any
opening it can be replaced by a different completion with the same
cost and \(I\), which is a tight change of origin. At a successful
search, interpreting the zero total exchange cost by
\eqref{middle:account} gives a tight change to the smaller \(I\).
The converse direction of Lemma~\ref{middle:exact}, applied to a
hypothetical cheaper completion or additional tight consumption,
gives the ordinary lower bound and validates failure of the search.
For the lower bound only the price inequality is needed. Any
nonzero real root coefficient costs at least the accumulated offset.
For failure one uses that every equality term is in the indicated
span. Observations made on exposed pairs use their actual new
memberships and are therefore valid for \(K\). The mark and cost
of any hidden pair remain fixed throughout its suspension, so the
stored input prices inside each record continue to apply.
Re-expressing a
completion at the same cost and \(I\) preserves exhaustion. An
observation at that completion can only increase the cost of any
competitor relative to it, so also preserves exhaustion.

\subsection{Updating the record}\label{middle:change}

We give all the updates at a virtual leaf. In particular, the
self-contact returned by a change higher up the tree matters, even
when the leaf was assigned the empty choice.

\begin{lemma}\label{middle:keep}
A tight pivot in a visible table, the absorption of a legal
self-contact at a cut, a legal outlet shear on its hub and a change
of its length preserving positivity maintain
\eqref{middle:operator}--\eqref{middle:account}.
\end{lemma}

\begin{proof}
If the chosen arm is \(i\), apply \(F_iF_h\) at the outlet of the
leaf and its inverse on the outer table. This changes the hub to
\(i\). Symmetric difference by the two chosen axes bijects the old
star and the new one, with the two prices negated. The increment in
\(\gamma_U\) is \(q_i-q_h=\tau_h+\tau_i\), exactly the price paid by
the choice. In fact for any old star input \(D\) the new input
price is
\[
             \tau'(D\dif\{h,i\})=\tau(D)-(\tau_h+\tau_i).
\]
Half the sum of all leaf axis prices decreases by exactly
the same amount. Hence the score comparison in the proof of
Lemma~\ref{lem:pivot} applies with this bottom star.
In hyperbolic coordinates \((z,p)\), toggling one axis is
\((z_j,p_j)\mapsto(-p_j,-z_j)\) there, up to a simultaneous scalar on
all coordinates. This follows by conjugating exterior multiplication
and contraction by \(F_j\). They are interchanged at \(j\) and
negated elsewhere. We use this negative swap on a virtual choice.
On a real pair one may restore the positive-swap convention by
negating both new axes together with their duals. These signs also
work in characteristic two. The visible pivot is the ordinary
quotient computation of Lemma~\ref{lem:pivot}, with the cut as a
bottom star. Its outgoing cut coordinate changes are the ones just
described. Together the real and virtual contributions and the
singleton prices give zero, as required by
\eqref{middle:account}.

Let \(A_1\) be the self-contact after this pivot in the new coordinates
of the leaf. We have
\((A_1)_{ij}\ne0\Rightarrow\tau_i+\tau_j\ge0\) by restricting the
filtered section to the leaf, as in Lemma~\ref{lem:pivot}.
Write \(A_1^\circ\) for \(A_1\) with row and column \(h\) zeroed.
Set \(r_i=(A_1)_{hi}\) and \(S_1=1+r e_h\trp\).
The identity and the corresponding update are
\begin{align}
 F_h\mathcal C(A_1)F_h&=\mathcal L(S_1)\mathcal C(A_1^\circ),\nonumber\\
 T&\gets TS_1,\qquad
 \Omega\gets S_1^{-1}(A_1^\circ+\Omega)S_1^{-\mathsf T}.
 \label{middle:self}
\end{align}
Indeed, the contraction factors involving \(h\) have pairwise
zero cross products. Conjugating their sum by \(F_h\) adds
\(e_h\wedge\iota_r\) to the identity. The other factors commute with
\(F_h\). Moving the shear through the contractions gives the inverse
congruence in \eqref{middle:self}, using
\(\mathcal L(S_1)\mathcal L(T)=\mathcal L(TS_1)\).
For \(r_i\ne0\), \(q_i\ge q_h\), and every nonzero entry of
\(A_1^\circ\) has \(q_i+q_j\ge 2\lambda\). Since
\(S_1^{-1}=1-r e_h\trp\), each term after the congruence has
strictly positive price sum. In the flat colors the shear mixes
only axes of the same color.

For a shear \(S_2=1+u e_h\trp\) at the outlet, with \(u_h=0\),
\[
 F_h\mathcal L(S_2)F_h=\mathcal C(A_2),\qquad
 (A_2)_{ih}=-u_i,\quad (A_2)_{hi}=u_i\quad(i\ne h).
\]
All other entries vanish. This follows by conjugating
\(e_h\wedge\iota_i\). Add \(A_2\) to \(\Omega\) and use the inverse
basis change outside. The allowed inequality \(\tau_i\ge\tau_h\)
gives \(q_i+q_h=\tau_i-\tau_h+2\lambda>0\).
A length change simply changes \(\lambda\) in \eqref{middle:prices}.
All updates preserve the full root functional up to a real change
of origin and a common nonzero multiplier. For the pivot statement
one can check this on the entire exterior space. The row that
takes the scalar coefficient after \(\mathcal C(C)\) is annihilated
on the right by \(c(z,Cz)\) for every \(z\). In fact, conjugation
then gives pure exterior multiplication. Conversely these equations
determine the row up to scale, since in the latter coordinates it
vanishes on every positive degree. Conjugating by the swap operators
therefore gives the row for the new graph, up to scale. They
permute monomials by symmetric difference with the usual exterior
signs. A consumed singleton is fixed in this calculation and can
then be deleted. For virtual toggles the two inverse actions cancel,
while absorption and the outlet shear are operator identities.
Thus the assertions apply recursively to records inside a new cut.
\end{proof}

For clarity, the numerical inequality \eqref{eq:num} is an
invariant at the logical configuration \((K,I)\). For any real
alternative \(Y\) consuming \(S\subseteq I\), the difference of
doubled costs, including the singleton prices, is
\[
     2w(Y)-2w(X)-\Gamma-2d(S)=2(w(Y)-w(K)-d(S)).
\]
The complete root functional used here is the one on all real
inputs, obtained by composing the stored maps. At suspension
it is unchanged. At each update just proved it is unchanged
up to one nonzero factor and signed relabelling by symmetric difference
on the actual displayed flips. Thus nonzero in this comparison
means exactly feasibility of \((Y,I\setminus S)\), also when
the bits of \(X\) alone do not describe a feasible configuration.
If the displayed pivot has price zero after including the offsets,
Lemma~\ref{middle:exact} gives a real tight change. The argument
after \eqref{eq:mu} preserves \eqref{eq:num} including its
\(\Phi\)-term. Both re-expression and observation also preserve
this term. We need only the ordinary contact inequality
\eqref{eq:contact} in the forest here. The stronger site
condition \eqref{eq:sites} of the upper band can be dropped.

\subsection{Returning to actual choices}\label{middle:return}

We open a collection of disjoint suspended components, leaving
earlier cuts inside them unopened. Repetition permits arbitrary
depth. We first describe the reconstruction assuming that the new
bottom choices have been found. They consist of real pairs or
retained virtual choices, and, in a search, possibly two singletons.
Call the selected axes \(D_*\) for this computation. We require
that their joint root coefficient is nonzero at equality. For a
pure opening no singleton is used and we prescribe no change of
real pairs that were already exposed. The following construction
handles every opened component at once.

\begin{lemma}[Joint restoration]\label{middle:joint}
The change to these bottom choices can be carried out by one
nonsingular principal pivot with two extra axes per opened
nonidentity record, together with one-dimensional kernel queries
on a laminar family of even sets bordered by single axes. It
restores the exposed price forest with its lengths, the invariant
\eqref{middle:account} and fullness of every remaining star.
\end{lemma}

\begin{proof}
Undo maps from the root downwards. Undoing \(\mathcal C(A)\)
adds \(A\) to the current matrix, and undoing \(\mathcal L(S)\)
is the congruence \(K_*\gets S K_* S\trp\). To undo \(F_j\),
move the old row and column of \(j\) to a fresh compulsory axis
\(x\). Give the new \(j\) just one contact, \(K_*[x,j]=1\).
Inserting \(x\) before the input and after the previous compulsory
axes implements \(F_j\) by expansion in that row or column.
If \(j\) is present, its only possible partner is \(x\), giving the
contraction term with its exterior sign. If \(j\) is absent, \(x\)
stands for the old \(j\), giving exterior multiplication. Equivalently
the equation \(p_x=0\) says \(p_j^{\rm old}=-z_j^{\rm new}\),
and \(p_j^{\rm new}=-z_x\). On subspaces this is the action of
\(F_j\), since an overall sign is immaterial. The full inner
coordinates \((z,p)\) determine the extra variable uniquely
by \(z_x=-p_j^{\rm new}\). We use no such uniqueness for the
creation coordinates alone. Copy the old color to \(x\) and
use the opposite color for the new \(j\).

In undoing \eqref{middle:operator} add \(x_h^U\) first, then
\(x_a^U\) after undoing \(\mathcal C(\Omega)\) and \(\mathcal L(T)\).
They are distinct even when \(h=a\). If the record has never
changed, cancel \(F_hF_a\) and use no extra axes. Let \(Z_*\)
collect the compulsory axes and \(K_*\) now denote the final
matrix. The assumed nonvanishing is precisely
\[
                       \Pf K_*[Z_*\cup D_*]\ne0.
\]
No invertibility of \(K_*[Z_*]\) is required. Pivot on
\(Z_*\cup D_*\), using the negative convention for retained
virtual choices. Delete the compulsory axes. As in
Lemma~\ref{lem:pivot}, keep the consumed singletons through the
proof and delete them at the end.

To identify the resulting graph, in the exposed bottom space
let \(L\) be the inverse image of the final creation space under
all the hyperbolic coordinate changes up to the root. It is a
totally singular space of half dimension and need not be a graph.
The preceding equations describe \(L\) upon imposing
\(p_{Z_*}=0\) and forgetting \(z_{Z_*}\). Since the root scalar
on \(D_*\) is nonzero, Lemma~\ref{lem:read} in the final
coordinates gives \(L\cap M_{D_*}=0\). The swaps on \(D_*\)
take \(M_{D_*}\) to the contraction space. In these coordinates
\(L\) is therefore a graph. This is precisely the graph given
by the enlarged pivot and deletion, since setting the new
creation coordinates of the compulsory axes to zero enforces
the old equations \(p_{Z_*}=0\). In the quotient proof below,
use \(L\) in place of \(H_C\) in Lemma~\ref{lem:pivot}. The
root section has the same value bound there. In fact, in the
final coordinates \(M_{D_*}\) is a graph from contraction to
creation, and each nonzero graph entry has price sum at most
zero by comparison of its two-axis term with the tight scalar.

We give the new hub tests explicitly. Let \(U\) now denote any
branch being rewritten, including an ordinary branch. At its outlet
let \(B\) be the current self-block in the downward calculation,
with exterior axes and all compulsory axes from ancestors set
to zero. Its nonzero entries have nonnegative pair price. To see
this inductively, the outlet prices of two distinct axes have sum
no larger than their inlet sum on an ordinary branch.
Undoing the shear and adding the contacts preserve the property.
At a changed record, removing \(x_h^U\) leaves just
\(B^\circ\), omitting row and column \(h\). Its nonzero entries
have \(q_i+q_j\ge2\lambda\). Hence
\(T(B^\circ+\Omega)T\trp\) satisfies the same nonnegativity test
in the flat prices, with the lower bound weakened to zero.
Removing \(x_a^U\) leaves row and column \(a\) zero, so the inlet
prices may again be used. For the two endpoint flags, first pass through \(F_a\),
\(\mathcal L(T)\) and \(\mathcal C(\Omega)\) at the bottom
of the branch. The first operation just relabels the axes and
their prices. The latter two preserve the bottom flag in both
directions by the price conditions on the record. In these flat
coordinates traverse the length with creation prices \(q_i\)
at the bottom and \(q_i-\lambda\) at the top. Finally \(F_h\)
just relabels the axes at the top. In particular the positivity
condition on \(\Omega\) is used at the bottom.

The appropriate flat subspace at the outlet, including the
self-contact, is
\[
 \widetilde L_U=\{(z,p):z_h=0,\ (p-Bz)_j=0\text{ for } j\ne h\}.
\]
The extra shear by \(B\) is allowed in both directions and at
both ends of this branch. Use \(q\) for the flat bottom prices
also on an ordinary branch. For \(i,j\ne h\), a nonzero
\(B_{ij}\) gives \(q_i+q_j\ge2\lambda\), which permits the
contact at both ends. A nonzero \(B_{hi}\) gives \(q_i\ge q_h\).
After exchanging the axes at \(h\) this entry adds the \(i\)th
coordinate to the \(h\)th with a scalar multiplier, with the
inverse transpose on the dual side. The price order is unchanged
by the common shift \(-\lambda\). The equality action of the
shear sends \(d+e_h\wedge v\)
to the same expression with a possible multiple of the arm values
added to \(d\). Thus it preserves nonvanishing of the equality part.
By the one-dimensional intersection argument in
Lemma~\ref{lem:pivot}, the chosen bottom space transported to this
outlet meets \(\widetilde L_U\) in dimension one. Indeed, the
nonzero root equality forces an equality term at every intermediate
branch. After flattening, the one-coordinate part is nonzero and
the higher odd parts lose strictly on traversal. This is precisely
the hypothesis used in that intersection argument.

For each \(U\), form the even set \(J_U\) of selected bottom axes
in \(U\) and both compulsory axes of each strictly descending record.
There are two cases.
\begin{itemize}
\item At a changed record use the principal submatrix on
\(J_U\cup\{x_a^U\}\). The other compulsory axis \(x_h^U\)
is omitted. Its coordinate and equation would be the old \(z_h\)
and the constraint on \(p_h\). The former is set to zero and
the latter is free.
\item At an ordinary branch, place a temporary test column with a
single unit contact at its outlet hub. Transport this column through
the downward calculation along with the other columns. Use \(J_U\)
bordered by this column and its alternating row. The equation at the
test axis sets \(z_h=0\), and its variable gives the free contribution
to \(p_h\). No two test axes are used together.
\end{itemize}
The downward equations identify these kernels bijectively with
the indicated intersections. In particular each has dimension one.
The sets \(J_U\) are disjoint or nested, allowing equality.
If \(z^*\) spans such a kernel on the bordered set \(J_U^+\),
the new hub functional on a bottom axis \(j\in U\) has coefficients,
up to a common scalar,
\begin{equation}\label{middle:readout}
 \begin{cases}
 z^*_j & j\in D_*\text{ with positive swap},\\
 -z^*_j & j\in D_*\text{ with negative swap},\\
 K_*[j,J_U^+]z^* & j\notin D_*.
 \end{cases}
\end{equation}
The test column, if any, is included in the last product. These
are exactly the dual coordinates of the intersection vector after
swapping. The odd matrix is bipartite, so the kernel is supported
on one color and the new functional has one color in the new
coordinates.

Read the functionals in the new child bases from the bottom up.
Choose each hub at a nonzero position of least inlet price.
The quotient proof of Lemma~\ref{lem:pivot} now applies verbatim
to the ordinary portions. At a changed record its flat space is
the one just computed. The extra change in the sum of axis prices
from the two toggles is
\(-2\pi_a-2q_h=-2\gamma_U\). The effective input cost changes
by \(-\gamma_U\). Hence the score obtained by subtracting half
the axis-price sum from the input cost is unchanged, just as for
the ordinary quotient. The proof by comparison of the two endpoint
filtrations therefore preserves all arm spans here as well.
The nonnegativity of new contacts follows by restriction of
the root section, absorbing returned self-contacts on remaining
virtual leaves by \eqref{middle:self}. For a pure opening the
shift of cost on the now real choices plus the change of the
offsets is zero. For a search the same sum also includes the
singleton prices. This proves \eqref{middle:account} and the
claimed restoration.
\end{proof}

\begin{remark}\label{middle:signs}
The formal exterior spaces in the proof can have exponential
dimension. The algorithm takes no coordinates in them. For a
suspended branch it stores its original input, the hub, ordinary
matrix data for \(T,\Omega\), and the scalar prices. The calculations
in \eqref{middle:self} and \eqref{middle:readout} are ordinary matrix
and one-coordinate calculations. In particular no generic field
element is chosen.
\end{remark}

\begin{example}[A singular block of compulsory axes]
Take the white pairs \(ab,cd\), the black pair \(gk\), and
the black singletons \(r,s\), with all pair costs zero. Merge
the three pairs at inlet prices zero, using only contacts
\(A_{bg}=A_{dk}=1\) and their reverses. Choose hub \(a\),
reading \(e_a^*+e_c^*\), and length two. Writing \(+\) for disjoint union, the choices
\[
          ab,\quad cd,\quad ab+gk,\quad cd+gk,\quad ab+cd+gk
\]
give arms \(b,d,k,g,c\), respectively, up to signs. For example,
the two contractions in the last choice leave \(a,c\).
The arm projections therefore span. At the outlet \(a\) has
price two and the other axes have price minus two. Give \(r,s\)
prices \(-2,2\), respectively, at a single numerical vertex.
Use only the cross contacts \(C^{\rm top}_{ar}=C^{\rm top}_{bs}=1\)
and their reverses in the outlet bases. These data describe an
ordinary instance over every field. Undo the shear on the cross
contacts to obtain its rectangular dictionary, using the four
black labels as the basic units. The numerical inequality holds
since a consumption must use both singletons and \(d_r+d_s=0\).

Suspend the branch. A tight consumption uses the virtual choice
\(a,b\) and both singletons. After the pivot and deletion of
\(r,s\), the new hub is \(b\) and the self-contact is zero.
The displayed set still consists of \(gk\) alone. In restoring
the branch, \(T=1,\ \Omega=0\), but the two toggles are different.
They give compulsory axes \(x_b,x_a\), with unit contacts to
\(b,a\), respectively, and none to each other. The original
shear and contacts leave the compulsory block zero. Its Pfaffian
is therefore zero, whereas the Pfaffian after including \(a,b\)
is a unit up to sign. The joint pivot discloses \(ab\) and gives
the physical basis \(ab+gk\). This illustrates why one solves
the enlarged system with the actual choices already included.
\end{example}
\section{Finding the bottom choices}\label{middle:probe}

We describe the implementation bounds in local units. Throughout the
next three sections use integers \(\mathcal N,H,M,\alpha,a\), with
\[
  \mathcal N\ge H^2,\qquad
  1\le M\le H,\qquad 1\le a\le\alpha\le H,\qquad
  H\le\alpha^2,\qquad H\le\alpha M .
\]
There are \(O(\mathcal N)\) axes, \(O(H^2)\) of them black.
Here and below the loss in \(\soft\) uses \(H^2\) for the row
bound. We will need an estimate of the form
\begin{equation}\label{middle:unit}
                   \soft \mathcal N(H^2M+\alpha t)
\end{equation}
for changes involving \(t\) distinguished indices. Eventually
\(\alpha\) will be roughly the current number of singletons and
\(M\) will depend on the depth of the region to be restored. In
particular, charging \(H\) per flip in place of \(\alpha\) could
be too expensive.

\begin{lemma}[Rectangular estimate]\label{middle:panel}
For \(p\ge q\ge t\ge1\), \(q=O(H^2)\), a matrix product in
any permutation of these dimensions costs
\[
 \soft p\bigl(q+q^{3/4}\sqrt t\bigr)
       \ \le\ O\bigl(p(H^2M+\alpha t)\bigr)
\]
where the second estimate applies to the displayed majorant.
Solves and elimination on \(t\) by \(p\) arrays cost
\(\soft p\alpha t\).
\end{lemma}

\begin{proof}
Use \(\lceil p/q\rceil\) tiles and Lemma~\ref{lem:mm} with
base \(q\). For \(q>1\) and \(t=q^z\), the excess over \(2\)
in \(U(1,1,z)\) is zero up to \(1/2\) and
\[
   (2z-1)^2/(4z)\le (z-1/2)/2
           \qquad (1/2\le z\le1).
\]
This gives the first bound. For the second use
\(H^{3/2}\sqrt{t}\le(H^2M+\alpha t)/2\). Finally
\(t^{1/4}=O(\alpha)\) so Lemma~\ref{lem:elimination}
gives the solve bound. Unit sizes may be handled directly.
\end{proof}

\subsection{Counting the two colors}

It is useful to separate an intrinsic count from a count readable
from the exterior table. The normalization of masses in this and
the following sections is local to the middle band. Let \(p_U\)
and \(b_U\) be the number of axes and the number of black axes
of \(U\), respectively. Use
\[
 m(U)=b_U+\frac{H^2}{\mathcal N}p_U,\qquad
 \mu(U)=m(U)+1-2[\,h_U\text{ is black}\,].
\]
In \(\mu\) the black count is made in flat coordinates.
On an ordinary branch this is twice the first mass of
\eqref{upper:mass}, with \(\lambda=H^2/(2\mathcal N)\), plus one.
We use flat coordinates to compare this count across a cut.
Tests involving these masses can be made after multiplication by
\(\mathcal N\). A positive-length branch consisting of one real
pair alone can be included in the prices of that pair, since the
two increments cancel. In counting branches we suppress such
branches. We may split a positive edge into unary pieces with the
same hub and no additional contacts. Any such extra split will be
counted separately.

\begin{lemma}\label{middle:mass}
On a nontrivial positive branch there are at least two axes of
each color and at least three of each in flat coordinates.
Under the tight pivots, suspensions and openings of a surviving
branch, \(\mu\) is invariant. The change of \(m\) between any two
such representations is at most two. With the inherited hub
choice whenever possible, the ordinary nodes can be divided into
\(O(H^2)\) single nodes and chains. Each chain consists of
merges of a nontrivial child with white real pairs, retaining
the same hub. One adds the number of extra splits and of records
with a changed map to this count.
\end{lemma}

\begin{proof}
Work from the leaves up. At a merge let \(f\) be the equal-price
part of its hub functional, normalized to one on the hub. The
one-coordinate responses to \(f\) span \(\ker f\). Indeed each
is a contraction \(\iota_f g\) of a two-vector and hence killed
by \(f\). Projection off the hub gives all arms by fullness. This
holds also with virtual children. A first monochromatic merge of
\(l\ge2\) pairs would have no contacts and response dimension at
most \(l<2l-1\). Hence both colors occur, each at least twice
by parity. If the only two black axes form a real pair and \(f\)
is black, then a response on any white pair must use exactly that
white pair and the black one. Its projection there spans at most
one dimension, violating fullness. If the black axes are in a
nontrivial child with white hub, the input of this child never has
more black than white axes. Thus \(f\) cannot be black since a
black response would require an excess of two black axes. This
proves the stronger flat count by induction, with the other
color treated in the same way.

For a pivot, write \(\epsilon_j=1\) on black and \(-1\) on
white. In the downward calculation each \(F\) changes the
black count on the original axes by \(-\epsilon_x\) for its
compulsory axis \(x\). Swapping a selected bottom axis \(j\)
changes the count by \(-\epsilon_j\) in the bottom colors.
In the odd matrix of Lemma~\ref{middle:joint} the sum \(s\) of
the color signs is \(1\) or \(-1\), since the nullity is one.
The kernel has the majority color. The new hub has the opposite
color by \eqref{middle:readout}, so \(\epsilon_{h'}=-s\).
At an ordinary branch the border has sign \(-\epsilon_h\)
and is not a toggle. At a changed branch the omitted \(x_h^U\)
has sign \(\epsilon_h\). In either case
\(b'_U=b_U-s-\epsilon_h\), so \(b'_U-\epsilon_{h'}=b_U-\epsilon_h\).
A virtual pivot keeps the same flat colors by construction.
This proves the assertions for \(\mu\) and \(m\).

Each retained virtual child still has at least two axes of each
color, since both flat counts are at least three. Thus the
argument of Lemma~\ref{lem:hubs} applies with these children
treated as leaves of the tree on black axes. In particular a
merge adding white pairs to a single nontrivial child inherits
its hub unless the color changes from black to white. Along
a path of such merges this can happen at most once. The leaf
and branching counts in that lemma are \(O(H^2)\) here.
Treating an extra split or a changed record as a separate
node breaks a run at most twice, as allowed.
\end{proof}

\subsection{One functional per child}

Suppose the child contacts and hub functionals are available.
A request in the following procedure is either the search for one
tight consumption, or a pure opening as in
Section~\ref{middle:return}. In the latter case we can fix to
empty all inputs in the previously visible part except the
records being opened. For simplicity this includes the retained
virtual leaves outside those records. The all-empty tentative
choice succeeds. We descend only in subtrees needing a realization.

At an ordinary merge or at the original merge of a suspended
record, compute with the equality contacts alone. Write \(d,g\)
for the scalar and two-vector parts of the result of contracting
the child product. Let \(f\) be as in Lemma~\ref{middle:mass}
and \(a_0\) the original hub. Let \(T_0\) be \(T\) restricted to
its equal-price diagonal blocks, or the identity at an ordinary
merge. The output in the coordinates of the empty and arm choices is
\begin{equation}\label{middle:out}
       \xi=T_0\trp u,\qquad
       u=d e_{a_0}+\Pi_{\ne a_0}\iota_f g .
\end{equation}
Here \(\Pi_{\ne a_0}\) zeros coordinate \(a_0\). Indeed, in applying
the shear only the equal-price terms contribute to an equality,
and the toggles give exactly the identification of
Lemma~\ref{middle:exact}. The coefficient of the current hub in
\(\xi\) is its empty coefficient. A conditional test \(\ell\)
obtained from above is nonvanishing of \(\ell\trp\xi\).

To calculate this test, write
\(T_0\ell=\gamma e_{a_0}+\lambda\) with \(\lambda_{a_0}=0\).
This is precisely the test in \eqref{search:probes}, with
\(a=a_0\) in that formula. Use the private axis for a child's
empty coefficient and the two mandatory probe axes \(x,y\)
as there, and return \(u\) by \eqref{search:recover} before
multiplying by \(T_0\trp\). This preserves the ratio of the
empty coefficient to the arms, including when the old and new
hubs differ. The input to each conditional test still has a
single price and color. Indeed, in the encoding of
\eqref{search:response} the hub coordinate has the opposite
price and color to the outgoing hub. Its grade and those of
all other coordinates are therefore exactly the flat grades
with \(l_U\) subtracted from each price, where
\(l_U\) denotes the current branch length. The two
applications of \(T_0\) preserve these grades. Equivalently
the price equation for real inputs has the constant shift
\(\gamma_U\) from \eqref{middle:prices}. Tentative searches
can use all grades of each free child.

\paragraph{Tentative choices and substitutions.}
At the root use the shortest-gain calculation of
Lemma~\ref{lem:dictionary}, except that for a pure opening
we start with all children empty. At interior nodes fullness
guarantees a nonzero test on some inputs. For \(\gamma\ne0\)
choose all children tentatively empty. Otherwise use the same
dictionary with \(x,y\) mandatory. For the two labels returned,
\eqref{search:length} gives a minimum number of used child stars.
At an interior node one child's tentative arms may first be
restricted as in Lemma~\ref{lem:onechild}. Minimality within
that table suffices.

Fix the tentatively used children one at a time. With all other
choices set to their current values, pass down the single
cofactor test on this child's arm vector. Obtain a genuine
input and the resulting vector by recursion, then substitute it.
Thus the determinant stays nonzero. With a restricted child,
perform its substitution last among the used children and then
allow all its arms. Next do the same for the unused children
that contain a record to be opened with a changed map, including
the child itself when appropriate. All other unused children
remain empty. At a real or retained virtual leaf choose a basis
input passing the test. The root uses the same prescription
without added probes or an outgoing vector.

In the first group of substitutions, the conditional test on
the empty input always vanishes. Otherwise expand the responses
of the already fixed children in their basis choices. A nonzero
term uses fewer children in the tentative table, a contradiction.
This holds also for the last, restricted child since the empty
input was allowed. Therefore every such child contains a real flip,
a retained virtual leaf or a changed record. In a completely
ordinary subtree every nontrivial branch containing a flipped
pair returns a vector with a nonzero arm part. We will use this
last assertion to charge the cost of changing the contacts of
small subtrees.

\begin{lemma}[Realization]\label{middle:real}
Suppose that the number of additional splits and changed records
is \(O(H^2)\), and the number of retained virtual leaves plus
records being opened is \(J=O(H^2)\). Let \(e_*\) bound, on any
axis, the sum of the numbers of stored columns of \(T-1\) in
the records being opened above it. With the merge data available,
a search for one consumption or a pure opening yielding \(k\) real
flips takes time
\[
        \soft \mathcal N\bigl(H^2 M+\alpha(k+J)+e_*\bigr)
\]
up to the numerical reconstruction of
Lemma~\ref{middle:joint}. A failed search takes this bound with
\(k=0\). A successful realization has the nonzero arm property just
proved.
\end{lemma}

\begin{proof}
The applications of \(T_0,T_0\trp\) require just the indicated
columns, filtering entries by price comparison, with total cost
\(O(\mathcal N(1+e_*))\). We give details for the possibly very
unequal sizes in the remaining work.

\paragraph{Solving for the substitutions at one node.}
Use \(p,q\) for the number of axes and a bound on the number
of black axes, including the fixed axes, all arm candidates for
the children to be substituted and their private axes. Include
unit allowances. The number \(D_0\) of fixed axes and current arm
values satisfies
\[
       D_0=O(q),\qquad D_0=O(1+k+J).
\]
Indeed a nonsingular choice is balanced, so the number of its pairs
is bounded by the black count. The other children handled in the
second group contain disjoint changed records, each with black
axes. The second estimate follows from minimality and disjointness.
Thus \(p,q\) can be bounded by constant multiples of the original
counts before adding the private axes. Include a private axis
for every substitution, using it as the initial arm value in
the second group. Omit the remaining children fixed to empty.
This convention applies also in a pure opening.

Use the bisection of Lemma~\ref{lem:substitution} in the order
just prescribed. We refine the cost of its Schur complements.
In a call with \(p'\) axes and assignment size \(D'\le D_0\)
we have \(D'\le p'\) and \(D'=O(H^2)\) by balance. Its solves
and products with two dimensions at most \(D'\) take
\(\soft p'\alpha D'\) by Lemma~\ref{middle:panel}. In the
remaining correction the inner dimension is at most \(D'\)
and the shorter outer dimension at most \(O(H^2)\). Enlarge
the latter to at least \(D'\), and the longer dimension to
\(p'\). The cost is \(\soft p'(H^2 M+\alpha D_0)\) by the
same lemma. The disjoint-candidate and fixed-nullity arguments
of Lemma~\ref{lem:substitution} give \(\sum p'=O(p)\) at a
given depth also for the second group, since the initial
values of its columns are just the corresponding private axes.
Thus the entire node, including the last response solve,
costs \(\soft p(H^2M+\alpha D_0)\).

\paragraph{Keeping one large child out of the recursion.}
At the root use \(p=O(\mathcal N),q=O(H^2)\), with no
restriction. At a general merge choose a child \(C\) with the
largest black count. Write \(A,q\) for the total and black
counts at the merge and \(b,d\) for those outside \(C\),
all with unit allowances.

For an initial nonempty test use the restriction in
Lemma~\ref{lem:onechild}. The tentative search costs
\(\soft (A+Ad+qb)\) including the color bisection. In the
second group we may have to enter \(C\) even if it was
tentatively empty, or substitute other children after \(C\).
In either group there is at most one substitution of \(C\)
itself. For the portions before and after that substitution
use a single current value for \(C\), giving \(p=O(b)\) and
\(q'=O(d)\) in the preceding paragraph. The number of extra
children outside \(C\) in the second group is \(O(d)\), since
each contains black axes. To pass the test to \(C\) use the
single null vector of the other assigned axes, then scan the
opposite-color entries against all its candidates. This is
exactly the calculation of Lemma~\ref{lem:onechild}, with the
private candidate also available. It costs \(O(A+Ad+qb)\)
besides solves on the small table, as does inserting the
returned column into the remaining computation. Thus the entire
work here is bounded by
\[
              \soft A+Ad+qb+b(H^2 M+\alpha D_0).
\]

Off the largest-black child the black count at least halves.
A child with no black axis is a white real pair. Consequently
each axis is counted \(O(L(H))\) times off the largest child
on its path. The single nodes of Lemma~\ref{middle:mass}
therefore have
\[
 \sum b=O(\mathcal N L(H)),\qquad
 \sum d=O(H^2 L(H)),\qquad
 \sum(A+Ad+qb)=O(\mathcal N H^2 L(H)).
\]
The unit allowances in these sums use the \(O(H^2)\) count
of single nodes.

\paragraph{Chains with the same hub.}
Index the readings as in the proof of Lemma~\ref{lem:plainsearch}.
At the first merge of a chain or at a single node use a full
vector. At each later merge store an array on the black axes
and the newly joined white pairs, and a list of the remaining
nonzero entries. Use consecutive numbers for the black axes of
the chain and for the new white axes at each merge. The arrays
take \(O(\mathcal N H^2)\) cells in total, since there are
\(O(H^2)\) chain starts and single nodes and \(O(\mathcal N)\)
merges. Each other coefficient occurs at most twice per axis
in a chain by the interval argument of Lemma~\ref{lem:hubs}.
Thus the list bound is the same. The hub entry is always one.

It remains to handle a merge adding white pairs to \(C\) with
the same hub. For \(\gamma\ne0\) take all children tentatively
empty and substitute \(C\) if it contains a changed record
to be opened. For \(\gamma=0,\ \lambda|_C\ne0\) use just \(C\). This works since
\(\iota_f(e_{a_0}\wedge v)\) projects off \(a_0\) to \(v\).
In both cases the test for \(C\), if needed, is just the restriction
and its response is extended by zero. Use the same array along
the chain, maintaining the number of nonzero entries by deleting
the added white pairs on descent. This also implements the
successive price restrictions since equality with the same hub
identifies the same arm coordinate.

For \(\gamma=0,\ \lambda|_C=0\), at least one of the new
white pairs is necessary. Counting colors in the nonsingular
matrix with \(x,y\) shows that exactly one suffices together with
at most \(C\), in which case the arm of \(C\) must be black.
In fact for a black hub the two probes are white and black,
and for a white hub both probes are black. Test first each
white pair alone and then each together with one black arm
of \(C\), using constant-order determinants. The needed reading
entries are in the arrays, so this takes \(O(1+q)\) per white
pair. We may restart the array for the
test of \(C\) and its response at cost \(O(A)\) here, even
when \(C\) was unused but contains a changed record. Each
restart consumes one distinct flipped white pair. Therefore
the total chain cost is \(O(\mathcal N(H^2+k))\), including
initializations and scans. This proves the lemma.
\end{proof}
\section{Implementing a change of origin with cuts}
\label{middle:static}

An operation uses either the currently visible forest alone or one
further layer stored at disjoint cuts. Older virtual leaves remain
in place. We give the bounds for a search, an opening of one layer
and a suspension of one layer. In these bounds \(J\) counts the
records involved, including those at retained virtual leaves. It
does not count hidden descendants of retained leaves.

\subsection{Representation}

Keep the whole alternating matrix in the current outlet bases,
with entries within ordinary components included. We call this the
outlet table. Its entries within a component are the internal
matrix expressed in the same basis as its external contacts.
They need not satisfy the outlet price test. Only the contacts
between different children at a merge are required to satisfy
the price test there. For an ordinary branch with
\(S=1+u e_h\trp\), going down in this table means the
congruence \(K\gets SKS\trp\). Going up uses \(S^{-1}\).
Indeed, if one stored just the cross contacts, one would
add the internal contacts at the appropriate steps of the
downward calculation. Including them at the top, after the
upward congruences, has exactly the same effect. In particular
the matrix at the bottom is the actual graph matrix on the
currently exposed bottom inputs.

At suspension take the downward calculation just to the outlets
at the cuts. Save the internal block there for each new cut. Put
zero in its place, use virtual leaves, and restore the ordinary
bases above. Together with the ordinary subtree below each cut
save a link to each older record that it contains. The initial
record uses \eqref{middle:operator} with the identity data. Conversely,
when opening, return to these same outlets, undo the current maps
down to \(B_0\) by Lemma~\ref{middle:joint}, then add the saved
blocks, in the original outlet bases. From there continue through
the ordinary branches in the saved subtrees. This order first
acts on the outer table and then adds the inner one. In particular
an internal block in a saved record is never interpreted as a
self-contact of its current virtual leaf. The inputs for
Lemma~\ref{middle:real} are obtained separately from the outer
and saved tables.

For each record keep \(\Omega\) on opposite-color cells, and
\(T-1\) by the columns that have been written, with their indices.
If the record is in \(U\) and has \(t_U\) such columns,
\eqref{middle:self} adds at most one column and costs
\[
                    O\bigl(p_U(1+b_U+t_U)\bigr).
\]
In fact the new column uses \(Tr\), and the correction to the
inverse congruence uses the \(h\)-row and column of
\(A_1^\circ+\Omega\), since the alternating diagonal entry vanishes.
Before this operation the pivoted virtual leaf can have a nonzero
self-contact, which is absorbed and zeroed \emph{before} restoring
the ordinary bases above it. The cost summed over disjoint records
is \(O(\mathcal N H^2)\) if \(\max t_U=O(H^2)\). Outlet shears and
length changes at a virtual leaf use the other formulas of
Lemma~\ref{middle:keep}, and add no columns to \(T-1\).

We specify how to count the stored information that is processed
on opening a layer. Each layer starts with a counter zero. Increment
it by one on a joint pivot in which its virtual leaves are used
as bottom inputs, whether selected or empty. If that layer is
suspended under another one the counter stays with the layer.
At such a pivot each of its leaves receives at most one
\eqref{middle:self} update. Thus on opening this layer, if the
counter is \(e\), every \(t_U\le e\) there. The overestimate
also covers zero columns, without comparing vectors to decide
whether to delete them. Discard the counter on opening. Future
usage of older records is counted in their own layer. Identity
records may be recognized by a bit that was never set by any
change of the map. It is harmless to use both compulsory axes
for any record whose bit is set. We verify the counter bounds
when forming the sequence of operations.

\paragraph{Normalizing the hub data.}
On an exposed ordinary branch with inlet prices \(q\) and length
\(l\), use only coefficients
\begin{equation}\label{middle:normalize}
              u_i\ne0\quad\Longrightarrow\quad
                 q_h\le q_i\le q_h+2l .
\end{equation}
An addition outside the right endpoint can be removed. In both
bases it adds a strictly cheaper axis to a more expensive one,
and has no effect on equality. The outlet price on vectors is
\[
  \max\{P_0(z)-l,\ q_h+l\ \text{if }z_h+u\trp z\ne0\},
\]
where \(P_0\) is the inlet price. A discarded coordinate in
the functional could change this test only on a vector for which
the first term already dominates. The restriction on the left
is ordinary legality. Thus after normalizing a child we can use
its new basis to evaluate the fixed parent functional. For
motion we restore the normalization after shortening or extension,
before the ordinary branch becomes an input to the next merge.
A length change at a virtual leaf leaves the stored \(B_0\)
untouched.

Use the hub choice of Lemma~\ref{middle:mass}. A unary positive
branch over a nontrivial child can always inherit its hub.
For the test to span the arms the functional must be nonzero
there, since otherwise only a multiple of the hub is returned.
Combine consecutive unary pieces on the identical set of axes,
adding their lengths and coefficients. Over a retained virtual
leaf put the added shear into \(\Omega\) by
Lemma~\ref{middle:keep}, then increase its length. The price test
for that shear is at the current outlet before the increase.
We may thus keep a temporary unary piece when making a cut and
suppress it on return. This prevents accumulation of splits.
All counts of subtrees, colors and depths can be made by a
postorder traversal and sums of child counts, using consecutive
intervals of a leaf order within each component. Ordinary pair
bases have just two columns and are kept separately.

\subsection{Basis changes with a height bound}

Consider the ordinary part on which we actually traverse branches.
In a short calculation we require that it have \(O(M^2)\) positive
branches per path, with \(M\le\sqrt H\). It may end at subtrees
whose outlet bases are treated as fixed. A long calculation allows
arbitrary depth, with \(M\ge\sqrt H\). The word height in these two
bounds counts nodes, so it is bounded by the sum of the positive
integral lengths. We also allow \(O(H^2)\) extra axes for bordering
and compulsory equations, using either color.

\begin{lemma}\label{middle:timed}
A full downward or upward pass of ordinary congruences on such a
part takes time \(\soft\mathcal N H^2M\), including extracting the
cross contacts of all its merges. In a downward pass for
Lemma~\ref{middle:joint} the bound includes insertion and transport
of the test columns needed below. For one layer of disjoint records
with counter \(e\), the additional work of undoing their maps is
\(\soft\mathcal N H^2(1+e)\).
\end{lemma}

\begin{proof}
We first group chains, then give the scalar-operation bounds.
In a chain of Lemma~\ref{middle:mass} enumerate the nodes from
bottom to top as \(1,\ldots,l_*\), starting with a node which may
have arbitrary children. Its common hub is \(h\). At the later
nodes only white pairs are added. Write \(t_s\) for the length
through node \(s\), \(t_0=0\), and \(q_*\) for the initial hub
price. Add elapsed length back to prices. Each nonhub coordinate
then has a fixed value from its entry onwards, whereas the hub
traverses the consecutive intervals
\[
                   [q_*+2t_{s-1},q_*+2t_s].
\]
By \eqref{middle:normalize}, each nonhub can have a nonzero
coefficient in at most two stages. It suffices to keep its
changes and their stages. Numbering stages, computing cumulative
prices and binary searching the two endpoints for every axis
take \(O(p_U L(p_U))\) operations for a chain with top \(U\).
The shears commute and their product is the single shear with
coefficient vector \(\sum_s u_s\), extending all vectors by zero.

Split a chain wherever traversal stops. On descent through a
layer being opened, isolate the original branch of each record
as a single node, including every identity record. Its stored
shear in \(B_0\) was normalized at the suspension length. It
can exceed the upper cutoff of \eqref{middle:normalize} after
shortening, but still obeys the lower bound, which suffices
for the flag and contact inequalities. Use the stored shear in
full at this one node. On ascent normalize the new reading at
the current length. Since the records of one layer are disjoint,
their shear vectors contain \(O(\mathcal N)\) entries altogether.
There are \(O(H^2)\) chain breaks since the stopped nontrivial
children are disjoint, as are the records, and each has black
axes.

Test columns at both endpoints of an ordinary chain suffice,
as proved below. At an isolated changed record the border is
already supplied by \(x_a^U\) as in Lemma~\ref{middle:joint}.
In the downward pass the test of the top ordinary node is
inserted before the grouped shear. For the test at the first
node, add its column just after the grouped shear, already
multiplied by the shear of that node alone. These are
time-stamped additions of matrix entries. The columns for the
distinct tests do not interact. The construction uses
\(O(\mathcal N H^2)\) additions over all chains.

\paragraph{Computing the rows and columns when they are needed.}
It suffices to treat a chronological list of \(O(H^2)\)
operations, each reading one row or column and adding multiples
of it within a prescribed subtree. Take the two sides of a
congruence in sequence. The resulting updates are outer products
\(u_j w_j\trp\) or their transposes with \(u_j\) given, and
\(w_j\) given by the read at that time. The support of \(u_j\)
is contained in the interval for a subtree in its color.
Initialize the values of the reads using only the initial table
and the time-stamped scalar additions, by one chronological
pass which ignores outer products. This costs
\(O(\mathcal N H^2)\) plus the sorting of the additions, which
is within the logarithmic allowance. The contributions of
the outer products are then evaluated using these initial
values. This works by linearity even if the same row is read
repeatedly.

In the short case, order the grouped nodes by their depth in
the grouped tree, in the required direction. Split into slabs
of \(M\) depths. There are \(O(M)\) slabs. Each axis belongs
to \(O(M)\) prescribed intervals within a slab since nodes at
the same depth are disjoint. Maintain the sum of the completed
slabs as an explicit table. To find a current row indexed by
\(x\), sum \(u_j(x)w_j\trp\) from earlier row additions in
its slab and \(w_j(x)u_j\trp\) from earlier column additions.
For the first sum enumerate just the intervals containing \(x\).
For the second scan all the coefficient lists.
Incidence lists are obtained by enumerating each interval.
Thus each read costs \(O(\mathcal N M)\), also for columns.

At a slab boundary split the axis order of the updated color
into blocks of \(M^2\). Pad the two dimensions to
\(s=O(\mathcal N),s'=O(H^2)\) in one order or the other, each
at least \(M^2\). For \(k_0\) updates on the side of size \(s\),
the sum over blocks of the counts of intervals meeting them is
\(O(k_0+s/M)\). In fact each interval meets at most two partial
blocks, and each full block is covered \(O(M)\) times. In each
block form the sum of the outer products in groups of \(M\).
This takes \(\soft s'M^2\) per group, including the last partial
group, by tiling the other side at \(M^2\) and using
Lemma~\ref{lem:mm} at \((1,1,1/2)\). Thus the cost is
\(\soft ss'+s'Mk_0\) per slab. In total this and all reads cost
\(\soft\mathcal N H^2M\).

In the long case bisect the list in time. Solve the left half,
apply the contributions of its outer products to all reads of
the right half, then solve the right half. With \(z\) operations
at a recursion node the four types of contributions have
dimensions bounded by \(z,\mathcal N,z\), up to constant factors.
For example for row updates followed by column reads one forms
the updated columns by restricting the right factors to the
requested column indices. The cost \(\soft\mathcal N z^{5/4}\)
sums to \(\soft\mathcal N H^{5/2}\) including the final write to
the table. The extra axes were included in the two dimensions
throughout.

\paragraph{Contact extraction.}
Starting at the bottom, compute the reads for the upward pass.
Use them a second time with the entry of each read set to zero
on the subtree being updated. Add this masked sum of outer
products to a separate copy of the bottom table. For an axis
pair the sum now uses precisely the transformations on its two
paths before they first belong to a common grouped node.
The hub diagonal is zero, so the two sides of a congruence add
no mixed quadratic term. The masking therefore gives the exact
cell immediately before that grouped node. The second sum has
the same costs as the first. In a chain, to get the contact of
an axis newly entering at stage \(s\) with an older axis \(y\),
we must still apply the stages \(1,\ldots,s-1\) on the older
side. Subtract \(\sum_{i<s}u_i(y)\) times the cell on the hub.
The two changes per coordinate give this sum directly. The other
cells are either from the first node, between two new axes of
the same color, or outside the chain. We can therefore extract
all cross contacts and check their equality grades with
\(O(\mathcal N H^2)\) additional cell operations. The merge
at which a pair first meets can be found by binary lifting in
the tree, storing the \(2^j\)-th ancestors from the \(2^{j-1}\)-th
ones and climbing in decreasing steps. Its extra logarithms are
allowed. The same path arrays give inlet prices by adding along
the chain intervals, including the starting prices at each
entry. Equivalently we can write the inlet prices for every
axis at chain boundaries explicitly.

\paragraph{Records.}
For a layer being opened, finish all downward operations above
the records, undo their extra maps on disjoint sets, then
continue the downward passes inside. Each \(F\) requires one
axis copy, clearing and one unit contact, and \(\Omega\) and
the saved blocks are added entrywise. Use the nonidentity
columns of \(T\) in each direction of its congruence, with all
sources on a given side read before updating that side.
Updating a black coordinate costs \(O(\mathcal N)\) per source,
a white coordinate \(O(H^2)\). The work in these congruences
is at most
\[
    O\left(\sum_U t_U
       \bigl(\mathcal N (b_U+1)+ H^2p_U\bigr)\right)
        =O(\mathcal N H^2 e)
\]
by disjointness and \(t_U\le e\). The temporary colors at
the two toggles differ by at most one black index from the
corresponding flat count. No dense same-color matrix needs
to be allocated.
\end{proof}

\subsection{The bordered kernels and the new bases}

We give the reason why endpoint tests suffice in
Lemma~\ref{middle:timed}. Split the old chains additionally at
any stage where a white side pair is flipped. There are at most
\(k\) such stages. At every other consecutive pair of stages
the parent and its nontrivial child have equal black counts
before the pivot and equal counts after the pivot. Since the
original hubs have the same color, Lemma~\ref{middle:mass}
gives equality of the new hub colors. The inheritance rule
permits the same new hub at every stage after the first. When
opening a layer, the colors on the two sides of a changed record
are identified by its flat count as in the proof of that lemma.
We handle each such record separately.

Let \(V\) consist of the already chosen new child basis at the
bottom of such a chain, with the added white pairs in their
fixed bases. Denote the functional of \eqref{middle:readout}
at stage \(s\), before transforming to this basis, by \(F_s\).
Choose \(h\) and the starting price \(q_*\) by reading \(F_1 V\)
on the first node. For \(y\ne h\), if its adjusted price belongs
to one of the closed hub intervals after its entry, put the
coefficient
\begin{equation}\label{middle:endpoint}
                     \frac{F_{l_*} V e_y}{F_{l_*} V e_h}
\end{equation}
at the first such stage. Otherwise use zero.

To verify the rule, imagine computing all intermediate
functionals. The \(h\)-column never changes, and
\(F_{l_*} V e_h\ne0\) by inheritance. Just before the last
stage the column at \(y\) is
\(V e_y-\sum_{s<l_*}u_s(y)V e_h\). If a coefficient is
allowed at this last stage, its value there is the ratio in
\eqref{middle:endpoint} minus the preceding sum. If the allowed
stage has already passed, that column is strictly cheaper than
the hub and is killed by \(F_{l_*}\). Again the ratio equals
the total. If no stage was allowed the total was zero.
For two allowed stages the prices coincide at their common
endpoint. Combining both coefficients at the earlier stage
is a basis change at equal prices there. It leaves the earlier
inlet equality unchanged because the nonhub was strictly more
expensive at that inlet. It preserves the empty input and all
hub-arm outputs, and the next inlet merely expresses the same
contacts and functional in the changed basis. The product at
the next outlet is unchanged. These operations commute on all
the relevant axes. Thus the rule gives valid intermediate
forests and the correct final basis without computing their
individual kernels.

\begin{lemma}[Static operation]\label{middle:build}
Assume \(J=O(H^2)\), with at most \(O(H^2)\) extra splits.
The ordinary branches traversed, before and after an opening or
a search, are an upward closed part as in Lemma~\ref{middle:timed}.
In a short calculation the rest may consist of disjoint ordinary
components with \(O(a)\) black and \(O(\mathcal N a/H^2)\) total
axes each, individual pairs and retained virtual leaves. These
ordinary components contain no records. Allow the analogous
traversal to the cuts for a suspension. With a layer counter
\(e=O(H^2)\), a search or one opening, including \(k\) displayed
pair flips and all updates, takes time
\begin{equation}\label{middle:buildcost}
         \soft \mathcal N\bigl(H^2(M+e)+\alpha(k+J)\bigr).
\end{equation}
Here \(e=0\) for a search without an opening. A suspension costs
\(\soft\mathcal N H^2M\). A long calculation may use the
whole ordinary forest in the traversed part.
\end{lemma}

\begin{proof}
Use Lemma~\ref{middle:timed} to obtain the merge data down to
the stopping components. In an ordinary stopping component of
size \(p\) with \(q\) black axes, group chains and apply the
\(O(1+q)\) shears directly on the internal rectangle.
The cost \(O(p(1+q)^2)\) up to logarithms sums to
\(\soft\mathcal N H^2\) over these components. Now apply
Lemma~\ref{middle:real}. The number of axes in the selected
and compulsory lists is
\(d=O(1+k+J)=O(H^2)\). To see the second bound independently
of \(k\), each compulsory pair of axes adds two to the
dimensions, the bottom colors differ from the original counts
by at most a constant per record, and a nonsingular selected
matrix is balanced. The selected real axes occur in whole pairs.
This bounds \(k\) as well.

In a stopping component with flips use Lemma~\ref{upper:light}
for the changes of basis down to the flip, the local hub tests,
and the way back up, with zero immediate increase in its pair
costs. Treat the transported test columns and the compulsory
axes above it as external rows of the appropriate colors.
The total charge is \(\soft\mathcal N a k\). Its hypothesis on
nonzero arms follows from Lemma~\ref{middle:real}. In detail,
as the outer maps are undone, the additional self-contact
returned to the component has nonnegative price sums by the
proof of Lemma~\ref{middle:joint}. It adds only a functional of
the equality arms to the empty term. It cannot produce an
equality arm from a higher-degree term because positive length
has already imposed strict loss on that term. Passing the
self-contact down to each descendant gives the same conclusion.
So the arm test also holds for the actual local matrix used
for the joint pivot. Where the selected set is empty the
basis is left alone, with any returning self-contact included in
the outlet table. A real pair by itself takes constant work
internally. Even changing the bases of all individual leaf pairs
once acts on the exterior in \(O(\mathcal N H^2)\) by
opposite-color scans.

On the traversed part use Lemma~\ref{middle:timed} for the
downward pass with endpoint tests. Form the selected block
with the compulsory axes. Before overwriting the table, solve
all bordered systems by Lemma~\ref{lem:laminar}. In that lemma
\(d\) now counts the union of selected and compulsory axes,
and \(p\) the queries, with \(d,p=O(H^2)\). Use zeros to put their selected
coordinates in a single \(d\)-row array. One product with
\(K_*[\cdot,Z_*\cup D_*]\), and one scaled column addition
per query for its border, give all components needed in
\eqref{middle:readout}. Mask out rows outside the queried
subtree and insert the prescribed signed kernel entries on
the swapped axes. Lemma~\ref{middle:panel} bounds the product by
\(\soft\mathcal N(H^2 M+\alpha d)\), and \(d^{1/4}=O(\alpha)\)
gives the same bound for all kernel solves.

Now do the numerical principal pivot and the deletions.
Gathering pivot rows, solving, and forming the correction to
the black by white rectangle use the same bound. In particular
the inverse times the pivot rows costs \(\soft\mathcal N d^{5/4}\)
and the outer correction has inner dimension at most \(d\).
The \(O(d)\) rows and columns changing colors can be gathered
separately. A pivot of size zero uses the unchanged matrix.
Apply the leaf updates of Lemma~\ref{middle:keep}. When moving
back up through the stopping components, include the new
functionals as external rows.

For the remaining new hub choices in the short case, apply
each grouped shear also to the functionals of its ancestors.
There are \(O(M^2)\) ancestors and each axis lies in at most
\(O(M^2)\) acted-on sets. This takes \(O(\mathcal N M^4)\)
operations, at most \(O(\mathcal N H^2)\). Endpoints and
prices are read as described in \eqref{middle:endpoint}.
In the long case bisect the bottom-up order. Solve the lower
half, apply the basis product to the functionals in the upper
half, then solve there. Disjoint subtrees have zero restriction
of one another's functionals. For a known sequence of \(z\)
basis changes \(1-e_{h_i}u_i\trp\), put \(E\) equal to the
matrix of columns \(e_{h_i}\) and \(V_*\) equal to the matrix
of rows \(u_i\trp\). The product in order is
\[
             1-E(1+\operatorname{strictUpper}(V_*E))^{-1}V_* .
\]
This follows by expanding the unit triangular inverse along
increasing index sequences. Thus a sequence of length at most
\(z\) can be applied to \(O(z)\) rows at cost
\(\soft\mathcal N z^{5/4}\), without expanding the full basis
product. Summation gives \(\soft\mathcal N H^{5/2}\), within
\eqref{middle:buildcost} in this case.
The final upward congruences again use Lemma~\ref{middle:timed}.
The new stored data satisfy the same normalization. For a
suspension only the two passes to and from the cut are needed,
with copying of disjoint internal rectangles. If the cut is
inside a positive length, the specified extra unary split uses
the same hub, placing its shear at the old inlet and keeping
the relevant total length. In the use below an interior split
is made only on a virtual edge, so its new upper piece has no
shear. This proves the cost and the representation statements.
\end{proof}
\section{Moves and observations with a suspended part}
\label{middle:repair}

We next identify exactly how far down the forest a move can
require information. Lengths in this section are lengths of the
price forest. A terminal edge is the positive edge retained on
a virtual leaf. Its depth is measured from a root of the forest
through the edge, including its own length. Several layers of
cuts can lie on a path. At present only the first one from the
root is used in the calculation.

\subsection{Moving the visible table}

\begin{lemma}\label{middle:move}
A single-source motion, including its tests, can treat the virtual
leaves as the outputs of ordinary branches until one of their
terminal edges reaches zero. The motion bound of Lemma~\ref{lem:motion} applies. For source
and test axes supplied by the singleton construction in
Section~\ref{sec:temporary}, the truncated tests
\eqref{eq:alltests} use the actual costs of the logical
configuration.
In particular a common move with window \(U\ge1\) takes time
\(\soft\mathcal N H^2\sqrt{U+1}\) if each terminal depth exceeds
\(C_{\rm m}(U+1)\), with \(C_{\rm m}\) an absolute constant.
The sum of motion times used on the retained table is at most
\(C_{\rm m}(U+1)\).
\end{lemma}

\begin{proof}
The static calculation sees just a star. It has at least two axes
of each color by Lemma~\ref{middle:mass} and the outlet prices
have common parity by \eqref{middle:prices}. Thus it meets the
protected-star condition of Lemma~\ref{lem:motion}. If the
star forms a whole rising group by itself, its hub can be
retained by the one-child argument above. If only the hub is
reached, shorten the edge. A change on this star alone therefore
uses just a change in length and possibly a shear on the hub,
both covered by Lemma~\ref{middle:keep}. A new larger group
is treated by an ordinary merge. A terminal edge can shorten only
while it is outermost. During motion the total length down to
its lower end changes at speed at most one. At the opening of
a zero-length ordinary edge the depth is continuous. Hence the
condition on depth suffices even if the terminal edge itself
was short at the start.

For the minimum tests one must justify using the real costs
also at a trial position. A trial uses extra pairs and copies of
singleton contacts at the top. Their labels are external to the
records. Composing with the stored maps before adding a singleton
test or using a copy of its contacts in the outer computation
gives the same scalar for each choice of the other inputs, up
to the common nonzero factor. To see this, keep the unconsumed singleton axes when
comparing the two root functionals in Lemma~\ref{middle:keep}.
The swaps and compulsory equations in the internal part do not
use these axes. Inserting a copy of an external contact row is
the substitution sending the new axis to the old one on the
external exterior space. It commutes with the internal
operations. A repeated singleton in a term gives zero by
alternation. The auxiliary axes and the source contribute only
the extra external contacts specified in the construction.
We do not need tests on arbitrary hidden coordinates.
For a fixed external test \(\ell\), let \(c_\ell\)
be the least actual input cost detected by that test in the
single-source problem, subtracting the offset \(\Gamma\) from
the cost relative to \(X\). It is constant during this motion.
The outlet still gives
\[
   g_\ell(t)=\min_{j:\ell_j(t)\ne0}(t+q_j(t))\le c_\ell
\]
at source price \(-t\), since giving the test price
\(t-g_\ell(t)\) enforces all contact inequalities. Here
Lemma~\ref{middle:exact} is used on \emph{all} monomials.
If the test is zero throughout, both values are infinite.

When \(g_\ell\) increases by less than elapsed time on a
constant-basis interval, the minimizing test on its last open
part reads just the moving active directions or the source.
For a direct contact with the source, the empty inputs pass
the test at equality. Otherwise surjectivity in the proof of
\eqref{eq:alltests} supplies a nonzero tight term. Either term
is realizable with actual inputs by the equality assertion of
Lemma~\ref{middle:exact}. The same argument applies to the tests
transported across a disappearing ordinary branch. Thus for
start time \(t_0\),
\[
 \min\{c_\ell,g_\ell(t_0)+t-t_0\}\le g_\ell(t)\le c_\ell .
\]
This proves the required truncated tests, without an assumption
that a prescribed virtual choice at positive slack has an exact
real representative. All subsequent numerical tests use the
actual costs by \eqref{middle:account}.

For clarity we also check the earlier stopping test for a
common move in Section~\ref{sec:temporary}. Temporarily pair
each still black singleton \(a_i\) with the auxiliary black
axis \(s_i\) as in \eqref{eq:temporary}. The white source and
all these axes are outside the cuts. At the first nontrivial
temporary group the hyperplane argument there gives a nonzero
tight scalar consuming \(a_i,a_j\). Expanding its virtual stars
at equality gives a feasible real choice \(Y\) with
\[
  2w(Y)-2w(X)-\Gamma+2(T-u)-2d'_i-2d'_j=0.
\]
By \eqref{middle:account} this implies \eqref{eq:break} at
the logical configuration. In the opposite direction, as long
as the temporary pairs remain separate, the left side is
nonnegative for every such feasible \(Y\), by the monomial
inequality alone. Thus continuing past the first binding
two-singleton bound of \eqref{eq:allow} is impossible, by
using a real minimizer there. This proves that the trial and
the rerun give the same capped width as on a physical table.
Each run lasts at most \(2U\) in forest units. A constant such
as \(C_{\rm m}=8\) suffices, counting even the discarded trial.

A virtual
edge needs no access to the hidden table, and changes to its
extra matrix on a shear touch just the hub row and column.
These are at most a constant number of arithmetic operations
per changed coefficient. The initial copies and the final
materialization of the table cost \(O(\mathcal N H^2)\)
apart from the ordinary forest data, which are included in
Lemma~\ref{middle:timed} through their grouped lists. This proves
the time bound.
\end{proof}

\subsection{Which branches can be large?}

For the rest of the proof call a positive branch \emph{large}
when \(\mu(U)>a+2\), and \emph{small} otherwise. We use the same
threshold on all layers during a period. The following facts
explain why a threshold in flat coordinates suffices.

\begin{lemma}\label{middle:large}
The large branches are closed upwards. A nontrivial small
component has \(O(a)\) black and \(O(\mathcal N a/H^2)\) total
axes. There are \(O(H^2/a)\) pairwise disjoint large components.
A change of origin preserves each surviving branch's status.
Repair of a small component by the bottom-up rule for increasing
costs creates no large branch inside it.
\end{lemma}

\begin{proof}
For a child \(V\) of \(U\) on a positive branch, if the black
counts differ, they differ by at least two. Thus
\(\mu(V)\le\mu(U)\). If the counts are equal, the other children
are white pairs. A white child hub and a black parent hub are
impossible by the arm argument of Lemma~\ref{middle:mass}.
The same inequality follows. This argument compares the colors
at the merge. Across a cut use the invariant flat count of the
record. The two size assertions follow from
\(|m(U)-\mu(U)|=1\), additivity of \(m\) and the bound
\(O(H^2)\) on its total. The change-of-origin assertion follows
from Lemma~\ref{middle:mass}.

For the repair assertion recall the bottom-up rule. Use repaired
child outlets and move the source given by the fixed old hub
functional through the length of the old branch \(U\).
Every extending group \(G\) that is a nontrivial positive
branch has \(\mu(G)\le\mu(U)\). As before, only equal black
counts with old hub black and new hub white could cause a
failure. The moving source then reads only black axes. All
black axes of \(U\) would be in \(G\), and all of them would
be active since its hub is white. They are orthogonal to the
source in the tight matrix. This leaves no tight first contact
from the source, contradicting reachability of \(G\). This
uses the description after the simultaneous basis corrections
on the rising groups. At any positive time step the same
argument applies. No other operation in this repair creates a
positive branch. Induction from the leaves proves the assertion.
\end{proof}

The ordinary large depth on an axis is the sum of lengths on
the large ordinary branches above it. A terminal virtual edge
will always be large, and we exclude it in measuring ordinary
large depth. Thus on a hidden axis all ordinary branches above
the terminal edge are counted. On an exposed axis the first
small branch and all those below it are omitted. In a
single-source motion each such sum changes at speed at most one.
Indeed the motion acts on disjoint top pieces at each instant,
with lengths entering or leaving at zero, and the status of an
existing branch does not change. Toggling a virtual leaf does
not change its flat mass or length. The cumulative depth
including a terminal edge when one is present has the same
motion bound.

\subsection{Charging a later observation}

The following operation will allow a decision about observation
to be taken after inspecting one more layer. There are two
types of input.
\begin{enumerate}
\item A single search with no large ordinary branch visible.
Observe its displayed flips.
\item Several successive pure openings, each preserving all
previously exposed real pairs, with no motion or observation
between them. Observe the flips exposed by all but the last
opening. Do not observe the flips of that last opening.
\end{enumerate}
Here observing a pair means setting its mark equal to its
current membership. The pair's doubled cost of the next flip
increases by either zero or eight.

\begin{lemma}[Repair after inspection]\label{middle:delay}
Let \(k_0\) be the number of displayed flips designated for
observation. In the second case let \(h_{\rm rep}\) bound the ordinary
large depth just before the last opening. In the first case set
\(h_{\rm rep}=0\). Suppose \(h_{\rm rep}=O(H^2)\), all cuts are large, and the
remaining terminal depths exceed \(2h_{\rm rep}\). These observations and
the repair of the visible data take time
\begin{equation}\label{middle:repairrate}
           \soft\mathcal N\bigl(H^2(1+h_{\rm rep})+a k_0\bigr).
\end{equation}
During the repair all remaining cuts can be kept. Total depths
to these cuts change by at most \(2h_{\rm rep}\). The increase of any
ordinary large depth is bounded by \(2h_{\rm rep}\). The real memberships
do not change.
\end{lemma}

\begin{proof}
A real pair changes at most once during the openings. Label the
newly revealed regions by the opening in which they first became
visible. An ordinary small component containing an observed pair
has all its axes in a single such region. Indeed, crossing out
of that region or containing a later region would make it
contain a large cut branch, whose status has been preserved on
opening. Likewise it has no retained virtual descendant. This
remains true when a cut is a unary piece, since any joined
piece on the same axes is still large. In the first case the
small components are just parts of the forest used by the
search.

Consider the maximal small ordinary components that meet these
flips. The arm condition in Lemma~\ref{upper:light} holds for
each of them with the flips in its region, including the flips
whose observations have zero increase. At the pivot in this
region it holds by Lemma~\ref{middle:real}. At each used
branch the old empty response and the response of the chosen
flips were independent. The change of the tight one-coordinate
space in the proof of Lemma~\ref{lem:pivot} is invertible,
and takes the latter response to the new empty one up to
scale. The choice returning to the old membership therefore
has a nonzero arm in the new coordinates. Subsequent openings
fix the inside choices. They can add a self-contact from above,
which changes only the scalar of the response as in the proof of
Lemma~\ref{middle:build}. All remaining coordinate changes
preserve the independence. Thus the part of the light-component
calculation for a cost increase may be performed now, even
though the pivot itself has already been done. Its total cost
is \(\soft\mathcal N a k_0\). A single pair can raise one of
its prices by the entire increase. No large branch is created
inside these components by Lemma~\ref{middle:large}.

The still required repairs are on the upward closed family
of large ordinary branches that have an observed descendant.
Call this family \(\mathcal B\). Every member was visible
before the last opening, because a previously exposed pair
lies in it. It has retained its length and large status.
Consequently
\begin{equation}\label{middle:repairpath}
                   \sum_{U\in\mathcal B:\,j\in U}l_U\le h_{\rm rep}
                     \quad\text{for every axis }j.
\end{equation}
Here an added unary branch over a remaining terminal edge
cannot have an observed descendant. We leave all other
lower portions of the table in their current bases until
touched by a motion.

In execution, first undo the bases on \(\mathcal B\), writing
its old hub readings in the outlet coordinates of the pieces
that remain. Carry these readings as external rows through
the lower repairs just specified. Then process \(\mathcal B\)
bottom up. For a branch with old inlet hub price \(\beta\),
let \(f\) be its stored reading, including all additions.
In the current child bases start a source with contact \(f\)
at price \(-\beta\) and lower its price through \(l_U\).
After deleting the source the new outlet dominates the old
one on every vector. Indeed, by induction the repaired child
prices dominate the old child prices. This makes their cross
contacts and the initial source legal. In motion each vector
price drops by at most \(l_U\), and a vector read by \(f\)
ends with price at least \(\beta+l_U\) by the source contact.
These are the two terms of \eqref{eq:out}. In particular,
at the root the original singleton tests can be put back at
unchanged prices. The contacts used in this operation are
always those of the same physical form on this region. No
exchange is made.

For a path, the cost in length of taking off the old branches
is at most \(h_{\rm rep}\), and its total time of new motions is also
at most \(h_{\rm rep}\), by \eqref{middle:repairpath}. The small repairs
are in disjoint regions without cuts and cannot create large
depth there. Thus all terminal edges have positive protection
throughout. As in Lemma~\ref{middle:move}, if one could shorten
to zero its entire remaining depth would have vanished.
These estimates prove the stated depth bounds.

It remains to count the work on \(\mathcal B\). We can afford
one pass per unit of its depth. The following details address the
possibly very large number of white axes. At any \(U\in\mathcal B\)
there are only \(h_{\rm rep}\) old ancestor readings, stored with their
domains. Applying a basis change in \(U\) to these readings
therefore uses \(O(H^2)\) exterior rows, even if the total
number of readings in disjoint regions exceeds \(H^2\).
For the same reason they fit the exterior sizes during a lower
repair. Prepare them on descent, applying each undone shear to
the preceding rows on its subtree, and carry them back on ascent.
This covers also a virtual outlet shear, whose effect in the
record is stored by Lemma~\ref{middle:keep}.

One unit of a single-source motion in \(U\) costs
\[
            \soft \mathcal N b_U+H^2p_U .
\]
Indeed the opposite-color scans and static source calculation
on the current pieces take \(\soft p_U(1+b_U)\) by
Lemma~\ref{lem:source}. Each nontrivial piece includes black
axes. Merges in this unit act on disjoint sets, with one hub
reading per new group. Reversing a disappearing edge at the
end, or doing a normalization, also needs just a bounded number
of such disjoint passes. Acting on a black index then uses
\(O(\mathcal N)\) exterior cells, and on a white index
\(O(H^2)\) including the restricted rows. Interior forest data
which are not currently exposed are left in place. The same
upper bound covers the initial descent at that branch. Lists
of the interested ancestors can be built by traversing the
tree with a stack, at a cost including at most \(h_{\rm rep}\) entries
per axis.
Finally \eqref{middle:repairpath} yields
\[
       \sum_{U\in\mathcal B} l_U
                \bigl(\mathcal N b_U+H^2p_U\bigr)
                 =O(\mathcal N H^2 h_{\rm rep}).
\]
Scanning the marks and displayed bits and writing the new
ones take a further \(O(\mathcal N)\) operations. This proves
\eqref{middle:repairrate}.
\end{proof}
\section{The middle band}\label{middle:band}

We now choose the layers and give the whole algorithm while
\(b<v\le\nu R\), where \(\nu=4096\).
The effective cost of a search on the shallowest layer will
be small enough for the windows in Lemma~\ref{middle:harmonic}.
Two different events require a deeper calculation. Elapsed
motion can use up the length protecting a suspended component.
Also an opening can reveal so many changes of membership that
their cost must be paid by an observation. We first handle
depth and then show why a single extra layer of inspection at
the stopping point is useful.

\subsection{Scales in a period}

Enter a period with the physical table, including the ordinary
price forest, and the current marks. Let \(w\) be the singleton
count on entry, and put \(L_w=s_w^2\). During the period call
one application of the rule in Section~\ref{middle:phases}
a day. A day with an exceptional move will be handled on the
full table and ends the period. Otherwise end the period after
\(\lfloor w/4\rfloor+1\) days, or on leaving the band.
Another stopping rule, given below, may end it earlier.
At the start of each day still in the period,
\begin{equation}\label{middle:period}
      v\le w\le2v,\qquad s_w\le s_v\le2s_w,\qquad
      R\le w s_w\le(\nu+1)R,\qquad L_w\le4R.
\end{equation}
Indeed, at most two singletons disappear on an ordinary day,
and \(w>b\ge\sqrt R\).

The scales are chosen for three related reasons. Ignoring the
small powers allowed at the end, the base width in
\eqref{middle:buildcost} should be \(s_w\) to permit summation
by \eqref{middle:windows}. The coefficient of the flip count
should be \(w\), so that multiplying it by the width gives at
least \(R\), as required by Lemma~\ref{middle:panel} at row
bound \(R^2\). Also \(w^2\ge R\) throughout the range in which
we need this calculation. Finally, a width allows a depth
proportional to its square. We therefore space depths by a
ratio \(q\), widths by \(\sqrt q\), and leave room to inspect
several further layers in one step.

Take a fixed integer \(D\ge4\), to be chosen large in the final
estimate. Put
\[
 \begin{gathered}
     d=D^2,\qquad Y_*=\max\{Q_0,\lceil R^{1/(2d)}\rceil\},
     \qquad q=Y_*^2,\\
     G=C_D q^{D+2},\qquad f=G^{10}.
 \end{gathered}
\]
The letters \(G,q\) here denote scale parameters local to this
section. All comparisons to find an integral root can be made
by integer powers and bisection in the row bound.
Let \(C_t\ge 64(1+C_{\rm m})\) be a fixed integer and take
\(Q_0\) large enough that \(q\ge 128 C_t\).
For \(C_*=\max\{Q_0^{2d},4^d\}\) we have
\[
            R\le q^d\le C_* R .
\]
Use \(C_D\ge 100(1+\nu+d+C_*)^2\), increasing this fixed
constant if needed for the absolute size bounds in the
preceding sections. In particular \(G=O_D(R^{(D+2)/d})\)
and \(d q^{D+1}\le G\). The local sizes are
\begin{equation}\label{middle:sizes}
 \begin{aligned}
      H&=\nu G^5 R,& \mathcal N&=100\nu^2 G^{10} N,\\
      a&=G^4 w,& \alpha&=G^5 w,\\
      M_i&=G^2 s_w Y_*^i\quad (0\le i\le d),&
      M_{d+1}&=H .
 \end{aligned}
\end{equation}
These enlarged bounds are used to estimate work, with the
original labels retained. Indeed \(\mathcal N\ge H^2\) since
\(R^2\le4\rho\), and \(M_i\le H\) since
\(s_wY_*^d\le2\sqrt{C_*}R\). We have \(a\le\alpha\le H\),
\(\alpha^2\ge H\) and \(\alpha M_0\ge H\) by
\eqref{middle:period}. Thus the rectangular estimates apply
with \(M=M_i\) at every level.

Level \(d+1\) denotes the full physical table. At levels
\(0,\ldots,d\) use the following depth thresholds,
\[
              h_0=0,\qquad h_i=L_w q^i\quad(1\le i\le d).
\]
They satisfy \(h_d\le4 C_* R^2\le H^2\) and
\(h_i\le M_i^2\).

\subsection{Cutting and reopening}

Starting at level \(d+1\), successively make layers
\(d,d-1,\ldots,0\). Making layer \(i\) on the table at level
\(i+1\) is the following simultaneous suspension.
Descend along the large branches. On each path take the first
large branch whose lower end is at depth strictly greater than
\(h_i\), and suspend it at its outlet. Stop on entering a small
component. If the first crossing is on a terminal edge, let
\(o\) be the depth before that edge. Make an ordinary unary
piece of length \(h_i+1-o\) at its upper end and suspend this
piece, leaving the positive residue on the older virtual leaf.
We will ensure that the older terminal depth exceeds \(h_i+1\).
A path ending before there is a crossing requires no cut.
Every older virtual leaf is thus inside a new suspended piece.
The cuts are disjoint, and there are \(O(H^2/a)\) of them by
Lemma~\ref{middle:large}. The empty collection is allowed and
is also counted as a layer.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\draw[very thin,sea!55,dashed] (155,0)--(155,77);
\node[above,text=sea] at (155,77) {\(h_i\)};
\draw[very thin,sea!55,dashed] (185,0)--(185,67);
\node[below,text=sea] at (185,0) {\(h_i+1\)};
\foreach \y in {18,56} {
 \draw[ink,thick] (30,\y)--(98,\y);
 \fill[ink] (30,\y) circle(2pt);
 \fill[ink] (98,\y) circle(2pt);
 \draw[sea,very thick] (98,\y)--(348,\y);
 \fill[sea] (348,\y) circle(2pt);
}
\draw[accent,line width=2.4pt] (98,18)--(185,18);
\fill[accent] (185,18) circle(3pt);
\node[left] at (27,56) {\(i+1\)};
\node[left] at (27,18) {\(i\)};
\node[above] at (64,56) {\(o\)};
\node[above,text=sea] at (260,56) {old terminal edge};
\node[above,text=accent,fill=white,inner sep=1pt] at (135,24)
 {new cut};
\node[above,text=sea] at (265,18) {residue};
\draw[ink!65] (348,56)--(365,64) (348,56)--(365,48)
 (348,18)--(365,26) (348,18)--(365,10);
\end{tikzpicture}
\caption{A cut inside a terminal edge, with depth increasing to the
right. In level \(i\) the new cut conceals the residue and the
old record. The two lengths add to the former terminal length.}
\label{middle:figcut}
\end{figure}

Immediately after making layer \(i\), the ordinary large depth is
at most \(h_i\) on every axis, and the depth including the new
terminal edge is greater than \(h_i\) on every hidden axis.
In particular level zero has no visible large ordinary branch.
Opening a layer is the pure opening of
Lemma~\ref{middle:build} at all its cuts. The displayed bits
outside the newly disclosed region remain unchanged. All older
cuts inside the opened records reappear simultaneously. We
specify how to keep the depth conditions valid after many such
operations.

Keep \(d\) nonnegative integer clocks \(c_0,\ldots,c_{d-1}\),
initially zero. These clocks are local to the period, unrelated
to the raw weight digits. They will satisfy
\begin{equation}\label{middle:clockcap}
               c_l\le 2q^l\quad(0\le l<d).
\end{equation}
Define
\begin{equation}\label{middle:lapse}
    t_0=0,\qquad t_l=C_t L_w(c_{l-1}+1)
        \quad(1\le l\le d).
\end{equation}
Then \(t_l\le h_l/16\).

\begin{lemma}[Depth through intervening layers]\label{middle:depth}
For a layer \(l\) made with its fresh bounds, suppose that,
while it remains on the stack, the total allowance for motion
and repair is at most \(t_l\). Count the time of each retained
motion and \(2h_{\rm rep}\) for a repair with depth parameter
\(h_{\rm rep}\) in Lemma~\ref{middle:delay}. Then when level
\(l\) is reached, its ordinary large depths are at most
\(h_l+t_l\), and each of its terminal depths is greater than
\(h_l-t_l\). This applies also to the layers used successively
in a single opening sequence.
\end{lemma}

\begin{proof}
For this proof keep the lengths along every path through the
saved pieces, using the current length of the suspending edge
in place of its old length, and the saved lengths underneath.
Keep the flat count at each edge. To measure at layer \(l\),
stop at the cuts of that layer. If a later cut split a terminal
edge of layer \(l\), regard the unary piece and the residual
length together as that same terminal edge. The upper part
acts on exactly the same axes as the residue, with the same
flat count. At this measurement neither part contributes to
ordinary large depth and both contribute to total terminal
depth. This convention also handles iterated splits. On other
edges an inserted boundary does not change the sum of counted
lengths. Cutting is thus free for these two measurements.
Opening restores exactly these lengths by
Lemma~\ref{middle:joint}, and a pivot leaves the status of each
surviving branch unchanged by Lemma~\ref{middle:large}.

In a motion, changes for each path are made only above the
current concealed parts or in the length of its first
concealing edge. No path has simultaneous length changes at
two different depths. The portion measured through a concealed
part is otherwise constant. Thus for both measurements the
absolute change is at most elapsed time.
In a repair, the small parts have no hidden descendants, and
still have no large branches afterwards. Removing the old
upper part and performing the motions there affect a path by
at most \(2h_{\rm rep}\), as in
\eqref{middle:repairpath}. In particular this also bounds the
possible decrease of an older terminal depth. Clock allowances
can therefore be summed even while the measured layer is behind
other cuts. This proves the two inequalities.
\end{proof}

The lemma does not require storing the paths through the hidden
pieces. It uses lengths, masses and the history of operations only
to certify subsequent openings. When a layer is made on level
\(i+1\le d\), the older terminal depths are at least
\(15h_{i+1}/16>h_i+1\), as promised.

\subsection{A day}

For sets of pairs put
\[
 \Delta(X,Y)=|X\dif Y|,\qquad
 C(X,Y,Z)=(X\dif Y)\cap(Y\dif Z).
\]
Here \(\Delta\) counts changed memberships.
The set \(C\) consists of the flips that would change a mark
on observing the new memberships. We describe the procedure
with clocks satisfying \eqref{middle:clockcap} and layer
allowances as in Lemma~\ref{middle:depth}.

\paragraph{Check before searching.}
Compute
\[
 j=\begin{cases}
      1+\max\{l<d:c_l\ge q^l\},&\text{if the set is nonempty},\\
      0,&\text{otherwise}.
    \end{cases}
\]
If \(j+D\ge d\), close the period before this day.
Closing means opening every remaining layer, with no observation.
This gives the physical table, possibly with a new logical set
of the same cost. Start a fresh period and execute the day there,
with \(j=0\). A second such reset is impossible since \(D<d\).
Take \(X,Z\) to be the displayed set and marks in the period
used for the day.

\paragraph{Direct search.}
Search for a single tight consumption at level zero.
If successful, do the pivot and observe exactly its displayed
flips, using Lemma~\ref{middle:delay}, case 1. Simplify and
leave the clocks unchanged. If unsuccessful and the exceptional
rule applies, close the period and execute that rule and
the maximum search on the physical table, as in
Lemma~\ref{middle:endgame}. In this case the day is over.
Opening has preserved exhaustion by \eqref{middle:account}.
The exceptional criterion uses the numerical data, which have
not changed.

\paragraph{Inspection after failure in the ordinary case.}
If the direct search fails and the day is ordinary, put
\[
                          T=R L_w q^j .
\]
Open the first \(j\) layers \(0,\ldots,j-1\). Let \(X_i\)
be the displayed set after opening the first \(i\) layers,
with \(X_0=X\), and let \(A_i=|C(X,X_i,Z)|\).
Starting at \(i=j\), open one more layer at a time. Stop at
the first \(i\) with
\begin{equation}\label{middle:stop}
              A_{i+1}\le f\max\{T,A_i\}.
\end{equation}
Set \(J_*=X_i,\ Y=X_{i+1}\), so the current level is \(i+1\).
If \(A_i>T\), observe just \(X\dif J_*\) and use case 2 of
Lemma~\ref{middle:delay}. Call this an observation during
inspection and put \(\ell_0=A_i\). Otherwise change no marks
in this inspection and put \(\ell_0=0\). In particular we
leave the last layer's flips unobserved. Since the successive
openings affect disjoint sets of pairs,
\begin{equation}\label{middle:inspect}
 \begin{gathered}
       (X\dif J_*)\cap(J_*\dif Y)=\varnothing,\qquad
       \Delta(X,Y)=\sum_{l=0}^{i}\Delta(X_l,X_{l+1}),\\
       |C(X,Y,Z)|\le f\max\{T,\ell_0\}.
 \end{gathered}
\end{equation}

The stopping point satisfies
\begin{equation}\label{middle:look}
                      j\le i,\qquad i+1\le j+D .
\end{equation}
To prove this even on an extremely wide instance, first count
the black axes in the outer table. The count starts at
\(\rho\) and suspension does not change it. Undoing one
\(F\) adds a black axis precisely when its compulsory axis
has the old color white. The principal pivot preserves the
total black count by balance, and deleting the compulsory
axes after their swaps removes precisely as many black axes
as were added. Deleted singletons were originally black and
are now white. Thus the outer count is still \(\rho\).
The number of axes including temporary ones in a single
operation is \(O(\mathcal N)\), with \(O(H^2)\) black.

For every cut the black counts just inside and outside the
saved part differ by at most two, by invariance of the flat
count. In a layer of disjoint cuts this gives \(O(H^2/a)\)
discrepancy, and there are at most \(d+1\) layers. For already
saved layers use their sizes when the layer was made, starting
each time with an outer count of \(\rho\) and at most
\(O(\mathcal N)\) axes. Consequently the displayed set at
any stage has \(O(H^2)\) members, since \(d+1\le a\).
This argument uses only the displayed real bits and color
counts. It is independent of the size of the concealed
realization.

The sets of candidate mark changes increase by inclusion
during inspection, by disjointness. If all \(D\) comparisons
from \(j\) through \(j+D-1\) failed, they would give
\(A_{j+D}> f^D T\), whereas
\(A_{j+D}\le|X|+|X_{j+D}|=O(H^2)\).
This is impossible, since
\[
        \frac{f^D T}{H^2}
          \ \ge\ \frac{G^{10(D-1)}}{\nu^2 R},
        \qquad
        R\le q^{D^2},\qquad G=C_D q^{D+2}.
\]
This proves \eqref{middle:look}.

\paragraph{Motion and second search.}
The logical state is still exhausted by
\eqref{middle:account} and the observation rule. On the table
at level \(i+1\), execute the common move with width capped at
\(s_v^2\), using Lemma~\ref{middle:move}. Update the clocks by
\begin{equation}\label{middle:clocks}
 c'_l=
 \begin{cases}
     1, & l<i,\\
     c_l+1+q^i[\,\ell_0>0\,], & l\ge i .
 \end{cases}
\end{equation}
Make layers \(i,i-1,\ldots,0\) again in that order. At
level zero retry the single-consumption search exactly once.
On success take the pivot and observe the displayed flips
as in the direct case. Simplify the numerical tree and finish
the day. If a period ends, close it and keep the resulting
physical table with the marks that have actually been set.
If still in the band, start a new period.

\begin{lemma}\label{middle:legal}
The daily procedure is well defined, preserves the digit
history and obeys the progress alternatives of
Lemma~\ref{middle:harmonic}.
\end{lemma}

\begin{proof}
For the clocks, if \(l\ge i\) then \(l\ge j\), so
\(c_l\le q^l-1\). Adding at most \(1+q^i\) gives
\eqref{middle:clockcap}. The reset entries also satisfy it.
For depth argue inductively with the allowances of
Lemma~\ref{middle:depth}. A newly made layer uses none of its
allowance. Direct success and the successful retry also use
none since the observation then takes place at level zero.
During inspection, the successive return to level \(l\)
is thus valid with the old allowances. At level \(i\)
before the final opening, all ordinary large depths are
at most \(2h_i\). Level \(i+1\) has terminal depths
greater than \(15h_{i+1}/16\).
Therefore we may afford \(4h_i\) of variation when observing
after inspection, and a further \(C_{\rm m}(s_v^2+1)\)
including the trial allowance for the move. Indeed
\[
     4h_i+C_{\rm m}(s_v^2+1)
          \le (4+5C_{\rm m})L_w q^i
          < h_{i+1}/16 .
\]
This is where the extra layer in \eqref{middle:stop}
is used. The lower bound on terminal depths is for the
deeper layer, whereas only \(2h_i\) is needed for the repair
parameter. For every surviving layer \(l\ge i+1\), the
required increase in its allowance is at most
\[
 C_t L_w\bigl(1+q^i[\,\ell_0>0\,]\bigr).
\]
This fits \eqref{middle:clocks} at \(l-1\). Remaking the
other layers is now allowed, and the fresh bounds start anew.
Closing an entire period uses the same argument, with no move.
In particular the last opening at level \(d\) is allowed to
return to arbitrary height.

Equality of the results of the visible searches with existence
of tight consumptions follows from Lemma~\ref{middle:exact}.
Only displayed pairs with new actual memberships are observed.
In particular none of the pairs of \(X\dif J_*\) was changed
by the inspection's last opening. The changes in logical
configuration during openings are tight, and the numerical
tests still apply after observing by Lemmas~\ref{middle:delay}
and~\ref{middle:move}. Thus the prescribed steps are valid
history steps, and the progress claim follows from the local
rule on the physical or logical configuration, as appropriate.
\end{proof}

\subsection{Cost of a day}

On an ordinary day let \(k\) count displayed flips with
multiplicity and \(\ell\) count changed marks, including any
second search. Let \(e\) be the sum of the layer counters
discarded during inspection. Do not include the separate
operations at period boundaries in these counts. On a day
of direct success use \(j=0\) in the charges, even when a
higher index was available, and take \(e=0\). The following
quantity will be charged before summation,
\begin{equation}\label{middle:ticket}
          R^2s_wq^j+R\ell+vk+R^2e .
\end{equation}

\begin{lemma}\label{middle:dayrate}
The time on an ordinary day is at most \(\soft G^{24}N\)
times \eqref{middle:ticket}. Starting or closing a period,
and an exceptional day including its closure, each take time
\(\soft G^{25}NR^3\).
\end{lemma}

\begin{proof}
First check the counter sizes. A successful joint pivot on
the visible table adds at most one to the counter of its
currently used layer. Opening it discards that counter and
can add one to the next one by the pivot of restoration.
This counts also changes to retained virtual leaves that were
assigned empty. Suspension adds no columns, and motion and
repair cause no new self-contact pivot. The latter use only
the length and outlet shear changes on a retained virtual
leaf. Thus the amount added to all counters on one ordinary
day is at most \(d+3\). The total number of days in any
period is at most \(\lfloor w/4\rfloor+1\). Including a
closure adds at most \(d+1\) further units. Hence each
counter during the period is \(O_D(R)\), within the required
\(O(H^2)\). Moreover the sum of counters discarded during
ordinary days is at most \(d+3\) times the number of such
days. One can charge each discarded unit to its creation
since each period starts at zero.

For Lemma~\ref{middle:build} take the traversed part to be
the large ordinary branches, including the branches to be
rewritten at the newly opened cuts. All remaining small
components meet its stopping bounds by Lemma~\ref{middle:large}.
A cut being opened has large mass and remains large. When
returning from level \(l\) to \(l+1\le d\), the traversed
height is \(O(1+h_{l+1})\), since after opening these paths
are the large ordinary paths at level \(l+1\). A unary
piece above an older terminal edge adds at most one temporary
node per path. Thus either the short or the long calculation
applies with \(M_{l+1}\), even if ordinary lengths inside
small parts are enormous. The same bounds apply to the new
suspensions. In making layers again after the last opening
and motion, the retained level \(i+1\) has the updated depth
bound. For the full table use \(M_{d+1}\).
Always \(J=O(H^2/a)\), so \(\alpha J=O(GH^2)\).
At level zero use \(M_0\) for the direct and second search.

On a day with inspection the largest width used in these
operations is bounded by
\[
               M_{i+1}\le G^2s_w q^j Y_*^D\le G^3s_w q^j .
\]
For the observation during inspection we have
\(\ell\ge\ell_0>T\) if the repair is required. In this case
\[
                h_i\le L_w q^i\le G T/R\le G\ell/R .
\]
Thus the cost of Lemma~\ref{middle:delay} fits the \(R\ell\)
part after scaling, with the constant part and all short
observations covered by \(R^2s_w q^j\) and \(vk\).
The common motion costs \(\soft\mathcal N H^2s_v\).
The bit operations for the masks, counts and tests require
\(O_D(\mathcal N)\) by individual scans. Simplification and
the other local decisions are also covered by the search
and motion bounds.

Combining these inequalities, including the analogous direct
case, the time per day is bounded by
\[
   \soft\mathcal N
       \left(H^2G^3s_w q^j+H^2G\ell/R+\alpha k+H^2e\right).
\]
Substitution of \eqref{middle:sizes} and \(w\le2v\) gives
the stated factor \(G^{24}N\). For boundary operations allow
\(\soft\mathcal N H^3\) using all \(d+1\) layers, since the
counters are \(O_D(R)\) and a single opening has \(k=O(H^2)\).
Direct initialization from a physical table is also covered
by this long calculation. For an exceptional day include
the full motion and maximum search bound already used in
Lemma~\ref{middle:endgame}. This proves the lemma.
\end{proof}

\subsection{Summing over periods}

The sums below apply to every finite prefix of the middle
band, including one ending within a period. Write \(L_\rho=L(\rho)\).
Lemmas~\ref{lem:prefix}, \ref{middle:harmonic}
and \ref{middle:legal} give
\begin{equation}\label{middle:basic}
 \sum_{\rm ordinary} s_w=O(RL_\rho),\qquad
 \sum_{\rm ordinary}\ell=O(R^2L_\rho),\qquad
 \#\{\text{exceptional days}\}=O(L_\rho).
\end{equation}
All constants in the following estimates may depend on \(D\).
The counter argument also gives \(\sum e=O_D(RL_\rho)\).
The first issue is to pay for the factor \(q^j\).

\paragraph{Clocks.}
Use a potential, zero at each period start,
\[
                     S(c)=R^2 s_w q\sum_{l<d}c_l.
\]
On a day of inspection, account for \eqref{middle:clocks} by
first setting the clocks below \(i\) to zero, then adding one
to every clock and finally including the extra increments for
observation. When \(j>0\), the first operation releases at
least \(R^2s_w q^j\), since
\(j-1<i\) and \(c_{j-1}\ge q^{j-1}\). On a day charged at
\(j=0\) use \(R^2s_w\) directly.
The unit increments add at most
\(d q R^2s_w\). Any extra increments due to observation add
at most
\[
           d q R^2s_w q^i
              \le d q^{D+1}R^2 L_w q^j
              \le d q^{D+1} R\ell .
\]
Consequently, with \(S_{\rm close}\) the value discarded at a
period boundary, including an early closure, telescoping gives
\begin{equation}\label{middle:sumclock}
   \sum_{\rm ordinary} R^2s_w q^j + \sum_{\rm boundaries} S_{\rm close}
      \le (1+d q^{D+1})\sum_{\rm ordinary}(R^2s_w+R\ell)
      =O_D(G R^3 L_\rho).
\end{equation}
A final nonnegative potential has been dropped. The estimate
also covers a prefix consisting only of direct successes.

A closure caused by \(j+D\ge d\) has
\[
         S_{\rm close}\ge R^2s_w q^j
               \ge R^3/q^D .
\]
There are therefore at most \(O_D(G^2 L_\rho)\) early closures.
A closure due to age has already used more than
\(w/4\) ordinary days, so their sum of \(s_w\) exceeds \(R/4\).
Such closures and exceptional ones are \(O(L_\rho)\) by
\eqref{middle:basic}. There can be at most one final exit
from the band. Altogether the number of periods met by the
prefix is \(O_D(G^2 L_\rho)\).

\paragraph{Discrepancies of displayed pairs.}
The other issue is the number of flips. A flip either removes
a disagreement with the marks or makes one. More precisely
\begin{equation}\label{middle:identity}
       \Delta(X,Y)+\Delta(Y,Z)
         =\Delta(X,Z)+2|C(X,Y,Z)|.
\end{equation}
For each flipped pair with the new bit equal to its mark, the
left and right contributions are one. For each other flipped
pair they are two. Unchanged pairs give identical terms on
both sides. When observing all flips, replacing \(Z\) by
the new marks on the left can only reduce that side, and the
cardinality on the right equals the number of marks changed.

Let \(X',Z',v'\) denote the data on the next step, before a
possible period closure. For inspection apply
\eqref{middle:identity} and \eqref{middle:inspect} through
\(Y\), observe the earlier flips when specified, and then
use \eqref{middle:identity} for the further changes at the
second search. This gives
\[
 k+\Delta(X',Z')\le
 \Delta(X,Z)+2 f\max\{T,\ell_0\}+2(\ell-\ell_0).
\]
This sum counts a pair flipped back at the second search a
second time. In the direct case only \(2\ell\) is needed on
the right in addition to \(\Delta(X,Z)\). Since \(v'\le v\),
\(vT\le(\nu+1)R^2s_w q^j\) and \(v\le\nu R\), both cases give
\begin{equation}\label{middle:sumflip}
 vk+v'\Delta(X',Z')\le v\Delta(X,Z)
           +2(\nu+1) f\bigl(R^2s_w q^j+R\ell\bigr).
\end{equation}

A closure can change the logical set without observing the
change. We can afford to discard the discrepancy potential
there and charge it anew at every entry. In fact \(X\) on
entry is a physical solution with at most \(\rho/2\) pairs.
The marks began empty at the start of this digit, and their
number is at most the number of previous mark changes
\(O(R^2L_\rho)\) by Lemma~\ref{lem:prefix}. Each initial
potential is therefore \(O(R^3 L_\rho)\).
Summing \eqref{middle:sumflip} within each period and using
\eqref{middle:sumclock} and the period count gives
\[
                  \sum_{\rm ordinary}vk
                    =O_D(G^{11} R^3 L_\rho^2).
\]
In particular no bound on the number of changes between
hypothetical completions in the concealed regions was needed.

\begin{theorem}[Middle band]\label{middle:main}
From a physical table in a valid digit history with at most
\(4096R\) singletons, one can reach at most \(b\) singletons
and return a physical table in time \(\soft NR^3\). With the
same bound one can finish the digit.
\end{theorem}

\begin{proof}
If necessary run the periods just described. Each day uses a
finite sequence of operations by \eqref{middle:look} and
Lemma~\ref{middle:legal}. An early closure is followed by a
day in a fresh period. The bounds on every finite prefix in
\eqref{middle:basic} now force termination. At the last boundary
all concealed pairs have been restored, with the same logical
cost and the current marks. The resulting history is valid
also for the final steps of Lemma~\ref{middle:endgame}.

By Lemma~\ref{middle:dayrate}, summing
\eqref{middle:ticket} and adding the boundary and exceptional
costs gives at most
\[
            \soft G^{35}NR^3 L_\rho^2
\]
where the loss of this estimate still uses \(H^2\) as row
bound.
For any desired \(\eta>0\) choose \(D\) so large that
\(35(D+2)/(2D^2)<\eta/2\). Then
\(G^{35}=O_\eta(\rho^{\eta/2})\) and \(H^2\) is bounded
by a fixed power of \(\rho\) times a constant depending only
on \(\eta\). Use the matrix and search estimates with sufficiently
small positive losses that they together use at most the other
\(\rho^{\eta/2}\). Since \(\mathcal N\) is \(N\) times at most
a fixed polynomial in \(\rho\) up to a constant, the logarithms
remain powers of \(L(P+\rho)\). This proves the bound in the
original convention. When there are already at most \(b\)
singletons, only the endgame is needed.
\end{proof}
\tocband{Putting the bounds together}
\clearpage
\section{The running time of the algorithm}\label{sec:finish}

We now combine the estimates. A digit algorithm will always mean
one with the full output specified at \eqref{eq:digit}. This convention
is essential. The small weighted problems use the last exchange
table, whereas the next digit needs the compact certificate.

\subsection{One pass over a digit}\label{sec:pass}

Here is the order of execution in the improved algorithm.
Fix a rational $a\in[3/4,1)$ and a previously constructed
digit algorithm.
\begin{enumerate}[label=\textbf{\arabic*.}]
\item Read the compact certificate, clear the marks and put a
singleton at each row. The old basis supplies the upper bound
on the cost. Start with $B=\varnothing$ and $G=1$.
\item \emph{Search with a cap.} Compute $T$ by \eqref{upper:gate}.
Handle single pairs directly. For every other slot with $q$
black axes, use the given digit algorithm through
Lemma~\ref{flags:main} if $q\le T$, and the lists maintained by
Proposition~\ref{upper:life} otherwise. Run Proposition~\ref{upper:capped},
pivot on its choice and observe the flipped pairs. If there are
$G$ gains and $2G<\rho$, double $G$ and repeat this step.
\item \emph{Leave an exhausted price.} If $v>4096R$, make the move
of Lemma~\ref{lem:local}. After a common move of width one set
$G=1$. After an exceptional move set $G=\rho$. In either case
go back to step 2. Otherwise pass the physical table to step 4.
Test $v$ only after exhausting the price, even at entry.
\item \emph{Unfold parts on demand.} While $v>b$, run the periods
of Section~\ref{middle:band}. Each day search for one tight gain.
On success, including at a retry, pivot and observe all displayed
flips. On ordinary failure open the prescribed layers and observe
only as specified by the inspection rule. Make a common move with
width capped at $s_v^2$, rebuild the layers and retry once.
In the exceptional case close the period, make the exceptional
move on the physical table and take a maximum tight consumption.
Closing a period opens all remaining layers without observation.
\item \emph{Finish on the full table.} Keep the marks fixed and
apply Lemma~\ref{middle:endgame} until no singleton remains.
Save the physical table and normalized forest. Remove the private pairs from the answer
and build the next compact certificate as in
Lemma~\ref{lem:restriction}.
\end{enumerate}

\Needspace{10\baselineskip}
The only calls to a digit algorithm in this list occur in step 2.
There are $O(L(q))$ calls per slot per trial. Each starts from
a \emph{local} certificate and solves one digit.
It never reads the original weight prefixes. Here are the costs
over the entire pass when the available exponent is $\sigma>3/2$,
with the losses of Section~\ref{sec:tools} understood.

\begin{center}
\small\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xll@{}}
\toprule
\textbf{Work} & \textbf{Total bound} & \textbf{Accounting}\\
\midrule
Entry and exit & $N\rho^{5/4}$ &
 Lemmas~\ref{lem:sites}, \ref{lem:restriction}\\
Capped trials and local calls &
 $N(\rho^{5/2-a}+\rho^{1+a(\sigma-1)})$ &
 Lemmas~\ref{upper:trial}, \ref{upper:visits}\\
Price, basis and list updates in the upper band & $N\rho^{3/2}$ &
 Proof of Theorem~\ref{upper:main}\\
Middle band and endgame & $N\rho^{3/2}$ &
 Theorem~\ref{middle:main}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{A finite sequence of improvements}

For integers $j\ge0$ put
\begin{equation}\label{eq:sequence}
 \beta_0=2,\qquad a_j=\frac{3}{2\beta_j},\qquad
 \beta_{j+1}=\frac52-a_j=1+a_j(\beta_j-1).
\end{equation}
The last equality follows from $a_j\beta_j=3/2$.
For example, $\beta_1=7/4$ and $\beta_2=23/14$.
Writing $e_j=\beta_j-3/2$ gives
$e_{j+1}=e_j/(3/2+e_j)$. Thus
\begin{equation}\label{eq:explicit}
       \beta_j=\frac32+\frac1{4(3/2)^j-2},
       \qquad \frac34\le a_j<1 .
\end{equation}
Indeed $1/e_0=2$ and $1/e_{j+1}=(3/2)/e_j+1$.

\begin{proposition}[One improvement]\label{prop:improve}
Suppose we have a digit algorithm of exponent $\sigma$.
For any $j\ge0$ and $\mu>0$ satisfying
\[
           \sigma\ge\beta_j,\qquad
           a_j(\sigma-\beta_j)<\mu
\]
there is a digit algorithm of exponent $\beta_{j+1}+\mu$.
\end{proposition}

\begin{proof}
Start with the compact certificate. Give all rows their individual
unit columns and start the digit with no pairs and no marks.
Lemmas~\ref{lem:digit} and~\ref{lem:sites} give the initial
inequalities and gap. Process the upper band by
Theorem~\ref{upper:main} with cutoff exponent $a_j$, using the
given program through Lemma~\ref{flags:main}. At most $4096R$
singletons remain, with a physical table and a valid history.
Theorem~\ref{middle:main} and Lemma~\ref{middle:endgame} give a
complete selection. It minimizes the marked costs by
\eqref{eq:num}, since a comparison with any other complete
selection consumes no singletons. Retain its table and use
Lemmas~\ref{lem:restriction} and~\ref{lem:compress} to return to
the ordinary problem. In particular the input for the next use
of the digit algorithm is again compact.

For the upper band the two exponents to be covered, before arbitrarily
small losses, are
\[
       \frac52-a_j=\beta_{j+1},\qquad
       1+a_j(\sigma-1)=\beta_{j+1}+a_j(\sigma-\beta_j).
\]
Both are strictly below $\beta_{j+1}+\mu$. The remaining costs,
including entry and exit, are $\soft N\rho^{3/2}$, since
$R^3\le 8\rho^{3/2}$. Take the internal losses within these
strict gaps. We have $\rho\le6\rho_0$ and $N=O(p_0)$, so all
terms fit \eqref{eq:digit}. The internal calls use only the
previously constructed algorithm. Their logarithmic factors are
bounded by a fixed power of $L(p_0+\rho_0)$, since local dimensions
are at most a constant times the parent dimensions. Extra read
charges add at the finite number of levels, and a returned physical
table can be written out once at cost $O(N\rho)$ plus these read
charges. The bound for a whole digit is independent of the size of
its inherited costs.
\end{proof}

\begin{corollary}\label{cor:digit}
For every $\eps>0$ a digit algorithm of exponent $3/2+\eps$
exists.
\end{corollary}

\begin{proof}
Begin with exponent seven from Corollary~\ref{middle:base}.
For $s\ge2$ put $j=0$, $\sigma=s+1/8$ and $\mu=s-7/4$.
The margin in Proposition~\ref{prop:improve} is
\[
          \mu-\tfrac34(\sigma-2)
                    =\tfrac14(s-2)+\tfrac5{32}>0 .
\]
Hence an exponent $s+1/8$ gives exponent $s$. Forty applications
give exponent two.

We next obtain $\beta_j+\mu$ for every $j$ and every $\mu>0$.
The base case follows by weakening the last bound. For the
induction step use the program at $\sigma=\beta_j+\mu/2$ and
apply Proposition~\ref{prop:improve}, since $a_j\mu/2<\mu$.
Finally choose $j$ by \eqref{eq:explicit} so that
$\beta_j<3/2+\eps$ and use $\mu=3/2+\eps-\beta_j$.
All choices are made before receiving the matrix. In particular
the depth is fixed even if some subproblem is as large as its
parent. The constants and the logarithmic degree are finite
for each fixed $\eps$.
\end{proof}

\subsection{Restoring the original dimensions and weights}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Return the default empty answer if $n=0$ or $r=0$.
Otherwise make the two copies and the links of
Section~\ref{sec:scale}. Use Corollary~\ref{cor:digit} once per
binary prefix, beginning with the all-zero certificate.
Equation~\eqref{eq:gap} supplies the hypotheses at each call.
At the final prefix any optimum with the returned marks minimizes
the original expense by the factor $H+1$ in the encoding.
The first copy of this basis therefore solves the original problem.
All ties in searches, elimination and sorting can be resolved by
the stored index orders.

Recall $\rho_0=2H\le 2r$, $p_0=n+H\le 2n$ and $W_0=\max_i|w_i|$
for the original weights.
For some fixed integer $d_0\ge0$ the total charge is at most
\[
  O_{\eps}\!\left(
      nr^{3/2+\eps} L(n+r)^{d_0}
       \bigl(1+L(H)+L(W_0)\bigr)\right).
\]
The constants are uniform in $\F$. Lemmas~\ref{lem:mm} and
\ref{lem:unweighted} fix the coefficient tables before the field is
specified. All other field computations use the same arithmetic and
zero tests, with size bounds valid on every branch. The rational
functions used to prove Lemma~\ref{lem:source} do not enter the program.

This count includes the row reduction, reading the pairing, extracting
all digits and writing the output. Since $L(H)\le L(n+r)$,
$W_0\le W$ and $L(W)\ge1$, the parenthesis is
$O(L(n+r)L(W))$. For $n+r\ge2$ these two logarithms are bounded
by constant multiples of $\log(n+r)$ and $\log(2+W)$,
respectively. This yields \eqref{eq:main} with $d=d_0+1$.
In particular no factor $\log(2+W)$ is incurred inside the
sequence of improvements.
\end{proof}

\subsection{What the exponent improvement gives}\label{sec:loss}

The saving over the earlier row exponent can already be seen
after two applications of \eqref{eq:sequence} starting at two.
The first uses $a_0=3/4$. The second uses $a_1=6/7$ and gives
\[
  1+\frac67\left(\frac74-1\right)
       = \frac{23}{14} = \frac53-\frac1{42}.
\]
For instance, allowing a margin of $1/84$ at this point gives
row exponent $139/84$ including the small power losses.
Throughout these improvements the dependence on $n$ stays
linear up to logarithms. This distinction matters on wide
instances. A factor $(n+r)^\eta$ in a product estimate could
not in general be absorbed by making the internal row exponent
smaller.

Two features prevent setting $\eps=0$ in this proof.
First, every finite term of \eqref{eq:explicit} is strictly
above $3/2$. Second, even the middle-band construction chooses
a number of layers depending on the allowed loss. In
Theorem~\ref{middle:main} the factor $G^{35}$ is absorbed by
fixing $D$ large enough before seeing the input. Neither the
constant nor the logarithmic degree was bounded uniformly as
the margin tends to zero. Obtaining a bound with row power
exactly $3/2$ and only logarithmic losses would require
further estimates.

The dependence on the weight magnitude has a different source.
It counts the prefixes of the original expenses. Even with
unit-cost arithmetic on prices, larger expenses can require
more digits. Thus the bound here leaves open whether one can
obtain the same dimension dependence with a number of operations
independent of $W$.

\clearpage
\section*{Formalization and methodology}
\phantomsection\addcontentsline{toc}{section}{Formalization and methodology}\label{sec:verification}

\paragraph{Scope of verification.}
The companion Lean~4 project states the following theorem in
\code{Elementary15.lean}.
\begin{center}
\code{NR15.weighted\_linear\_matroid\_parity\_elementary}
\end{center}
\noindent
It quantifies over a field with an
equality test and a positive real $\eps$, then fixes one program
and constants for all dimensions, pairings and signed integer
weights. For the same execution it proves independence of the
selected original columns, optimal weight and the elementary operation
bound with natural logarithms. Uniqueness is for the output and
charge of that program. The optimum itself may have ties.
This is a theorem about an arithmetic algorithm. It does not
estimate bit costs or timings on a particular computer.

The Lean theorem fixes the field before choosing the program
and constants. The uniformity in the field in Theorem~\ref{thm:main}
is proved here using Lemmas~\ref{lem:mm} and~\ref{lem:unweighted}.
The formalization also uses integer product formulas~\cite{integral}.
In the upper
band this paper uses the fixed threshold $R$ on the pivot-invariant
mass of Lemma~\ref{upper:masslemma}. The formal proof uses a size
threshold that increases with a counter, defined in
\code{NR15/Root/HighSize.lean}. This concerns the physical updates,
separately from the trial parameter $T$ in \eqref{upper:gate}.
The formal check applies to the statements in the source files. It does not certify
the wording of this manuscript or a line-by-line correspondence
between the two presentations.

\paragraph{Reading the formal proof.}
The following files are entry points for comparing the statements
and the accounting in the two arguments. All paths start in the
project directory.
\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textbf{Role in the proof} & \textbf{Lean source}\\
\midrule
From a digit algorithm to the original problem & \code{NR15/Digit/Goal.lean}\\
Combining the search procedures & \code{NR15/Route/Build.lean}\\
The exponents and cutoffs in \eqref{eq:sequence} & \code{NR15/Cost/Exponent.lean}\\
Finite iteration from the initial exponent & \code{NR15/Boot/Reduce.lean}\\
Equivalence of the two cost accounts & \code{Elementary15/Exact.lean}\\
Independence in the input matrix & \code{Independence15.lean}\\
The four-row instance in Example~\ref{ex:copy} & \code{Worked15.lean}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Reproducibility.}
The project directory is \href{https://github.com/tomabou/math/tree/main/weighted-linear-matroid-parity-nr15}{\code{weighted-linear-matroid-parity-nr15}}
in the distribution for \href{https://github.com/tomabou/math}{\code{tomabou/math}}.
It contains the proof sources, dependency pins and scripts.
On Linux with Bash, GNU coreutils, Git, Python~3 and Lean~4.34.1
via elan, run \code{bash scripts/replay15.sh -{}-cache -{}-kernel} in that directory.
The main theorem reports only \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. The SHA-256 digest of the proof input
manifest \code{checks15/proof-inputs.sha256} is
\begin{center}
{\footnotesize\ttfamily 5957d057d24dfa648df1ef58b83b4f8026066931c1fb6a67bb33cfba2a43725a}
\end{center}

\paragraph{AI assistance.}
OpenAI Codex and parallel agents were used to develop and check
parts of the argument from the proposed algorithm and the earlier
formalization, write and test Lean proofs, search the literature,
draft and revise the English and Japanese texts, and check the
calculations and references. Lean and its kernel checker were used
for the formal proofs. The mathematical proof above can be read
independently of the software.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\emergencystretch}{3em}
\newcommand{\pubdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\pubarx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\pubhex}[1]{\href{https://hexagonmath.org/#1}{\nolinkurl{Hexagon:#1}}}

\endgroup
\end{document}